\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,amsfonts,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem}
\usepackage{microtype,xcolor}
\usepackage{tikz}
\usepackage[titles]{tocloft}
\definecolor{sectionblue}{HTML}{153E6B}
\definecolor{sourceteal}{HTML}{005E59}
\usepackage[
  colorlinks=true,
  linkcolor=sectionblue,
  citecolor=sourceteal,
  urlcolor=sourceteal,
  pdftitle={New bounds on centrally symmetric universal cover polytopes},
  pdfsubject={Universal covers circumscribed about a ball and odd interpolation on the sphere},
  pdfauthor={Yizhen Chen}
]{hyperref}
\setlist[enumerate]{leftmargin=2.2em,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{construction}[theorem]{Construction}
\newtheorem{setup}[theorem]{Set-up}

\theoremstyle{remark}

\providecommand{\R}{\mathbb R} 
\providecommand{\Z}{\mathbb Z} 
\providecommand{\Ftwo}{\mathbb F_2} 
\providecommand{\SO}{\operatorname{SO}} 
\providecommand{\OO}{\operatorname{O}} 
\providecommand{\PSO}{\operatorname{PSO}} 
\providecommand{\Spin}{\operatorname{Spin}} 
\providecommand{\SU}{\operatorname{SU}} 
\providecommand{\RP}{\mathbb {RP}} 
\providecommand{\CP}{\mathbb {CP}} 
\providecommand{\Sq}{\operatorname{Sq}} 
\providecommand{\eps}{\varepsilon} 
\providecommand{\im}{\operatorname{im}} 
\providecommand{\rank}{\operatorname{rank}} 
\providecommand{\Iso}{\operatorname{Iso}} 
\providecommand{\Cyl}{\operatorname{Cyl}} 
\providecommand{\Th}{\operatorname{Th}} 
\providecommand{\KO}{\mathrm{KO}} 
\providecommand{\KU}{\mathrm{KU}} 
\providecommand{\KSp}{\mathrm{KSp}} 
\providecommand{\absmap}{\operatorname{abs}} 
\providecommand{\cylpair}{\mathcal D} 
\providecommand{\wpoly}{\Omega} 
\begin{document}
\begin{center}
{\Large\bfseries New bounds on centrally symmetric universal cover polytopes\par}
\medskip Yizhen Chen
\end{center}

\begin{abstract}
A convex set in $\R^d$ is a universal cover if it contains a congruent
copy of every set of diameter one. Let $n(d)$ be the largest $N$ for
which every centrally symmetric polytope in $\R^d$ with $N$ pairs of
opposite facets, all tangent to an inscribed ball of diameter one, is
a universal cover. We prove that $n(d)\ge\lceil 4d/3\rceil$ for every
$d>1$. If $s\ge2$ is a power of two and $m\ge3$ is odd, we also prove
that $n(sm)\ge sm+3s-1$. For $m=3$ this matches Chen's upper bound
and gives $n(3s)=6s-1$. This work is generated by AI.
\end{abstract}

\tableofcontents
\clearpage
\section{Introduction}\label{sec:01-introduction}

A convex set $K\subset\R^d$ is a \emph{universal cover} if every set
of diameter one fits inside $K$ after an isometry. We allow
translations, rotations and reflections. Lebesgue asked for a
universal cover of least area in the plane \cite[p.~4]{pal1920}.
In higher dimensions one asks for the least volume.

The unit cube is a universal cover in every dimension, since the
projection of a set of diameter one on each coordinate axis fits
in an interval of length one. We can reduce the volume of the cube
by cutting off corners with pairs of parallel planes tangent to its
inscribed ball. This suggests a question about all centrally symmetric
polytopes circumscribed about a ball of diameter one.
\begin{quote}
How many pairs of parallel facets can we prescribe and still
guarantee a universal cover for \emph{every} choice of directions?
\end{quote}

Fix $d>1$. Choose unit vectors $v_1,\ldots,v_N$ spanning $\R^d$,
no two equal or antipodal. We call such a list \emph{admissible}.
The corresponding pairs of tangent hyperplanes bound the polytope
\[
 K(v_1,\ldots,v_N)
   =\bigcap_{i=1}^N\{x\in\R^d: |x\cdot v_i|\le\tfrac12\}.
\]
Each pair gives two facets, since at $\pm v_i/2$ the other
inequalities are strict. Conversely, every such polytope has this
form once we put the centre of the ball at the origin.

Let $n(d)$ be the largest $N$ for which $K(v_1,\ldots,v_N)$ is a
universal cover for \emph{every} admissible list. Adding directions
shrinks $K$, so a single failure at $N$ rules out every larger count.

The word \emph{every} matters already in dimension three. The
rhombic dodecahedron and the regular dodecahedron each have six
pairs of facets. Circumscribe both about a ball of diameter one.
The rhombic dodecahedron is a universal cover, as shown by Makeev
\cite{makeev1997}, Kuperberg \cite{kuperberg1999} and Hausel, Makai
and Sz\H{u}cs \cite[Theorem~3]{hausel2000}. Chen proved that the
regular dodecahedron fails to cover some sets of diameter one
\cite[Theorem~2(i)]{chen2026}.

\subsection{Earlier bounds}

Makeev \cite{makeev1981} proved that every choice of $d+1$ pairs
gives a universal cover. In dimensions four and eight he proved the
same for $2d-1$ pairs. Chen recalls both arguments in
\cite[Proposition~14 and the proof of Proposition~5(ii)]{chen2026}.
In the other direction, Makeev constructed examples with $3d-2$
pairs that fail to be universal covers \cite[p.~200]{makeev1982b}.
Chen reduced this count to $2d$ in every dimension
\cite[Theorem~6]{chen2026}. Thus
\[
                         d+1\le n(d)\le 2d-1 .
\]

Call a power of two \emph{dyadic} and write $d=sm$ with $s$ dyadic
and $m$ odd. For $d>2$, Chen \cite[Proposition~5(ii)]{chen2026} proved
\[
 n(d)\ \ge\
 \begin{cases}
   2d-1 & \text{if }m=1,\\
   d+1  & \text{if }m>1,\ s=1,\\
   d+3  & \text{if }m>1,\ s=2,\\
   d+s  & \text{if }m>1,\ s\ge4 .
 \end{cases}
\]
In particular $n(d)=2d-1$ for dyadic $d$, including $d=2$ by the
bounds above.

If we are free to choose the directions, the maximum grows
quadratically with $d$. Makeev \cite{makeev1982a} proved that
$N\le d(d+1)/2$ for any universal cover of this form and conjectured
that equality is possible. Chen constructed examples attaining
equality in every dimension \cite[Theorem~4 and Proposition~13]{chen2026}.

\subsection{Results}

Our bounds hold for \emph{every} admissible choice of directions.

\begin{theorem}\label{thm:introduction-main}
For every integer $d>1$,
\[
                         n(d)\ge\left\lceil\frac{4d}{3}\right\rceil .
\]
\end{theorem}

Thus we may prescribe $\lceil d/3\rceil$ further pairs of facets
after choosing $d$ pairs with independent normals. In particular
this improves the bound $d+1$ in every odd dimension $d\ge5$.
In dimension eleven, for example, the guarantee rises from twelve
pairs to fifteen.

For even $d=sm$ with $m\ge3$, an unsigned note supplied with the
problem (Appendix~\ref{app:ai-problem}) gives $n(sm)\ge sm+2s-1$.
This agrees with Chen's lower bound for $s=2$ and improves it by
$s-1$ pairs for $s\ge4$. Our second result gains a further $s$ pairs.

\begin{theorem}\label{thm:introduction-even}
Let $s\ge2$ be dyadic and $m\ge3$ odd. Then
\[
                     n(sm)\ge sm+3s-1 .
\]
For $m=3$ we have $n(3s)=6s-1$.
\end{theorem}

For sharpness when $m=3$, take the product of $3s/2$ regular
octagons, each circumscribed about a disk of diameter one. This
polytope has $6s$ pairs of facets and fails to be a universal cover
\cite[Theorem~6]{chen2026}. Thus we have a second infinite family
of exact values, beginning with
\[
                 n(6)=11,\qquad n(12)=23,\qquad n(24)=47 .
\]
Together the two theorems improve the bounds above in every
non-dyadic dimension greater than three.
We also obtain bounds on whole intervals of dimensions, with no
divisibility condition on $d$.

\begin{corollary}\label{cor:introduction-tails}
For every dyadic $s\ge2$ and every integer $d$,
\begin{enumerate}[label=(\roman*)]
\item if $d\ge7s$, then $n(d)\ge d+3s-1$,
\item if $d\ge5s$, then $n(d)\ge d+2s$.
\end{enumerate}
\end{corollary}

For instance, $s=2$ gives four extra pairs from dimension ten on
and five from dimension fourteen on. Section~\ref{sec:06-even}
proves a stronger form of Theorem~\ref{thm:introduction-even}.
In Section~\ref{sec:18-bound} we assemble the dimension estimates
to prove Theorem~\ref{thm:introduction-main} and
Corollary~\ref{cor:introduction-tails}.

\subsection{From universal covers to odd interpolation}\label{sec:cover-fit}

A translation moves the midpoints of all projections by a single
linear form. This observation turns circumscription into an
interpolation problem, as in Makeev \cite[Theorem~1]{makeev1982a}. See also
\cite[\S6]{hausel2000} for the edge directions of a regular simplex.
We give the equivalence for smooth test functions.

For a set $X$ of diameter one let $h_X(v)=\sup_{x\in X}x\cdot v$.
The smallest closed interval containing its projection in direction
$v\in S^{d-1}$ is $[-h_X(-v),h_X(v)]$. It has length at most one.
Its midpoint, called the \emph{shift} in
\cite[Definition~7]{chen2026}, is the continuous odd function
\[
                    s_X(v)=\frac{h_X(v)-h_X(-v)}2 .
\]
Translating $X$ by $-b_0$ subtracts $b_0\cdot v$ from this midpoint.
Thus if $s_X(gv_i)=b_0\cdot gv_i$ for every $i$ and some $g\in\OO(d)$,
then $X\subset b_0+gK(v_1,\ldots,v_N)$. For a body of constant
width one the converse holds as well, since each interval then fills
its slab.

Call the normals $v_i$ \emph{labels}. A \emph{fit} to an odd
function $f$ consists of $g\in\OO(d)$ and $b_0\in\R^d$ with
\begin{equation}\label{eq:cover-fit}
                   f(gv_i)=b_0\cdot gv_i\qquad(1\le i\le N).
\end{equation}
We claim that $K(v_1,\ldots,v_N)$ is a universal cover if and only
if every smooth odd $f\colon\R^d\to\R$ admits a fit.

Indeed, Chen \cite[Lemma~8]{chen2026} realizes a small positive
multiple of any smooth odd function on the sphere as the shift of a
body of constant width one. A universal cover gives a fit to this
shift. Dividing $b_0$ by the same multiple gives a fit to $f$.
Conversely, suppose we can fit every smooth odd function on $\R^d$.
By Stone--Weierstrass and taking odd parts, there are odd
polynomials $f_j$ converging uniformly to $s_X$ on the sphere.
Choose fits $(g_j,b_j)$. By compactness we may pass to a subsequence
with $g_j\to g\in\OO(d)$. Then $f_j(g_jv_i)\to s_X(gv_i)$ for
every $i$. The values on a basis among the $v_i$ determine $g_j^t b_j$
by a fixed invertible linear system, so $b_j$ also converges.
The limiting fit to $s_X$ gives the desired containment.

\subsection{Fitting a basis}

Take the three directions
\[
               e_1,\qquad e_2,\qquad \frac{e_1+e_2}{\sqrt2}
\]
in the plane. Given a continuous odd function $f\colon\R^2\to\R$,
rotate the first two directions to $u,v$. There is just one linear
form with the right values there. Its coefficient vector is
\[
                     b_0=f(u)u+f(v)v .
\]
What error do we make at the third direction? It is
\[
             f\left(\frac{u+v}{\sqrt2}\right)
                         -\frac{f(u)+f(v)}{\sqrt2}.
\]
Turn the pair through a half-turn. At the end $b_0$ is back to its
initial value, since both factors in each summand have changed sign.
The error has changed sign. By continuity it vanishes at some point
during the turn. The linear form determined by the first two values
at that point fits all three.

In dimension $d$ the $N-d$ errors give coordinates for Makeev's
quotient \cite{makeev1981} of odd functions on $\{\pm v_i\}$ by
restrictions of linear forms, as in \cite[Lemma~11]{chen2026}.
For our fifteen labels in dimension eleven we must annul four errors
\emph{at the same rotation}. We follow this example from
Section~\ref{sec:03-frames} through Section~\ref{sec:10-reflections}.

In even dimension $D$ the half-turn has a useful analogue, observed
by Makeev \cite[Theorem 4 Remark 1]{makeev1981}.
If $g\in\SO(D)$, so is $-g$, and \emph{all} the errors change sign.
Write $\PSO(D)=\SO(D)/\{\pm I\}$ and let $\lambda_D$ be the real
line associated to this double cover by the sign representation.
The $r=N-D$ errors give a section of $r\lambda_D$, the sum of $r$
copies of the line. Theorem~\ref{thm:even} says that when $D=sm$
as in Theorem~\ref{thm:introduction-even}, every continuous section of
$(3s-1)\lambda_D$ has a zero. This holds even for sections whose
coordinates do not come from evaluating a single function.

There are two limitations to the sign argument. In even dimension
the first Stiefel--Whitney class of the cover has last nonzero
power $s-1$ \cite[Theorem~3]{petrovic1997}. Thus its powers alone
detect only the first $s-1$ errors. Going further requires information
about the classes on the frame space itself. Antoniano's formula
for Steenrod squares on projective Stiefel manifolds
\cite[Theorem~2.1]{antoniano1977} illustrates the need to keep track
of terms pulled back from the base of a fibration.
In odd dimension the difficulty starts earlier. The matrices $g$
and $-g$ belong to different components of $\OO(d)$.

\subsection{From cancellation to a single fit}

Write $F(g)$ for the vector of errors after fitting a basis. In odd
dimension we can still reverse many labels. For our fifteen labels
in dimension eleven put the first ten in a hyperplane, and take the
rotation $S$ which negates that hyperplane and fixes its normal line.
In the sum
\[
                              F(g)+F(gS)
\]
the first ten labels cancel. The other five, together with the normal
line, lie in a six-plane. Knowing how $g$ places this plane determines
the sum. Thus we can look for zeros of the sum on a space of
six-frames, keeping five directions free in which to complete a frame
to a rotation.

What have we gained at a zero of the sum? For \emph{every} completion,
the two error vectors are opposite. We can still join the rotations
by a path. But even in two coordinates a semicircle joins opposite
errors and misses zero.
\begin{center}
\begin{tikzpicture}[font=\small,>=stealth]
  \draw[black!45] (-2.45,0)--(2.45,0);
  \draw[sectionblue,very thick,->] (-1.85,0)--(1.85,0);
  \fill[sectionblue] (-1.85,0) circle (1.8pt) node[below=2pt] {$-a$};
  \fill[sectionblue] (1.85,0) circle (1.8pt) node[below=2pt] {$a$};
  \fill (0,0) circle (1.8pt) node[below=2pt] {$0$};
  \node at (0,1.6) {One error};
  \begin{scope}[shift={(7,0)}]
    \draw[black!45] (-2.45,0)--(2.45,0) (0,0)--(0,1.28);
    \draw[sourceteal,very thick,->] (-1.12,0) arc (180:0:1.12);
    \fill[sourceteal] (-1.12,0) circle (1.8pt) node[below=2pt] {$-w$};
    \fill[sourceteal] (1.12,0) circle (1.8pt) node[below=2pt] {$w$};
    \fill (0,0) circle (1.8pt) node[below=2pt] {$0$};
    \node at (0,1.6) {Two errors};
  \end{scope}
\end{tikzpicture}
\end{center}
The picture on the right illustrates what a path of errors could do
if we knew only its endpoints. The important question is whether
nonzero error directions can vary continuously with the frame and
its completion.

The last two cases of Theorem~\ref{thm:introduction-main} are
\[
       n(7)\ge10\quad\text{(Theorem~\ref{thm:seven})},\qquad
       n(19)\ge26\quad\text{(Theorem~\ref{thm:nineteen})}.
\]
They give particularly concrete ways to see the obstruction.
In each case suppose that $F$ never vanishes.

\paragraph{Ten labels in dimension seven.}
There are three errors. It suffices by approximation to take the
labels in general position. Let $S$ fix a normal to the first six
labels and negate its orthogonal complement. After six labels cancel,
the paired sum depends on a five-frame. We have a circle of ways to complete this
frame, since its orthogonal complement $Q$ is an oriented plane.
Where the sum vanishes, the two unit error directions are antipodes
on $S^2$. Regard them as orthogonal complex lines in $\mathbb C^2$
by the Hopf map. We can lift the error direction on the rotation
group to a unit vector on its line. The two lifted columns have
determinant of modulus one. Watch its phase as we go once around
the completion circle. How many times does it turn?

The first answer is \emph{an odd number}. Here is where the parity
comes from. The four remaining labels give four scalar readings,
each using a common frame vector and one further vector. A zero of
the paired sum means that these four readings agree. We can perturb
the readings slightly while preserving the failure of a fit. We do
this so that the equality loci are regular and one prescribed pair
of vectors cannot occur at equality. For example, with the common
vector fixed, make the first two maxima distinct and prescribe a
maximizer of the larger one.

The missing prescription gives a family of frames disjoint from the
equality locus. We use it to assign a number modulo two to each
open and closed part of the locus modulo the two symmetries. The
numbers add, and the number of the whole locus is one. Two tests
for this number to vanish are the heart of Theorem~\ref{thm:component}.
Together they select one connected component $D_0$ upstairs.
The component is invariant both under
negation of the frame and under the exchange $x\mapsto xS$ of
the two residuals. On the quotient by exchange let $C$ be the
sign line of the exchange cover. The selection ensures that
$c_1(C\otimes_{\R}\mathbb C)$ remains nonzero modulo four on every
neighborhood of the image of $D_0$. Exchanging the two columns
negates their determinant. It also negates both completing vectors.
Downstairs the phase is therefore a map of circles from the unit
bundle of $Q\otimes C$ to that of $2C$.
If its fibre degree is $h$, the Euler classes satisfy
\[
               c_1(C\otimes_{\R}\mathbb C)=h\,e(Q\otimes C).
\]
The classes on the two sides before multiplication by $h$ have the
same reduction modulo two. An even $h$ first makes this reduction
zero, so $e(Q\otimes C)$ is itself even. The displayed identity
would now make the left side zero modulo four. This is why we need
the extra factor of two in the calculation.

The second answer is \emph{zero}, on the very same $D_0$.
Upstairs, forget any one of the four further vectors.
The possible images of the missing vector form a two-sphere with
tangent plane $Q$. Its Euler number is two. If the rational Euler
class of $Q$ vanished on $D_0$, the sphere calculation and frame
negation would force $D_0$ to project onto a whole component of
each three-reading equality locus. Maximize the common reading on
$D_0$. Its maximum would then still be a maximum after any one
reading was dropped. The unique four Lagrange multipliers, normalized
to sum to one, would each have to be zero. Thus $e(Q)$ is rationally
nonzero on $D_0$. In the rational Gysin sequence
(Theorem~\ref{thm:gysin}) we have
\[
 H^1(S(Q|_{D_0}))\xrightarrow{\ \text{integrate on circles}\ }
 H^0(D_0)\xrightarrow{\ \smile e(Q)\ }H^2(D_0).
\]
The first arrow reads the winding of the determinant phase.
The second is injective because $D_0$ is connected.
Thus the winding is zero, contradicting the first answer.

\paragraph{Twenty-six labels in dimension nineteen.}
We now have seven errors. Choose a three-plane $J$ perpendicular
to the first sixteen labels. Let $S$ fix $J$ and negate $J^\perp$.
The last ten labels together with $J$ fit inside a thirteen-plane
$E$. Write $W=E^\perp$, of dimension six. At a zero of the paired
sum we again have antipodal unit error directions for all completions,
this time in $S^6$.

We compare two maps of a six-disk into $S^6$. For its boundary,
change a completion by two reflections in $W$, one fixed and one
variable. To fill the disk, let the variable reflecting line move
out of $W$ towards one additional vector $p\in E$. Denote the product
of the reflections by $\rho$. With $\phi=F/\|F\|$, the maps are
\[
                         \phi(g\rho),\qquad -\phi(gS\rho).
\]
On the boundary $\rho$ fixes $E$ and commutes with $S$, so the
maps agree. Glue the two disks with opposite orientations.
The degree of the resulting sphere map measures the difference
between the fillings. Here is the domain of that map.
\begin{center}
\begin{tikzpicture}[font=\small,>=stealth]
  \filldraw[draw=sectionblue,fill=sectionblue!7,thick]
    (0,0) circle (1.08);
  \node at (0,0) {$\phi(g\rho)$};
  \node at (0,1.42) {First disk};
  \filldraw[draw=sourceteal,fill=sourceteal!8,thick]
    (3.25,0) circle (1.08);
  \node at (3.25,0) {$-\phi(gS\rho)$};
  \node at (3.25,1.42) {Reversed disk};
  \draw[->,thick] (4.85,0)--node[above] {glue} (6.55,0);
  \begin{scope}[shift={(8.15,0)}]
    \path[fill=sectionblue!7] (-1.08,0) arc (180:0:1.08)
      arc (0:-180:1.08 and .22);
    \path[fill=sourceteal!8] (-1.08,0) arc (180:360:1.08)
      arc (0:-180:1.08 and .22);
    \draw[sectionblue,thick] (-1.08,0) arc (180:0:1.08);
    \draw[sourceteal,thick] (-1.08,0) arc (180:360:1.08);
    \draw (-1.08,0) arc (180:360:1.08 and .22);
    \draw[dashed] (-1.08,0) arc (180:0:1.08 and .22);
    \node at (0,1.42) {$S^6$};
    \draw[<-] (.96,-.1)--(1.4,-.58) node[right] {$S^5$};
  \end{scope}
\end{tikzpicture}
\end{center}
The equator corresponds to the moving unit vector staying in $W$.
The reflecting line is its span, so opposite boundary points give
the same reflection. We glue the two copies point for point.

Theorem~\ref{thm:localized} singles out zeros at which this degree
is $2$ modulo four both for the frame and for its negative.
The theorem does more than find such a zero. The paired sum is
odd under frame negation, so it gives a section of seven copies of
a line on the quotient by negation. If $b$ is the first
Stiefel--Whitney class of the line, the selected zeros alone carry
the entire nonzero mod-two Euler class $b^7$. The calculation first
proves the degree even and then reads the parity of half the
degree on each sheet. Multiplying those
parities picks out precisely the zeros that pass both tests.

Now turn two directions in $J$ through a half-turn while fixing a
unit vector $u$ along the third. Keep negating $J^\perp$. At each
time the sum is still an odd function of the same thirteen-frame.
The disk degree is locally constant on the zero set in the product
of time and frame space. Consequently the selected part is open
and closed there. We can localize the Euler class on this part over
the whole time interval. After forgetting supports its restrictions
to the time slices all agree, since the inclusions of the slices
are homotopic. Thus a nonzero degree must occur at every time.
We never have to follow a particular zero.

At the endpoint $S_1$ fixes the line through $u$ and negates $u^\perp$.
Choose the extra direction $p$ in $E$ perpendicular to $u$ and
to the last ten labels. There is room, since we have at most eleven
conditions in thirteen dimensions. Throughout the disk both
reflections now fix $u$ and all ten labels. Their product commutes
with $S_1$ and leaves every surviving term in the sum unchanged.
Thus $\phi(g\rho)=-\phi(gS_1\rho)$ on the \emph{entire disk} at a
zero. The glued map factors through one disk. Its degree is zero,
the required contradiction.

\subsection{How to read the calculations}

The longer arguments address the same question about a family of
error directions. For the central sign in even dimensions the ordinary
Euler class vanishes too early. In rank five we group four coordinates
into a quaternion and multiply its Euler class by that of the fifth
line in twisted real K-theory. In higher ranks a hypothetical section
gives, after a Thom shift, a class with vanishing positive squares.
This lets us choose contractions of the inner squares in a relation.
For instance, at $s=4$ we use
\[
                 \Sq^4\Sq^4+\Sq^6\Sq^2+\Sq^7\Sq^1=0.
\]
The contractions need not agree with the one furnished by the
relation. Comparing them gives a secondary value. We use Harper's
cofiber formula in the form stated by Grant
\cite[Proposition~2.1]{grant2026} (Theorem~\ref{thm:secondary-cofiber}).
When we restrict the value to a smaller space, any change of
contraction must still come from the original space. In the example one
coefficient of the answer can change. A second coefficient changes
with it, and their sum detects the obstruction.

For moving frames we must retain information near \emph{all} zeros
of the paired sum. If $F$ misses zero, then near these frames we can
subtract the mean of the two errors without making either one zero.
This produces opposite directions continuously for every completion.
There are two sheets, corresponding to the frame and its negative
after quotienting by exchange. We use a relative multiplicative norm
to multiply the data of the two sheets even when they interchange.
The resulting relative class must have certain Steenrod squares.
Varying a frame by reflections turns those requirements into
incompatible equations. In dimension eleven the class has degree
ten, and four square conditions suffice.

\paragraph{Reading guide.}
Sections~\ref{sec:02-notation} and~\ref{sec:03-frames} set up the
errors and the two frame symmetries. For the even theorem, read the
frame calculation in Section~\ref{sec:04-rotations} and then
Sections~\ref{sec:05-five} and~\ref{sec:06-even} for the two tests.
Section~\ref{sec:07-four} uses four rotations just above a power of
two. For the example in dimension eleven, follow the norm in
Section~\ref{sec:08-norm}, the construction near the zeros in
Section~\ref{sec:09-neighborhood} and the reflection test in
Section~\ref{sec:10-reflections}. Sections~\ref{sec:11-completions}
and~\ref{sec:12-upper} handle the extra term that can occur for
$7H+k$ dimensions, and Section~\ref{sec:13-middle} fills the
interval between $12s$ and $14s$. For a first reading of the two
exceptional cases, pair the statement of Theorem~\ref{thm:component}
in Section~\ref{sec:14-winding} with the plane argument in
Section~\ref{sec:15-plane}, and the statement of
Theorem~\ref{thm:localized} in Section~\ref{sec:16-degree} with
the deformation in Section~\ref{sec:17-deformation}. Then return to
the two calculations that select the zeros. The table in
Section~\ref{sec:18-bound} puts the dimensions together.
Appendix~\ref{sec:19-reference} gives the sign conventions and the
cohomology of frames. Appendix~\ref{sec:20-twists} translates the
conventions for secondary operations and twisted K-theory.

\section*{Acknowledgements}

The main result of this paper was obtained using modified versions of
Danus~\cite{Liu+26} and Pharos, automated mathematical reasoning systems
built on Rethlas~\cite{Ju+26}. We thank Bin Dong, Guoxiong Gao,
Jiedong Jiang, Shurui Liu, Zeming Sun, and Bin Wu for developing
and refining Pharos. We also thank Jihao Liu, Bohan Fang, Jingjun Han,
Guchuan Li, Ruochuan Liu, Yujie Luo, Zhenfu Wang, and Yijun Yuan
for their feedback and suggestions on Pharos. Agents running on the following
models contributed to this paper, including all research and writing, and
modification of Danus and Pharos:
GPT 6, 6.2, and 6.3 Astra, Claude Opus 5.5 and 5.6, and Claude Fable 5.2.
The operator's mathematical contribution is minimal, including posing the
question and asking the agents to improve lower bounds on $n(d)$ for unbounded
sets of $d$, and in particular, lower bounds on $\liminf_{d\to\infty}n(d)/d$.
The proof is mostly verified by Claude Opus 5.5, and not formally checked.

\section{Configurations and notation}\label{sec:02-notation}
\begin{setup}\label{setup:interpolation}
Fix an integer $d>1$. An \emph{admissible configuration} is a spanning list
$v_1,\ldots,v_N$ of unit vectors in $\R^d$ with $v_i\ne\pm v_j$ for $i\ne j$.
A \emph{fit} to an odd function $f\colon\R^d\to\R$ consists of
$g\in\OO(d)$ and $b_0\in\R^d$ satisfying \eqref{eq:cover-fit}.
By Section~\ref{sec:cover-fit}, $n(d)$ is the largest $N$ for which every
admissible configuration of size $N$ admits a fit to every smooth odd $f$.
A rotation means an element of $\SO(d)$. We call $s$ dyadic if
$s=2^j$ for an integer $j\ge0$.
\end{setup}

Vectors are columns. An ordered orthonormal $L$-frame in $\R^D$ is an
isometry $\R^L\to\R^D$ onto its image. We write $V_{D,L}$ for the space
of such frames. More generally $\Iso(E,\R^D)$ denotes the space of
linear isometric injections, or the corresponding bundle if $E$ varies.
Right multiplication changes the source of a frame.
We write $r\xi$ for a direct sum of $r$ copies of a bundle $\xi$,
and $S(\xi)$ and $D(\xi)$ for its unit sphere and disk bundles.
For even $D$ write $\PSO(D)=\SO(D)/\{\pm I\}$ and let $\lambda_D$
be the real line associated to this double cover by the sign representation.

Cohomology is singular cohomology over $\Ftwo$ unless we give other
coefficients. We identify a real line with its pullback when the map
is clear. The same convention applies to its first Stiefel--Whitney
class. We use $\Sq=\sum_{i\ge0}\Sq^i$, and $[w]_j$ denotes the degree-$j$
part of a series $w$. In the frame arguments $a,b,c$ denote the
classes of the sign lines $A,B,C$ unless specified otherwise.
For frame generators the index in $a_j$ gives the degree.
In a defining system for a secondary operation $\Omega$
denotes loops. In a formula involving $[\wpoly]_j$ it denotes the
total class defined in Definition~\ref{def:tests}.

Appendix~\ref{sec:19-reference} gives the conventions for actions and
orientations and the results on frame bundles.
Appendix~\ref{sec:20-twists} treats the indeterminacy of a secondary
operation, degree shifts and twists in real K-theory.

\section{Fitting a basis and moving the other labels}\label{sec:03-frames}

We first fit the values on a rotated basis, as we did with $e_1,e_2$
in the plane. We call the vectors $v_i$ in Set-up~\ref{setup:interpolation}
\emph{labels}. We combine the errors at the remaining labels into one
vector. We then pair two rotations so that most labels cancel from the
sum of their errors. For these arguments we allow arbitrary spanning
lists and continuous odd functions.

Take fifteen labels in $\R^{11}$ and number them so that the first
eleven form a basis. For each rotation $g$, the eleven equations
$b_0\cdot gv_i=f(gv_i)$ determine $b_0$ uniquely. Write
\[
 v_{11+j}=\sum_{i=1}^{11}\alpha_{i,j}v_i
 \qquad (1\le j\le4).
\]
The error at the next label is
\[
 f(gv_{12})-b_0\cdot gv_{12}
    =f(gv_{12})-\sum_{i=1}^{11}\alpha_{i,1}f(gv_i).
\]
We expanded $b_0\cdot gv_{12}$ by linearity of $y\mapsto b_0\cdot y$.
The term $f(gv_{12})$ is a separate evaluation. In the planar example
the two coefficients for $(e_1+e_2)/\sqrt{2}$ were both $1/\sqrt{2}$.
Here we need all four errors to vanish at the same $g$.

Each error tests one relation among the labels. These four relations
are independent since their coefficients on the last four labels
form the identity matrix. We call the vector of errors, in any basis
of the relations, the \emph{residual}. Makeev describes this
formulation of the covering problem as a variant of Knaster's
problem \cite[\S2, Remark~2, p.~435]{makeev1990}. One seeks a
rotation that makes prescribed linear combinations of function
values vanish. Here the rows span the space of combinations that
annihilate all linear forms. The matrix description
also works for spanning lists with repeated or nonunit vectors.

\begin{proposition}\label{prop:residual}
Let $D>1$, $r\ge1$ and let $v_1,\ldots,v_{D+r}$ span $\R^D$.
Let $C_i$ be the columns of an $r$-row matrix whose rows form a basis
of the relations among the $v_i$. For continuous odd $f$ put
\[
                   F(g)=\sum_i C_i f(gv_i),\qquad g\in\SO(D).
\]
Then $F(g)=0$ if and only if there is a fit with rotation $g$.
For even $D$, if $r\lambda_D$ admits no nowhere-zero section,
then $n(D)\ge D+r$.
\end{proposition}

Thus we can test for a fit without choosing which labels to fit first.
In even dimension one change of rotation reverses every error.

\begin{proof}
Let $V$ be the matrix with columns $v_i$ and let $y(g)$ be the column
of values $f(gv_i)$. The rows used to test $y(g)$ span $\ker V$, so
\[
 F(g)=0 \quad\Longleftrightarrow\quad
 y(g)\in(\ker V)^\perp=\im V^t.
\]
If $y(g)=V^t z$, we take $b_0=gz$. Conversely a fit gives this equality
with $z=g^t b_0$.

For even $D$ we have $-g\in\SO(D)$ and $F(-g)=-F(g)$ by oddness.
Hence $[g]\mapsto[g,F(g)]$ is a continuous section of $r\lambda_D$.
Under the hypothesis it has a zero. This gives a fit for each admissible
list and each smooth odd $f$, since $\SO(D)\subset\OO(D)$.
\end{proof}

We use two consequences of working with spanning lists. First, a result
for all such lists of a given size applies to shorter spanning lists
by appending zeros, since $f(0)=0$. Within the admissible lists we
append unit vectors. The sphere is infinite and we need only avoid the
previous labels and their antipodes at each choice. In either case we
restrict the fit to the original list.

Second, for fixed continuous $f$ a fit by rotations persists under
limits of lists of the same size, provided the limit spans. Pass to a
subsequence on which the rotations converge, by compactness of $\SO(D)$.
The value columns then converge as well. In the notation of the proof
of Proposition~\ref{prop:residual}, at a fit we have
\[
                   z=(VV^t)^{-1}Vy(g).
\]
Since $VV^t$ stays invertible at the limit, $z$ converges and the
equations pass to the limit.

\subsection{What survives the sum of two residuals}

In dimension eleven, $-g$ reverses orientation. Take a line
$J$ perpendicular to $v_1,\ldots,v_{10}$ and let $S$ fix $J$ and
negate $J^\perp$. This reverses ten directions, so $gS$ is a rotation.
On adding the first errors for $g$ and $gS$, oddness cancels the first
ten terms. In the basis of relations above we obtain
\[
 F_1(g)+F_1(gS)
 =f(gv_{12})+f(gSv_{12})
  -\alpha_{11,1}\bigl(f(gv_{11})+f(gSv_{11})\bigr).
\]
For the other three coordinates we replace $12$ by $11+j$ and
$\alpha_{11,1}$ by $\alpha_{11,j}$. Thus the four sums together use
only the five labels $v_{11},\ldots,v_{15}$ and their images under $S$.

Since $Sv_i$ is twice the projection of $v_i$ on $J$ minus $v_i$,
we can compute all four sums from $x=g|_E$ on a six-plane $E$
containing $J$ and the five labels. We enlarge their span if necessary.
We still have to complete the frame on $W=E^\perp$, of dimension five.
Here $k=\dim J=1$, $r=4$ and $L=\dim E=6$. In general we leave
$r+k$ labels after cancellation and allow $k$ more dimensions for $J$.

\begin{setup}\label{setup:frames}
Take positive integers $D,r,k$ with $D-k$ even and $L=r+2k<D$.
Fix $J\subset E\subset\R^D$ of dimensions $k,L$. Write $W=E^\perp$,
$G=\SO(D)$, $H_0=\SO(W)$ fixing $E$ pointwise, and
$M=G/H_0=\Iso(E,\R^D)$, with projection $\pi_M$.
Let $S$ fix $J$ and negate $J^\perp$. Let $T=-I$ for $D$ even and
$T=2ee^t-I$ for $D$ odd, with $e$ a unit vector of $W$.
The right actions on $M$ generate $K=\langle S,T\rangle$.
For the real lines $A,B,C$ of its three nontrivial characters use signs
$(-,+),(+,-),(-,-)$ on $(S,T)$ and classes $a,b,c=a+b$.
We consider continuous maps $F\colon G\to\R^r$, $U\colon M\to\R^r$
satisfying
\begin{equation}\label{eq:paired}
 F(g)+F(gS)=U(\pi_M g),\qquad U(xS)=U(x),\qquad U(xT)=-U(x).
\end{equation}
\end{setup}

At a zero of $U$ we have $F(gS)=-F(g)$ for every completion $g$ of
the frame. We can join $g$ to $gS$ by turning through $\pi$ in each
of $(D-k)/2$ orthogonal planes in $J^\perp$. For a scalar residual the
intermediate value theorem then gives a fit. In $\R^4$ a semicircle
can join opposite vectors while missing zero. We still need a single
rotation at which all four errors vanish.

The splitting $E=J\oplus(E\cap J^\perp)$ gives two blocks of columns.
To keep track of their signs we attach a unit vector in $S^\infty$ to
each block. When we reverse a block we also reverse its vector.
Forgetting the frame then leaves two lines, a point of
$\RP^\infty\times\RP^\infty$.

Appendix~\ref{sec:19-reference} lists the three covers and translates
between actions on a frame and actions on its coordinates.
For a principal bundle with right action and a left representation
$\rho$ we use
\[
          [ph,v]=[p,\rho(h)v].
\]
A section thus has coordinates $s(ph)=\rho(h)^{-1}s(p)$.
Here $EK=S^\infty\times S^\infty$ with the signs $B,C$ is a
contractible free right $K$-space and
$BK=EK/K=\RP^\infty\times\RP^\infty$. We use $A,B,C$ also for
the associated lines, with $A=B\otimes C$. The \emph{Borel construction}
$EK\times_K M$ takes the pairs $(u,x)$ modulo
$(u,x)\sim(uh,xh)$. This uses the left action $h\cdot x=xh^{-1}$
on the second factor.

\begin{proposition}\label{prop:frames}
In Set-up~\ref{setup:frames}, for a spanning list of $D+r$ vectors
and continuous odd $f$, choose $J$ perpendicular to the first $D-k$
vectors and $E$ containing $J$ and the remaining vectors. Then the
residual in Proposition~\ref{prop:residual} satisfies \eqref{eq:paired}
for some $U$. Moreover $K$ acts freely on $M$, and the space
\[
 X=EK\times_K M=\Iso(kB\oplus(r+k)C,\R^D)\longrightarrow BK
\]
maps by a homotopy equivalence to $M/K$ respecting the three lines.
\end{proposition}

The quotient $M/K$ suffices for studying $U$ as a section. The other
description gives us a specific map to $BK$. The kernel of
$H^*(BK)\to H^*(X)$ is the Fadell--Husseini index of the $K$-space
$M$ \cite{fadell1988}. We will need to know how classes in this
kernel lift to the cohomology of the mapping cylinder relative to $X$.

\begin{proof}
We first compute the sum on a frame, then identify the two projections
of the Borel construction by the signs of the columns.

\smallskip
\noindent\emph{The sum depends only on the frame.}
The first $D-k$ vectors have a common perpendicular space of dimension
at least $k$. Once we choose $J$ in it, the span of $J$ and the last
$r+k$ vectors has dimension at most $L$. Thus we can choose $E$ as
stated, even if there are dependencies in either group.
Every $x\in\Iso(E,\R^D)$ has an oriented orthogonal completion $g$
since $D-L\ge1$. Its completions form $gH_0$.

We have $S,T\in G$. Indeed $S$ negates $D-k$ directions, an even
number, and $T$ negates $D$ directions for $D$ even and $D-1$ for
$D$ odd. Both preserve $E$ and $W$, so they normalize $H_0$.
In fact $S$ centralizes $H_0$ since it is scalar on $W$. It commutes
with $T$ since $T$ is scalar on $E$. Their right actions descend to
$M$, where $xh=x\circ h|_E$ for $h=S,T$.

For $i\le D-k$ we have $Sv_i=-v_i$. For all other indices both
$v_i$ and $Sv_i$ lie in $E$. Hence $F(g)+F(gS)=U(g|_E)$ with
\[
 U(x)=\sum_{i>D-k} C_i\bigl(f(xv_i)+f(xSv_i)\bigr).
\]
This is continuous. Replacing $x$ by $xS$ interchanges the two
summands in parentheses. Replacing $x$ by $xT$ negates both inputs.
This proves \eqref{eq:paired} without requiring any sign for $F(gT)$
in odd dimension.

\smallskip
\noindent\emph{The two blocks of columns give the two independent signs.}
Use an orthonormal basis of $E$ beginning with one of $J$. The first
$k$ columns have character $B$ and the last $r+k$ have character $C$.
For the fifteen labels the signs are
\[
\begin{array}{c|cc|c}
 &\text{column }1&\text{columns }2,\ldots,6&
    \text{each of the four entries of }U\\ \hline
 S  &+&-&+\\
 T  &-&-&-\\
 ST &-&+&-
\end{array}
\]
In general both blocks are nonempty. Each nonidentity sign change
negates some unit column, so $K\cong(\Z/2)^2$ acts freely.
In particular $U$ gives a section of $rB$ on $M/K$.

Over $BK$ the representation on $E$ gives the bundle
$kB\oplus(r+k)C$. At $[u]\in BK$ the pair $(u,x)$ specifies the
isometry $[u,v]\mapsto xv$ on this fibre. Changing $u$ to $uh$
changes its coordinate map to $v\mapsto x(hv)$, exactly $xh$.
This gives the asserted identification with $X$ in each local
trivialization.

The projection $[u,x]\mapsto[x]$ to $M/K$ is a bundle with fibre $EK$,
as we see by choosing a local lift of the frame. The fibre is
contractible, so the homotopy sequence gives isomorphisms on all
homotopy groups. To see the CW structures here, lift a finite
triangulation of the compact smooth manifold $M/K$ to the cover $M$.
The product cells on $EK\times M$ are permuted freely by $K$ and
give cells on the quotient. Whitehead's theorem
\cite[Theorem~4.5]{hatcher2002} now makes the projection a homotopy
equivalence.
The choices of lifts $u$ and $x$ over $[u,x]$ change by the same $h$.
Thus the lines from $BK$ and $M/K$ agree on $X$ for each character.
\end{proof}

Return to the fifteen labels. If no rotation gave a fit, we would have
$\delta=\min_{g\in G}\|F(g)\|>0$ by compactness. Over every frame
$x=\pi_M g$ with $\|U(x)\|<\delta$, the vector
\[
       F(g)-\frac12 U(x)=\frac12\bigl(F(g)-F(gS)\bigr)
\]
would still have norm at least $\delta/2$. It changes sign under
$g\mapsto gS$. Thus a failure to fit all fifteen labels would give
a nonvanishing map to $\R^4$ with this sign on the completions of
an entire neighborhood of the zeros of $U$.

\subsection{Two errors in dimension five}

In dimension five the sum in \eqref{eq:paired} leads to four complex
numbers with sum zero. If the residual never vanished, we could
follow its argument continuously as a real number. We show that at some
rotation all four arguments would have to agree.

\begin{lemma}\label{lem:frames-two-errors}
In Set-up~\ref{setup:frames} take $D=5$, $r=2$ and $k=1$.
Let $F\colon G\to\R^2$ and $U\colon M\to\R^2$ be continuous maps
satisfying \eqref{eq:paired}. Then $F$ has a zero. In particular,
$n(5)\ge7$.
\end{lemma}

Here the complement $W$ is a line, so $H_0$ is trivial and the frame
determines the entire rotation. This lets us compare the arguments on
a single $K$-orbit in $G$.

\begin{proof}
We turn the differences of the arguments into a section of
$A\oplus B\oplus C$. We realize this bundle by traceless Hermitian
matrices. A nowhere-zero section would split a complex vector bundle
of rank two into lines. We rule out this splitting by pulling back to $G$.

\smallskip
\noindent\emph{The arguments give a nowhere-zero section.}
Identify $\R^2$ with $\mathbb C$ and suppose $F$ never vanishes.
Since $M=G$ and $S,T$ commute, adding \eqref{eq:paired} at $g$ and
$gT$ gives
\[
                        \sum_{h\in K}F(gh)=0 .
\]
We can write $F(g)=|F(g)|\exp(i\theta(g))$ with $\theta$ continuous
and real. Indeed, $\SO(3)=\RP^3$ by conjugation of imaginary quaternions
by unit quaternions. Rotation by angle $t$ about the unit axis $u$
comes from $\cos(t/2)+u\sin(t/2)$, with kernel $\{\pm1\}$ for the action.
The last-column bundles
\[
          \SO(j-1)\longrightarrow\SO(j)\longrightarrow S^{j-1}
                  \qquad (j=4,5)
\]
induce isomorphisms on $\pi_1$ from fibre to total space, since the
bases have trivial $\pi_1$ and $\pi_2$. Thus $\pi_1(G)=\Z/2$, generated
by a full turn in a coordinate plane. Indeed, the turn lifts in the
unit quaternions to a path from $1$ to $-1$. The same bundles show
that $G$ is connected. The map $F/|F|$ induces
the zero homomorphism to $\pi_1(S^1)=\Z$, giving the lift by
\cite[Proposition~1.33]{hatcher2002}.

Put $Z=G/K$ and write $\tau\colon G\to Z$ for the quotient map.
Consider the four real coordinates
\[
          \xi(g)_h=\theta(gh)-\frac14\sum_{m\in K}\theta(gm),
                  \qquad h\in K .
\]
They sum to zero and cannot all vanish. Otherwise the four complex
numbers would lie on the same open ray, contrary to their zero sum.
For $\ell\in K$ we have $\xi(g\ell)_h=\xi(g)_{\ell h}$. Thus
$\xi(g\ell)=\ell^{-1}\cdot\xi(g)$ for the left action
$(\ell\cdot\zeta)_h=\zeta_{\ell^{-1}h}$ on $\R^K$. Each sign character
$\chi$ gives an eigenvector since $\chi(\ell^{-1}h)=\chi(\ell)\chi(h)$.
The three nonconstant characters are mutually orthogonal and span
the zero-sum subspace. This makes $\xi$ a nowhere-zero section of
$A\oplus B\oplus C$ over $Z$.

\smallskip
\noindent\emph{The three signs act by conjugation.}
Let $\widetilde G\to G$ be the universal covering group, with kernel
$\{1,z\}$. We use homotopy classes of paths from the identity,
with endpoints fixed and multiplication defined pointwise.
The kernel is central since it is discrete and $\widetilde G$ is
connected. Let $\Gamma$ be the preimage of $K$ and choose lifts
$\alpha,\beta$ of $S,T$.

A half-turn in one plane lifts to an element whose square is $z$.
Indeed, squaring the path of rotations gives the full turn above,
and all planes are conjugate by rotations. Now $S$ and $T$ each negate
a four-plane, so each is a product of half-turns in two orthogonal
planes. We can make both turns simultaneously. The squared path then
gives two full turns, whose classes add to zero. The product $ST$
negates just the plane $J\oplus W$. We obtain
\[
       \alpha^2=\beta^2=1,\qquad
       (\alpha\beta)^2=z,\qquad [\alpha,\beta]=z .
\]
These identities hold for either choice of each lift since $z^2=1$.

There is a unitary representation $\rho$ of $\Gamma$ on $\mathbb C^2$
given by
\[
 \rho(\alpha)=P=\begin{pmatrix}1&0\\0&-1\end{pmatrix},
 \qquad
 \rho(\beta)=Q=\begin{pmatrix}0&1\\1&0\end{pmatrix},
 \qquad \rho(z)=-I .
\]
Indeed $P,Q$ are involutions and $PQ=-QP$. The relations reduce every
word to $z^{m_0}\alpha^{m_1}\beta^{m_2}$ with exponents in $\{0,1\}$, accounting
for all eight elements of $\Gamma$.

On $Z=\widetilde G/\Gamma$ form the Hermitian bundle
$\mathcal H=\widetilde G\times_\Gamma\mathbb C^2$.
Conjugation on traceless Hermitian matrices factors through $K$.
On the real basis $P,Q,iPQ$, conjugation by $P$ has signs $(+,-,-)$
and conjugation by $Q$ has signs $(-,+,-)$. Hence the bundle of these
endomorphisms of $\mathcal H$ is $B\oplus A\oplus C$. Our section
gives a nowhere-zero traceless Hermitian endomorphism $R$.
Its eigenvalues are $\pm\nu$ with $\nu=\sqrt{\operatorname{tr}(R^2)/2}>0$.
The continuous projections $(I\pm R/\nu)/2$ split $\mathcal H$ into
two complex line bundles.

\smallskip
\noindent\emph{Both lines become trivial on $G$.}
First $H^2(G;\R)=0$. This holds for $\RP^3$ and passes up the two
last-column bundles above. In their real cohomology spectral sequences
the base spheres have no cohomology in degrees one and two, leaving
only the fibre term in total degree two, which is zero by induction.
Pullback by $\tau$ is injective over $\R$, since summing a cochain over
the four lifts of each simplex commutes with coboundary and multiplies
pulled-back cochains by four. Thus $H^2(Z;\R)=0$.

The coefficient sequence for $\Z\subset\R$ now gives a surjection
\[
              H^1(Z;\R/\Z)\longrightarrow H^2(Z;\Z).
\]
We identify $\pi_1(Z)$ with $\Gamma$ by taking the inverse endpoint
of a lifted loop starting at $1$. Indeed, when we traverse two loops
in order, their endpoints multiply in reverse order since the deck
action is on the right. The subgroup for $G$ is $\{1,z\}$.
On the left $\tau^*$ restricts homomorphisms $\Gamma\to\R/\Z$ to
this subgroup. They all kill $z=[\alpha,\beta]$. By naturality and
surjectivity, $\tau^*$ vanishes on the right as well. Complex lines
on these compact manifolds are classified by their first Chern class
\cite[Proposition~3.10]{hatcher2017}.
Consequently the splitting would make $\tau^*\mathcal H$ trivial.

\smallskip
\noindent\emph{The rank-two bundle remains nontrivial on $G$.}
Let $\mu$ be the real line of $\widetilde G\to G$.
Restriction to $\{1,z\}$ gives two complex sign lines since
$\rho(z)=-I$. Thus the underlying real bundle of $\tau^*\mathcal H$
is $4\mu$, with fourth Stiefel--Whitney class $w_1(\mu)^4$.
To detect it, fix orthogonal unit vectors $p,q$ in $\R^5$. For
a unit vector $v$ write $R_v=I-2vv^t$ for reflection in $v^\perp$.
Use the map
\[
               \RP^4\longrightarrow G,\qquad [v]\longmapsto R_vR_p .
\]
The loop given by $v=p\cos t+q\sin t$, $0\le t\le\pi$, generates
$\pi_1(\RP^4)$. Its image is a full turn in the $p,q$ plane, since
\[
            R_vR_p p=2v\cos t-p=p\cos(2t)+q\sin(2t).
\]
Thus the pulled-back cover is nontrivial. Its line is the tautological
line, whose first class has nonzero fourth power on $\RP^4$.
This contradicts triviality and forces a zero of $F$.

\smallskip
\noindent\emph{Application to seven labels.}
For seven admissible labels in dimension five take $k=1$ in
Proposition~\ref{prop:frames}. Choose $J$ perpendicular to the
first four and a four-plane $E$ containing $J$ and the last three.
Here $5-k=4$ is even and $L=2+2k=4<5$. Thus the residual satisfies
\eqref{eq:paired}. We have just shown that it has a zero, so
Proposition~\ref{prop:residual} gives a fit.
\end{proof}

\subsection{The classical bounds}

\begin{proposition}\label{prop:elementary}
For $d>1$ we have $d+1\le n(d)\le2d-1$.
If $d\ge2$ is dyadic then $n(d)=2d-1$ and
$w_1(\lambda_d)^{d-1}\ne0$.
\end{proposition}

The lower bound is due to Makeev \cite{makeev1981}. Chen gives
the proof in \cite[Proposition~14]{chen2026} and proves the upper
bound in \cite[Theorem~6]{chen2026}. For dyadic $d>2$ equality
follows from \cite[Proposition~5(ii)]{chen2026}. For $d=2$ the
two bounds already coincide. The assertion about $w_1$, used in Section~\ref{sec:07-four},
is Petrovi\'c's index calculation \cite[Corollary~1, p.~137]{petrovic1997}.
Indeed, for even $d$ the first $d-1$ columns identify $\SO(d)$ with
$V_{d,d-1}$ equivariantly for simultaneous negation. Index $d$ means
that the first power of the cover class to vanish is the $d$th.

\section{What a rotation remembers on a sphere bundle}\label{sec:04-rotations}

We keep the notation of Section~\ref{sec:02-notation} and work over
$\Ftwo$. In even dimension $D$, the residual $F\colon\SO(D)\to\R^r$
of Proposition~\ref{prop:residual} satisfies $F(-g)=-F(g)$. If it has
no zero, then $[g]\mapsto[F(g)/\|F(g)\|,g]$ gives a section of
$S(r\lambda_D)$ over $\PSO(D)$. We put the unit vector first in
$[v,g]$ here, so this is $[g,v]$ in the associated bundle convention
of Appendix~\ref{sec:19-reference}. The section spans a trivial summand
of $r\lambda_D$, forcing $w_r(r\lambda_D)=w_1(\lambda_D)^r$ to vanish.
We determine the first vanishing power and the freedom it leaves in
choosing a class that restricts to the generator on each sphere fibre.

\paragraph{One more column.}
We use the real frame calculation of Theorem~\ref{thm:frames}
\cite[Chapter~2, Theorems~2.3--2.4 and Remark~2.4]{bruner2013}
for $1\le L<D$ in either parity of $D$. For the pullback under
forgetting a column we follow the proof of Theorem~2.3 there.
Appendix~\ref{sec:19-reference} explains the misprint in the remark.
To see the origin of the
basis, start with $V_{D,1}=S^{D-1}$. For $2\le L<D$, suppose we have
chosen the first $L-1$ columns. The next column is a unit vector in
their orthogonal complement $\nu$. Thus forgetting it gives the sphere bundle
\[
 S^{D-L}\longrightarrow V_{D,L}
       \xrightarrow{\ \pi\ }V_{D,L-1}.
\]
The first $L-1$ columns frame a trivial bundle, so
$\nu\oplus(L-1)\eps\cong D\eps$ and $w(\nu)=1$.
We apply the Gysin sequence, Theorem~\ref{thm:gysin}
\cite[Theorem~12.2 and its mod-two version on p.~144]{milnor1974}.
The base is a compact smooth manifold, hence admits a CW structure,
and the rank-$(D-L+1)$ bundle has its mod-two orientation. Its top
class vanishes, so some $a_{D-L}\in H^{D-L}(V_{D,L})$ satisfies
$\pi_!a_{D-L}=1$. This determines $a_{D-L}$ uniquely since the first
positive degree on $V_{D,L-1}$ is $D-L+1$. By naturality over a point
it restricts to the generator on each sphere. Together with $1$ it
therefore gives a basis on every fibre.
Leray--Hirsch, Theorem~\ref{thm:leray}
\cite[Theorem~4D.1]{hatcher2002}, applies since the two fibre groups
are free of rank one. Each basis element $b$ of the base contributes
two classes, $\pi^*b$ and $a_{D-L}\pi^*b$.

For instance, over $V_{4,1}=S^3$ we choose a second column on a
$2$-sphere. Thus $H^*(V_{4,2})$ has basis $1,a_2,a_3,a_2a_3$.
The third column adds $a_1$ and doubles this list again. The fourth
is forced by orientation. In general we identify
$G=\SO(D)=V_{D,D-1}$ this way. Theorem~\ref{thm:frames} gives
compatible classes $a_j$ of degree $j$. Forgetting columns pulls the
classes of the shorter frame back to those of the same name. Restricting
to a smaller rotation block keeps the indices below its dimension and
kills the others.

\paragraph{Multiplying rotations and multiplying classes.}
Write $\mathcal H=H^*(G)$. The coproduct
$\Delta\colon\mathcal H\to\mathcal H\otimes\mathcal H$ is pullback
by $(g,h)\mapsto gh$, using the K\"unneth isomorphism. The generators
are \emph{primitive}, meaning that
$\Delta a_j=a_j\otimes1+1\otimes a_j$. Thus the two mixed terms in
$\Delta(a_1a_2)$ are $a_1\otimes a_2$ and $a_2\otimes a_1$ when
$D\ge3$. In general put $\mathcal I=\{1,\ldots,D-1\}$ and
$a_J=\prod_{j\in J}a_j$ for $J\subseteq\mathcal I$, with
$a_\varnothing=1$. Multiplicativity distributes the factors between
the two rotations in all possible ways,
\[
             \Delta a_J=\sum_{K\subseteq J}a_{J\setminus K}\otimes a_K .
\]

The $a_J$ form a basis. A repeated factor need not give zero.
For example, in $\SO(5)$ we have
\[
             a_1(a_1a_2)=a_2^2=a_4 ,
\]
which becomes zero on $\SO(4)$. We use here the square formula of
Theorem~\ref{thm:frames}
\cite[Chapter~6, Corollaries~6.5--6.6]{bruner2013}.
Each replacement $a_j^2=a_{2j}$ is a binary carry. For odd $1\le u<D$
we have $a_{2^e u}=a_u^{2^e}$, with zero at indices at least $D$.
Thus the indices $2^e u$ present in $J$ give the binary digits of
the exponent of $a_u$ in $a_J$. If $h_u$ is the least integer with
$2^{h_u}u\ge D$, this gives the presentation
\[
 \mathcal H\cong
 \bigotimes_{\substack{1\le u<D\\ u\text{ odd}}}
                    \Ftwo[a_u]/(a_u^{2^{h_u}}).
\]
Indeed the monomials below these truncations correspond bijectively
to the squarefree basis.

\paragraph{Two projections.}
For even $D$ and $s\ge2$ we can record a rotation $g$ and a unit
vector $v$ in $\R^s$, up to changing both signs. We have
\[
 \RP^{s-1}\xleftarrow{\ \rho\ }
 P=(S^{s-1}\times G)/\{\pm1\}
 \xrightarrow{\ q\ }\PSO(D),\qquad
 \rho[v,g]=[v],\qquad q[v,g]=[g].
\]
Choosing a representative of $[v]$ identifies the fibre of $\rho$
with $G$. Choosing a representative of $[g]$ identifies the fibre
of $q$ with $S^{s-1}$. Both choices can be made locally, so both maps
are bundles. We use $\rho$ to bring the classes $a_j$ onto $P$ and
$q$ to decide which combinations come from $\PSO(D)$. The right
action $[v,g]h=[v,gh]$ of $G$ respects the simultaneous sign change.

For even $D$, the space $\PSO(D)$ is the projective Stiefel
manifold of $(D-1)$-frames. Its mod-two cohomology is classical
\cite{baum1965,gitler1968}. Here we need to choose classes on $P$
that respect the right action and to control how their Steenrod
squares depend on the choice.

\begin{theorem}\label{thm:lifts}
Let $s\ge2$ be dyadic, $m\ge1$ odd, $D=sm$, $G=\SO(D)$,
$Y=\PSO(D)$ and $q\colon P=S(s\lambda_D)\to Y$.
Put $z=q^*w_1(\lambda_D)$. Then $w_1(\lambda_D)^s=0$, and on
$P=(S^{s-1}\times G)/\{\pm1\}$ there are lifts $x_j$ of the
primitive classes $a_j$ of Theorem~\ref{thm:frames} under restriction
to a fibre over $\RP^{s-1}$, with the following properties.
\begin{enumerate}[label=(\roman*)]
\item The lifts give an algebra isomorphism
$H^*(P)\cong\Ftwo[z]/(z^s)\otimes H^*(G)$.
Under the right $G$-action, $x_j$ pulls back to
$x_j\otimes1+1\otimes a_j$.
\item With $x_j=0$ for $j\ge D$,
$\Sq^i x_j=\binom ji x_{j+i}+\epsilon_{ij}z^{i+j}$,
where $\epsilon_{ij}\in\Ftwo$ and the correction vanishes for $i=0$
or $i+j\ge s$.
\item The operator $q^*q_!$ is the derivation taking $x_{s-1}$ to $1$
and all other generators, including $z$, to zero.
Pullback $q^*$ identifies $H^*(Y)$ with its kernel.
\end{enumerate}
\end{theorem}

In the squarefree basis, integration followed by pullback erases
$x_{s-1}$ from terms containing it and kills the remaining terms.
This lets us recognize the classes from $Y$ by inspection.

\begin{proof}
We first use transgression to find the vanishing power on $Y$ and to
lift the fibre classes along $\rho$. We then use the right action to
control the products and Steenrod squares of the lifts. Finally we
integrate along $q$ and determine which lift generates on its spheres.

\smallskip
\noindent\emph{Transgression kills $w_1(\lambda_D)^s$.}
Let $\gamma$ be the tautological line on $\RP^\infty$ and
$t=w_1(\gamma)$. Enlarge the first sphere in $P$ to $S^\infty$ to get
\[
 \RP^\infty\xleftarrow{\ \rho_\infty\ }
 P_\infty=(S^\infty\times G)/\{\pm1\}
 \xrightarrow{\ q_\infty\ }Y .
\]
The fibre of $q_\infty$ is contractible, so its Serre sequence has
only the base row and $q_\infty^*$ is an isomorphism. The lines
$q_\infty^*\lambda_D$ and $\rho_\infty^*\gamma$ come from the same
double cover $S^\infty\times G\to P_\infty$. In particular
$q_\infty^*w_1(\lambda_D)=\rho_\infty^*t$, and on $P$ we have
$z=\rho^*t$.

The map $\rho_\infty$ is the oriented frame bundle of
$D\gamma=\gamma\otimes\R^D$.
Indeed $[v,g]$ supplies the columns $v\otimes ge_j$ for $1\le j\le D$.
Replacing $v$ by $-v$ preserves the reference orientation since $D$ is
even, and replaces the matrix for the same frame by $-g$.
The generator of $\pi_1(\RP^\infty)$ acts on $G$ by translation by
$-I$, homotopic to the identity since $G$ is connected. Thus the
Serre sequence \cite[Theorem~5.2]{mccleary2001} starts at
$E_2=\Ftwo[t]\otimes\mathcal H$.
Universal transgressivity in
Theorem~\ref{thm:frames}
\cite[Chapter~5, proof of Theorem~5.1 and Corollary~5.5]{bruner2013}
applies by pullback from the universal oriented frame bundle.
The class $a_j$ in column zero has no differential before $d_{j+1}$.
This differential, from the fibre column to the base row, is its
transgression. It is given by
\[
                  d_{j+1}a_j=w_{j+1}(D\gamma)
\]
modulo the images of earlier differentials. Later differentials out
of $a_j$ would have negative fibre degree. The class $t$ already lies
in the base row, so it supports no differential.

For example, for $D=12$ we get
$(1+t)^{12}=(1+t^4)^3=1+t^4+t^8+t^{12}$.
The transgressions of $a_1,a_2$ vanish and $d_4a_3=t^4$.
In general the Whitney product formula gives
\[
        w(D\gamma)=(1+t)^D=(1+t^s)^m .
\]
The first term of positive degree is $t^s$ since $m$ is odd.
All differentials before $d_s$ vanish on the generators and hence
on the entire algebra. Thus $d_sa_{s-1}=t^s$ kills this power.
In the decreasing Serre filtration of $H^n(P_\infty)$, the group
$\mathcal F^p$ consists of classes vanishing over the
$(p-1)$-skeleton of the base, and
$\mathcal F^p/\mathcal F^{p+1}=E_\infty^{p,n-p}$.
In degree $s$ the pullback of $t^s$ lies in $\mathcal F^s$, and its
class there modulo $\mathcal F^{s+1}$ is zero by the differential.
Since $\mathcal F^{s+1}=0$ in this degree, we get
$\rho_\infty^*t^s=0$ and hence $w_1(\lambda_D)^s=0$.

\smallskip
\noindent\emph{Every rotation class lifts to $P$.}
The bundle $\rho$ is the pullback of $\rho_\infty$ to the
$(s-1)$-skeleton $\RP^{s-1}$. The same generators, now with
$t^s=0$, give the $E_2$ page. All the earlier differentials still
vanish and the targets in columns $s$ and higher are absent. The edge homomorphism
in column zero is therefore onto. It is restriction
\[
 \iota^*\colon\mathcal P=H^*(P)\longrightarrow\mathcal H,\qquad
                 \iota(g)=[v_0,g]
\]
for a fixed $v_0\in S^{s-1}$. A path from $v_0$ to any other unit
vector gives a homotopy of these inclusions. Hence homogeneous lifts
of the $a_J$ restrict to a basis in every fibre. Since $\mathcal H$
is finite dimensional, Theorem~\ref{thm:leray} makes these lifts a
free basis of $\mathcal P$ over $H^*(\RP^{s-1})$. Taking $1$ as the
lift of $a_\varnothing$ identifies this ring with
\[
                 R=\rho^*H^*(\RP^{s-1})=\Ftwo[z]/(z^s).
\]
In particular $z^{s-1}\ne0$, so $w_1(\lambda_D)^{s-1}\ne0$ as well.
Restriction to the fibre sets $z$ equal to zero, giving
$\ker\iota^*=z\mathcal P$. So far we know only that a product of
lifts differs from a lift of the product by an element of this ideal.

\smallskip
\noindent\emph{We can lift compatibly with the right action.}
Let $\psi\colon\mathcal P\to\mathcal P\otimes\mathcal H$ be pullback
by this action, again using K\"unneth. We call it the coaction.
Associativity of the action, equivariance of $\iota$ and invariance
of $\rho$ give
\[
 (\psi\otimes\mathrm{id})\psi=(\mathrm{id}\otimes\Delta)\psi,\qquad
 (\iota^*\otimes\mathrm{id})\psi=\Delta\iota^*,\qquad \psi(z)=z\otimes1.
\]
To lift all the $a_J$ compatibly, it suffices to lift the single
product $a_{\mathcal I}$. We explain how to extract its factors.

In the linear dual $\mathcal H^\vee$ let $\theta_J$ be the functional
dual to $a_J$. Give $\mathcal H^\vee$ the multiplication
$(\theta\theta')(b)=(\theta\otimes\theta')\Delta b$.
The coproduct formula gives
\[
 \theta_J\theta_K=
 \begin{cases}
 \theta_{J\cup K}& J\cap K=\varnothing,\\
 0&J\cap K\ne\varnothing .
 \end{cases}
\]
Thus the dual is the exterior algebra on the $\theta_{\{j\}}$.
It acts on $\mathcal H$ by $\theta\cdot b=(\mathrm{id}\otimes\theta)\Delta b$
and on $\mathcal P$ by $\theta\cdot y=(\mathrm{id}\otimes\theta)\psi y$.
Indeed, applying $\mathrm{id}\otimes\theta\otimes\theta'$ to the associativity
identity gives $\theta\cdot(\theta'\cdot y)=(\theta\theta')\cdot y$,
and the same holds for $\Delta$. The unit $\theta_\varnothing$ acts
as the identity by restriction to the identity rotation. The map
$\iota^*$ respects these actions.

The coefficient of the top monomial $\theta_{\mathcal I}$ in
$\theta_K\theta_J$ is $1$ precisely when $K=\mathcal I\setminus J$.
Equivalently,
\[
            \theta_J\cdot a_{\mathcal I}=a_{\mathcal I\setminus J}.
\]
These vectors run through a basis, so $\mathcal H$ is free of rank
one over $\mathcal H^\vee$ with generator $a_{\mathcal I}$.
This gives an explicit instance of the Frobenius property of
finite-dimensional Hopf algebras \cite{larson1969}.
Choose a homogeneous lift $y_*$ of this generator. The module map
\[
 \sigma\colon\mathcal H\longrightarrow\mathcal P,\qquad
 \sigma(a_{\mathcal I\setminus J})=\theta_J\cdot y_*
\]
splits $\iota^*$ since $\iota^*(\theta_J\cdot y_*)=\theta_J\cdot a_{\mathcal I}$.
It preserves degrees since $\theta_J$ lowers degree by $\deg a_J$.
In particular $\sigma(1)=1$ since $P$ is connected.
Applying $\mathrm{id}\otimes\theta_J$ for every $J$ recovers all coefficients
of a tensor. Thus the module identity for $\sigma$ says exactly that
\[
                   \psi\sigma=(\sigma\otimes\mathrm{id})\Delta .
\]

\smallskip
\noindent\emph{The coaction detects the classes from projective space.}
We call $y$ \emph{coinvariant} if $\psi y=y\otimes1$. By the free basis
above we can write $y$ uniquely as
\[
                   y=\sum_{p=0}^{s-1}z^p\sigma(b_p),
                   \qquad b_p\in\mathcal H .
\]
Applying $\psi$ replaces $\sigma(b_p)$ by
$(\sigma\otimes\mathrm{id})\Delta b_p$ and $z^p$ by $z^p\otimes1$.
Comparing coefficients of $z^p\sigma(a_J)$ in the first factor shows
that $y$ is coinvariant exactly when $\Delta b_p=b_p\otimes1$ for each $p$.
Setting the first rotation equal to the identity on the two sides
gives $b_p=b_p|_{\{I\}}\,1$. Thus the coinvariants are precisely $R$.
In particular a homogeneous coinvariant of degree at least $s$ vanishes.

\smallskip
\noindent\emph{The products lift exactly.}
We need no multiplicative property of $\sigma$. For odd $1\le u<D$ set
$x_u=\sigma(a_u)$. Primitivity gives
$\psi x_u=x_u\otimes1+1\otimes a_u$. Repeated squaring gives
\[
 \psi(x_u^{2^e})=x_u^{2^e}\otimes1+1\otimes a_{2^e u}.
\]
At $e=h_u$ the second term vanishes. Thus $x_u^{2^{h_u}}$ is
coinvariant of degree at least $D\ge s$ and must vanish.
For $j=2^e u<D$ put $x_j=x_u^{2^e}$. These classes restrict to $a_j$
and satisfy the required coaction formula. The truncations just proved
give an algebra map $R\otimes\mathcal H\to\mathcal P$ sending
$1\otimes a_j$ to $x_j$. The products $\prod_{j\in J}x_j$ restrict
to the basis $a_J$ and so form an $R$-basis by Theorem~\ref{thm:leray}.
This proves (i) without choosing a section of the frame bundle.

\smallskip
\noindent\emph{Only a power of $z$ can correct a Steenrod square.}
Naturality and the Cartan formula give
\[
 \psi(\Sq^i x_j)=\Sq^i x_j\otimes1+1\otimes\Sq^i a_j .
\]
By Theorem~\ref{thm:frames} the second term is
$1\otimes\binom ji a_{j+i}$. Thus
$\Sq^i x_j+\binom ji x_{j+i}$ is coinvariant and belongs to $R^{i+j}$.
This proves (ii), since $R^{i+j}=0$ for $i+j\ge s$ and $\Sq^0$ is
the identity. For example, if $D=s=8$, then
$\Sq^2x_3=x_5+\epsilon_{23}z^5$. Replacing $x_5$ by $x_5+z^5$
preserves its restriction, the coaction formula and the relation
$x_5^2=0$, since $z^{10}=0$. It changes $\epsilon_{23}$ by $1$.
Thus (i) leaves room for a correction in (ii).

\smallskip
\noindent\emph{Integration along $q$ gives a derivation.}
Write $\partial=q^*q_!$, of degree $1-s$, and
$\mathcal B=q^*H^*(Y)$. The bundle $s\lambda_D$ has positive rank
over the compact smooth manifold $Y$. It is oriented over $\Ftwo$ and
\[
             w(s\lambda_D)=(1+w_1(\lambda_D))^s
                         =1+w_1(\lambda_D)^s=1 .
\]
Since the Euler class is zero, Theorem~\ref{thm:gysin} makes $q^*$
injective and $q_!$ surjective, with $\ker q_!=\mathcal B$. Hence
\[
        \ker\partial=\im\partial=\mathcal B,\qquad
        \partial^2=0,\qquad \partial z=0 .
\]

We need the product and square rules for this integration. Let $U_q$
be the mod-two Thom class of $s\lambda_D$. By Theorem~\ref{thm:thom}
\cite[Chapter~8, Theorems~8.3 and~8.7]{bruner2013} we have
$\Sq U_q=w(s\lambda_D)U_q=U_q$. The connecting map of the disk and
sphere pair takes $y$ to $(q_!y)U_q$, with base classes pulled back
to the disk bundle \cite[\S4.D, p.~444]{hatcher2002}.
It commutes with squares by stability, so
\[
       (q_!\Sq y)U_q=\Sq\big((q_!y)U_q\big)=(\Sq q_!y)U_q .
\]
The Thom isomorphism gives $q_!\Sq=\Sq q_!$, and naturality of $q^*$
gives $\partial\Sq=\Sq\partial$. The connecting map is also linear over the
base. Indeed, if we extend a cocycle on the sphere bundle to a cochain
on the disk bundle, multiplication by a cocycle from the base commutes
with taking its coboundary over $\Ftwo$. Applying the inverse Thom
isomorphism gives the projection formula
$q_!(q^*\beta\cdot y)=\beta\cdot q_!y$ for $\beta\in H^*(Y)$.

Choose $\eta\in H^{s-1}(P)$ with $q_!\eta=1$. The projection formula
gives $\partial(\eta c)=c$ for $c\in\mathcal B$. Thus
$\mathcal P=\mathcal B\oplus\eta\mathcal B$, since
$y+\eta\partial y$ belongs to $\ker\partial$ for every $y$.
Moreover
\[
      \partial(\eta^2)=\partial\Sq^{s-1}\eta
           =\Sq^{s-1}1=0 .
\]
Consequently, for $\alpha,c,\alpha',c'\in\mathcal B$ we have
\[
 \partial\big((\alpha+\eta c)(\alpha'+\eta c')\big)=\alpha c'+c\alpha'
                   =c(\alpha'+\eta c')+(\alpha+\eta c)c'.
\]
This is the derivation rule.

\smallskip
\noindent\emph{The class $x_{s-1}$ integrates to $1$.}
Expand $\eta$ in the basis of (i). In degree $s-1$ every term other
than $x_{s-1}$ is a product of powers of $z$ and classes $x_j$ with
$j<s-1$. We have $\partial z=0$, and $\partial x_j=0$ for $j<s-1$
by degree. Since $\partial\eta=1$, the coefficient of $x_{s-1}$ is
$1$ and $\partial x_{s-1}=1$. In particular $q_!x_{s-1}=1$ by
injectivity of $q^*$.

\smallskip
\noindent\emph{The higher generators integrate to zero.}
For $s=4$ and $D=12$, (ii) gives
$\Sq^1x_3=x_4$, $\Sq^2x_3=x_5$ and $\Sq^3x_3=x_6$.
Their derivatives are the corresponding positive squares of $1$.
In general, over $\Ftwo$,
\[
      (1+T)^{s-1}=\frac{1+T^s}{1+T}=1+T+\cdots+T^{s-1}.
\]
For $1\le k\le s-1$ the coefficient of $T^k$ is $1$ and
$s-1+k\ge s$, so (ii) has no correction. Hence
\[
          \partial x_{s-1+k}
          =\partial\Sq^k x_{s-1}=\Sq^k1=0 .
\]

For $j\ge2s-1$ we use the right action again. The action maps fit into
a pullback square
\[
\begin{array}{ccc}
 P\times G & \longrightarrow & P\\
 \downarrow\scriptstyle{q\times\mathrm{id}} && \downarrow\scriptstyle q\\
 Y\times G & \longrightarrow & Y .
\end{array}
\]
Indeed right multiplication by $h$ identifies the sphere over $[g]$
with that over $[gh]$, with inverse given by $h^{-1}$. It extends
linearly over the disks. Naturality of Theorem~\ref{thm:gysin} therefore
identifies integration after pullback by the top map with pullback
after integration by $q$. Integration for $q\times\mathrm{id}$ sends
$y\otimes b$ to $q_!y\otimes b$, by naturality for the first projection
and the projection formula for the second factor. Pulling back once
more gives
\[
                 \psi\partial=(\partial\otimes\mathrm{id})\psi .
\]
Thus $\psi(\partial x_j)=\partial x_j\otimes1$, since $\partial 1=0$.
This coinvariant has degree $j-s+1\ge s$, so it vanishes.
Together with the square calculation for $s\le j\le2s-2$ and the
normalization in degree $s-1$, this proves (iii).
\end{proof}

\paragraph{The ambiguity of a fibre class.}
We keep the notation of the proof of Theorem~\ref{thm:lifts}.
The corrections in (ii) come from $\RP^{s-1}$. For the problem of
finding a section we need all the classes from $Y$. In a squarefree
product the factor $x_{s-1}$ occurs at most once.
Deleting it from distinct products containing it gives distinct
products. Thus $\mathcal B=\ker\partial$ has basis
\[
       z^p\prod_{j\in J}x_j,\qquad
       0\le p<s,\quad J\subseteq\mathcal I,\quad s-1\notin J.
\]
For $s=4$ and $D=12$, for instance, $x_3^2=x_6$ belongs to this
kernel even though $R^6=0$. The product $x_3x_5$ has derivative
$x_5\ne0$. Since $\partial z=0$, reduction modulo $z$ gives a
derivation $\delta$ of $\mathcal H$ taking
$a_{s-1}$ to $1$ and all other $a_j$ to zero. The same basis with
$p=0$ shows that $\iota^*(\ker\partial)=\ker\delta$.

For the application take $m\ge3$ and $r=3s-1$ residual coordinates. Put
$Q=S(r\lambda_D)$ with projection $\pi_r\colon Q\to Y$, and let
$\jmath\colon P\to Q$ use the first $s$ coordinates. Since
$w_1(\lambda_D)^r=0$, Theorem~\ref{thm:gysin} for this rank-$r$
bundle gives a class in $H^{r-1}(Q)$ generating on every sphere.
All such choices differ by exactly $\pi_r^*H^{r-1}(Y)$.
Under $\jmath^*$ the possible changes therefore fill precisely
$\mathcal B^{r-1}$.

In fact $\jmath^*H^*(Q)=\mathcal B$ in all degrees. To see the inclusion
in $\mathcal B$, let $p_1,p_2$ be the projections of $P\times_Y P$.
Since $r\ge2s$, we have room for two blocks of $s$ coordinates in
$Q$. For unit vectors $v,w$ in the same fibre of $s\lambda_D$, the path
\[
       (\cos\theta\,v,\sin\theta\,w,0),\qquad
                         0\le\theta\le\pi/2,
\]
joins $(v,0,0)$ to $(0,w,0)$. We follow the same path backwards
with $v$ replaced by $w$, ending at $(w,0,0)$. These formulas respect
the simultaneous sign change and give a homotopy from $\jmath p_1$
to $\jmath p_2$. The bundle $p_1$ is the pullback of $q$ along
$q$, so naturality and exactness of the Gysin sequence give
\[
       \partial\jmath^*b=(p_1)_!p_2^*\jmath^*b
                        =(p_1)_!p_1^*\jmath^*b=0
                        \qquad(b\in H^*(Q)).
\]
The reverse inclusion follows from $\jmath^*\pi_r^*=q^*$.

For example, if a calculation allows the addition of $\Sq^k b$
for arbitrary $b\in H^\ell(Q)$, then after restriction the possible
additions fill exactly $\Sq^k(\mathcal B^\ell)$ by naturality.
An obstruction to a section must survive the allowed changes. Once it
rules out a section of $\pi_r$, every residual with $3s-1$ coordinates
has a zero, giving a fit by Proposition~\ref{prop:residual}.

\section{The five-dimensional obstruction over the projective rotation group}\label{sec:05-five}

We keep the cover line $\lambda_D$ of $\SO(D)\to\PSO(D)$.
For eleven readings in dimension six, fitting a basis leaves five
errors as in Proposition~\ref{prop:residual}. We want to force all
five to vanish at one rotation.
The first test gives no information. Indeed,
Theorem~\ref{thm:lifts} with $s=2$ and $m=3$ gives
$w_1(\lambda_6)^2=0$, so the top Stiefel--Whitney class of
$5\lambda_6$ vanishes.

\begin{theorem}\label{thm:five}
For every even $D\ge6$, the bundle $5\lambda_D$ on $\PSO(D)$
has no nowhere-zero continuous section.
\end{theorem}

A unit section would give a map $\SO(D)\to S^4$ taking $A$ and
$-A$ to antipodes. We first rule this out in dimension six.
We group four errors into one quaternion. The Euler class of the
resulting four-plane in real K-theory first appears on cells of
dimension six. Multiplying by the Euler class of the remaining line
gives an obstruction on the seven-skeleton. We then pull the problem
for each larger even dimension back to this one.

\subsection{A square root of the complexified cover line}

For four copies of a real line we can use the scalar action of
$\{\pm1\}$ on the quaternions. To calculate with it we first lift
the sign to a character of order four.

\begin{lemma}\label{lem:five-cover}
The exterior square of the defining representation of $\SU(4)$
has a real form of dimension six on which it induces a double
cover $\SU(4)\to\SO(6)$ with kernel $\{\pm I\}$.
The inverse image of $\{\pm I\}\subset\SO(6)$ is
$C_4=\langle iI\rangle$, and $\SU(4)\to\PSO(6)$ is the universal cover.
\end{lemma}

Thus a loop based at the identity which interchanges the two sheets
of the rotation cover lifts from $I$ to $iI$ or $-iI$ in $\SU(4)$.

\begin{proof}
On $\Lambda^2\mathbb C^4$ use the Hermitian product, linear in its
first argument, and the standard volume element $\nu$. Define $*$ by
\[
                \alpha\wedge *\gamma=\langle\alpha,\gamma\rangle\nu .
\]
It is antilinear. It exchanges complementary basis wedges with the
sign of their product, so $*^2=1$. Its real fixed space has dimension
six and complexifies to the whole exterior square. Both forms in the
definition are invariant, so $\SU(4)$ acts orthogonally on this real
space. The last-column maps give bundles
$\SU(j-1)\to\SU(j)\to S^{2j-1}$. We can complete the column locally
to a unitary frame and adjust the first column to fix the determinant.
For $j=2$ this completion is unique. Starting with $\SU(2)=S^3$,
the homotopy sequences give connectedness and simple connectivity.
In particular the action preserves orientation.

If the action is trivial, the eigenvalues of the unitary matrix
satisfy $\mu_j\mu_k=1$ for every $j\ne k$. They are all equal to
$1$ or all equal to $-1$. The kernel is therefore $\{\pm I\}$.
The differential is injective and both groups have dimension fifteen.
The image is open and hence all of the connected group $\SO(6)$.
This gives the double cover. The scalar $iI$ acts by $i^2=-1$,
which identifies the four sheets over $\PSO(6)$.
\end{proof}

\begin{setup}\label{setup:five-lines}
Put $Y=\PSO(6)=\SU(4)/C_4$ and $\lambda=\lambda_6$ as in
Lemma~\ref{lem:five-cover}. Let $\chi$ be the complex line associated
to $iI\mapsto i$, with $(U c,w)\sim(U,cw)$ for $c\in C_4$ viewed
also as a scalar. Write $\chi^j$ for a tensor power. Put
\[
        t=w_1(\lambda),\qquad u=c_1(\chi),\qquad y=\rho u ,
\]
where $\rho$ reduces integral coefficients modulo two.
The class $t$ takes the generator $iI$ of $\pi_1(Y)$ to $1$.
Write $\Z_t$ for the local system of integers on which this generator
acts by $-1$. We fix a finite CW structure on the compact smooth
manifold $Y$ and write $X=Y^{(7)}$.
\end{setup}

The square of the character gives
$\chi^2=\lambda\otimes_{\R}\mathbb C$. The sum $4\chi$
is trivial. The isometry on its fibre over $[U]$ sends $[U,w]$ to
$Uw\in\mathbb C^4$. We will use both facts.

\subsection{The Euler class of the four coordinates}

A \emph{quaternionic line} is a bundle of one-dimensional right
$\mathbb H$-vector spaces. In unit frames its changes of coordinates
are left multiplications by elements of the group $\operatorname{Sp}(1)$
of unit quaternions. Our line is
\[
                  M=\lambda\otimes_{\R}\mathbb H .
\]
Its real bundle is $4\lambda$. A nonvanishing section of $M$ would
give a basis in each fibre and make $[M]-[\mathbb H]$ zero in the
Grothendieck group $\KSp^0(Y)$ of quaternionic bundles. For five
coordinates the quaternion may vanish where the last coordinate is
nonzero. We need a product of Euler classes to test for a common zero.

We use complex and real K-theory $\KU,\KO$ together with $\KSp$.
Theorem~\ref{thm:ko-quaternionification} applies to $Y$ and its
finite skeleta. In particular
$\KSp^q=\KO^{q-4}\cong\KO^{q+4}$ by real Bott periodicity.
Quaternionification $h$ extends complex scalars to $\mathbb H$.
For example,
\[
         \chi^2\otimes_{\mathbb C}\mathbb H
            =(\lambda\otimes_{\R}\mathbb C)\otimes_{\mathbb C}\mathbb H
            \cong M .
\]
The map $h$ is additive and identifies a bundle with its conjugate.
We will take powers in $\KU^0$ before applying $h$.

The fifth real coordinate requires a twist. On a trivialized bundle of rank $r$
the Thom class restricts on each compactified fibre to the suspension
of $1\in\KO^0(\mathrm{pt})$. A change of frame with negative
determinant acts on that sphere by degree $-1$, so it negates this
generator. Going around the loop given by $iI$ does just this for
$\lambda$. Twisted real K-theory allows the coefficient generator to
change sign along the same loop.

For a real bundle $V$ of rank $r$ on $Y$ we use the Thom class of
Theorem~\ref{thm:twisted-ko-thom}. It is a relative class for
$(D(V),S(V))$ of degree $r$ with the twist pulled back from
$(w_1(V),w_2(V))$. We write
$e(V)\in\KO^r(Y;w_1(V),w_2(V))$ for its pullback by the zero section.
A nowhere-zero section would give
$e(V)=0$, since we could normalize it and homotope the zero section
to it through the disk bundle over $Y$.

The first entry records the sign just described. A spin structure
trivializes the twist. We will specify one for the four-plane by
lifting its frame changes to the spin group.
For bundle twists the Whitney formula gives the direct sum rule
\[
       (\sigma_1,\sigma_2),\ (\sigma'_1,\sigma'_2)
       \ \longmapsto\
       (\sigma_1+\sigma'_1,\sigma_2+\sigma'_2+\sigma_1\sigma'_1).
\]
In our sum $\lambda\oplus4\lambda$ the pairs are $(t,0)$ and
$(0,0)$, since $w(4\lambda)=(1+t)^4$.
Thus the product will need just the pairing of twisted with
untwisted $\KO$. In particular the degree-two entry is zero.
To see the effect of a Clifford sign convention here, write the
line transitions as $(-1)^{e_{ij}}$ with $e_{ij}\in\{0,1\}$.
Lifting them to powers of a Clifford unit with square $-1$ instead
of $+1$ changes the sign on a triple overlap by
$(-1)^{e_{ij}e_{jk}}$. The change represents $t^2=0$. Equivalently,
the inverse of $(t,0)$ under the displayed rule is $(t,t^2)=(t,0)$.

\begin{lemma}\label{lem:five-product}
In Set-up~\ref{setup:five-lines} put $\delta=[\chi]-1\in\KU^0(Y)$.
For the spin structure on $4\lambda$ induced by its quaternionic
line and suitable choices of Thom classes, we have
\[
 \begin{aligned}
       e(4\lambda)&=h(\delta^3) &&\text{in }\KO^4(Y),\\
       e(5\lambda)&=e(\lambda)\,h(\delta^3)
                       &&\text{in }\KO^5(Y;t,0).
 \end{aligned}
\]
\end{lemma}

The cube tells us to look in filtration six. We will see that each
factor contributes a first Chern class in degree two.

\begin{proof}
We identify the spinor bundles, express their difference using
$\chi$, and choose a Thom class for the sum.

\emph{The two half-spin bundles.}
Use $\operatorname{Sp}(1)\times\operatorname{Sp}(1)$ as $\Spin(4)$,
acting on $\mathbb H$ by $(a,b)v=bv\bar a$. Indeed, the kernel is
$\{\pm(1,1)\}$, both dimensions are six, and the source is
$S^3\times S^3$. This gives the simply connected double cover as
in Lemma~\ref{lem:five-cover}. Quaternionic conjugation changes
$bv\bar a$ to $a\bar v\bar b$. This converts to the convention in
which the second factor acts on the right, reversing the real
orientation. We use the Clifford module construction of Atiyah,
Bott and Shapiro \cite[\S11, pp.~25--26]{atiyah1964}. On the two
quaternionic summands with actions $a$ and $b$, Clifford
multiplication in our coordinates is
\[
               c(v)=\begin{pmatrix}0&-\bar v\\v&0\end{pmatrix}.
\]
Its square is $-|v|^2 I$ and conjugation by $\operatorname{diag}(a,b)$
takes $c(v)$ to $c(bv\bar a)$. The two summands give the two
half-spin modules. Indeed $c(1)c(i)c(j)c(k)=\operatorname{diag}(1,-1)$,
so even products span the two diagonal blocks separately by using
$c(1)c(v)$. Lifting a quaternionic transition $b$ to $(1,b)$ gives
the trivial line and $M$ on these summands. The lower block $v$
maps the first to the second and is invertible away from zero.
This identifies the grading for the spin Euler formula of
Theorem~\ref{thm:quaternionic-euler} applied to the quaternionic
line $M$ on the finite complex $Y$. We take the sign giving
\[
             e(4\lambda)=[\mathbb H]-[M]=-h([\chi^2]-1).
\]

\emph{The difference is a cube after quaternionification.}
The exterior square of the trivial $4\chi$ gives a trivial
$6\chi^2$. In $\KU^0(Y)$ this says
\[
                  4\delta=0,\qquad 6(2\delta+\delta^2)=0 .
\]
Thus both $6\delta^2$ and $4\delta^2$ vanish, so $2\delta^2=0$.
Since $\chi^4$ is trivial, expanding $(1+\delta)^4=1$ now gives
$\delta^4=0$.
Consequently
\[
 \bar\delta=-\delta+\delta^2-\delta^3,\qquad
 \delta-\bar\delta=2\delta+\delta^2+\delta^3=[\chi^2]-1+\delta^3 .
\]
Applying $h$ kills the left side of the second equality and proves
the first formula of the lemma.

\emph{The product tests the five coordinates together.}
Take the exterior product of the twisted line Thom class with the
spin Thom class and pull it back over the diagonal of $Y$.
In each fibre the product of disk pairs represents the disk pair of
the sum, using the maximum norm. The product of the two suspended
units is the suspended unit in dimension five. Hence the module
pairing of Theorem~\ref{thm:twisted-ko-thom} gives a Thom class for
$5\lambda$ with twist $(t,0)$. Pulling it back by the zero section
gives the second formula.
\end{proof}

\subsection{Cohomology of the projective rotation group in dimension six}

The class $u^3$ is integral. On applying $h$ in filtration six
we will see its reduction $y^3$. To decide whether a differential
can hit this reduction or its product with $t$, we need the following
groups and squares. Write $\beta$ for the integral Bockstein
associated to multiplication by two on $\Z$.

\begin{lemma}\label{lem:five-cohomology}
In Set-up~\ref{setup:five-lines} there are classes $b_3\in H^3(Y)$
and $b_5\in H^5(Y)$ with the following properties.
\begin{enumerate}[label=(\roman*)]
\item We have $H^1(Y;\Z)=0$, $H^2(Y;\Z)=\Z/4\{u\}$,
$\beta t=2u$ and $H^6(Y;\Z)=\Z/2\{u^3\}$. The group $H^3(Y;\Z)$
is infinite cyclic with a generator $\omega$ satisfying $\rho\omega=ty$.
\item The monomials
\[
         t^i y^j b_3^k b_5^\ell,\qquad
         0\le i,k,\ell\le1,\quad 0\le j\le3,
\]
of degree at most seven form a basis through degree seven. We have
$t^2=b_3^2=0$ and
\[
\begin{array}{c|cccc}
        &t&y&b_3&b_5\\ \hline
 \Sq^1  &0&0&y^2&0\\
 \Sq^2  &0&y^2&b_5&0 .
\end{array}
\]
\item We have $H^0(Y;\Z_t)=0$. The groups $H^1(Y;\Z_t)$ and
$H^4(Y;\Z_t)$ are cyclic of order two with respective generators
$\tau$ and $\xi$ satisfying $\rho\tau=t$ and $\rho\xi=y^2+t b_3$.
\end{enumerate}
\end{lemma}

In particular $ty^3$ is nonzero in ordinary cohomology. Part (iii)
will determine whether the integral row of twisted real K-theory
can kill it.

\begin{proof}
We compute the integral groups for both coefficient systems using
the fourfold cover. We read the products and squares from
Theorem~\ref{thm:lifts}, then use the first square to identify the
integral reductions. Throughout, $d_r$ moves $r$ columns to the
right and $r-1$ rows down.

\emph{Cohomology of the cyclic group.}
Use $BC_4=S^\infty/C_4$ with the scalar action on the complex unit
sphere. The map to $\CP^\infty$ takes the orbit of $v$ to its complex
span. Let $\gamma$ be the tautological line on $\CP^\infty$.
Its pullback is the line of the character $iI\mapsto i$, by
$[v,w]\mapsto wv$. Write $u_0$ for the pullback of $c_1(\gamma)$.
Sending the orbit to $v^{\otimes4}$ identifies $BC_4$ with the
circle bundle of $\gamma^{\otimes4}$. The underlying real two-plane
has its complex orientation and Euler class $4c_1(\gamma)$.
Theorem~\ref{thm:gysin} applies over this CW base. Multiplication by
that Euler class is injective on the integral polynomial ring, so
\[
                    H^*(BC_4;\Z)=\Z[u_0]/(4u_0).
\]
For the sign system $\Z_-$ on $BC_4$ the generator of the circle
fibre acts by $-1$. Indeed a trip around it lifts from $v$ to $iv$.
The circle cochain complex is $\Z\xrightarrow{-2}\Z$.
The Serre sequence over the simply connected $\CP^\infty$ now has
only the fibre row of degree one, with coefficients $\Z/2$.
Thus $H^p(BC_4;\Z_-)$ is $\Z/2$ in positive odd degrees and zero
in even degrees.

\emph{The integral transgressions.}
We use the homotopy fibration
\[
                    \SU(4)\longrightarrow Y\longrightarrow BC_4 .
\]
For the inclusion $C_4\subset\SU(4)$ the induced principal bundle
has total space $EC_4\times_{C_4}\SU(4)$. Its projection
$[e,A]\mapsto[A^{-1}]$ to $Y$ has contractible fibre $EC_4$.
With $(ec,A)\sim(e,cA)$, the pair $(e,A^{-1})$ transforms by the
same right scalar in both entries when we change representatives.
Thus the map to $BC_4$ classifies our cover and pulls $u_0$ back to $u$.
The monodromy acts by translations in a connected group, hence
trivially on fibre cohomology.

Write $\alpha_3,\alpha_5,\alpha_7$ for the integral exterior
generators of the fibre $\SU(4)$ in
Theorem~\ref{thm:unitary-cohomology}. The defining bundle over
$BC_4$ is the sum of four copies of the character line, with total
Chern class $(1+u_0)^4$. Pulling back the universal transgressions gives
\[
             d_4\alpha_3=6u_0^2=2u_0^2,\qquad
             d_6\alpha_5=4u_0^3=0
\]
on their respective pages, with no earlier differentials on either
generator. The fibre has no cohomology in degrees one and two, giving
the asserted $H^1$ and $H^2$ with ordinary integral coefficients.
In degree three the only term is $(0,3)$, with no incoming arrow.
The kernel of $d_4$ is $2\Z\{\alpha_3\}$ and later targets have
negative fibre degree. Thus a generator $\omega$ restricts to
$2\alpha_3$ up to sign. In degree six only $(6,0)$ occurs.
It has no outgoing differential. Of its possible sources only
$(2,3)$ and $(0,5)$ have nonzero fibre groups. The first sends
$u_0\alpha_3$ to $2u_0^3$ and the second sends $\alpha_5$ to zero.
The quotient is $\Z/2\{u^3\}$. Each of these degrees has a single
surviving term, so there is no additive extension. The coefficient
sequence for multiplication by two now gives $\beta t=2u$ since
$t\ne0$ and $H^1(Y;\Z)=0$.

For sign coefficients the fibre cohomology is free and the sign
comes entirely from the base. The base row gives $H^0(Y;\Z_t)=0$
and $H^1(Y;\Z_t)=\Z/2$ generated by the pullback $\tau$ of the
generator $\tau_0$ in degree one. In total degree four only
$\tau_0\alpha_3$ in $(1,3)$ occurs. There is no incoming arrow,
and $d_2,d_3$ have zero target rows. The module product with ordinary
integral cohomology gives
\[
           d_4(\tau_0\alpha_3)=-\tau_0\cdot 2u_0^2=0 .
\]
Later targets have negative fibre degree. This gives the asserted
group with generator $\xi$.

\emph{The products and squares on $Y$.}
In Theorem~\ref{thm:frames} take $D=6$ and $L=5$.
The relations $a_1^2=a_2$, $a_2^2=a_4$ and
$a_4^2=a_3^2=a_5^2=0$ give
$H^*(\SO(6))=\Ftwo[a_1]/(a_1^8)\otimes\Lambda(a_3,a_5)$.
For $s=2$, $m=3$ the sphere bundle $q\colon P\to Y$ of
Theorem~\ref{thm:lifts} therefore has
\[
       H^*(P)=\Ftwo[z,x_1]/(z^2,x_1^8)\otimes\Lambda(x_3,x_5),
       \qquad z=q^*t .
\]
The derivation $q^*q_!$ differentiates in $x_1$. It takes the basis
monomials with odd $x_1$ exponent bijectively to those with even
exponent and kills the latter. Hence $q^*$ identifies $H^*(Y)$
with the span of the even ones. In particular $q^*y=x_1^2$ since
$u$ generates $\Z/4$ and its reduction is nonzero. Choose $b_3,b_5$
pulling back to $x_3,x_5$. This proves the basis assertion and
determines the products themselves. For example
\[
       q^*\Sq^1 b_3=x_4=x_1^4=q^*y^2,\qquad
       q^*\Sq^2 b_3=x_5 .
\]
There is no correction in Theorem~\ref{thm:lifts}(ii) since both
output degrees are at least two. The same formula gives zero for
both squares on $b_5$ since $x_j=0$ for $j\ge6$. The other entries
follow from instability, $t^2=0$ and the integral lift of $y$.

\emph{The integral reductions.}
Reduction injects each integral group modulo twice that group into
mod-two cohomology, also with sign coefficients. Thus $\rho\tau=t$.
In degree three, $\rho\omega$ is nonzero and killed by
$\Sq^1=\rho\beta$. Of the basis $ty,b_3$ only $ty$ lies in the
kernel, giving $\rho\omega=ty$.

Let $\beta_t$ be the Bockstein for multiplication by two on $\Z_t$.
For a mod-two class $a$ we have
\[
                       \rho\beta_t a=\Sq^1 a+t a .
\]
Indeed, choose signs at the vertices and lift a cocycle to integers
at the first vertex of each simplex. In the coboundary only the first
face requires transport, along the first edge. If the transition is
$(-1)^\eta$ with $\eta=0$ or $1$, its difference from $1$ is $-2\eta$.
Dividing the coboundary by two and reducing adds precisely the cup
product of the sign cocycle with $a$. Now $\rho\xi$ is a nonzero
element of the kernel of $\Sq^1+t\smile -$. On the basis $y^2,tb_3$
of $H^4(Y)$ both images are $ty^2\ne0$. Thus $\rho\xi=y^2+tb_3$.
\end{proof}

\subsection{Detection on the six-dimensional cells}

We work on $X=Y^{(7)}$ of Set-up~\ref{setup:five-lines}.
Restriction from $Y$ is an isomorphism on cohomology below degree
seven and injective in degree seven, also with sign coefficients.
Indeed the relative cells start in dimension eight. We will only
need the independence of certain degree-seven classes from $Y$.

For a K-theory $E$ write
\[
       F^p E^n(X)=\ker\bigl(E^n(X)\longrightarrow
                                      E^n(X^{(p-1)})\bigr).
\]
The Atiyah--Hirzebruch spectral sequence for this filtration has
$E_2^{p,q}$ equal to cohomology
in degree $p$ with coefficients in the degree-$q$ group of a point,
with the prescribed monodromy. Since $X$ is finite, $E_\infty^{p,q}$
is $F^p/F^{p+1}$ in degree $p+q$. We use
Theorem~\ref{thm:ku-ahss} for $\KU$ and
Theorem~\ref{thm:twisted-ko-ahss} for $\KO$ with twists $(0,0)$
and $(t,0)$. For $\KSp$ we use the untwisted real sequence with
row $q$ replaced by the real row $q-4$, as in
Theorem~\ref{thm:ko-quaternionification}.

We explain how products enter the filtration. Lift classes of
filtrations $p,p'$ to classes relative to the respective preceding
skeleta. Their exterior product is a class on $X\times X$ relative to
\[
       X^{(p-1)}\times X\ \cup\ X\times X^{(p'-1)} .
\]
A cellular approximation to the diagonal sends $X^{(p+p'-1)}$ into
this union. On the next layer only products of cells of dimensions
$p,p'$ contribute. Pullback thus gives filtration at least $p+p'$
and on cellular cochains the cup product with coefficient
multiplication. This also works for the module product with the
twist from the first factor, transported along the homotopy of the
diagonal. Hence a surviving cup product gives the associated class
of the actual product. A change of either lift in higher filtration
contributes only in filtration at least $p+p'+1$.

\begin{lemma}\label{lem:five-four-plane}
In Set-up~\ref{setup:five-lines}, with the spin orientation of
Lemma~\ref{lem:five-product}, the class $e(4\lambda)|_X$ in
$\KSp^0(X)$ has filtration six. Its nonzero associated class in
$E_\infty^{6,-6}$ is represented by $y^3$.
\end{lemma}

The coefficient map of $h$ reduces $u^3$ modulo two. The point is
to check that this reduction still represents a nonzero class after
the differentials.

\begin{proof}
We first compute the differential from degree three in complex
K-theory. We then use $h$ to account for the entire source of its
quaternionic counterpart. Neither sequence has an outgoing arrow
from $(6,-6)$ on $X$, since the first target column would be eight.

\emph{The integral cube survives in $\KU$.}
Let $\delta$ be the line difference of Lemma~\ref{lem:five-product},
restricted to $X$. By Theorem~\ref{thm:ku-ahss} its filtration-two
class is $\pm u$. This survives because it comes from $\delta$ and
the only possible incoming differential, $d_2$, vanishes.
The product rule gives $u^3$ up to sign in
$(6,-6)$ for $\delta^3$. By Lemma~\ref{lem:five-cohomology}(i)
this class has order two. The possible incoming $d_3$ starts at
$(3,-4)$ with generator $\omega$, since $d_2=0$ in $\KU$.
Using $\rho\omega=ty$ and the squares of
Lemma~\ref{lem:five-cohomology}(ii), we get
\[
       \Sq^2(ty)=ty^2,\qquad
       d_3\omega=\beta(ty^2)=(\beta t)u^2=2u^3=0 .
\]
Here the integral lift $u^2$ can be factored out of the Bockstein.
The only possible $d_3$ into $(3,-4)$ is from $(0,-2)$, whose
classes come from a point and therefore have zero differential.
For arrows into $(6,-6)$ the source is $(6-r,r-7)$. The even
lengths have odd coefficient degree and the length-five source is
$H^1(X;\Z)=0$. Lengths greater than six have negative source
filtration. Thus $u^3$ represents the nonzero associated class of
$\delta^3$.

\emph{The mod-two cube survives in $\KSp$.}
The three coefficient rows of interest are
\[
\begin{array}{c|ccc}
      q&-4&-5&-6\\ \hline
      q-4&-8&-9&-10\\
      \KSp^q(\mathrm{pt})&\Z&\Z/2&\Z/2 .
\end{array}
\]
Thus the incoming $d_2$ from $(4,-5)$ is $\Sq^2$. On the basis
of $H^4(X)$ its values are
\[
             \Sq^2(y^2)=y^3+y^3=0,\qquad
             \Sq^2(tb_3)=tb_5 .
\]
By Lemma~\ref{lem:five-cohomology}(ii), $tb_5$ and $y^3$ are
independent. This leaves $y^3$ nonzero on page three.

The possible $d_3$ into $(6,-6)$ starts at $(3,-4)$.
Its source on page two is $\Z\{\omega\}$. There is no incoming
$d_2$ there since $\KSp^{-3}(\mathrm{pt})=0$, but the outgoing
$d_2$ to $(5,-5)$ sends $\omega$ to
$\Sq^2\rho\omega=ty^2\ne0$. Thus exactly $2\Z\{\omega\}$ remains.

Quaternionification takes the complex generator in $(3,-4)$ to
$2\omega$ by Theorem~\ref{thm:ko-quaternionification}.
It commutes with the differential here. Indeed on relative groups
of degree $-j$ for $j\ge0$ we extend scalars on reduced degree-zero
classes of the $j$-fold suspension of the quotient. This respects
restrictions and the connecting maps from degree $-1$ to degree
zero, which are induced by maps to suspended quotients.
Concretely, the vanishing of the complex $d_2$ lets us extend a
representative of $\omega$ to a class of degree $-1$ on
$(X^{(5)},X^{(2)})$. Its boundary on $X^{(6)}/X^{(5)}$
represents $d_3$. Applying $h$ gives one such extension for
$2\omega$. The ambiguity from changing the extension is already
divided out on page three, by taking cohomology and then quotienting
by the incoming $d_2$. Hence
\[
           d_3^{\KSp}(2\omega)=h(d_3^{\KU}\omega)=0 .
\]
This accounts for the full source of $d_3$. For $r=4,5,6$ the source
rows $-3,-2,-1$ correspond to real rows $-7,-6,-5$, all zero.
There are no further sources.

\emph{The surviving class belongs to the Euler class.}
On the six-cells the coefficient map of $h$ in degree $-6$ is
reduction $\Z\to\Z/2$. Applying it to a relative representative of
$\delta^3$ gives $y^3$ on page two, which we have just seen survives.
The row $\KSp^{-7}(\mathrm{pt})=\KO^{-11}(\mathrm{pt})$ is zero, so
there is no further filtration in total degree zero on $X$ above six.
Lemma~\ref{lem:five-product} identifies $h(\delta^3)$ with
$e(4\lambda)|_X$.
\end{proof}

\subsection{The fifth coordinate}

We now multiply by the line Euler class. This changes the integral
rows of the spectral sequence, even though the product itself will
be detected on a mod-two row.

\begin{lemma}\label{lem:five-six}
In Set-up~\ref{setup:five-lines}, the Euler class of $5\lambda$ chosen
in Lemma~\ref{lem:five-product} restricts to a nonzero class in
$\KO^5(X;t,0)$. In particular $5\lambda_6$ on $\PSO(6)$
has no nowhere-zero continuous section.
\end{lemma}

The product $ty^3$ in filtration seven forces a zero of the last
coordinate somewhere on the zero set of the quaternion.

\begin{proof}
We find the coefficient of the line on the one-skeleton and then
check the arrows into the product on the seven-skeleton.

\emph{The line contributes the sign class.}
The Euler class $e(\lambda)$ vanishes at the vertices. To read it on
the edges, choose a unit vector over each vertex and deform the zero
section to these choices there. Extend along each edge by linear
interpolation in a unit frame.
The section extends to $X$ since the disk fibres are contractible.
Its Thom pullback gives a lift of $e(\lambda)$ relative to the
vertices. Equal ends on an edge give zero relative class.
Opposite ends cross the interval fibre once and pull back its Thom
generator to $\pm1\in\KO^0(\mathrm{pt})=\Z$. Reversing the frame
reverses this sign. Thus the first coefficient is a cochain with
values in $\Z_t$ whose reduction records exactly the edges where
the two choices disagree under transport. It represents $t$ modulo
two, so its integral class is $\tau$ by
Lemma~\ref{lem:five-cohomology}(iii). This term in $(1,0)$ has no
incoming differential and extends over $X$ by the Euler class itself,
so all its outgoing differentials vanish.

With $\KSp^0=\KO^4$, the class in Lemma~\ref{lem:five-four-plane}
moves from $(6,-6)$ to $(6,-2)$. Coefficient multiplication
$\Z_t\otimes\Z/2\to\Z/2$ reduces the first factor. By
Lemma~\ref{lem:five-product} the product has filtration at least
seven and its candidate in $(7,-2)$ is $\rho\tau\, y^3=ty^3$.
There is no outgoing differential in column seven.

\emph{The incoming second differential misses $ty^3$.}
For our twist $(t,0)$ Theorem~\ref{thm:twisted-ko-ahss} gives
integral rows with coefficients $\Z_t$ and constant mod-two rows.
Although $H^2(X)$ contains $y\ne0$, the degree-two entry of this
twist is zero, so the cup product term in $d_2$ vanishes.
Put $\mathcal S=\Sq^2+t\Sq^1$. Then $d_2$ from row $-1$ is
$\mathcal S$ and that from row zero is $\mathcal S\rho$.
The source in $(5,-1)$ has basis $yb_3,b_5,ty^2$ by
Lemma~\ref{lem:five-cohomology}(ii). The first element gives
\[
 \mathcal S(yb_3)
   =(\Sq^2y)b_3+y\Sq^2 b_3+ty\Sq^1 b_3
   =y^2b_3+yb_5+ty^3 .
\]
Both squares vanish on $b_5$ and on $ty^2$.
The three terms of the displayed sum are independent on $Y$ and
remain so on $X$ by injectivity in degree seven. Thus $ty^3$ is
outside the image.

\emph{The third differential has zero source.}
Its proposed source $(4,0)$ starts as $H^4(X;\Z_t)=\Z/2\{\xi\}$.
There is no incoming $d_2$ since row one is zero. By
Lemma~\ref{lem:five-cohomology}(iii), the outgoing arrow to $(6,-1)$
is given by
\[
          d_2\xi=\mathcal S(y^2+tb_3)=tb_5\ne0 .
\]
Here $\mathcal S(y^2)=0$ and $t\Sq^1(tb_3)=t^2y^2=0$.
Hence $E_3^{4,0}=0$.

An arrow of length $r$ into $(7,-2)$ starts at $(7-r,r-3)$.
For $r=4,5,6$ the sources are in rows
$1,2,3$, all zero by real periodicity. For $r=7$ the source in
$(0,4)$ starts as $H^0(X;\Z_t)=0$ because the monodromy is
nontrivial. Longer arrows start in negative columns. Thus $ty^3$
survives to give the associated class of the Euler product. Since
$F^8=0$ on $X$, we obtain $e(5\lambda)|_X\ne0$. A nowhere-zero
section over $Y$ would force this restriction to vanish.
\end{proof}

\subsection{Passage to larger even dimensions}

\begin{proof}[Proof of Theorem~\ref{thm:five}]
We will pull $\lambda_D$ back to $\lambda$ on $Y$ of
Set-up~\ref{setup:five-lines}. We first trivialize $D\lambda$ there for
$D=6,8,10$, then take direct sums.

\emph{Six and eight copies admit orthogonal trivializations.}
For six copies use $[A,x]\mapsto([A],Ax)$ with $A\in\SO(6)$.
For eight copies use Makeev's octonion construction
\cite{makeev1981}, recalled at the end of the proof of
\cite[Proposition~5(ii)]{chen2026}. Identify $\R^8$ with the
octonions $\mathbb O$. By bilinearity and multiplicativity of the
norm \cite[\S2]{baez2002}, left multiplication $L_u$ by a unit
octonion is orthogonal and $L_{-u}=-L_u$. For a fixed linear
isometry $\iota\colon\R^6\to\mathbb O$, the matrix $L_{\iota(Ae_1)}$
changes sign with $A$ and hence trivializes $8\lambda$.

\emph{Ten copies and the other even ranks.}
Using the two isometries just obtained gives actual isometries
\[
   10\lambda
      \cong 2\lambda\oplus6\eps\oplus2\eps
      \cong 2\lambda\oplus6\lambda\oplus2\eps
      \cong 10\eps .
\]
Every even $D\ge6$ is $6$, $8$ or $10$ plus a nonnegative multiple
of six, according to its residue modulo six. Direct sums give an
orthogonal trivialization of $D\lambda$ in every case.

\emph{Pullback of the obstruction.}
Write the trivialization as
$[A,v]\mapsto([A],\Phi_D(A)v)$. Its being well defined means
$\Phi_D(-A)=-\Phi_D(A)$. Since $\SO(6)$ is connected, composing
with one fixed reflection if necessary gives a map into $\SO(D)$.
On passing to the quotients we obtain $Y\to\PSO(D)$ pulling back
$\lambda_D$ to $\lambda$ via $[A,r]\mapsto[\Phi_D(A),r]$.
A nowhere-zero section of $5\lambda_D$ would pull back to one of
$5\lambda$, contrary to Lemma~\ref{lem:five-six}.
\end{proof}

For eleven readings in dimension six, choose six independent labels.
At each rotation their values determine the linear functional.
By Proposition~\ref{prop:residual} and Theorem~\ref{thm:five} the
other five errors vanish together at some rotation. This gives one
fit to all eleven readings. The upper bound in
Proposition~\ref{prop:elementary} gives $n(6)=11$.
\section{A secondary operation for the central sign}\label{sec:06-even}

We retain the notation of Theorem~\ref{thm:lifts}. We will show that
$3s-1$ continuous real functions on $\SO(sm)$ which change sign under
$g\mapsto-g$ have a common zero when $s\ge2$ is dyadic and $m\ge3$ is
odd. This will give a fit with $3s-1$ labels beyond a basis.
The tuple of functions gives a section of $(3s-1)\lambda_{sm}$
by sending $[g]$ to the class of $g$ and the tuple at $g$.
Theorem~\ref{thm:five} gives the case $s=2$. For the remaining
cases take $s=2u\ge4$ and put
\[
 D=sm,\qquad Y=\PSO(D),\qquad \lambda=\lambda_D,\qquad p=s-1.
\]
The mod-two Euler class of $(2s+p)\lambda$ vanishes.
Indeed, Theorem~\ref{thm:thom}
(\cite[Theorems~8.3 and 8.7]{bruner2013}) identifies it with the
top Stiefel--Whitney class. We use the canonical mod-two orientation
of this positive-rank real bundle over the compact manifold $Y$.
That class is $w_1(\lambda)^{2s+p}$, and already $w_1(\lambda)^s=0$
by Theorem~\ref{thm:lifts}.

Here is the idea. A unit section would give a class on the sphere bundle
which generates the top cohomology of each fibre. After a Thom shift,
its positive squares would all vanish. This leaves us one more test.
We can choose nullhomotopies for some of these squares and measure
their compatibility with a relation among squares. We will restrict
the answer to a smaller sphere bundle. A section would give zero there
by dimension. A cofiber calculation will force a nonzero answer for
\emph{every} choice of the nullhomotopies.

\subsection{What survives restriction}

Consider a finite relation of stable mod-two operations
\[
 \sum_\ell \Sq^{b_\ell}\Sq^{c_\ell}=0,\qquad
 b_\ell,c_\ell>0,\qquad b_\ell+c_\ell=L.
\]
Write $\theta$ for the tuple of inner squares and $\varphi$ for the
sum of the outer squares on a tuple. Think of classes and operations
as maps to and between representing spectra. Since $\varphi\theta$
represents zero, we can fix a nullhomotopy of it once and for all.
Now take a class $a$ for which $\theta a=0$. We can choose a
nullhomotopy of $\theta a$ too. Applying $\varphi$ to this choice
gives a second way to contract $\varphi\theta a$. Following one
contraction and reversing the other gives a loop. This is why
the secondary operation raises degree by $L-1$.

\begin{definition}\label{def:even-systems}
Fix an integer $n$ and a nullhomotopy for a finite stable relation
$\sum_\ell\Sq^{b_\ell}\Sq^{c_\ell}=0$ with $b_\ell,c_\ell>0$ and
$b_\ell+c_\ell=L$. Put
$\mathcal H(k)=\Sigma^k H\Ftwo$, the spectrum representing mod-two
cohomology in degree $k$. Use the maps of spectra
\[
 K_0=\mathcal H(n)\xrightarrow{\ \theta\ }
 K_1=\prod_\ell\mathcal H(n+c_\ell)
 \xrightarrow{\ \varphi\ } K_2=\mathcal H(n+L).
\]
Write $E_\theta$ for the homotopy fibre of $\theta$ and
$\iota\colon\Omega K_1\to E_\theta$ for the fibre inclusion over the
base point of $K_0$. Comparing contractions as above gives a map
$\widehat\varphi\colon E_\theta\to\Omega K_2$.
For a CW spectrum $Z$ and $a\in\widetilde H^n(Z)$ with $\theta a=0$,
a \emph{defining system} is a lift of $a$ to $[Z,E_\theta]$.
We write $\Phi(a)$ for the set of \emph{secondary values} obtained
by composing these lifts with $\widehat\varphi$. We use reduced
cohomology on spectra and identify a pointed space with its suspension
spectrum in this notation.
\end{definition}

Two choices of contraction of $\theta a$ differ by a loop into $K_1$.
Thus the values differ by outer squares. If we restrict the values
from a space to a subspace, only the loops that extend are available.
This is the \emph{restricted indeterminacy}.

For a homotopy cofiber sequence of pointed CW complexes, this is
the quotient in Theorem~\ref{thm:secondary-cofiber}
(\cite[\S2, Proposition~2.1, p.~5]{grant2026}). In positive input
degree our representing spaces are products of Eilenberg--Mac Lane
spaces. By adjunction a lift from a suspension spectrum gives the
same paths in the diagram of spaces. There $K_1$ and $K_2$ are
represented by H-spaces, the outer map is an H-map by additivity,
and the last space is simply connected since $n+L\ge2$. We give
the stable version, including the assertion about the defining
system itself.

\begin{lemma}\label{lem:even-stable-cofiber}
Use Definition~\ref{def:even-systems} for a finite stable relation of
total degree $L$, input degree $n$ and a fixed nullhomotopy. Put
$d_\ell=n+c_\ell-1$.
\begin{enumerate}[label=(\roman*)]
\item For a CW spectrum $Z$ and $a\in\widetilde H^n(Z)$ killed by
all $\Sq^{c_\ell}$, the set $\Phi(a)$ is a coset in
$\widetilde H^{n+L-1}(Z)$ of
$\sum_\ell\Sq^{b_\ell}\widetilde H^{d_\ell}(Z)$.
Pullback, addition and suspension of defining systems give the
corresponding pullback, sum and suspension of their values, using
the suspended relation and nullhomotopy for suspension.
\item Let $A\xrightarrow{i}B\xrightarrow{\kappa}C
\xrightarrow{\tau}\Sigma A$ be a homotopy cofiber sequence of CW
spectra. Suppose $w\in\widetilde H^n(C)$ and
$\kappa^*\Sq^{c_\ell}w=0$ for every $\ell$. For any
$v_\ell\in\widetilde H^{d_\ell}(A)$ with
$\tau^*\Sigma v_\ell=\Sq^{c_\ell}w$, there is a defining system
for $\kappa^*w$ restricting to $\iota_*(v_\ell)_\ell$ on $A$.
Moreover, as a set of classes on $A$,
\[
 i^*\Phi(\kappa^*w)=
 \sum_\ell\Sq^{b_\ell}v_\ell+
 \sum_\ell\Sq^{b_\ell}i^*\widetilde H^{d_\ell}(B).
\]
\end{enumerate}
\end{lemma}

Thus we can calculate a secondary value by finding preimages under
the connecting map and applying primary squares to them. We always
have $i^*\kappa^*w=0$. Yet the restricted coset can miss zero, since
we may change the $v_\ell$ only by restrictions from $B$.

\begin{proof}
We first determine the effect of changing a lift. We then construct
one lift with the prescribed restriction.

\smallskip\noindent\emph{The full ambiguity.}
On $\Omega K_1$ the input to $K_0$ is constant, so the comparison of
paths gives $\widehat\varphi\iota\simeq\Omega\varphi$. In the exact
sequence
\[
 [Z,\Omega K_1]\xrightarrow{\iota_*}[Z,E_\theta]\longrightarrow
 [Z,K_0]\xrightarrow{\theta_*}[Z,K_1]
\]
the lifts exist and differ by the entire image of $\iota_*$. Applying
$\widehat\varphi_*$ gives (i), since looping the outer map represents
the same squares one degree lower. Composition of maps of spectra
is additive on homotopy classes and commutes with precomposition.
Suspension is an equivalence on spectra, so it carries the homotopy
fibre to the fibre of the suspended map. It carries the comparison
of the two nullhomotopies to the suspended comparison under
$\Sigma\Omega K_2\simeq\Omega\Sigma K_2$. This proves the claimed
compatibilities, also after desuspension.

\smallskip\noindent\emph{A prescribed restriction.}
Exactness gives the $v_\ell$. Their defining equality gives a homotopy
making the square
\[
 \begin{array}{ccc}
 C&\xrightarrow{\ \tau\ }&\Sigma A\\
 {\scriptstyle w}\downarrow &&\downarrow{\scriptstyle(\Sigma v_\ell)_\ell}\\
 K_0&\xrightarrow{\ \theta\ }&K_1
 \end{array}
\]
commute. The fibre of the top row is $B$ with map $\kappa$ to $C$.
Indeed, rotating the cofiber sequence gives cofiber $\Sigma B$ for
$\tau$, and in spectra the fibre is its desuspension. The preceding
map $\Omega\Sigma A\to B$ is $i$ up to sign. To map fibres, apply
$w$ to the input and concatenate the chosen homotopy with the image
of the path to the base point under $(\Sigma v_\ell)_\ell$. On loops
this gives the loop of the right vertical map. Hence the resulting
lift on $B$ restricts to $\iota_*(v_\ell)_\ell$, with signs immaterial
over $\Ftwo$. Its value restricts to the first sum in (ii). Restricting
all changes from (i) gives exactly the second sum.
\end{proof}

For Thom spectra we will keep two degrees in view. Suppose a real line
$\ell_0$ on a CW complex $Z$ comes with a choice of complement
$p\ell_0\oplus\mu\cong t\eps$ with $t>p$. We use the notation
\[
 Z^{-p\ell_0}=\Sigma^{-t}\Th(\mu),\qquad
 \widetilde H^k(Z^{-p\ell_0})=H^{k+p}(Z)U_- .
\]
Here $U_-$ is the Thom class in degree $-p$. We use the same
complement on pullbacks. Theorem~\ref{thm:thom} applies to the
positive-rank bundle $\mu$ with its mod-two orientation. The Whitney
product formula and suspension give
\[
 \Sq(bU_-)=(1+w_1(\ell_0))^{-p}\Sq(b)\,U_- .
\]
Thus the squares in Thom degree act by twisted squares in ordinary
degree. On spaces over $Y$ we put $z=w_1(\lambda)$ and take
$\ell_0=\lambda$. Since $(1+z)^s=1+z^s=1$ there, we have
\begin{equation}\label{eq:even-twist}
 T_p=(1+z)^{-p}\Sq=(1+z)\Sq,\qquad T_p(z^p b)=z^p\Sq b .
\end{equation}
The second identity uses $\Sq(z^p)=z^p(1+z)^p$. We write $T_p^i$
for the component raising ordinary degree by $i$.

\subsection{Two coefficients}

We will collapse $F=S((s+p)\lambda)$ in $X=S(s\lambda\oplus(s+p)\lambda)$.
Off $F$ we can normalize the first $s$ coordinates to get a point of
$P=S(s\lambda)$. The remaining coordinates range over an open disk.
Thus the collapse contributes a Thom class for $(s+p)\lambda$ over
$P$. This explains the shift by $-p\lambda$. It leaves the Thom class
of $s\lambda$, whose positive squares vanish since $(1+z)^s=1$.

Multiplying this Thom class by $x_{s-1}$ will give the input of
degree $2s-1$ for Lemma~\ref{lem:even-stable-cofiber}. We will read
the restricted value on $P$ by including it as an equator of $F$. The
relation has degree $2s$, so the answer has Thom degree $4s-2$ and
ordinary degree $4s+p-2$. Only classes from $Y$ will be available to
change the answer on $P$. Proposition~\ref{prop:residue} shows why
these changes cannot cancel it. Lemma~\ref{lem:even-uniqueness} then
shows why changing the input by a class from $Y$ cannot help either.
One can read the geometric argument in the proof of
Theorem~\ref{thm:even} first, using these two conclusions.

For $G=\SO(D)=V_{D,D-1}$ we have $1\le D-1<D$, so
Theorem~\ref{thm:frames}
(\cite[Chapter~2, Theorems~2.3--2.4, and Chapter~6, Corollaries~6.5--6.6]{bruner2013})
gives the basis of products of distinct $a_j$ and $a_j^2=a_{2j}$.
By Theorem~\ref{thm:lifts}(i) we can use the same basis in the $x_j$
over $R=\Ftwo[z]/(z^s)$, with $x_j^2=x_{2j}$.

\smallskip\noindent\emph{The case $s=4$.}
Here the relation is
\[
 \Sq^4\Sq^4+\Sq^6\Sq^2+\Sq^7\Sq^1=0 .
\]
We use the lifts of Theorem~\ref{thm:lifts} with $D=4m\ge12$.
We have $\Sq^4 x_3=0$, $\Sq^2x_3=x_5$ and $\Sq^1x_3=x_4$.
The expression we will obtain in ordinary degree $17$ is
\[
 z^3\bigl(\Sq^6(x_3x_5)+\Sq^7(x_3x_4)\bigr)
   =z^3\bigl(x_4x_{10}+x_5x_9+x_6x_8\bigr).
\]
For example, $x_5x_9$ comes from
$(\Sq^2x_3)(\Sq^4x_5)$. We might try to read just its coefficient
at $z^3$. But $z x_5x_7$ comes from $Y$ by Theorem~\ref{thm:lifts}(iii),
and an allowed change is
\[
 T_3^4(z x_5x_7)=z\Sq^4(x_5x_7)+z^3\Sq^2(x_5x_7).
\]
This changes the coefficient of $z^3x_5x_9$. It also changes that of
$z x_5x_{11}$, since $\Sq^4x_7=x_{11}$. We will see that the
\emph{sum} of these two coefficients survives all the changes.

\begin{lemma}\label{lem:even-squares}
For every dyadic integer $a\ge1$ the following identities hold in the
mod-two Steenrod algebra.
\[
 \sum_{\substack{1\le j\le a\\ j\ \mathrm{dyadic}}}
      \Sq^{2a-j}\Sq^j=0,\qquad
 \Sq^{a-1}\Sq^a=\Sq^{2a-1}.
\]
\end{lemma}

We will use the first relation at $a=s$ for the secondary operation
and at smaller powers of two to establish uniqueness of its input.

\begin{proof}
We read binomial coefficients modulo two. The factorization of
$(1+T)^k$ as the product of $1+T^{2^i}$ over the one-bits $2^i$ of
$k$ shows that $\binom{k}{j}$ is odd precisely when every one-bit of
$j$ occurs in $k$. This is Lucas's theorem modulo two
\cite[\S XXI, pp.~229--230]{lucas1878}. For $0<d'<2a$ the Adem
relation \cite{adem1952}, in the notation of
\cite[\S4.L, p.~496]{hatcher2002}, gives
\[
 \Sq^{d'}\Sq^a
   =\sum_{j=0}^{\lfloor d'/2\rfloor}
     \binom{a-j-1}{d'-2j}\Sq^{d'+a-j}\Sq^j .
\]
For $d'=a$ the term with $j=0$ vanishes. At $j>0$ the coefficient
is $\binom{a-j-1}{j-1}$. In the binary places below $a$, the digits of
$a-j-1$ complement those of $j$. Thus $j$ and $j-1$ must have
disjoint one-bits, which holds exactly for dyadic $j$. Moving the
left side into the sum gives the first identity. For $d'=a-1>0$
the coefficient is $\binom{a-j-1}{j}$, which leaves only $j=0$.
At $a=1$ the second identity is $\Sq^0\Sq^1=\Sq^1$.
\end{proof}

We can also write the basis of $H^*(P)$ over $R$ as monomials in
the odd-indexed generators $x_o$. The first zero power is $2^e$ with
$e$ least such that $2^e o\ge D$. Indeed, writing an exponent in
binary replaces its bit $2^i$ by the factor $x_{2^i o}$. We will use
both descriptions.

For the squares we must keep the correction in
Theorem~\ref{thm:lifts}(ii). We have
\begin{equation}\label{eq:even-errors}
 \Sq^i x_k=\binom{k}{i}x_{k+i}+\epsilon_{ik}z^{k+i},
 \qquad \epsilon_{ik}=0\quad\text{if }i=0\text{ or }k+i\ge s .
\end{equation}
In particular a low-index factor can disappear from a product under
a square, leaving just a power of $z$ in its place.

\begin{proposition}\label{prop:residue}
Let $s=2u\ge4$ be dyadic, $m\ge3$ odd, and use $P,q,x_j,z$ of
Theorem~\ref{thm:lifts} for $D=sm$. Write $p=s-1$, $x=x_{s-1}$,
$B_0=q^*H^*(\PSO(D))$, $I_s=\{1,2,4,\ldots,s\}$ and
$T_p^i(y)=[(1+z)^{-p}\Sq(y)]_{\deg y+i}$ for homogeneous $y$.
Then
\[
 z^p\sum_{j\in I_s}\Sq^{2s-j}(x\Sq^j x)
 \notin \sum_{j\in I_s}T_p^{2s-j}(B_0^{\,4s+p-2-(2s-j)}).
\]
\end{proposition}

The left side is the value we will get from the cofiber. The right
side allows a separate choice of a class from the base for each
outer square, including $\Sq^s$ even though $\Sq^s x=0$.

\begin{proof}
We first find the squares in $G$ that can reach the two monomials
of interest. We then group the terms in $P$ according to which
factors contribute the correction in \eqref{eq:even-errors}.

\smallskip\noindent\emph{The two coefficients.}
Put $r=u-1$, so $p=u+r$, and set
\[
 A=x_{3u-1},\qquad B=x_{5u-1},\qquad C=x_{4u-1},\qquad E=x_{6u-1}.
\]
These are distinct odd-indexed generators, since $u$ is even and
$D\ge6u$. Write $[M]w$ for the coefficient of a monomial $M$ in the
odd generators and $z$. Both monomials in
\[
       \mathcal L(w)=[z^p AB]w+[z^r AE]w
\]
have degree $4s+p-2$. By Theorem~\ref{thm:lifts}(iii), the derivation
$q^*q_!$ differentiates with respect to $x$. Thus $B_0$ has basis
the monomials of even exponent in $x$. Differentiating the remaining
monomials gives distinct basis elements.

\smallskip\noindent\emph{Which squares can contribute.}
Write $\Sq_G$ for the squares in $G$, using $x_k$ in place of $a_k$
in the algebra identification. Here are all single factors which
give the indicated output under $\Sq_G^i$. A dash means none.
\[
 \begin{array}{c|ccc}
 \text{output}& i=0&i=u&i=2u\\ \hline
 A&A&x&-\\
 B&B&C&A\\
 E&E&-&C
 \end{array}
\]
Indeed, to reach $x_{tu-1}$ we need $2i\le tu-1$ and
$\binom{tu-1-i}{i}$ odd. If $u\nmid i$, the least one-bit of $i$
lies below $u$. Subtracting $i$ from $tu-1$ clears that bit, so the
coefficient vanishes. At $i=\nu u$ it has the parity of
$\binom{t-\nu-1}{\nu}$. For $t=3,5,6$ this gives the table.

A nonzero image of one odd generator in $G$ is a positive power of a
single odd generator. Thus a Cartan term reaching $AB$ or $AE$ must
start with exactly two factors, counted with multiplicities. Neither
output can come from a square, since $\Sq_G(M^2)=(\Sq_G M)^2$.
This removes the possible source $A^2$ of $AB$. For a monomial $M$
of even exponent in $x$ we can also exclude all pairs containing
just one $x$. The table now gives, for $v>0$,
\begin{equation}\label{eq:even-pairs}
 [AB]\Sq_G^v M=
 \begin{cases}[AC]M&v=u,\\0&v\ne u,\end{cases}
 \qquad
 [AE]\Sq_G^v M=
 \begin{cases}[AC]M&v=2u,\\0&v\ne2u.\end{cases}
\end{equation}

\smallskip\noindent\emph{The proposed value has coefficient sum one.}
Put
\[
                 \Delta=\sum_{j\in I_s}\Sq^{2s-j}(x\Sq^j x).
\]
Every positive square of $x$ has target degree at least $s$,
and this also holds for the squares of each nonzero $\Sq^j x$.
Thus $\Delta$ contains no $z$. The term $j=s$ vanishes by instability.
For $j<u$ the outer degree exceeds $3u$, the largest possible sum
of degrees into $A$ and $B$ in the table, even allowing $x$.
For $j=u$ the inner square gives $A$. Exactly one term of
$\Sq^{3u}(xA)$ gives $AB$, namely $(\Sq^u x)(\Sq^{2u}A)$.
Hence $\mathcal L(z^p\Delta)=1$.

\smallskip\noindent\emph{All corrections reduce to a common source.}
Let $b=2s-j$ for $j\in I_s$. We test $T_p^b$ on a basis monomial
$z^i M$ of $B_0$, with $M$ a product of odd generators. By
\eqref{eq:even-twist},
\[
             T_p(z^i M)=z^i(1+z)^{i+1}\Sq M .
\]
Distinguish repeated occurrences in $M$. Fix the factors using the
correction in \eqref{eq:even-errors}, the square degree on each, and
the degree $a$ taken from $(1+z)^{i+1}$. Let $J$ be the sum of the
original degrees of these factors and $k$ the sum of their square
degrees. The remaining product $M'$ still has even exponent in $x$,
since $x$ admits no correction. Summing over all allocations to $M'$
gives, up to the fixed scalar, $z^e\Sq_G^v M'$ with
\[
             e=i+a+J+k,\qquad v=b-a-k=b-e+i+J .
\]
Taking this whole square retains the cancellations for repeated
factors in \eqref{eq:even-pairs}.

For $b\ge3u$ we have $v>u$ at $e=p$ and $v>2u$ at $e=r$, so both
coefficients vanish. The remaining outer degree is $b=2u$. At
$e=p$ we have $v>0$, so the first coefficient requires $v=u$,
$M'=AC$ and $i+J=r$. At $e=r$ the second requires $v=2u$ and
$M'=AC$. Then $a=k=0$. Every correction has positive square degree,
so there are none and $i=r$.

\smallskip\noindent\emph{The changes cancel.}
We have only to test sources $hAC$ with $|h|=r$. The second
coefficient of $T_p^{2u}(hAC)$ is $[z^r]h$. For the first, $A,C$
cannot give corrections, and the only contribution from them is
$A\Sq^u C=AB$. Hence
\[
 [z^p AB]T_p^{2u}(hAC)=[z^p]T_p^u h
       =[z^p](z h^2)=[z^r]h .
\]
Indeed $\Sq^u h=0$ and $\Sq^{u-1}h=h^2$. In the actual algebra
$p-1=2r<s$, and a monomial containing an odd generator squares
either to zero or to a monomial still containing that generator.
The two changes add to zero. Thus $\mathcal L$ kills every summand
on the right of the proposition and takes value one on the left.
\end{proof}

\subsection{Uniqueness of the input}

Two classes with the same value on a sphere fibre can differ by a
class from the base. We need to rule out every such difference that
has vanishing positive squares after the Thom shift.

\begin{lemma}\label{lem:even-uniqueness}
Let $s=2u\ge4$ be dyadic and $m\ge3$ odd. Use $P,p,I_s,T_p$ of
Proposition~\ref{prop:residue} for $D=sm$. If $b\in H^{3s-2}(P)$
satisfies $T_p^a b=0$ for every $a\in I_s$, then $b=0$.
\end{lemma}

This tests the whole cohomology group on $P$. In particular it tests
the pullback of every class of degree $3s-2$ on $Y$.

\begin{proof}
We separate products by the number of distinct factors in the basis
of Theorem~\ref{thm:frames}. At the largest number present the
corrections disappear. We will prove injectivity of one square there,
use it to recover the coefficient of $z^{s-1}$, then descend through
the other coefficients.

\smallskip\noindent\emph{Keeping the terms of greatest length.}
Give a product of distinct $a_j$ length equal to the number of
factors. Let $F_\ell$ be the span in $H^*(G)$ of basis products of
length at most $\ell$, with $F_{-1}=0$, and let
$N_\ell=F_\ell/F_{\ell-1}$. Every square preserves $F_\ell$.
In the Cartan formula each factor gives at most one factor. Replacing
two equal factors by $a_j^2=a_{2j}$ reduces the number, and truncation
can only kill a term. Thus the induced squares on $N_\ell$ still
satisfy the Steenrod relations.

Use the same filtration on $H^*(P)$ with the $x_j$ in place of the
$a_j$ and with $z$ of length zero. Each correction in
\eqref{eq:even-errors} removes a factor, so it strictly lowers length.
The quotient at length $\ell$ is therefore $R\otimes N_\ell$ with
the Cartan action of the squares. Multiplication by $1+z$ preserves
the filtration as well.

\smallskip\noindent\emph{Injectivity in degree $2s-1$.}
We claim that
\[
       \Sq^s\colon N_\ell^{2s-1}\longrightarrow N_\ell^{3s-1}
       \quad\text{is injective}.
\]
By Lemma~\ref{lem:even-squares}, its kernel lies in the kernel of
$\Sq^{2s-1}$. Compute this last map before passing to the quotient.
Squaring a basis product doubles each index. The doubled indices
remain distinct, so the nonzero outputs retain their length and are
pairwise distinct. For $m\ge5$ none vanish, since $4s-2<D$.

For $m=3$, precisely the products containing an index $J\ge3s/2$
square to zero. In degree $2s-1$ each has a unique such index, so it
is $a_J c$ with $|c|=2s-1-J<s/2$. Write $J=s+k$. In the Cartan
formula for $\Sq^s(a_J c)$, a positive square of degree $d'$ on $c$
requires $1\le d'\le s-1-k$. Then $k<s-d'<s$, so the binary digits
of $s-d'$ cannot all occur in $s+k$. Thus
$\binom{J}{s-d'}=0$ in $\Ftwo$, whereas $\binom{J}{s}=1$. We obtain
\[
                   \Sq^s(a_J c)=a_{J+s}c .
\]
Here $J+s<3s$, and $J+s$ exceeds every index in $c$. These images
retain their length and we recover $J$ from their largest index.
They are independent in $N_\ell$. This proves the claim also for
$m=3$.

\smallskip\noindent\emph{The top coefficient vanishes.}
Suppose $b\ne0$ and take the greatest length $\ell$ occurring in
it. Its image in $R\otimes N_\ell$ is a nonzero class
\[
        \bar b=\sum_{j=0}^{p} z^j c_j,\qquad
        c_j\in N_\ell^{3s-2-j},\qquad p=s-1 .
\]
All the indicated $T_p^a$ kill $\bar b$. In this quotient
\[
      T_p(z^j c_j)=z^j(1+z)^{j+1}\Sq c_j .
\]
For example, when $s=4$, reading the coefficient of $z^3$ in
$T_3^1,T_3^2,T_3^4$ gives successively
\[
 \begin{aligned}
 0&=\Sq^1 c_3+c_2,\\
 0&=\Sq^2 c_3+\Sq^1 c_2+c_1,\\
 0&=\Sq^4 c_3+\Sq^3 c_2+\Sq^2 c_1 .
 \end{aligned}
\]
The first two give $c_2=\Sq^1 c_3$ and $c_1=\Sq^2 c_3$ since
$\Sq^1\Sq^1=0$. In the third the last two terms now cancel by
Lemma~\ref{lem:even-squares}, leaving $\Sq^4 c_3=0$.

In general the coefficient from $z^{p-r}c_{p-r}$ at $z^p$ involves
$\binom{s-r}{r}$. For $1\le r<s$, the digits of $s-r$ below $s$
complement those of $r-1$. Hence the coefficient is odd exactly
for dyadic $r\le u$. For $a\in I_s$ we get
\[
  0=[z^p]T_p^a\bar b
    =\Sq^a c_p+
     \sum_{\substack{r\in I_s\\r\le\min(a,u)}}
            \Sq^{a-r}c_{p-r}.
\]
At $a=1$ this gives $c_{p-1}=\Sq^1 c_p$. Inductively for dyadic
$2\le a\le u$, substitute $c_{p-r}=\Sq^r c_p$ for $r<a$.
Their sum vanishes by Lemma~\ref{lem:even-squares} at $a/2$.
The remaining term in the sum gives $c_{p-a}=\Sq^a c_p$.
At $a=s$ the same relation at $s/2$ cancels the entire sum.
Thus $\Sq^s c_p=0$. Since $|c_p|=2s-1$, injectivity gives $c_p=0$.

\smallskip\noindent\emph{The remaining coefficients vanish.}
Suppose $j<p$ and $c_i=0$ for $i>j$. Let $r$ be the largest power
of two dividing $j+1$. Then $r\le u$ and $j+r\le p$ since $j+1$
and $s$ are multiples of $r$ with $j+1<s$. Under $T_p^r$ terms
below $z^j$ cannot reach $z^{j+r}$. Hence
\[
        0=[z^{j+r}]T_p^r\bar b=\binom{j+1}{r}c_j=c_j .
\]
Descending to $j=0$ contradicts $\bar b\ne0$.
\end{proof}

\subsection{The class forced by a section}

\begin{theorem}\label{thm:even}
Let $s\ge2$ be dyadic and $m\ge3$ odd. Then
$(3s-1)\lambda_{sm}$ on $\PSO(sm)$ has no nowhere-zero continuous
section. In particular $n(sm)\ge sm+3s-1$ and $n(3s)=6s-1$.
\end{theorem}

The sphere of this bundle has dimension $3s-2$ in each fibre. We
will compare two ways of obtaining its top class, one by collapsing
a smaller sphere and one by using a hypothetical section.

\begin{proof}
For $s=2$ the rank is five and $sm\ge6$ is even, so the nonsection
assertion follows from Theorem~\ref{thm:five}. Take $s\ge4$ and
use the notation of Proposition~\ref{prop:residue}. We will normalize
the cofiber calculation so that it gives exactly that proposition.
Then we will identify the class coming from a section by
Lemma~\ref{lem:even-uniqueness} and show that its restricted secondary
value must vanish.

\smallskip\noindent\emph{A common Thom shift.}
Suppose a nowhere-zero section exists. Normalizing and pulling back
to $G=\SO(D)$ gives a map
\[
       f_0\colon G\longrightarrow S^{3s-2},
       \qquad f_0(-g)=-f_0(g).
\]
The induced map $Y\to\RP^{3s-2}$ pulls the tautological line
$\gamma$ back to $\lambda$, since $[g,a]\mapsto a f_0(g)$ gives
the line isomorphism. Choose the complement $p\gamma^\perp$ to
$p\gamma$ in $p(3s-1)\eps$ and pull it back to $Y$. We use these
complements for all the Thom shifts. All the bases below are compact
smooth manifolds, so we can use CW models. All the bundles have
their canonical mod-two orientation.

Put $V=s\lambda$, $W=(s+p)\lambda$ and use the projections to $Y$
\[
 q\colon P=S(V)\to Y,\qquad q_F\colon F=S(W)\to Y,\qquad
 \pi\colon X=S(V\oplus W)\to Y .
\]
Write $i\colon F\to X$ for the second summand inclusion and
$h\colon P\to F$ for the equator given by $W=V\oplus p\lambda$.
Theorem~\ref{thm:gysin} (\cite[\S4.D, The Gysin Sequence]{hatcher2002})
applies to these sphere bundles of positive rank over $Y$. Their Euler
classes are powers of $z$ of exponent at least $s$, hence zero by
Theorem~\ref{thm:lifts}. Thus the pullbacks are injective and the
sphere integrations are surjective.

\smallskip\noindent\emph{The connecting map and the exact image.}
The cofiber sequence we need is
\begin{equation}\label{eq:even-cofiber}
 F^{-p\lambda}\xrightarrow{i} X^{-p\lambda}
   \xrightarrow{\kappa} \Th(q^*V)
   \xrightarrow{\tau} \Sigma F^{-p\lambda}.
\end{equation}
Indeed, attach $D(q^*W)$ to $F$ along the projection
$P\times_Y F\to F$. The map from the disk bundle to $X$ is
\[
       (v,v_F)\longmapsto \bigl(\sqrt{1-\|v_F\|^2}\,v,v_F\bigr),
        \qquad \|v\|=1 .
\]
On the boundary this forgets $v$ and off the boundary it is one-to-one
onto $X\setminus i(F)$. This identifies the pushout with $X$ by
compactness. To form the Thom spaces, take the product over $Y$
with the disk bundle of the chosen complement $\mu$ and collapse
its sphere bundle. We now attach the product disks for $q^*W$
and $q^*\mu$ along the union of their two boundary faces.
This is a disk bundle and its boundary for the maximum norm, so the
attachment gives a cofibration with quotient $\Th(q^*(W\oplus\mu))$.
Since $W\oplus\mu\cong V\oplus t\eps$
for $t=p(3s-1)$, desuspending by $t$ gives \eqref{eq:even-cofiber}.

Let $U$ be the degree-$s$ Thom class of $q^*V$. For $b\in H^*(F)$
we have
\begin{equation}\label{eq:even-boundary}
          \tau^*\Sigma(bU_-)=(q^*q_{F!} b)U .
\end{equation}
To see this, pull $b$ to the attaching sphere $P\times_Y F$.
The boundary of the disk pair over $P$ is integration over that
sphere bundle followed by the Thom isomorphism. By naturality of
Theorem~\ref{thm:gysin} for the pullback along $q$, the integral is
$q^*q_{F!}b$. The extra Thom factor of $\mu$ extends over the disk
bundle and commutes with the boundary. Indeed, multiplying a cochain
extension by a cocycle for that factor multiplies its coboundary by
the same cocycle. The two Thom factors multiply to the Thom class
of the sum, as one sees on each fibre. Desuspending gives the formula.

Since $q^*$ is injective, exactness in \eqref{eq:even-cofiber}
and the Gysin sequence for $q_F$ give, in ordinary degrees,
\begin{equation}\label{eq:even-image}
     \im i^*=\ker q_{F!}=q_F^*H^*(Y),\qquad
     \im(h^*i^*)=B_0 .
\end{equation}
In particular no class with nonzero sphere integral on $F$ occurs
as a change of source in the restricted calculation.

\smallskip\noindent\emph{Normalizing the equator.}
Choose $y\in H^{s+p-1}(F)$ with $q_{F!}y=1$. We can arrange that
\begin{equation}\label{eq:even-equator}
                         h^*y=z^p x .
\end{equation}
In fact the inclusion of disk pairs for $V\subset W$ pulls the
Thom class of $W$ back to that of $V$ times $z^p$. This follows
by restricting the factor for $p\lambda$ along its zero section,
using Theorem~\ref{thm:thom}. Naturality of the boundary therefore
gives $q_!h^*y=z^p q_{F!}y=z^p$. Also $q_!x=1$ by
Theorem~\ref{thm:lifts}(iii) and injectivity of $q^*$.
Sphere integration commutes with multiplication by a class pulled
back from the base, by the same cochain extension argument for the
disk pair. Thus $q_!(h^*y+z^p x)=0$. Write the difference as $q^*\delta$
and add $q_F^*\delta$ to $y$. This preserves the integral and gives
\eqref{eq:even-equator}.

\smallskip\noindent\emph{A class with vanishing squares.}
Put
\[
       \alpha=\kappa^*(xU)\in\widetilde H^{2s-1}(X^{-p\lambda}) .
\]
Its ordinary degree is $2s+p-1=3s-2$. On a single fibre, $x$
restricts to the generator on $S^{s-1}$ since $q_!x=1$. The collapse
induces an isomorphism in top degree there, since the collapsed
$S^{s+p-1}$ has zero cohomology in degrees $3s-3$ and $3s-2$.
Hence $\alpha$ corresponds to the top generator on each sphere
fibre of $\pi$. Also $i^*\alpha=0$.

By Theorem~\ref{thm:thom} for $q^*V$ we have
$\Sq U=(1+z)^s U=U$. For every $j>0$,
$\Sq^j x\in B_0$ by \eqref{eq:even-errors} and
Theorem~\ref{thm:lifts}(iii). Choose $\omega_j\in H^{s-1+j}(Y)$ with
$q^*\omega_j=\Sq^j x$. Then
\[
 \xi_j=(y\,q_F^*\omega_j)U_-\in
       \widetilde H^{2s+j-2}(F^{-p\lambda}),\qquad
 \tau^*\Sigma \xi_j=(\Sq^j x)U=\Sq^j(xU)
\]
by \eqref{eq:even-boundary} and $q_{F!}y=1$. Since
$\kappa^*\tau^*=0$, all positive squares of $\alpha$ vanish.
We have also found the preimages needed to compute a secondary value.

\smallskip\noindent\emph{The restricted value misses zero.}
Take the relation of Lemma~\ref{lem:even-squares} with $a=s$ and
fix a nullhomotopy. Its inner degrees are $j\in I_s$, its outer
degrees $2s-j$. Apply Lemma~\ref{lem:even-stable-cofiber}(ii) to
\eqref{eq:even-cofiber} with $w=xU$ and the preimages $\xi_j$.
The values on $X^{-p\lambda}$ have Thom degree $4s-2$. On pulling
back by $i$ and then $h$, the sources $\xi_j$ become
$(z^p x\Sq^j x)U_-$ by \eqref{eq:even-equator}. By
\eqref{eq:even-image} the possible changes in each source are
exactly the classes from $B_0$ times $U_-$. Thus, suppressing $U_-$
and writing the result in ordinary degree $4s+p-2$, we obtain
\[
 h^*i^*\Phi(\alpha)=
 z^p\sum_{j\in I_s}\Sq^{2s-j}(x\Sq^j x)
 +\sum_{j\in I_s}T_p^{2s-j}
          (B_0^{\,4s+p-2-(2s-j)}).
\]
Here \eqref{eq:even-twist} removes the twist from the first sum.
Proposition~\ref{prop:residue} says that this coset misses zero.

\smallskip\noindent\emph{The section gives the same input.}
Consider the space
\[
       M=(S^{3s-2}\times S^{3s-2})/\{\pm1\}
\]
with simultaneous negation. Via the second coordinate this is
$S((2s+p)\gamma)$ over $\RP^{3s-2}$. The diagonal section splits
$(2s+p)\gamma=\eps\oplus\eta$. Stereographic projection from that
section identifies its complement in $M$ with the total space of
$\eta$. Thus collapsing the section gives $\Th(\eta)$. More
explicitly, use the inverse projection on the interior of $D(\eta)$
after sending a vector $w'$ to $w'/(1-\|w'\|)$. Sending the boundary
to the section extends this to a map of pairs over the base which
induces a homeomorphism of the quotients. The relative cohomology
identification therefore respects multiplication by base classes.
Let $\beta_0\in H^{3s-2}(M)$ be the image of the Thom class. It is
the top generator on each fibre, and $\Sq\beta_0=w(\eta)\beta_0$ by
Theorem~\ref{thm:thom} for this rank-$(3s-2)$ bundle.

Put $t_0=w_1(\gamma)$ and
$\beta=\beta_0U_-\in\widetilde H^{2s-1}(M^{-p\gamma})$. We get
\[
       \Sq\beta=w(\eta)(1+t_0)^{-p}\beta
               =(1+t_0)^{2s}\beta=(1+t_0^{2s})\beta .
\]
In particular $\Phi(\beta)$ is defined, since every inner degree
is at most $s$. The map
\[
        \psi\colon X\longrightarrow M,\qquad
                       [v',g]\longmapsto [v',f_0(g)]
\]
uses $X=(S^{3s-2}\times G)/\{\pm1\}$ and is well defined by oddness.
It is an isomorphism on each sphere fibre and identifies the lines and
the chosen complements under pullback. Thus $\psi^*\beta$ has the same fibre
value as $\alpha$, and its positive squares vanish since
$\psi^*t_0=z$ and $z^s=0$.

The ordinary difference has zero integral on every fibre. The Gysin
sequence for $\pi$ therefore gives
\[
        \psi^*\beta+\alpha=(\pi^*b_1)U_-,\qquad
                              b_1\in H^{3s-2}(Y).
\]
Pulling back by $i$ and $h$ shows that $q^*b_1$ is killed by every
positive $T_p^j$. Lemma~\ref{lem:even-uniqueness} gives $q^*b_1=0$,
so $b_1=0$ by injectivity. We have proved $\psi^*\beta=\alpha$.

\smallskip\noindent\emph{The dimension at the inclusion $i$.}
The composite $\psi i$ already factors through
\[
       M_F=(S^{s+p-1}\times S^{3s-2})/\{\pm1\}\ \subset M ,
\]
since $i$ uses only the $W$ coordinates. This free quotient has
dimension
\[
          (s+p-1)+(3s-2)=5s-4 .
\]
The ordinary target degree of $\Phi(\beta)$ is $4s+p-2=5s-3$,
one higher. Thus
$\widetilde H^{4s-2}(M_F^{-p\gamma})=H^{5s-3}(M_F)U_-=0$.
Choose any defining system for $\beta$. Its value pulls back to
zero on $F^{-p\lambda}$ through $M_F^{-p\gamma}$. By
Lemma~\ref{lem:even-stable-cofiber}(i) the pullback of that system
to $X^{-p\lambda}$ gives a value for $\alpha$. It restricts to zero
on $F$ and hence on $P$, contradicting the coset calculation.
This proves nonsection for $s\ge4$.

\smallskip\noindent\emph{A fit.}
In both cases $D=sm$ is even. Apply Proposition~\ref{prop:residual}
with $3s-1$ relations. Their errors must vanish at a single rotation,
so one linear functional fits all $sm+3s-1$ labels. When $m=3$ this
gives $6s-1$ labels, and Proposition~\ref{prop:elementary} bounds
$n(3s)$ above by $2(3s)-1$. Thus $n(3s)=6s-1$.
\end{proof}

For example, taking $m=5$ with $s=2$ and $s=4$ gives
$n(10)\ge15$ and $n(20)\ge31$. In dimension $20$, after fitting a
basis, we can make all eleven remaining errors vanish together.
\section{Four rotations just above a power of two}\label{sec:07-four}

We use the residual $F$ of Proposition~\ref{prop:residual} to find a
fit in dimension $2k+j$ with $k\ge4$ dyadic and $1\le j\le k/2$.
If two residuals sum to zero, they may still be $u$ and $-u$ with
$u\ne0$. With four rotations arranged in a square, we can choose
the pairing of rotations separately for each label. For some labels
the values cancel along the rows and for the others down the columns.
This makes the sum of the four residuals zero throughout the family.

We still need the two row sums to agree, the two column sums to
agree and the two diagonal sums to agree. Adding the three differences
to the total, with the upper left residual always taken positively,
gives four times that entry. We will force the three differences to
vanish together by two independent sign changes. One is central
negation on $\SO(2k)$. For $j\ge2$ the other comes from the following
space of complex structures.

\begin{proposition}\label{prop:complex}
Let $k\ge4$ be dyadic. On the space of orthogonal complex structures
on $\R^k$ inducing a fixed orientation, $J\mapsto-J$ is a free
involution. The first class $t$ of the resulting double cover
satisfies $t^{k-2}\ne0$.
\end{proposition}

In particular, $k-2$ continuous real functions odd under this
involution have a common zero. They give a section of $k-2$ copies
of the sign line, whose top Stiefel--Whitney class is $t^{k-2}$.

\begin{proof}
We identify the classes on the space of complex structures by pulling
them back to the rotation group. We then lift the classes in low degrees
to the quotient by negation and use Steenrod squares to extend the
range. The Gysin sequence turns these lifts into the required power
of $t$.

\smallskip\noindent
\emph{The involution on the chosen component.}
Put $p=k/2$ and denote our space of complex structures by $Z_p$.
Identify the oriented space $\R^k$ with $\mathbb C^p$ and write $J_0$ for
multiplication by $\mathrm i$. Since $J^{\mathsf T}=J^{-1}=-J$, a unit vector
$v$ and $Jv$ are orthogonal and their common perpendicular is
$J$-invariant. We thus get an oriented orthonormal basis of the form
$v_1,Jv_1,\ldots,v_p,Jv_p$. The orbit map
\[
 q_p\colon\SO(k)\longrightarrow Z_p,\qquad
 g\longmapsto gJ_0g^{-1}
\]
is onto, with stabilizer the unitary group $\mathrm U(p)$.
Complex conjugation $\kappa$ on $\mathbb C^p$ reverses $p$ real
coordinates. Since $p$ is even, $\kappa\in\SO(k)$ and
$q_p(g\kappa)=-q_p(g)$. Negation therefore preserves $Z_p$.
It is free since $J^2=-I$ excludes $J=0$.

Write $\pi\colon Z_p\to\overline Z_p$ for the double cover. It is the
sphere bundle of the sign line. Its base is a closed smooth manifold
since the involution is smooth and free on $Z_p=\SO(k)/\mathrm U(p)$.
We use a CW model for the base and the canonical mod-two orientation
of this rank-one bundle. Theorem~\ref{thm:gysin}
\cite[Theorem~12.2 and the mod-two version on p.~144]{milnor1974}
gives the exact sequence
\[
 H^i(\overline Z_p)\xrightarrow{\pi^*}H^i(Z_p)
 \xrightarrow{\pi_!}H^i(\overline Z_p)
       \xrightarrow{\smile t} H^{i+1}(\overline Z_p).
\]
Thus it suffices to prove that $\pi^*$ is onto through degree $k-3$.
Multiplication by $t$ will then be injective in each of the degrees
$0,\ldots,k-3$.

\smallskip\noindent
\emph{The even generators on the orbit.}
The orbit map $q_p$ is the quotient by $\mathrm U(p)$. By
Bruner--Catanzaro--May \cite[Proposition~5.6, p.~49]{bruner2013},
$q_p^*$ is injective and $H^*(Z_p)$ has a basis of squarefree
products of classes $y_{2i}$ with
\[
             q_p^*y_{2i}=a_{2i}\qquad(1\le i<p).
\]
Here their $x_j$ is our primitive class $a_j$ of
Theorem~\ref{thm:frames}. In particular, we can test identities
among the $y_{2i}$ by pulling back to $\SO(k)$.

\smallskip\noindent
\emph{Lifts through degree $p-2$.}
Write $G=\SO(k)$ and let $C_2=\Z/2$ act on $G$ by $g\mapsto g\kappa$
and on $Z_p$ by negation. Right translation by $\kappa$ is homotopic
to the identity since $G$ is connected. Equivariance of $q_p$ and
injectivity of $q_p^*$ show that negation acts trivially on cohomology
as well.

For either space $X$ form the bundle over $BC_2=\RP^\infty$ with
total space $EC_2\times_{C_2}X$, using the contractible free space
$EC_2$. For $X=Z_p$ the map to $\overline Z_p$ forgetting the first
coordinate is a bundle with contractible fibre $EC_2$. It induces a
cohomology isomorphism, and on the fibre over a point of $BC_2$ it is
$\pi$. We can therefore find lifts under $\pi^*$ by finding permanent
cycles in column zero. With $u$ the generator of $H^1(BC_2)$, the map
of Serre spectral sequences induced by $q_p$ starts with the injection
\[
 1\otimes q_p^*\colon
 \Ftwo[u]\otimes H^*(Z_p)\longrightarrow \Ftwo[u]\otimes H^*(G).
\]
Both coefficient systems are constant by the preceding paragraph.

Inversion on $G$ changes right translation by $\kappa$ to left
translation by $\kappa$. It fixes the primitive classes $a_i$ in
mod-two cohomology, as we see by pulling the coproduct back along
$g\mapsto(g,g^{-1})$. Thus for $X=G$ we may use the principal
$G$-bundle induced by $C_2\to G$ sending the generator to $\kappa$.
The associated real $k$-plane bundle has $p$ trivial and $p$ sign
summands. Since $p$ is dyadic, its total Stiefel--Whitney class is
\[
                         (1+u)^p=1+u^p.
\]
By the universal transgressions in Theorem~\ref{thm:frames}
\cite[Chapter~5, proof of Theorem~5.1 and Corollary~5.5]{bruner2013},
$d_s a_i=0$ for $s<i+1$, and $d_{i+1}a_i$ is the image of
$w_{i+1}$ on that page. It vanishes if $i+1<p$. Later differentials
on $a_i$ have negative target fibre degree. Since the $a_i$ and $u$
generate, all differentials for $G$ vanish for $2\le s<p$.
As long as the differentials for $Z_p$ have also vanished, the
comparison on page $s$ is still the injection on page two. Naturality
therefore gives $d_s=0$ for $Z_p$ throughout the same range.
A class in column zero of degree at most $p-2$ has no incoming
differential and no outgoing one of length at least $p$. This proves
the asserted lifting range.

\smallskip\noindent
\emph{Lifts through degree $k-3$.}
For $p=2$ the required range ends in degree one and $H^1(Z_2)=0$.
For $p=4$ a lift of $y_2$ also gives a lift of
$y_4=\Sq^2 y_2$. In general, for $p\ge4$, injectivity of $q_p^*$
and the square formula in Theorem~\ref{thm:frames}
\cite[Corollary~6.5]{bruner2013} give
\[
 \Sq^{2i}y_{p-2}=\binom{p-2}{2i}y_{p-2+2i}=y_{p-2+2i}
                   \qquad(0\le 2i\le p-2).
\]
Indeed over $\Ftwo$ we have
\[
 (1+T)^{p-2}=\frac{1+T^p}{1+T^2}=1+T^2+\cdots+T^{p-2}.
\]
Applying these squares to a lift of $y_{p-2}$ lifts all the remaining
generators through degree $2p-4$. Products of the lifts now give
surjectivity through degree $2p-3=k-3$, since all generators are even.
The successive injections in the Gysin sequence take $1$ to $t^{k-2}\ne0$.
\end{proof}

We next describe the four rotations. We want to build them first in
coordinate subspaces and then adapt them to the given labels.

\begin{definition}\label{def:four-square}
For $D>1$ and $T\in\OO(D)$ write $E(T)=\im(I-T)$ for the
\emph{moving space} of $T$. Let $\mathcal X_D$ consist of triples
$(A,U,V)\in\SO(D)\times\OO(D)\times\OO(D)$ with
\[
 \det U=\det V=(-1)^D,\qquad E(U)\perp E(V),\qquad
 0<\dim E(U)<D,\qquad \dim E(V)<D.
\]
The \emph{square of rotations} of a triple is
\[
 \begin{matrix}
       A & -AU\\
      -AV & AUV .
 \end{matrix}
\]
For $\Gamma=(\Z/2)^2$ with generators $\alpha,\tau$ we use the changes
\[
 (A,U,V)\alpha=(-AU,U^{-1},V),\qquad
 (A,U,V)\tau=(-AV,U,V^{-1}).
\]
\end{definition}

Since $E(T)^\perp=\ker(I-T^{\mathsf T})=\ker(I-T)$, each of $U,V$ fixes
the moving space of the other. Hence $(I-U)(I-V)=(I-V)(I-U)=0$
and $UV=VU$. The determinants of $-U$ and $-V$ are both
$(-1)^D(-1)^D=1$, so all four entries are rotations. Inverting $U$
or $V$ preserves its moving space. Thus the two changes are commuting
involutions, interchanging columns and rows respectively. The action
is free. A fixed point of $\alpha$ or $\tau$ would require $U=-I$
or $V=-I$, and a fixed point of $\alpha+\tau$ would require $UV=I$.
The last equality would give $E(U)=E(V)$, impossible since they are
perpendicular and $E(U)\ne0$.

For a label $v$ fixed by $U$, its images are
\[
 \begin{matrix}
    Av & -Av\\
    -AVv & AVv .
 \end{matrix}
\]
Oddness cancels the values along each row. For a label fixed by $V$
we get cancellation down each column. We must therefore place the
two moving spaces in the perpendiculars to two groups of labels.
A single orthogonal change of coordinates may fail to do this, since
it preserves all angles between the two subspaces. We use an
invertible matrix $H$ and its inverse transpose $H^{-\mathsf T}$.

\begin{lemma}\label{lem:four-transport}
Let $D>1$, let $H\colon\R^D\to\R^D$ be linear with positive determinant
and use $\Gamma,\mathcal X_D$ from Definition~\ref{def:four-square}.
Then there is a continuous $\Gamma$-equivariant map
$\mathcal X_D\to\mathcal X_D$, $(A,U,V)\mapsto(A',U',V')$, such that
\[
 E(U')=H E(U),\qquad E(V')=H^{-\mathsf T}E(V).
\]
\end{lemma}

These two changes preserve the pairing between the moving spaces.
Equivariance ensures that $A'$ gives the prescribed changes of rows
and columns.

\begin{proof}
We first change $U$ and $V$ by acting on their graphs.
We then change $A$ by averaging over the four choices of the first
vertex of the square.

\smallskip\noindent
\emph{Transport of the moving spaces.}
For $T\in\OO(D)$ put $P_T=(I+T)/2$ and $Q_T=(I-T)/2$. On the
graph of $T$ we use the half-sum $P_Tv$ and half-difference $Q_Tv$
of $v$ and $Tv$. For an invertible matrix $L$ we apply $L$ to the
first and $L^{-\mathsf T}$ to the second, then recover the two
entries by addition and subtraction. Thus we set
\[
 D_\pm=L P_T\pm L^{-\mathsf T}Q_T,\qquad T_L=D_-D_+^{-1}.
\]
The two new vectors $D_+v,D_-v$ have the same length. Indeed
$P_T^{\mathsf T}Q_T+Q_T^{\mathsf T}P_T=0$, so
\[
   \|D_\pm v\|^2=\|L P_Tv\|^2+\|L^{-\mathsf T} Q_Tv\|^2.
\]
This is positive for $v\ne0$ since $P_T+Q_T=I$. Thus $T_L$ is
defined, orthogonal and continuous in $T,L$. We have
\[
 (I-T_L)D_+=L^{-\mathsf T}(I-T),\qquad
 (T^{-1})_L=(T_L)^{-1}.
\]
For the second identity, $P_{T^{-1}}T=P_T$ and $Q_{T^{-1}}T=-Q_T$
interchange $D_+$ and $D_-$ after right multiplication by $T$.
Also $P_{T_L}D_+=L P_T$ and $Q_{T_L}D_+=L^{-\mathsf T}Q_T$.
It follows that a further change by $L_1$ gives $T_{L_1L}$.

For $x=(U,V)$ take $x'=(U',V')=(U_{H^{-\mathsf T}},V_H)$.
Since $E(T_L)=L^{-\mathsf T}E(T)$, we get the asserted moving spaces.
They remain perpendicular since
$\langle Hv,H^{-\mathsf T}w\rangle=\langle v,w\rangle$. Compatibility
with inversion gives $(xg)'=x'g$ for $g\in\Gamma$, acting on pairs by the
indicated inversions. A path from $I$ to $H$ through matrices of
positive determinant shows that $\det U'=\det U$ and $\det V'=\det V$.
Such a path exists by polar decomposition, since $\SO(D)$ is connected
and the positive definite matrices form a convex set.

\smallskip\noindent
\emph{Transport of the first vertex.}
For $g=i\alpha+l\tau$ with $i,l\in\{0,1\}$ put
\[
 M_g(x)=(-1)^{i+l}U^iV^l .
\]
Then $(A,x)g=(AM_g(x),xg)$, so
$M_h(x)M_g(xh)=M_{h+g}(x)$. For example,
$M_\alpha(x)M_\alpha(x\alpha)=(-U)(-U^{-1})=I$.
We seek a correction $R(x)\in\SO(D)$ such that changing $A$ to
$AR(x)$ commutes with the action. The required identity is
\[
                M_h(x)R(xh)=R(x)M_h(x').
\]
For $H$ close to $I$ first take the matrix
\[
                 B(x)=\frac14\sum_{g\in\Gamma}
                           M_g(x)M_g(x')^{-1}.
\]
The average satisfies this identity, since
\[
 M_h(x)B(xh)M_h(x')^{-1}
   =\frac14\sum_{g\in\Gamma} M_{h+g}(x)M_{h+g}(x')^{-1}=B(x).
\]
The formula extends to the compact set of all orthogonal pairs
with $(I-U)^{\mathsf T}(I-V)=0$. At $H=I$ it gives $I$ throughout that set.
Hence for all $H$ sufficiently close to $I$ we have
$\|B(x)-I\|<1$ in operator norm for every $x$. The segment from $I$
to $B(x)$ consists of invertible matrices, so $\det B(x)>0$.
The orthogonal polar factor $R=B(B^{\mathsf T}B)^{-1/2}$ is continuous
and has determinant $1$.
It satisfies the same identity, since left and right orthogonal
multiplication carry the polar factor to the corresponding product.
This gives the map $(A,x)\mapsto(AR(x),x')$ for small changes.
Subdivide the path to $H$ so that each successive quotient is
sufficiently close to $I$. The changes on the two graphs compose
by matrix multiplication, so composing the equivariant maps gives
the required transport.
\end{proof}

\begin{theorem}\label{thm:four}
Let $k\ge4$ be dyadic and $1\le j\le k/2$ integral.
Then $n(2k+j)\ge 2k+j+k-2$.
For $j=1$ we have $n(2k+1)\ge 3k$.
\end{theorem}

In dimension nine we can fit twelve labels. We will use a square in
which four labels cancel along the rows and eight down the columns.
The same construction fits twenty-four labels in dimension seventeen.
In dimension eighteen we will fit twenty-four labels using complex
structures.

\begin{proof}
We build squares with the two moving spaces in prescribed coordinate
subspaces. We compute the three sign classes on the parameter space,
then transport the squares to the two groups of labels. Finally we
use the sign classes to make all the residuals zero.

\smallskip\noindent
\emph{Two subspaces for the two groups.}
Put $D=2k+j$ and let $W_a$ be the span of the first $a$ coordinate
vectors of $\R^D$. We choose the number $r$ of extra labels and
the two dimensions $P,Q$ as follows.
\[
 \begin{array}{c|ccc|cc}
       & r & P & Q & D-P & D-Q\\ \hline
 j=1   & k-1 & k+1 & 1 & k & 2k\\
 2\le j\le k/2 & k-2 & k & j & k+j & 2k
 \end{array}
\]
For a square as in Definition~\ref{def:four-square} we ask that
$E(U)\subset W_P$ and $E(V)\subset W_Q$. Then $U$ fixes $W_P^\perp$
and $V$ fixes $W_Q^\perp$. Their dimensions, in the last two columns,
sum to at least $D+r$. This is why we can accommodate all the labels
after transport.

\smallskip\noindent
\emph{The two changes of sign.}
Set $M=W_j=W_Q$ and let $S$ negate $M$ and fix $M^\perp$. We extend
matrices on coordinate subspaces by the identity on the orthogonal
complement. For $R\in\SO(P)$, $V\in\OO(Q)$ and $g\in\SO(2k)$ put
\[
        A=\operatorname{diag}(I_j,g)R,\qquad U=R^{-1}S R.
\]
Changing $g$ to $-g$ multiplies $A$ on the left by $-S$. This
gives $-AU$ since $S$ commutes with $\operatorname{diag}(I_j,g)$.
Also $U^{-1}=U$, so this change will realize $\alpha$.

We want the second change to take $A$ to the opposite vertex
$AUV=\operatorname{diag}(I_j,g)S R V$. We therefore seek a compact
space $Y$ with a free involution $\sigma$ and continuous choices
$R(y)\in\SO(P)$, $V(y)\in\OO(Q)$ satisfying
\begin{equation}\label{eq:four-parameters}
 \begin{gathered}
   \det V=(-1)^j,\qquad R E(V)\subset M^\perp,\\
   R(\sigma y)=S R(y)V(y),\qquad V(\sigma y)=V(y)^{-1}.
 \end{gathered}
\end{equation}
We also require $t^r\ne0$ for the sign class $t$ of $Y\to Y/\sigma$.

With these choices $A\in\SO(D)$ and $\det U=\det V=(-1)^j=(-1)^D$.
The first line of \eqref{eq:four-parameters} makes
$E(U)=R^{-1}M\subset W_P$ perpendicular to $E(V)\subset W_Q$.
Both spaces are proper and $\dim E(U)=j>0$, so our triples lie in
$\mathcal X_D$. In particular $U,V$ commute. The second line sends
$A$ to $AUV$, $V$ to $V^{-1}$ and $U$ to $V^{-1}UV=U$. Thus $\sigma$
realizes $\alpha+\tau$.

\smallskip\noindent
\emph{The extra label when $j=1$.}
Take $Y=\SO(k)$ and $\sigma y=-y$. Proposition~\ref{prop:elementary}
gives $t^{k-1}\ne0$ since $k$ is dyadic. Identify $\R^k$ with
$W_{k+1}\cap e_1^\perp$ and let $w$ be the first column of $y$ in
this space. Take $V=S$, a reflection of determinant $-1$ with
$V^{-1}=V$, and let $R$ be the quarter-turn
\[
                  e_1\longmapsto w,\qquad w\longmapsto-e_1
\]
fixing the orthogonal complement of this plane. It varies continuously
with $w$ and sends $E(V)$ into $M^\perp$. Replacing $w$ by $-w$ gives
$S R V$, since this product sends $e_1$ to $-w$ and $w$ to $e_1$.
This gives \eqref{eq:four-parameters}.

\smallskip\noindent
\emph{Perpendicular moving spaces when $j\ge2$.}
Take for $Y$ the space of Proposition~\ref{prop:complex} on $W_k$,
with $\sigma J=-J$. Now $t^{k-2}\ne0$. Put $M'=W_k\cap M^\perp$ and
decompose $J|_M$ into its projections $B\colon M\to M$ and
$C\colon M\to M'$ in $W_k=M\oplus M'$. Since $J^{\mathsf T}=J^{-1}=-J$,
\[
                   B^{\mathsf T}=-B,\qquad B^{\mathsf T}B+C^{\mathsf T}C=I_M.
\]
If $B=0$, we can negate all of $M$ by $V$ and turn $M$ onto
$JM\subset M'$ by $R$. In general we arrange that $V$ fixes the
eigenspaces of $B^{\mathsf T}B$ with eigenvalue at least $1/4$. On the rest
$C^{\mathsf T}C$ has eigenvalues greater than $3/4$, so we can normalize $C$
to get the isometry we need for the turn.

For $0\le u\le1$ put $\rho(u)=1/\max(1/2,\sqrt u)$, and set
\[
 X=B\rho(B^{\mathsf T}B),\qquad L=C\rho(C^{\mathsf T}C),\qquad
 K=\begin{pmatrix}0&-L^{\mathsf T}\\ L&0\end{pmatrix}.
\]
We apply $\rho$ to the eigenvalues of the symmetric matrices.
This is continuous even when eigenvalues coincide. Indeed, along
any convergent sequence of these matrices we can pass to a
subsequence on which the orthogonal diagonalizers and the diagonal
entries converge. Applying $\rho$ gives the same limit for every
such subsequence, since it acts by a scalar on each eigenspace.
Since $B^{\mathsf T}B=-B^2$ commutes with $B$, both $X$ and $K$ are
skew-symmetric. Define
\[
 V|_M=-\exp(\pi X),\qquad
 R=\exp(\pi K/2)
       \begin{pmatrix}\exp(-\pi X/2)&0\\0&I_{M'}\end{pmatrix}.
\]
The exponentials are orthogonal with determinant $1$, so $R\in\SO(k)$
and $\det V=(-1)^j$.

On an eigenspace of $B^{\mathsf T}B$ with eigenvalue $u\ge1/4$ we have
$X^2=-u\rho(u)^2 I=-I$, so $\exp(\pi X)=-I$ and $V=I$ there.
Thus $E(V)$ lies in the sum of the eigenspaces with $u<1/4$.
This sum is preserved by $\exp(-\pi X/2)$. On it $C^{\mathsf T}C$ has
eigenvalues $1-u>3/4$, so $L^{\mathsf T}L=I$. For each $v$ in this sum,
$Kv=Lv$ and $K^2v=-v$, whence $\exp(\pi K/2)v=Lv\in M'$.
This proves $R E(V)\subset M^\perp$. The eigenspaces were used
only to verify the inclusion.

Negating $J$ negates $B,C,X,L,K$ and inverts $V$. Since $SKS=-K$
and $SV$ restricts to $\exp(\pi X)$ on $M$, we get
\[
 S R V=\exp(-\pi K/2)
       \begin{pmatrix}\exp(\pi X/2)&0\\0&I_{M'}\end{pmatrix}
       =R(-J).
\]
This proves \eqref{eq:four-parameters} also in this case.

\smallskip\noindent
\emph{The three signs on the square.}
On $\SO(2k)\times Y$ we have realized $\alpha$ by negating $g$
and $\alpha+\tau$ by applying $\sigma$ to $y$. These are independent
free involutions on the two factors. Our map to $\mathcal X_D$ is
therefore equivariant for a free $\Gamma$-action with quotient
\[
                    \PSO(2k)\times (Y/\sigma).
\]
Write $z=w_1(\lambda_{2k})$. Since $\tau$ changes both factors,
the lines of classes $z$ and $t$ have signs $(-,-)$ and $(+,-)$ on
$(\alpha,\tau)$. Their tensor product has signs $(-,+)$ and class
$z+t$.

The top Stiefel--Whitney class of $r$ copies of each of these three
lines, taken together, is
\[
                            \bigl((z+t)t z\bigr)^r\ne0.
\]
Choosing $z$ in every factor $z+t$ gives the unique term of bidegree
$(2r,r)$, namely $z^{2r}t^r$. Its first factor is nonzero by
Proposition~\ref{prop:elementary} since $2k$ is dyadic
and $2r\le2k-1$. The second factor is nonzero by the quarter-turn
construction for $j=1$ and Proposition~\ref{prop:complex} for $j\ge2$.
The K\"unneth formula over $\Ftwo$ now gives the claim.

\smallskip\noindent
\emph{Transport to the given labels.}
Fix a spanning list of $D+r$ vectors and a continuous odd
$f\colon\R^D\to\R$. Append $D-r-P-Q$ auxiliary vectors and split
the enlarged list into groups of sizes $D-P$ and $D-Q$. For example,
in dimension eighteen we append two vectors to get groups of ten
and sixteen. Write $E_1$ and $E_2$ for the perpendiculars to the two
spans. First assume that each group is independent and that orthogonal
projection $E_2\to E_1$ is injective.

These conditions hold on a dense open set of enlarged lists. Indeed,
under independence the projection condition says that no nonzero
vector in the first span is perpendicular to the second. Equivalently,
the matrix of pairings, with rows indexed by the second group and
columns by the first, has full column rank. This is possible since
$P\ge Q$, as we see by taking the first group to be part of an
orthonormal second group. Each rank condition, including spanning by
the original labels, is given by the nonvanishing of some maximal
minor. Each holds on a dense open set since the corresponding minors
are polynomials and at least one is nonzero somewhere.

The adjoint projection $E_1\to E_2$ is onto. Choose the first $Q$
columns of a matrix $H$ in $E_1$ projecting to a basis of $E_2$.
Continue with a basis of $E_1\cap E_2^\perp$ and complete this latter
basis to one of $E_2^\perp$. The columns form a basis of $\R^D$.
By changing one sign if necessary we obtain
\[
         \det H>0,\qquad H W_P=E_1,\qquad H^{-\mathsf T}W_Q=E_2,
\]
where the last equality follows from $H W_Q^\perp=E_2^\perp$.
Apply Lemma~\ref{lem:four-transport} to our family. The resulting
$U'$ fixes every label in the first group and $V'$ fixes every label
in the second. The parameter action and hence all three sign lines
are unchanged.

\smallskip\noindent
\emph{One fit on all the labels.}
Use the residual $F$ of Proposition~\ref{prop:residual} for the
original $D+r$ vectors alone. At a parameter $x=(g,y)$ let
$h(x)=F(A'(x))\in\R^r$. For each character
$\chi\colon\Gamma\to\{\pm1\}$ put
\[
           h_\chi(x)=\frac14\sum_{\gamma\in\Gamma}
                                 \chi(\gamma)h(x\gamma).
\]
The component for the trivial character vanishes identically.
Indeed the four rotations are $A',-A'U',-A'V',A'U'V'$. For each
original label the four values of $f$ cancel along rows or columns
as above, before multiplication by its column of the relation matrix.

The other three components are the differences of the row, column
and diagonal sums divided by four. For every $\delta\in\Gamma$ we
have $h_\chi(x\delta)=\chi(\delta)h_\chi(x)$ by reindexing. Thus
these components give a section of the bundle of rank $3r$ whose
top class we computed. A nowhere-zero section would split off a
trivial line and make that class zero. At a common zero of the three
components we obtain
\[
        h(x)=\sum_\chi h_\chi(x)=0,
\]
since all four characters are positive at $0$ and exactly two are
positive at each nonzero element. Proposition~\ref{prop:residual}
gives a fit with the single rotation $A'(x)$.

For an arbitrary spanning list, approximate the enlarged list by
lists in the dense open set. The argument allowed arbitrary lengths
of the vectors. Pass to a subsequence along which the fitting
rotations converge in $\SO(D)$. A fixed basis among the original
labels remains a basis for all sufficiently close lists. Solving the
fit equations on this basis gives convergence of the fitting vectors
by continuity of matrix inversion and of $f$. Passing to the limit
in every equation gives one fit on all $D+r$ labels. In particular
this applies to every admissible configuration and smooth odd $f$.
The two values of $r$ in the table give the stated bounds.
\end{proof}
\section{A relative class from two sheets}\label{sec:08-norm}

What does a neighborhood of the zeros of $U$ remember downstairs when
each point has two lifts? In Set-up~\ref{setup:frames} we can first
divide by $S$. Over the orbit of a frame $x$ under $K$ we then have
two points, represented by $x$ and $xT$. The pair $g,gS$ in
\eqref{eq:paired} singles out the first point when $\pi_M g=x$.
An argument using this pair may give us a class upstairs without
giving us one downstairs.

Suppose first that we can name the two sheets globally. A class of
degree $m$ upstairs is a pair $(x_0,x_1)$. The transfer gives
$x_0+x_1$ downstairs. The \emph{norm} gives $x_0x_1$, of degree $2m$.
For two copies of the generator of $H^1(\RP^\infty)$ the sum vanishes
and the product survives. We construct the product when the sheets
can interchange. We then use the zeros of $U$ to pass from a class
relative to their neighborhood to one relative to the entire frame
space of Proposition~\ref{prop:frames}.

\begin{definition}\label{def:tests}
Use Set-up~\ref{setup:frames} and $X$ of Proposition~\ref{prop:frames}.
Put $\cylpair=\Cyl(X\to BK)$ with $X$ at its free end, and write
$\absmap$ for passage from relative to absolute cohomology.
For $H\ge2$, $q\ge H$ and $1\le t\le q$, take $N\subset M$
invariant and open, $Y=N/\langle S\rangle$ and
$\pi\colon\widehat Y=S(HA|_Y)\to Y$.
We use the following two conditions, with $a$ pulled back as necessary.
The first asks for $y\in H^{q-1}(\widehat Y)$ with
\begin{equation}\label{eq:angular}
 \pi_! y=a^{q-H},\qquad
 \Sq^j y=\binom qj a^j y\quad(1\le j\le t).
\end{equation}
For the second put $\wpoly=(1+b)^r(1+a)^q(1+c)^q$.
It asks for $P\in H^{r+2q}(\cylpair,X)$ with
\begin{equation}\label{eq:test}
 \absmap(P)=b^r(ac)^q,\qquad
 \Sq^j P+[\wpoly]_jP\in(ac)^H H^*(\cylpair,X)\quad(1\le j\le2t).
\end{equation}
\end{definition}

The line $A$ on $Y$ comes from $N\to Y$. The free involution on the
open manifold $N$ gives a manifold $Y$, so we can use a CW model
for the base. The bundle $HA$ has positive rank $H$ and the canonical
mod-two orientation. Thus we can integrate over the sphere by
Theorem~\ref{thm:gysin}
\cite[Theorem~12.2 and the mod-two sequence, pp.~143--145]{milnor1974}.
Since $e_{\Ftwo}(HA)=a^H$, the first equality of \eqref{eq:angular}
implies $a^q=0$ on $Y$. Keeping the particular $y$ that gives this
vanishing will let us control the squares in \eqref{eq:test}.

\subsection*{Keeping the class on the sphere}

We use CW pairs throughout the constructions. For any pair $(Q,V)$
we can take the realizations of its singular simplicial sets. Evaluation
induces the singular cohomology isomorphisms on both spaces, hence also
on the pair, compatibly with the connecting map $\partial$. This allows
even an arbitrary open subspace at the free end of a cylinder. A simplex
of the base of a cover lifts once we lift one vertex, so the realized
cover is the pullback cover. We pull back disk and sphere bundles too.
The comparison maps of their total spaces are weak equivalences by
the homotopy sequences of the bundles, hence induce the same singular
cohomology isomorphisms. In particular we can use the Thom isomorphism
of Theorem~\ref{thm:thom} \cite[Theorems~8.3 and~8.7]{bruner2013}
on these CW bases for our positive-rank real bundles over $\Ftwo$.

For a pair $(Q,V)$ write
\[
 \mathcal K(Q,V)=\ker\bigl(H^*(Q,V)\xrightarrow{\absmap} H^*(Q)\bigr)
                =\im\bigl(\partial\colon H^{*-1}(V)\to H^*(Q,V)\bigr).
\]
We use two properties of this kernel. For $\eta\in H^*(Q)$ and
$h\in H^*(V)$ we have $\eta\,\partial h=\partial(\eta|_V\,h)$,
by taking the coboundary of a product with an extension of a cochain
for $h$. Also, for $v,w\in H^*(Q,V)$,
\[
             vw=\absmap(v)w=v\absmap(w).
\]
All three products use the same cup product of cochains vanishing on
$V$. Thus $\mathcal K(Q,V)$ annihilates the relative ring. Moreover
an absolute class which vanishes on $V$ annihilates $\mathcal K(Q,V)$.

\begin{lemma}\label{lem:norm-lift}
Let $(Q,V)$ be a pair with a map $Q\to BK$ pulling back $A$ and $a$.
Let $q\ge H\ge2$ and write $\pi\colon(\widehat Q,\widehat V)\to(Q,V)$
for the sphere bundle of $HA$ and its restriction. Then the following
hold.
\begin{enumerate}[label=(\roman*)]
\item For each $y\in H^{q-1}(\widehat V)$ with $\pi_!y=a^{q-H}$
there exists $z\in H^q(Q,V)$ with $\absmap(z)=a^q$ and
$\pi^*z=\partial y$.
\item The kernel of $\pi^*\colon H^*(Q,V)\to H^*(\widehat Q,\widehat V)$
is $a^H H^*(Q,V)$. If multiplication by $a^H$ is injective on
$H^*(Q)$, the kernel on $\mathcal K(Q,V)$ is $a^H\mathcal K(Q,V)$.
\end{enumerate}
\end{lemma}

The integral alone suffices to match the prescribed boundary.
We can therefore keep track of a discrepancy in a square of $y$
even when the second equality in \eqref{eq:angular} fails.

\begin{proof}
We first match the two classes on the disk over $V$. We then use the
disk over the pair to find the kernel.

\smallskip\noindent\emph{A lift for the given $y$.}
Write $\mathcal L=D(HA)$, $\mathcal L_V=\mathcal L|_V$ and let
$u_H\in H^H(\mathcal L,\widehat Q)$ be the Thom class. In
$H^q(\mathcal L,\widehat V)$ form
\[
             a^{q-H}u_H+\partial_{\mathcal L,\widehat V}y,
\]
using the image of the first term. On $(\mathcal L_V,\widehat V)$
the inverse Thom isomorphism takes the two terms to $a^{q-H}$ and
$\pi_!y$, by the definition of integration in Theorem~\ref{thm:gysin}.
Their sum is zero. Exactness for
$\widehat V\subset\mathcal L_V\subset\mathcal L$ lifts the sum to
$H^q(\mathcal L,\mathcal L_V)=H^q(Q,V)$ by disk retraction.
Forgetting the relative condition leaves $a^{q-H}a^H$ by the
zero-section formula. Restricting instead to $(\widehat Q,\widehat V)$
kills the Thom term and leaves exactly $\partial y$.

\smallskip\noindent\emph{The kernel on the pair.}
For the triple $\mathcal L_V\subset\mathcal L_V\cup\widehat Q
\subset\mathcal L$ the relevant exact sequence is
\[
 H^{i-H}(Q,V)\xrightarrow{\ \smile a^H\ }H^i(Q,V)
                  \xrightarrow{\pi^*}H^i(\widehat Q,\widehat V).
\]
Indeed the last group computes the cohomology of the union relative
to $\mathcal L_V$ by excision. We can use subcomplexes here. Lift the
cells of $(Q,V)$ to the cover $S(A)$ and use an antipodally invariant
cell structure on the disk and its boundary. The product cells modulo
the simultaneous involution give the required disk and sphere pairs.
Multiplication by $u_H$ identifies the first group with
$H^i(\mathcal L,\mathcal L_V\cup\widehat Q)$. To see this, compare the
exact sequence of $(Q,V)$ with that of the triple
$\widehat Q\subset\mathcal L_V\cup\widehat Q\subset\mathcal L$.
On $Q$ and on $V$ the comparison maps are the Thom isomorphisms.
They commute with the boundaries by the cochain product rule, so the
relative comparison is an isomorphism as well. Forgetting the sphere
condition gives multiplication by the Euler class $a^H$. Finally,
if $\absmap(a^H v)=0$ and $a^H$ acts injectively on $H^*(Q)$, then
$\absmap(v)=0$.
\end{proof}

\subsection*{The norm of a relative class}

Our norm is the multiplicative transfer for a double cover.
Steiner \cite[\S\S2--4 and Theorem~6.1]{steiner1982} gives the
construction for pairs with graded local coefficients. We work over
$\Ftwo$ and will need both the restriction to one fibre and the
restriction to the diagonal.

Suppose $p\colon Q'\to Q$ is a double cover with deck involution
$\iota$. To multiply the values on the two sheets we would like to map
$Q$ to $Q'\times Q'$ by listing the two lifts in order. Changing the
order interchanges the factors. We keep both orders by letting the
group $C_2$ act on the product and using the Borel construction.

\begin{construction}\label{constr:norm-power}
For a pair $(Q,V)$ put
\[
 \mathcal B(Q,V)=EC_2\times_{C_2}
       \bigl(Q\times Q,\,(V\times Q)\cup(Q\times V)\bigr),
\]
with the interchange action. Let $u$ generate $H^1(BC_2)$.
For $h\in H^m(Q,V)$, $m\ge0$, we use the \emph{external square}
$P_2 h\in H^{2m}(\mathcal B(Q,V))$. Its two restrictions, to a fibre
and along the diagonal $\Delta$ from $BC_2\times(Q,V)$, are
\begin{equation}\label{eq:norm-diagonal}
  (P_2h)|_{\text{fibre}}=h\times h,\qquad
  \Delta^*P_2h=\sum_{i=0}^m u^{m-i}\Sq^i h .
\end{equation}

We describe the cochains to specify the relative condition.
Take simplicial models as above and use normalized chains
over $\Ftwo$. For $EC_2$ use the simplicial set of strings of elements
of $C_2$ with faces deleting an entry and degeneracies repeating one.
It is contractible by prepending the identity. Its chains form the free
resolution with one free generator in each degree and differential
$1+\sigma$ in positive degrees, where $\sigma$ interchanges the
two strings with alternating entries. The chain model for our pair is
\[
 C_*(EC_2)\otimes_{\Ftwo[C_2]}
           \bigl(C_*(Q,V)\otimes C_*(Q,V)\bigr).
\]
Indeed the product cells give the tensor chains, and the relative
condition removes the cells with either factor in $V$. The free action
identifies the two cells in each orbit. We can give the product cells
the CW topology since each singular simplex projects into a finite
subcomplex in each factor. Downstairs the same comparison applies by
lifting simplices through the cover.

For a cocycle $\chi$ representing $h$, take $\chi\otimes\chi$ on
the generator in resolution degree zero and zero in higher resolution
degrees. This is a cocycle since $\chi\otimes\chi$ is invariant.
The construction is natural. If we change $\chi$ by a coboundary,
the two cocycles are restrictions of one relative cocycle on the
cylinder. Indeed extend a primitive of their difference at one end
and zero at the other, and add its coboundary to the constant cocycle.
The two end inclusions are homotopic, also after taking the twofold
product with interchange. Thus the resulting class $P_2h$ is well
defined. Restriction to the fibre gives the tensor square.

To check the diagonal formula in \eqref{eq:norm-diagonal}, pass to
the reduced class on $Q/V$, adjoining a basepoint if $V$ is empty.
The quotient map pulls the tensor cocycle back to the one above,
since either factor in $V$ maps to the basepoint. It commutes with
the diagonals and identifies reduced cohomology of the quotient
with relative cohomology of the CW pair. For $m>0$ the external
square on the universal class of $K(\Ftwo,m)$ is uniquely determined
by its fibre restriction \cite[\S4.L, pp.~502--505]{hatcher2002}.
Thus our natural construction gives the same diagonal coefficients
$\Sq^{m-j}h$ at $u^j$ for $0\le j\le m$. For $m=0$ the formula
just says $h^2=h$.

Now put $V'=p^{-1}(V)$ and choose an equivariant map
$\gamma\colon Q'\to EC_2$. On a free CW model it exists and is unique
up to equivariant homotopy by extending over one cell in each orbit,
using contractibility of $EC_2$. Define the \emph{relative multiplicative
norm} $N_p x\in H^{2m}(Q,V)$ for $x\in H^m(Q',V')$ by pulling
$P_2 x$ back along
\[
 (Q,V)\longrightarrow\mathcal B(Q',V'),\qquad
             p(w)\longmapsto [\gamma(w),w,\iota w].
\]
The other lift gives the same point. Over $V$ both factors lie in $V'$.
The class is natural for pullbacks of covers and pairs, and forgetting
the relative condition commutes with $N_p$.
\end{construction}

We write $\operatorname{tr}_p$ for the additive transfer, given on
cochains by summing the values on both lifts of each simplex
\cite[\S3.G, p.~321]{hatcher2002}. This commutes with the
differential and with pullbacks of covers. Summing
the cup product with a pulled-back cochain gives the projection formula
$\operatorname{tr}_p(p^*v\,w)=v\operatorname{tr}_p(w)$.
In particular $\operatorname{tr}_p p^*=0$ over $\Ftwo$. We write
$\operatorname{Tr}$ for the transfer from the ordered product with
$EC_2$ to $\mathcal B(Q,V)$, suppressing the contractible factor in
its argument. For $x,x'\in H^*(Q,V)$ we have
\[
 \operatorname{Tr}(x\times x')|_{\text{fibre}}
                  =x\times x'+x'\times x,\qquad
 \Delta^*\operatorname{Tr}(x\times x')=0 .
\]
Indeed the diagonal pulls the cover back to the product of
$EC_2\to BC_2$ with $(Q,V)$. Every class upstairs there is pulled
back from $(Q,V)$, so its transfer vanishes.

\begin{lemma}\label{lem:norm-detection}
Let $(Q,V)$ be a CW pair with $H^m(Q,V)$ finite dimensional over
$\Ftwo$ for every $m$. Then restriction to a fibre and pullback by
the diagonal jointly determine each class of $H^*(\mathcal B(Q,V))$.
\end{lemma}

The fibre sees the two orders of distinct factors. The diagonal
recovers the classes divisible by the class of the cover. For
$V=\varnothing$ the spectral sequence calculation below is due to
Nakaoka \cite{nakaoka1961}. See also
\cite[\S3.2, Propositions~3.1--3.2]{baralic2018}. We include the
argument for pairs.

\begin{proof}
We find the kernel of restriction to the fibre by filtering over
$BC_2$, then read off its coefficients on the diagonal.

\smallskip\noindent\emph{The positive columns.}
In the relative Serre spectral sequence the coefficient module is
$H^*(Q,V)^{\otimes 2}$ by the finite type assumption. Choose a
homogeneous basis. On $e\otimes e$ for a basis vector $e$ the
action is trivial. For distinct basis vectors $e,e'$ the two orders
span a free permutation module. The differential $1+\sigma$ in the
resolution shows that the latter contributes just
$e\otimes e'+e'\otimes e$ in column zero. Each $e\otimes e$ contributes
$u^j(e\otimes e)$ in every column $j\ge0$.

The column-zero elements lift by $P_2 e$ and
$\operatorname{Tr}(e\times e')$. All other elements are products of
these permanent cycles with base classes. The module rule thus gives
zero differentials on each page in turn. The filtration is finite in
each degree, so the kernel of fibre restriction is spanned by
$u^jP_2e$ with $j>0$.

\smallskip\noindent\emph{The lowest degree on $Q$.}
In \eqref{eq:norm-diagonal} the term of lowest $(Q,V)$-degree for
$u^jP_2e$ is $u^{j+\deg e}e$. In a nonempty sum of distinct such
terms of fixed total degree, take the smallest $\deg e$ that occurs.
At that degree the basis vectors have independent coefficients, since
$j$ is fixed by $\deg e$. The diagonal image cannot vanish.
\end{proof}

We can use these two restrictions to prove identities of natural
operations on arbitrary pairs. For a finite list of cocycles take
one simplicial set $Z^m(\Delta^\bullet)$ per cocycle of degree
$m$. Its simplices are the cocycles on the corresponding simplex.
It carries the universal cocycle given by evaluation on the identity
$m$-simplex. Restricting a cocycle to each simplex gives a map pulling
back this universal cocycle. For a relative cocycle the map takes $V$
to the zero cocycle. Take the product of these simplicial sets with
the subspace on which the relative coordinates are zero, leaving the
absolute coordinates free. For absolute identities alone we take
the empty subspace. This pair has finitely many simplices in
each degree. We can therefore prove the identities there by
Lemma~\ref{lem:norm-detection} and pull them back. This argument also
allows multiplication by absolute classes on $\mathcal B(Q,V)$,
since we kept the product before collapsing either factor.

\begin{lemma}\label{lem:norm-rules}
Let $p\colon Q'\to Q$ be a double cover of class $\beta$ with deck
involution $\iota$, let $V\subset Q$ and put $V'=p^{-1}(V)$.
Use the norm of Construction~\ref{constr:norm-power}. For
$x,x'\in H^m(Q',V')$, $h\in H^m(Q,V)$, $v\in H^n(Q')$ and
$w\in H^n(V')$, with $m,n\ge0$, the following hold.
\begin{enumerate}[label=(\roman*)]
\item $p^*N_p x=x\,\iota^*x$ and
$\displaystyle N_p(p^*h)=\sum_{i=0}^m\beta^{m-i}\Sq^i h$.
\item $N_p(vx)=N_p(v)N_p(x)$ and
\[
        N_p(x+x')=N_p x+N_p x'
                    +\operatorname{tr}_p(x\,\iota^*x').
\]
\item For the connecting maps of the pairs upstairs and downstairs,
\[
                N_p(\partial w)=\beta\,\partial N_{p|_{V'}}(w).
\]
\end{enumerate}
\end{lemma}

In particular a degree-one class $h$ downstairs gives
$N_p(p^*h)=h^2+\beta h$. For degree zero the norm multiplies the
two values, as we see by restricting to points. A boundary acquires
one extra factor of the class of the cover.

\begin{proof}
We evaluate the two restrictions of the external square, expand
products and sums there, and compute the norm of a suspension for
the boundary formula.

\smallskip\noindent\emph{The two pullbacks.}
The map listing the lifts pulls the interchange cover back to $p$,
so $u$ pulls back to $\beta$. After pullback to $Q'$ we have an
ordering. Contracting the $EC_2$ coordinate upstairs reduces the map
to $w'\mapsto(w',\iota w')$ in one fibre. This gives the first formula
of (i). For $p^*h$ both points have the same image in $Q$, so naturality
reduces the calculation to the diagonal in \eqref{eq:norm-diagonal}.
Also, by pullback of the transfer, the image of
$\operatorname{Tr}(x\times x')$ under the map listing the lifts is
$\operatorname{tr}_p(x\,\iota^*x')$.

\smallskip\noindent\emph{Products and sums.}
On the fibre, $P_2(vx)$ and $P_2(v)P_2(x)$ both restrict to
$(vx)\times(vx)$. On the diagonal the two expressions agree by
Cartan in \eqref{eq:norm-diagonal}. For the sum, expansion on the
fibre gives two additional terms $x\times x'+x'\times x$. On the
diagonal the squares are additive. Hence the two tests give
\[
            P_2(x+x')=P_2x+P_2x'+\operatorname{Tr}(x\times x').
\]
Lemma~\ref{lem:norm-detection} with the universal pairs above proves
both identities. Evaluating on the lifts gives (ii).

\smallskip\noindent\emph{Suspension and the boundary.}
Attach $V\times[0,1]$ to $Q$ at zero and take $V\times\{1\}$ as
relative subspace. Do the same upstairs. Collapsing the cylinders
gives isomorphisms on the pair groups by their exact sequences and
respects the covers. If we also make the old space relative,
restriction to the cylinder with both ends relative is an isomorphism
by excision. Write $\epsilon$ for the generator of
$H^1([0,1],\{0,1\})$. Under this isomorphism, $w\times\epsilon$ gives
$\partial w$ on forgetting the old space. Indeed one can extend a
cochain for $w$ from the free end by zero on the old space and take
its coboundary. On the cylinder this is the boundary of $(0,w)$
from the two ends, namely $w\times\epsilon$.

On the cylinder, (i) gives $\beta\epsilon$ for the norm of the
pulled-back interval class since $\epsilon^2=0$. Multiplying by the
norm of $w$ via (ii) and forgetting the old space gives (iii), by
linearity of the connecting map over absolute classes.
\end{proof}

\subsection*{Squares of a norm}

Consider $\Sq^2$ first. On the ordered product the Cartan formula
for $x\times x$ gives
\[
 x\times\Sq^2 x+\Sq^1 x\times\Sq^1 x+\Sq^2 x\times x .
\]
The middle term comes from $P_2(\Sq^1 x)$. The outer terms form a
transfer. Neither tells us the coefficient of $u^2P_2 x$, which the
fibre cannot see. The missing coefficients are given by Kuhn's
cohomological Nishida relation
\cite[Proposition~3.15(i), p.~2118]{kuhn2008}. We translate it to
the norm of a relative class.

\begin{lemma}\label{lem:norm-squares}
Let $p\colon Q'\to Q$ be a double cover of class $\beta$ with deck
involution $\iota$, $V\subset Q$, $V'=p^{-1}(V)$, and
$x\in H^m(Q',V')$ with $m>0$. Then for every integer $\ell\ge0$,
with all indices nonnegative,
\begin{equation}\label{eq:norm-squares}
\begin{aligned}
 \Sq^\ell N_p x
  &=
   \sum_{\substack{j\le m\\2j\le\ell}}
      \binom{m-j}{\ell-2j}\beta^{\ell-2j} N_p(\Sq^j x)\\
  &\quad+
    \sum_{\substack{i<j\\ i+j=\ell}}
       \operatorname{tr}_p\bigl(\Sq^i x\,\iota^*\Sq^j x\bigr).
\end{aligned}
\end{equation}
\end{lemma}

For $\ell=2$ the missing coefficient is $\binom m2$.
In general only the transfers can involve a square of $x$ of index
greater than $\ell/2$.

\begin{proof}
First consider the external square. As after
Lemma~\ref{lem:norm-detection}, we can work on the universal based
space $Y=K(\Ftwo,m)$ and pull back along the map representing $x$.
This gives the bounded-below, finite-type cohomology required in
\cite[\S3]{kuhn2008}. Collapsing the relative subspace of
$\mathcal B(Y,*)$ gives the reduced extended square
\[
             D_2Y=(EC_2)_+\wedge_{C_2}(Y\wedge Y).
\]
For $n=\infty$ and $j=1$ in Kuhn's notation
\cite[Definitions~3.1--3.3]{kuhn2008}, the operations on reduced
classes of positive degree are
\[
         \widehat Q_r(z)=u^r P_2 z,\qquad
         z*z'=\operatorname{Tr}(z\times z').
\]
The product is the transfer by definition. For $r=0$ the first
identity follows from the universal fibre restriction $z\times z$,
as in Construction~\ref{constr:norm-power}.

For $r>0$, $\widehat Q_r(z)$ is obtained by pulling
$P_2(\Sigma^r z)$ back along $\Sigma^r D_2Y\to D_2(\Sigma^r Y)$
and desuspending. The map puts the same suspension coordinate in
both factors. Indeed, in the little cubes description
\cite[Corollary~1.9 and \S7.1]{ahearn2002} one can take both
cubes to span the first $r$ coordinates and to be disjoint in the
remaining coordinates. At the infinite stage these configurations
already form a contractible free $C_2$-space.
On a fibre the reduced diagonal $S^r\to S^{2r}$ gives zero.
On the diagonal, \eqref{eq:norm-diagonal} and stability of the squares
give, after desuspending,
\[
       \sum_{i=0}^{\deg z}u^{\deg z+r-i}\Sq^i z
                       =u^r\Delta^*P_2 z .
\]
These are also the two restrictions of $u^rP_2 z$. They determine
the class by Lemma~\ref{lem:norm-detection}.

Now set $d=m$ and $s=\ell$ in \cite[Proposition~3.15(i)]{kuhn2008}
and pull back to $(Q',V')$. The first sum has terms
$\binom{m-j}{\ell-2j}\widehat Q_{\ell-2j}(\Sq^j x)$, with $j>m$
excluded by instability. The second has terms $\Sq^i x*\Sq^j x$
for $i<j$ and $i+j=\ell$. The map listing the two lifts in
Construction~\ref{constr:norm-power} pulls $u$ back to $\beta$ and
$P_2$ to $N_p$. On the ordered cover the lifts are $w$ and $\iota w$,
so by naturality the transfer of $\Sq^i x\times\Sq^j x$ pulls back
to $\operatorname{tr}_p(\Sq^i x\,\iota^*\Sq^j x)$, as required.
\end{proof}

\subsection*{From the sphere to the double cover}

We now use $BK=\RP^\infty\times\RP^\infty$, with $a,b$ as the two
generators. We identify $b$ with the homomorphism $K\to\Ftwo$ given
by the sign of $B$. For the $b$-cover we have $\beta=b$ and $a(a+b)=ac$.
We use a hat for pullback of the sphere bundle of $HA$ and write
$\partial y$ for the connecting class of the resulting pair.

\begin{proposition}\label{prop:norm}
Let $\cylpair$ be a mapping cylinder over $BK$ as above, or that of
any map $X\to BK$ of spaces of CW type. Let $O\subset X$ be open,
and use tildes for the $b$-double cover $f$.
If \eqref{eq:angular} holds on the sphere bundle over $\widetilde O$
in place of $Y$, then $a^q$ has a lift
$z\in H^q(\widetilde{\cylpair},\widetilde O)$ whose pullback to the
sphere bundle of $HA$ is $\partial y$. Its relative multiplicative
norm $R=N_f(z)\in H^{2q}(\cylpair,O)$ satisfies
\[
 \absmap(R)=(ac)^q,\qquad
 \Sq^j R+[(1+b+ac)^q]_j R\in(ac)^H\ker\absmap
 \qquad(1\le j\le 2t).
\]
\end{proposition}

The range of squares doubles. Moreover the error is $(ac)^H$ times
a boundary from $O$. Thus vanishing of $(ac)^H$ on $O$ alone would
kill the error on the original pair.

\begin{proof}
We lift $y$ by its integral, eliminate the transfers using the
absolute image of the lift, and apply the square conditions on $y$
to the remaining norms.

\smallskip\noindent\emph{The lift and its errors upstairs.}
The cylinder retraction lifts to the double cover. Over $BK$ this
cover is $EK/\ker b$, of type $B\langle S\rangle$ with $a$ the
generator in degree one. Hence
\[
 H^*(\cylpair)=\Ftwo[a,b],\qquad
 H^*(\widetilde{\cylpair})=\Ftwo[a].
\]
Apply Lemma~\ref{lem:norm-lift}(i) on
$(\widetilde{\cylpair},\widetilde O)$ to obtain $z$ with
$\absmap(z)=a^q$ and $\pi^*z=\partial y$. Put
\[
     E_i=\Sq^i z+\binom qi a^i z\qquad(i\ge0).
\]
All $E_i$ have zero absolute image by Cartan on $a^q$. For
$1\le i\le t$ we also have
\[
     \pi^*E_i=\partial\left(\Sq^i y+\binom qi a^i y\right)=0
\]
by stability, linearity of the boundary over absolute classes and
\eqref{eq:angular}. Multiplication by $a^H$ is injective in $\Ftwo[a]$.
Lemma~\ref{lem:norm-lift}(ii) gives
\[
        E_i=a^H \delta_i,\qquad
        \delta_i\in\mathcal K(\widetilde{\cylpair},\widetilde O)
                          \text{ of degree }q+i-H \quad(1\le i\le t).
\]

\smallskip\noindent\emph{The transfer terms vanish.}
Set $R=N_f z$. Forgetting the relative condition and applying
Lemma~\ref{lem:norm-rules} gives $\absmap(R)=(ac)^q$.
In the relative products of \eqref{eq:norm-squares} we can discard
$E_i$ and $\iota^*E_j$ for \emph{all} $i,j$ because each annihilates
the relative ring. Hence
\[
 \Sq^i z\,\iota^*\Sq^j z
    =\binom qi\binom qj a^{i+j} z\,\iota^*z
    =\binom qi\binom qj f^*(a^{i+j}R).
\]
This transfers to zero, even if $j>t$.

\smallskip\noindent\emph{The remaining terms through $2t$.}
For $1\le j\le t$, Lemma~\ref{lem:norm-rules} yields
\[
        N_f(\Sq^j z)
       =\binom qj(ac)^j R+(ac)^H N_f(\delta_j).
\]
The cross term in norm addition vanishes because it contains
$\iota^*E_j$ in a relative product. Also $N_f(\delta_j)$ belongs to
$\mathcal K(\cylpair,O)$ by compatibility with $\absmap$.
For $j=0$ we have just $R$. In the first sum of
\eqref{eq:norm-squares}, $\ell\le2t$ requires only $j\le t$.
The coefficient of $R$ is the degree-$\ell$ part of
\[
        \sum_{j=0}^q\binom qj(ac)^j(1+b)^{q-j}=(1+b+ac)^q.
\]
All the other terms lie in $(ac)^H\mathcal K(\cylpair,O)$, as claimed.
\end{proof}

Two later calculations use the formulas before this simplification.
In dimension seven we use $f^*R=z\,\iota^*z$ itself.
In dimension nineteen a boundary occurs in $\Sq^1 z$. We can take
its norm by Lemma~\ref{lem:norm-rules}(iii) and follow its contribution
in Lemma~\ref{lem:norm-squares}.

\subsection*{Using the zero set}

The class $R$ is relative to the neighborhood $O$. To obtain a class
relative to $X$, we need a second factor relative to the complement
of the zeros. The same construction will let us keep just a specified
part of the zero set.

\begin{construction}\label{constr:norm-localization}
Let $\nu$ be a section of a real bundle $\xi$ of rank $l>0$ over
$Q$, with zero set $Z$. The pullback of the mod-two Thom class is
\[
                 e_Z(\nu)\in H^l(Q,Q\setminus Z).
\]
Here we take the Thom class relative to the nonzero vectors.
Restriction to the disk and sphere gives the usual class since the
total space retracts onto the disk and the nonzero vectors onto the
sphere. By Theorem~\ref{thm:thom} and homotopy to the zero section,
$\absmap(e_Z(\nu))=w_l(\xi)$ and $\Sq e_Z(\nu)=w(\xi)e_Z(\nu)$.

Let $Z_0$ be open and closed in $Z$. Both $Z_0$ and $Z\setminus Z_0$
are closed in $Q$. Restrict $e_Z(\nu)$ to
$Q_0=Q\setminus(Z\setminus Z_0)$ and use the inverse of
\[
 H^l(Q,Q\setminus Z_0)\ \xrightarrow{\ \cong\ }\
 H^l(Q_0,Q_0\setminus Z_0).
\]
This is excision since the removed closed set lies in the open set
$Q\setminus Z_0$. We call the resulting class $e_{Z_0}(\nu)$ the
\emph{Euler class localized at $Z_0$}. It has the same Thom square
formula by naturality. After forgetting supports its image may
differ from $w_l(\xi)$.

The construction commutes with pullback, taking inverse images of the
two parts of $Z$. Indeed restriction to the inverse image of $Q_0$
is again the excision isomorphism, and the Thom pullbacks agree there.
In particular for a section over $[0,1]\times Q$ it gives on every
slice the Euler class localized at the corresponding part of the
zeros on that slice. Its absolute images at the two ends agree by
homotopy. No smoothness of $Z$ is required.
\end{construction}

\begin{lemma}\label{lem:norm-support}
Let $\cylpair=\Cyl(X\to BK)$, $X$ at the free end, and let $\nu$
be a section of $rB$ on $X$, $r\ge1$, with zero set $Z$ contained
in an open $O\subset X$. For $h\in H^m(O)$ let $\mu(h)\in H^{r+m}(X)$
be the absolute image of the class corresponding to
$e_Z(\nu)|_O\,h$ by excision on $(X,X\setminus Z)$.
Then there is a class $\tau\in H^r(\cylpair,X\setminus Z)$ with
\[
 \tau|_X=e_Z(\nu),\qquad \absmap(\tau)=b^r,\qquad
 \Sq\tau=(1+b)^r\tau .
\]
Relative multiplication by $\tau$ takes $H^*(\cylpair,O)$ into
$H^{*+r}(\cylpair,X)$ and satisfies, for every $m\ge0$ and $h\in H^m(O)$,
\begin{equation}\label{eq:norm-support}
      \tau\,\partial_{\cylpair,O}h=\partial_{\cylpair,X}\mu(h).
\end{equation}
\end{lemma}

For a locally constant $\Ftwo$-valued function $h$ on $O$ the class
$\mu(h)$ keeps the zeros where $h=1$. Indeed on the two open parts of $O$ the
product is the Thom pullback and zero, respectively. Excision gives
the absolute image of the localized class of
Construction~\ref{constr:norm-localization}.

\begin{proof}
We extend $\nu$ down the cylinder, then take the relative product
and compute it on a connecting class.

\smallskip\noindent\emph{The Thom factor.}
Use cylinder coordinate $\rho$ from $0$ at $BK$ to $1$ at $X$.
The section $\rho\nu$ extends by zero at $BK$ since it is continuous
on the product and agrees with zero on the identified end.
Its Thom pullback relative to $X\setminus Z$ gives $\tau$.
It restricts to $e_Z(\nu)$ and has the asserted absolute image and
squares by Theorem~\ref{thm:thom} for the real bundle $rB$, whose
total class is $(1+b)^r$.

\smallskip\noindent\emph{The product and its boundary.}
The open subsets $X\setminus Z$ and $O$ cover $X$. We can enlarge
each to its open collar $\rho>1/2$ in $\cylpair$. This leaves the
relative groups unchanged by retraction of each collar and the exact
sequence of the pair. Take the product relative to their union and
restrict to $(\cylpair,X)$. This gives the relative cup product with
the Cartan formula and the usual multiplication by absolute classes.

To check \eqref{eq:norm-support}, represent $\tau$ by a cocycle
$\theta$ vanishing on $X\setminus Z$. Extend a cocycle for $h$ to
a cochain $\bar h$ on $\cylpair$. The cochain
$\theta\smile\bar h$ restricts on $O$ to the supported product and
vanishes on $X\setminus Z$. Its restriction to $X$ therefore
represents $\mu(h)$, using chains small for the two open sets of
$X$. On these chains its coboundary $\theta\smile d\bar h$ vanishes,
and on $\cylpair$ this coboundary represents the relative product on
the left. Indeed replacing the chains of $X$ by the sum of the chains
of its two open sets induces the same relative cohomology by subdivision.
This computes the boundary on the right.
\end{proof}

\begin{theorem}\label{thm:norm}
In Definition~\ref{def:tests}, suppose $U$ satisfies the two sign
identities of \eqref{eq:paired} and $N$ contains all its zeros.
Then \eqref{eq:angular} implies \eqref{eq:test}.
\end{theorem}

The test on the cylinder no longer mentions the particular neighborhood
of the zeros or the map $U$.

\begin{proof}
We first pull the class on the actual neighborhood to the Borel
construction. We then multiply its relative norm by the Thom factor.

\smallskip\noindent\emph{The cover of the neighborhood.}
Use $X=EK\times_K M$ from Proposition~\ref{prop:frames}. The two signs
make $[\omega,x]\mapsto[\omega,U(x)]$ a section of $rB$ over $X$. Write $Z$
for its zero set. The open set $O=EK\times_K N$ contains $Z$.
The inverse image of $O$ in the $b$-cover of the cylinder is
\[
             \widetilde O=EK\times_{\langle S\rangle}N
                    \longrightarrow Y=N/\langle S\rangle,\qquad
                         [\omega,x]\longmapsto[x],
\]
since $\ker b=\langle S\rangle$. This projection pulls the sign
line of $N\to Y$ back to $A$ on $\widetilde O$. In both lines the
trivialization given by $x$ changes sign under $x\mapsto xS$.
We pull $y$ along the induced map of sphere bundles. Naturality of
squares and of the disk connecting map and Thom isomorphism preserves
both identities of \eqref{eq:angular}. The base $X$ has CW type by
Proposition~\ref{prop:frames} and the free finite quotient of the
frame manifold. Thus Proposition~\ref{prop:norm} gives $R$ on
$(\cylpair,O)$.

\smallskip\noindent\emph{The class relative to all frames.}
With $\tau$ from Lemma~\ref{lem:norm-support}, set
\[
            P=\tau R\in H^{r+2q}(\cylpair,X).
\]
Forgetting relativity gives $b^r(ac)^q$. Since
$(1+a)(1+c)=1+b+ac$, the Cartan formula gives, for $1\le j\le2t$,
\[
 \Sq^jP+[\wpoly]_jP
  =\sum_{i=0}^j\binom ri b^i\tau
       \bigl(\Sq^{j-i}R+[(1+b+ac)^q]_{j-i}R\bigr).
\]
The term with $i=j$ vanishes. In the others the parenthesis belongs
to $(ac)^H\mathcal K(\cylpair,O)$ by Proposition~\ref{prop:norm}.
Multiplication by $\tau$ takes $\mathcal K(\cylpair,O)$ into
$\mathcal K(\cylpair,X)$ by \eqref{eq:norm-support}. This proves
the required inclusion, even with the kernel in place of the whole
relative group.
\end{proof}

For example, all the errors vanish on pulling the pair back to
$S(HA)$ or $S(HA\oplus HC)$. The tautological unit vector kills
the respective Euler class $a^H$ or $(ac)^H$. We can also stay on
the original pair. If $b^s(ac)^H$ vanishes on $O$ for an integer
$s\ge0$, this product kills $\mathcal K(\cylpair,O)$, so $b^s$
kills every error before multiplication by $\tau$. Cartan then gives
\[
     \Sq^j(b^sP)=[(1+b)^s\wpoly]_j\, b^s P\qquad(1\le j\le 2t).
\]

\subsection*{Fifteen labels in dimension eleven}

Take $D=11$, $k=1$ and $r=4$ in Proposition~\ref{prop:frames}.
The first ten labels cancel in the paired sum. We keep the line
$J$ and the other five labels in a six-plane, so the bundle of
frames is $X=\Iso(B\oplus5C,\R^{11})$. Take an invariant open
neighborhood $N$ of the zeros of $U$. For $H=2$, $q=3$ and $t=2$,
suppose the circle bundle $S(2A|_Y)$ has a class $y$ of degree two with
\[
       \pi_!y=a,\qquad \Sq^1 y=ay,\qquad \Sq^2 y=a^2y .
\]
Here $a^2$ pulls back to zero on the circle bundle, so the last
condition says $y^2=0$. The class $y$ gives a degree-three lift of
$a^3$ upstairs. Its norm has degree
six and absolute image $(ac)^3$. The four components of the paired
sum supply the factor of degree four. Thus Theorem~\ref{thm:norm}
would give
\[
       P\in H^{10}(\cylpair,X),\qquad \absmap(P)=b^4(ac)^3 .
\]
Expanding $(1+b^4)(1+b+ac)(1+b^2+(ac)^2)$ gives the four tests
modulo $(ac)^2 H^*(\cylpair,X)$,
\[
\begin{aligned}
 \Sq^1P&\equiv bP,                 &\Sq^2P&\equiv (b^2+ac)P,\\
 \Sq^3P&\equiv b^3P,               &\Sq^4P&\equiv (b^4+b^2ac+(ac)^2)P .
\end{aligned}
\]

At a zero of $U$ the errors $F(g)$ and $F(gS)$ can still be opposite
and nonzero. The next two sections address this difficulty from
the two ends of Theorem~\ref{thm:norm}. First we use the assumption
that $F$ never vanishes to produce $y$ over a whole neighborhood
of the zeros. Then we use reflections to rule out $P$. Together
these calculations force a zero of $F$ itself, which gives a fit
by Proposition~\ref{prop:residual}.
\section{Keeping the whole zero neighborhood in dimension \texorpdfstring{$5H+k$}{5H+k}}\label{sec:09-neighborhood}

We return to the two residuals of Set-up~\ref{setup:frames}. At a
zero of $U$ the vectors $F(g)$ and $F(gS)$ are opposite for every
completion $g$ of the frame. Suppose $F$ never vanishes. Near the
zeros of $U$ we can make the vectors opposite by subtracting their
mean, without passing through zero. We keep track of this deformation
for all completions at once. This will give us the class on the
sphere bundle in Definition~\ref{def:tests}.

\begin{theorem}\label{thm:five-input}
Let $H\ge2$ be dyadic, $1\le k<H$, $D=5H+k$, $r=2H$.
In Set-up~\ref{setup:frames} suppose \eqref{eq:paired} holds and
$F$ never vanishes. For any $0<\delta<\min_G\|F\|$ put
$N=\{x\in M:\|U(x)\|<\delta\}$. Then \eqref{eq:angular}
holds with $q=2H-1$ and $t=H$.
\end{theorem}

For the fifteen labels in dimension eleven we have $H=2$, $k=1$
and $q=3$. Normalizing the vector of four errors gives a point of $S^3$.
We have to get from this map on rotations to a degree-two class
on a circle bundle over $Y=N/\langle S\rangle$. Its integral around
the circle must be the class $a$ of the double cover $N\to Y$.
In general the required integral is $a^{H-1}$. If this power
vanishes on $Y$, the zero class suffices. We concentrate on the
case where the power survives.

We do this in three stages. We attach a line disk to record the
deformation. Over the resulting space of frames we still have to
choose a completion to know the residual. We use squares to remove
this choice from a cohomology class, and a secondary operation to
determine its sphere integral. Finally we undo the disk attachment.
This last step lowers the degree by one.

\subsection{Joining the two sheets}

Over $[x]\in Y$ we want an interval. Its ends are the frames $x,xS$,
and its midpoint is where we have subtracted the full mean. Changing
the choice of $x$ exchanges the ends. This is precisely the unit disk
of $A$ over $[x]$. The bound on the mean holds on the entire open set
$N$. We need no regularity of $U^{-1}(0)$ and no choice of a smaller
neighborhood.

We will use the same attachment when $S$ negates $7H$ directions.
We give the common construction here.

\begin{construction}\label{constr:neighborhood-attachment}
In Set-up~\ref{setup:frames} take dyadic $H\ge2$, $1\le k<H$,
$\nu\in\{5,7\}$ and $D=\nu H+k$. Put $\ell=H-1$, $q=r-1$ and
$m=\dim W=D-L$, with $r$ as follows.
\[
\begin{array}{c|ccc}
 \nu & r & q & m\\ \hline
 5 & 2H & 2H-1 & 3H-k\\
 7 & 3H-1 & 3H-2 & 4H+1-k .
\end{array}
\]
Assume \eqref{eq:paired}, $F$ nowhere
zero and $0<\delta<\min_G\|F\|$. Take $N=\{\|U\|<\delta\}\subset M$
and $Y=N/\langle S\rangle$. The two signs of $U$ make $N$ invariant.
Let $Y_0=M/\langle S\rangle$ and $Q=G/\langle S\rangle$. Write
$A_V,a_V$ for the sign line of $M\to Y_0$ and its class pulled back
to a space $V$ over $Y_0$. For $V=Y$ this gives $A|_Y,a$.
Form
\[
 \mathcal B=M\cup_{N} D(A_Y),\qquad
 p\colon\mathcal P=\mathcal B\times_{Y_0} Q\longrightarrow\mathcal B .
\]
Here $N\to S(A_Y)$ sends $x$ to $[x,1]$. The map
$\mathcal B\to Y_0$ is the quotient on $M$ and the disk projection
followed by inclusion on the other piece. A hat denotes the unit
sphere of $H$ copies of the line. Thus we have a pullback square
\[
\begin{array}{ccc}
 \widehat{\mathcal P}&\xrightarrow{\ \widehat p\ }&\widehat{\mathcal B}\\
 {\scriptstyle\pi_{\mathcal P}}\downarrow&&
                  \downarrow{\scriptstyle\pi_{\mathcal B}}\\
 \mathcal P&\xrightarrow{\ p\ }&\mathcal B .
\end{array}
\]
The vertical fibres are $S^\ell$. We write $\pi=\pi_Y$ as in
Definition~\ref{def:tests}.
\end{construction}

The horizontal fibres are the choices of completion. Indeed $S$ acts
freely on $M$ since it negates the last $r+k$ columns. It commutes
with $H_0=\SO(W)$ since it is scalar on $W$. Thus $Q\to Y_0$ is a
principal right $H_0$-bundle. Choose a local sheet in $M$, then
complete the frame locally to get a bundle chart. Over $M$ its
pullback is $G$, since exactly one of $g,gS$ lies over the specified
sheet. In particular $A_Q$ is the sign line of $G\to Q$. The action
on $\widehat{\mathcal P}$ leaves the sphere coordinate fixed.

We explain the topology used in the attachment. The space $\mathcal B$
is the double mapping cylinder of $M\leftarrow N\to Y$. At parameter
$u$ from $0$ to $1$ its disk radius is $1-u$. The same description
holds after pulling back the bundles, with the corresponding bundles
on the three pieces. In local charts over $Y_0$ this gluing is a
product with a compact manifold, which preserves the quotient map.
These cylinders have CW type, since they are homotopy pushouts of
manifolds. They are path connected since $M$ is path connected, each
interval meets $M$ and the bundle fibres $H_0,S^\ell$ are connected.
The bundles are pulled back from numerable bundles over the compact
manifold $Y_0$. We can thus work on CW models. For the positive-rank
real bundles below we use their canonical mod-two orientations in
Theorems~\ref{thm:thom} and~\ref{thm:gysin}
\cite[Theorems~8.3, 8.5 and 8.7]{bruner2013}
\cite[Theorem~12.2 and the mod-two sequence, pp.~143--145]{milnor1974}.

The inclusion $M\to\mathcal B$ is a cofibration since it is a
pushout of the disk boundary inclusion. Collapsing $M$ gives the
Thom space of $A_Y$. Over $M$ the sheet $x\mapsto[x,1]$ trivializes
the line. Thus the corresponding subspace of $\widehat{\mathcal B}$
is $M\times S^\ell$, and its collapse gives the Thom space of the
line over $\widehat Y$.

\begin{definition}\label{def:neighborhood-thom}
For the \emph{disk attachment} of
Construction~\ref{constr:neighborhood-attachment} write
$\mathcal J$ for the composite
\[
 H^i(Y)\xrightarrow{\ \cong\ }H^{i+1}(\mathcal B,M)
       \longrightarrow H^{i+1}(\mathcal B)
\]
of the line Thom isomorphism and forgetting the relative condition.
We use $\widehat{\mathcal J}$ for the analogous map from
$H^i(\widehat Y)$ to $H^{i+1}(\widehat{\mathcal B})$, with
$M\times S^\ell$ as the subspace.
\end{definition}

\begin{lemma}\label{lem:neighborhood-disk}
In Construction~\ref{constr:neighborhood-attachment} suppose
$a_Y^\ell\ne0$. Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item The sphere bundle $S(rA_{\mathcal P})$ has a section $Z$
agreeing with $F/\|F\|$ over $G$ in the sheet trivialization.
\item We have $\mathcal J(a_Y^i)=a_{\mathcal B}^{i+1}$ for $i\ge0$,
and $\mathcal J$ is injective for $0<i<m$.
\item We have $a_{\mathcal B}^H\ne0$ and $a_{\mathcal P}^H=0$.
The map $\pi_{\mathcal B}^*$ is an isomorphism through degree $\ell$,
and $\pi_{\mathcal P}^*$ is injective in every degree with
$(\pi_{\mathcal P})_!$ surjective.
\end{enumerate}
\end{lemma}

Thus retaining the completion kills the Euler class of $HA$.
This will give us a class of integral one on $\widehat{\mathcal P}$.
After we forget the completion, the nonzero Euler class will tell
us which integral to look for.

\begin{proof}
We construct the section on completions, then compare the two
Euler classes using the disk on one side and the rotation on the other.

\smallskip\noindent\emph{A section on completions.}
On the cylinder over $\pi_M g\in N$ use $g$ to trivialize the line
and put
\[
 Z(g,u)=\frac{F(g)-u\,U(\pi_M g)/2}
              {\|F(g)-u\,U(\pi_M g)/2\|}.
\]
The denominator is at least $\min_G\|F\|-\delta/2>0$. At $u=0$ we
recover the given map on $G$. At $u=1$ the numerator is
$(F(g)-F(gS))/2$. It changes sign under $g\mapsto gS$, exactly the
change of coordinates at the identified end. This proves (i).

\smallskip\noindent\emph{The Euler class on frames.}
The unit section of $A_{\mathcal B}$ on $M$ given by the sheet
extends over the disk by its tautological vector. Pulling back the
Thom class relative to $M$ gives the line Thom class on the disk,
since the vector there is the disk coordinate itself. Forgetting
relativity gives the Euler class, so $\mathcal J(1)=a_{\mathcal B}$.
Multiplication by $a_{\mathcal B}^i$ gives the formula in (ii).
The tower of frames for $M=V_{D,L}$ adds columns on spheres of
dimensions $D-1$ down to $m$. Its homotopy sequences give
$(m-1)$-connectivity. Thus $H^i(M)=0$ for $0<i<m$, and exactness
for $(\mathcal B,M)$ gives injectivity.
Since $0<\ell<m$, we obtain $a_{\mathcal B}^H=\mathcal J(a_Y^\ell)\ne0$.

\smallskip\noindent\emph{Vanishing on completions.}
On $Q$, the rule $[g,v]\mapsto gv$ trivializes
$k\eps\oplus \nu H A_Q$ by the two eigenspaces of $S$. Hence
\[
 1=(1+a_Q)^{\nu H}=(1+a_Q^H)^\nu .
\]
As $\nu$ is odd, degree $H$ gives $a_Q^H=0$, hence $a_{\mathcal P}^H=0$.
In the sphere Gysin sequence multiplication by $a_{\mathcal B}^H$
is injective on $H^0(\mathcal B)$, since $\mathcal B$ is connected.
This gives the asserted isomorphism even in degree $\ell$. On
$\mathcal P$ the Euler multiplication is zero in every degree,
giving the two remaining assertions.
\end{proof}

\subsection{Forgetting a completion}

Choose orthonormal coordinates with $W$ last, so $H_0$ is the last
$\SO(m)$ block. We use Theorem~\ref{thm:frames}
\cite[Chapter~2, Theorems~2.3--2.4 and Remark~2.4, and Chapter~6,
Corollaries~6.5--6.6]{bruner2013} on the groups
$\SO(n)=V_{n,n-1}$ for $n=m,\nu H,D$, all with $n>1$.
We use $a_i$ for a primitive rotation generator and $a$ for the
line class.

\begin{definition}\label{def:neighborhood-coaction}
For a right $\SO(m)$-action $\rho$ on a space $V$ of CW type and
$z\in H^*(V)$ define the \emph{coaction coefficients} $z_I$ by
\[
 \rho^*z=\sum_{I\subseteq\{1,\ldots,m-1\}} z_I\otimes a_I,
 \qquad a_I=\prod_{i\in I}a_i,\qquad a_\varnothing=1.
\]
We call $z$ \emph{coinvariant} if $\rho^*z=z\otimes1$.
\end{definition}

The K\"unneth formula applies since $H_0$ has finite-dimensional
cohomology. The empty coefficient is $z$, by the identity element.
Coinvariance tests the action of a varying completion. Each fixed
element acts trivially on cohomology since $H_0$ is connected.

\begin{lemma}\label{lem:neighborhood-completions}
In Construction~\ref{constr:neighborhood-attachment} assume
$a_Y^\ell\ne0$. Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item There are $X_i\in H^i(\widehat{\mathcal P})$, $1\le i<m$,
with $\rho^*X_i=X_i\otimes1+1\otimes a_i$. We can take
$X_{2^e}=X_1^{2^e}$ for integers $e\ge0$ with $2^e<H$.
The products $X_I=\prod_{i\in I}X_i$ for $I\subseteq\{1,\ldots,m-1\}$
form a basis of $H^*(\widehat{\mathcal P})$ as a module over
$H^*(\widehat{\mathcal B})$ via $\widehat p^*$. This pullback is
injective with image the coinvariants.
\item For every $z\in H^\ell(\widehat{\mathcal P})$ we have
\[
                  z_{\{\ell\}}=(\pi_{\mathcal P})_!z
                  \qquad\text{in }\Ftwo .
\]
\end{enumerate}
\end{lemma}

In degree $\ell$ we can thus read the sphere integral on a completion
orbit. In dimension eleven, a class of integral one on the circle
has coefficient one at $a_1$ on $\SO(5)$.

\begin{proof}
We first obtain lifts from a larger rotation group. We then use them
to recognize pullbacks and to calculate the integral.

\smallskip\noindent\emph{Lifts from the moving columns.}
Recording the images of a fixed orthonormal basis of $J$ gives a bundle
\[
 (S^\ell\times\SO(\nu H))/\{\pm1\}\longrightarrow
                 \widehat Q\longrightarrow V_{D,k}.
\]
Indeed we can complete these $k$ columns locally. Over the original
$k$-frame, $S$ acts by central negation on the remaining rotation
and by the antipodal map on $S^\ell$. The inclusion of this fibre
respects the right $H_0$-action. The base is $(\nu H-1)$-connected
by its column tower. Fibre restriction is an isomorphism through
degree $\nu H-2$ by the Serre spectral sequence. Only column zero
occurs there, and every possible outgoing differential lands in a
positive column of index at most $\nu H-1$. By K\"unneth the same
is true after taking products with $H_0$.

Apply Theorem~\ref{thm:lifts}(i) on this fibre with dyadic scale $H$
and odd multiplier $\nu$. Its right coaction restricts along the
block $H_0\subset\SO(\nu H)$ by Theorem~\ref{thm:frames}. Since
$m-1\le\nu H-2$, we can transport the lifts in degrees $1,\ldots,m-1$
and their coaction identities to $\widehat Q$. Pull back to
$\widehat{\mathcal P}$. We may use powers of $X_1$ at the indicated
indices since $a_1^{2^e}=a_{2^e}$ and taking a power of two preserves
the additive coaction formula.

\smallskip\noindent\emph{The classes from the base.}
On every orbit the $X_i$ restrict to $a_i$, by the coaction formula
at a point. The $X_I$ therefore restrict to a basis on every fibre
of $\widehat p$. This fibre has finite free cohomology over $\Ftwo$,
so Theorem~\ref{thm:leray} \cite[Theorem~4D.1]{hatcher2002} gives
the claimed basis and injectivity. Pullbacks are coinvariant. In an
expansion $\sum_I\widehat p^*u_I X_I$ choose a nonempty $I$ of
maximal size with $u_I\ne0$, if there is one. The coefficient of
$a_I$ in its coaction is $\widehat p^*u_I$, since only supersets of
$I$ can contribute. This proves the converse.

\smallskip\noindent\emph{The coefficient of $a_\ell$.}
In degree $\ell$ every term except a scalar multiple of $X_\ell$
comes from $\mathcal P$. Indeed the base coefficients come from
$\mathcal B$ by Lemma~\ref{lem:neighborhood-disk}(iii), and the
$X_i$ of degree below $\ell$ come from $\mathcal P$ by Gysin.
These terms have integral zero and their products of distinct
indices have zero $a_\ell$ coefficient. Since integration onto
$H^0(\mathcal P)$ is surjective, $X_\ell$ has integral one.
Its $a_\ell$ coefficient is one as well.
\end{proof}

We need a way to recognize coinvariants before passing to the sphere
bundle. For the number of residuals in Theorem~\ref{thm:five-input},
vanishing of the positive squares will suffice.

\begin{lemma}\label{lem:neighborhood-squares}
Let $H\ge2$ be dyadic, $m\ge2H+1$ and $1\le d_0<2H$.
Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item Every nonzero class of degree $d_0$ on $\SO(m)$ has a nonzero
positive square.
\item For any space $V$ of CW type with a continuous right $\SO(m)$-action
and any $\eta\in H^{d_0}(V)$ satisfying $\Sq\eta=\eta$, the class
$\eta$ is coinvariant.
\end{enumerate}
\end{lemma}

The first assertion must deal with sums of products. On a single
generator, for instance, $\Sq^1a_{2H-1}=a_{2H}\ne0$. The point of
the bound on $m$ is that the generator on the right still exists.

\begin{proof}
We realize the squares on the group in a truncated polynomial ring.
We then look at the part of the coaction of highest group degree.

\smallskip\noindent\emph{Detecting a positive square.}
For $n\ge0$ set
\[
 R_n=\Ftwo[t_1,\ldots,t_n]/(t_1^m,\ldots,t_n^m),
 \qquad |t_i|=1,\qquad \Sq t_i=t_i+t_i^2 .
\]
These are the squares on a product of projective spaces. With
$n=m-1$ the rule
\[
                   a_i\longmapsto \sum_{v=1}^{m-1}t_v^i
\]
defines a ring map. It preserves $a_i^2=a_{2i}$, with $a_j=0$ for
$j\ge m$, and these relations suffice since they reduce all products
to the basis of Theorem~\ref{thm:frames}. It respects squares by
$\Sq^j a_i=\binom ij a_{i+j}$ and Cartan. It is injective. In any
nonzero sum of basis monomials choose a set
$I=\{i_1<\cdots<i_u\}$ of maximal size occurring. The coefficient
of $t_1^{i_1}\cdots t_u^{i_u}$ is one. To use $u$ variables one
must assign one factor to each, which specifies exactly $I$ and
the assignment.

For any number of variables, no nonzero homogeneous polynomial of
degree between $1$ and $2H-1$ in this ring is killed by all positive
squares. We induct on the number of variables, starting with the
constant ring. In a putative example of degree $d_0$ let
$t_1^e f_e$ be the term with least exponent of $t_1$ and $f_e\ne0$.
The coefficient of $t_1^e$ after applying $\Sq^j$ is $\Sq^j f_e$, since
the exponent cannot decrease. The induction hypothesis forces
$e=d_0$, so the example is $t_1^{d_0}$. Let $j$ be the largest power
of two dividing $d_0$. Then $\binom{d_0}j$ is odd, by factoring
$(1+T_0)^{d_0}$ into $1+T_0^{2^i}$ for the one-bits of $d_0$.
Also $2H-d_0$ is a positive multiple of $j$, so
$\Sq^j t_1^{d_0}=t_1^{d_0+j}\ne0$ since $d_0+j\le2H<m$.
This proves (i).

\smallskip\noindent\emph{The largest group degree.}
If some part of $\rho^*\eta$ has positive group degree, take the
largest such degree $d_1$. Write that part as
$\sum_v u_v\otimes y_v$ with the $u_v$ linearly independent.
For $j>0$ the part of group degree $d_1+j$ in $\Sq^j\rho^*\eta$
is exactly $\sum_v u_v\otimes\Sq^j y_v$. A smaller group degree
cannot reach $d_1+j$. This sum vanishes by naturality. Thus each
$y_v$ is killed by every positive square, contradicting (i) since
$1\le d_1\le d_0$. Only the empty coefficient remains.
\end{proof}

\subsection{A secondary value supplied by the section}

We now take $\nu=5$, so $q=2H-1$. Assume $a_Y^\ell\ne0$.
We explain what remains to be detected. Suppose we have found
$\eta\in H^q(\mathcal P)$ with $\Sq\eta=\eta$. Since $m\ge2H+1$,
Lemma~\ref{lem:neighborhood-squares} makes $\eta$ coinvariant.
The pullback $\pi_{\mathcal P}^*\eta$ is then coinvariant too.
By Lemma~\ref{lem:neighborhood-completions} there is a unique
$\gamma\in H^q(\widehat{\mathcal B})$ with
\begin{equation}\label{eq:neighborhood-descent}
                \widehat p^*\gamma=\pi_{\mathcal P}^*\eta .
\end{equation}
Injectivity gives $\Sq\gamma=\gamma$. For
$\zeta=(\pi_{\mathcal B})_!\gamma\in H^H(\mathcal B)$ we obtain
\[
    p^*\zeta=(\pi_{\mathcal P})_!\pi_{\mathcal P}^*\eta=0 .
\]
Hence $\widehat p^*\pi_{\mathcal B}^*\zeta=0$ and
$\pi_{\mathcal B}^*\zeta=0$. Gysin and connectedness leave just
two possibilities,
\[
                   \zeta=0\qquad\text{or}\qquad
                   \zeta=a_{\mathcal B}^H .
\]
We will construct $\eta$ from the section $Z$ of
Lemma~\ref{lem:neighborhood-disk} so as to force the second one.
We will need the choices of nullhomotopies for the vanishing squares.

For $H=2$ we use the relation $\Sq^3\Sq^1+\Sq^2\Sq^2=0$ on a class
of degree three. If the inner squares vanish we can choose their
nullhomotopies. Applying the outer squares to these contractions
and comparing with a fixed contraction of the relation gives a class
of degree six. Changing the two choices adds
$\Sq^3 h_1+\Sq^2 h_2$ with $h_1,h_2$ of degrees three and four.
We will have to keep the pair $(h_1,h_2)$, even when we know the sum.

In general let $I_H$ be the powers of two from $1$ to $H$
and put $b_j=2H-j$ for $j\in I_H$.
We use the relation of Section~\ref{sec:06-even}
\[
                   \sum_{j\in I_H}\Sq^{b_j}\Sq^j=0 .
\]
Indeed in the Adem expansion of $\Sq^H\Sq^H$ the coefficient for
$j=0$ is zero. For $1\le j\le H/2$ it is
$\binom{H-j-1}{j-1}$, odd exactly when $j-1$ and $j$ have disjoint
one-bits, that is, when $j$ is dyadic.

We recall the defining systems in these degrees.
Let $\mathcal H(i)=\Sigma^i H\Ftwo$ represent cohomology
in degree $i$. The inner tuple $\theta$ and outer sum $\varphi$ give
\[
 K_0=\mathcal H(q)\xrightarrow{\ \theta\ }
 K_1=\prod_{j\in I_H}\mathcal H(q+j)
 \xrightarrow{\ \varphi\ }K_2=\mathcal H(q+2H).
\]
Fix any stable nullhomotopy of $\varphi\theta$. A defining system
for a class killed by $\theta$ is a lift to the homotopy fibre
$E_\theta$ of $\theta$. Compare its nullhomotopy with the fixed one
as above to get the map $\widehat\varphi\colon E_\theta\to\Omega K_2$
giving the secondary value. On the inclusion
$\iota\colon\Omega K_1\to E_\theta$ this comparison is $\Omega\varphi$,
since there the input is zero. Write $[V_+,-]$ for stable maps, up
to homotopy, from $V$ with a disjoint base point. Exactness of
\[
 [V_+,\Omega K_1]\xrightarrow{\iota_*}[V_+,E_\theta]
       \longrightarrow [V_+,K_0]\xrightarrow{\theta_*}[V_+,K_1]
\]
shows that all lifts differ by the image of $\iota_*$. Writing
$\Phi$ for the set of secondary values on a given input, we obtain
a coset of
\[
 \mathcal I(V)=\sum_{j\in I_H}\Sq^{b_j} H^{q+j-1}(V)
                 \ \subset\ H^{4H-2}(V).
\]
Every tuple of these source degrees is allowed. We can add and
pull back systems with their values, by additivity of composition
and naturality in stable mapping groups.

\begin{lemma}\label{lem:neighborhood-value}
In Construction~\ref{constr:neighborhood-attachment} let $\nu=5$,
$a_Y^\ell\ne0$ and fix a section $Z$ as in
Lemma~\ref{lem:neighborhood-disk}. For the relation above and any
fixed stable nullhomotopy there is a class $\eta\in H^q(\mathcal P)$ with
$\Sq\eta=\eta$ such that for every $x\in H^\ell(\widehat{\mathcal P})$
of integral $(\pi_{\mathcal P})_!x=1$ some $v\in\Phi(\eta)$ satisfies
\begin{equation}\label{eq:neighborhood-value}
 \pi_{\mathcal P}^* v
      =\sum_{j\in I_H}\Sq^{b_j}(x\,\Sq^j x).
\end{equation}
\end{lemma}

Such an $x$ exists by Lemma~\ref{lem:neighborhood-disk}. The right
side uses only primary squares. This particular representative of
the secondary value will let us read one coefficient on $G$.

\begin{proof}
We first compute a restricted secondary value by collapsing a smaller
sphere bundle. We then use $Z$ to account for the part of the value
that comes from the base $\mathcal P$.

\smallskip\noindent\emph{A class on the larger sphere.}
Put $\xi=HA_{\mathcal P}$ and let $p_R\colon R=S(\xi\oplus\xi)
\to\mathcal P$. Include $\widehat{\mathcal P}$ as the first sphere
by $i$, and use the second sphere as the base of a disk bundle.
We have a cofiber sequence
\[
 \widehat{\mathcal P}_+\xrightarrow{\ i\ } R_+
 \xrightarrow{\ \kappa\ }\Th(\pi_{\mathcal P}^*\xi)
 \xrightarrow{\ \tau\ }\Sigma\widehat{\mathcal P}_+ .
\]
Indeed the map from the disk bundle is
\[
            (u',u'')\longmapsto
            (u',\sqrt{1-\|u'\|^2}\,u''),\qquad \|u''\|=1 .
\]
It forgets $u''$ on the boundary and is one-to-one off the
boundary. In bundle charts this is the quotient of compact fibres
giving the sphere of the sum. The boundary inclusion is a
cofibration, and collapsing the first sphere gives the indicated
Thom space.

Let $u_H$ be its degree-$H$ Thom class. For $z$ on the first sphere
the connecting map is
\begin{equation}\label{eq:neighborhood-boundary}
      \tau^*\Sigma z=\pi_{\mathcal P}^*((\pi_{\mathcal P})_!z)\,u_H .
\end{equation}
Indeed the attaching map pulls $z$ to the product of the two spheres
over $\mathcal P$. The disk boundary map there integrates over the
first sphere and multiplies by $u_H$, giving the formula by base
change. In this formula and below, integration commutes with
multiplication by a class from the base. The class extends over
the disk, so multiplication by a cocycle for it commutes with
taking the coboundary of an extension.

Set $\alpha_0=\kappa^*(x u_H)$. It restricts to zero under $i$ and
to the generator on every $S^q$ fibre of $R$. In fact $x$ gives the
top generator on the second $S^\ell$, and collapsing the first
$S^\ell$ induces an isomorphism in degree $q$ since $q-1>\ell$.
Changing $x$ by another choice adds $\pi_{\mathcal P}^*h$ to it by
Gysin. But $(\pi_{\mathcal P}^*h)u_H=\tau^*\Sigma(x\pi_{\mathcal P}^*h)$
by \eqref{eq:neighborhood-boundary}, so $\alpha_0$ is independent
of $x$.

\smallskip\noindent\emph{The vanishing and the restricted choices.}
By Lemma~\ref{lem:neighborhood-disk},
$w(\xi)=1+a_{\mathcal P}^H=1$. Thus $\Sq u_H=u_H$, and integration
for $\xi$ commutes with squares. Indeed squares commute with the
boundary map, and the Thom isomorphism commutes with them by Cartan.
For $j>0$ we get $(\pi_{\mathcal P})_!\Sq^j x=\Sq^j1=0$, so
$\Sq^j x$ comes from $\mathcal P$. Formula~\eqref{eq:neighborhood-boundary}
now gives
\[
       \Sq^j(xu_H)=(\Sq^j x)u_H
                   =\tau^*\Sigma(x\,\Sq^j x).
\]
In particular $\Sq^j\alpha_0=0$ for every $j>0$.

We apply the cofiber comparison of Section~\ref{sec:06-even}.
Here we are in the space case of Theorem~\ref{thm:secondary-cofiber}
\cite[\S2, Proposition~2.1, p.~5]{grant2026} with input $xu_H$
and preimages $\Sigma(x\,\Sq^j x)$ for $j\in I_H$. Indeed
$x\,\Sq^j x$ has degree $2\ell+j=q+j-1$. We have a
homotopy cofiber sequence on pointed CW models, and the inner
squares vanish after $\kappa^*$. On spaces the spectra above give
products of Eilenberg--Mac Lane spaces in positive degrees. The
outer map is an H-map by additivity and the last space is simply
connected since $q+2H>1$. The fixed stable nullhomotopy gives the
one on spaces. By suspension spectrum adjunction, a lift to the
homotopy fibre gives exactly the same choice of paths in this
diagram of spaces. Thus we may use the restricted coset with our
defining systems. The sign disappears over $\Ftwo$.

The full image of $i^*$ is $\pi_{\mathcal P}^*H^*(\mathcal P)$.
Indeed $1,\alpha_0$ restrict to a basis on each $S^q$ fibre, so
Theorem~\ref{thm:leray} makes them a basis over $\mathcal P$.
Now $i^*\alpha_0=0$ and $p_R i=\pi_{\mathcal P}$. Thus the
restricted coset is
\begin{equation}\label{eq:neighborhood-coset}
 i^*\Phi(\alpha_0)
    =\sum_{j\in I_H}\Sq^{b_j}(x\,\Sq^j x)
        +\pi_{\mathcal P}^*\mathcal I(\mathcal P).
\end{equation}
Only sources that extend over $R$ enter this formula.

\smallskip\noindent\emph{The section accounts for the coset.}
Put $\eta=Z^*\alpha_0$, so $\Sq\eta=\eta$. We will show that
$\alpha_0+p_R^*\eta$ has a system with value restricting to zero
under $i$. To see why, regard $Z$ as an isometric inclusion of
$A_{\mathcal P}$ into the trivial $\R^{2H}$, using the metric
to identify the line with its dual. Its image classifies the
line by a map to $\RP^q$. For the tautological line $\lambda$ there,
the inclusion $\lambda\hookrightarrow\R^{2H}$ is itself a unit
section $\sigma$ of $2H\lambda$. Our sphere bundle with its section
is the pullback of $S(2H\lambda)$ with $\sigma$.

Stereographic projection from $\sigma$ identifies each sphere minus
that point with the perpendicular space $\sigma^\perp$. Sending
$\sigma$ to the base point gives a map to $\Th(\sigma^\perp)$.
The pullback of its Thom class gives a class $\omega$ of degree $q$
on $S(2H\lambda)$ with fibre value one and $\sigma^*\omega=0$.
All positive squares of $\omega$ vanish, since
\[
 w(\sigma^\perp)=w(2H\lambda)=1+w_1(\lambda)^{2H}=1
                        \qquad\text{on }\RP^q .
\]
Every secondary value on $\omega$ restricts to zero on the first
$S(H\lambda)$ by dimension. This bundle has dimension
$q+\ell=3H-2<4H-2$.

The bundle map from $R$ preserves the first $H$ coordinates as a
summand, since it uses the same line isometry in each coordinate.
Thus $i$ maps to the very inclusion on which the values vanish.
The pullback of $\omega$ to $R$ is $\alpha_0+p_R^*\eta$.
Both classes have fibre value one and vanish on $Z$, which determines
them by the basis $1,\alpha_0$. Pull back any system for $\omega$
and add the pullback by $p_R$ of a system for $\eta$ with value
$v_0$. This gives a system for $\alpha_0$ with restricted value
$\pi_{\mathcal P}^*v_0$. By \eqref{eq:neighborhood-coset} its
difference from the displayed representative is the pullback of
an element of $\mathcal I(\mathcal P)$. Changing the system on
$\eta$ by the corresponding tuple gives \eqref{eq:neighborhood-value}.
\end{proof}

\subsection{Two sources for one coefficient}

We will compare systems for $\eta$ and $\gamma$. Their inputs agree
on $\widehat{\mathcal P}$ by \eqref{eq:neighborhood-descent}, but
their systems can differ. We read one coefficient of the difference
on $G$, where we have all the rotation generators. For instance,
when $H=4$ and $k=3$ we will read $a_5a_9$. The completion group is
$\SO(9)$, which has no $a_9$. The two products which can change the
coefficient are $a_3a_7$ and $a_3a_5$. Both still exist on $\SO(9)$.
This will let us integrate the change of system over the sphere.

\begin{lemma}\label{lem:neighborhood-integral}
In Construction~\ref{constr:neighborhood-attachment} let $\nu=5$
and $a_Y^\ell\ne0$. Let $\eta$ be as in
Lemma~\ref{lem:neighborhood-value} and let
$\gamma\in H^q(\widehat{\mathcal B})$ satisfy
\eqref{eq:neighborhood-descent}. Then
\[
                      (\pi_{\mathcal B})_!\gamma=a_{\mathcal B}^H .
\]
\end{lemma}

Thus the class on the sphere bundle of frames has nonzero integral
even though its pullback to the sphere bundle of rotations has
integral zero.

\begin{proof}
We calculate the two source coefficients, express their sum by
sphere integration and show that a zero integral for $\gamma$
would force the sum to vanish.

\smallskip\noindent\emph{The change of system.}
Choose $x$ of integral one and a system $\eta'$ with value $v$
as in \eqref{eq:neighborhood-value}. Choose any system $\gamma'$
for $\gamma$, with value $w_0$. This is possible since
$\Sq\gamma=\gamma$. By exactness there is a tuple
$h_j\in H^{q+j-1}(\widehat{\mathcal P})$ such that
\begin{align}
 \pi_{\mathcal P}^*\eta'-\widehat p^*\gamma'
      &=\iota_* (h_j)_{j\in I_H} ,
          \label{eq:neighborhood-systems}\\
 \pi_{\mathcal P}^*v
      &=\widehat p^*w_0+\sum_{j\in I_H}\Sq^{b_j}h_j .
          \label{eq:neighborhood-changes}
\end{align}
The second equation follows by applying $\widehat\varphi_*$
to the first. The first holds in maps to $E_\theta$ and will
give a constraint on the whole tuple.

\smallskip\noindent\emph{The coefficient on $G$.}
Over $G\subset\mathcal P$ choose a fixed point of $S^\ell$ in the
sheet trivialization. This includes $G$ in $\widehat{\mathcal P}$
equivariantly for the right action of $H_0$. Write $[z]^G_{i,j}$
for the coefficient of $a_i a_j$ after this restriction, for
$1\le i<j<D$. Put
\[
 s=H/2,\qquad \ell=2s-1,\qquad
 \alpha=3s-1,\qquad \chi=4s-1,\qquad \beta=5s-1 .
\]
We read $[\ ]^G_{\alpha,\beta}$ in degree
$\alpha+\beta=4H-2$. Both indices are below $D$.
The term $\widehat p^*w_0$ has zero coefficient there. Indeed its
restriction factors through $M$, so it is coinvariant on $G$.
In the coaction of $a_\alpha a_\beta$ we find
$a_\beta\otimes a_\alpha$, since $\alpha<m$. No other product of
distinct indices can give that tensor, by primitivity and block
restriction.

On $G$ the coefficient of $a_\ell$ in $x$ is one. To see it,
restrict further to an $H_0$-orbit and use
Lemma~\ref{lem:neighborhood-completions}(ii). Such a restriction
from $G$ is block restriction, since a translate induces the same
map by connectedness. We now show that
\begin{equation}\label{eq:neighborhood-sources}
       1=[\pi_{\mathcal P}^*v]^G_{\alpha,\beta}
        =[h_H]^G_{\ell,\chi}+[h_s]^G_{\ell,\alpha}.
\end{equation}

\smallskip\noindent\emph{The even indices for $H=2$.}
Here $(\ell,\alpha,\chi,\beta)=(1,2,3,4)$ and $x$ restricts to
$a_1$. In \eqref{eq:neighborhood-value} we have $\Sq^2x=0$.
The other term on $G$ is
\[
       \Sq^3(a_1\Sq^1a_1)=\Sq^3(a_1^3)=a_1^6=a_2a_4 .
\]
We list all source monomials in \eqref{eq:neighborhood-changes}.
Theorem~\ref{thm:frames} and Cartan give
\[
 \begin{array}{c|c|c}
  j & \text{monomial in degree }q+j-1 & \Sq^{b_j}\text{ of the monomial}\\ \hline
  2 & a_4       & 0\\
  2 & a_1a_3    & a_1a_5+a_2a_4\\
  1 & a_3       & a_6\\
  1 & a_1a_2    & a_2a_4 .
 \end{array}
\]
For example $\Sq^2(a_1a_3)=a_1\Sq^2a_3+(\Sq^1a_1)(\Sq^1a_3)$.
The two occurrences of $a_2a_4$ give \eqref{eq:neighborhood-sources}.

\smallskip\noindent\emph{The odd indices for $H\ge4$.}
When $H=4$ the relevant term is
$\Sq^6(a_3\Sq^2a_3)=\Sq^6(a_3a_5)$. Splitting the last increment
as $2+4$ gives $a_5a_9$. We check all the possibilities, including
this case, by listing the single generators that can reach either
index. The entries give the input index and the increment.
\[
 \begin{array}{c|ccc}
   \alpha &(\alpha,0)&(\ell,s)&\\
   \beta  &(\beta,0)&(\chi,s)&(\alpha,2s).
 \end{array}
\]
Indeed to reach $i$ with increment $e$ we need $2e\le i$ and
$\binom{i-e}{e}$ odd. Since $i\equiv-1\pmod s$, the digits of
$i-e$ below $s$ complement those of $e$. Hence $s\mid e$.
The indicated multiples satisfy the binomial test, since
$\ell=2s-1$ and $\chi=4s-1$ contain the bit $s$, and $\alpha$
contains $2s$.

Only products of length two can supply the odd pair under a square.
A repeated index reduces by $a_i^2=a_{2i}$, creating an even index.
It stays even under any further nonzero square, by the binomial
formula, or under another such reduction. Thus longer products
cannot contribute, and a single generator gives at most one generator.

In \eqref{eq:neighborhood-value} the term $j=H$ vanishes by
instability on $x$. For $j<s$ the outer increment exceeds $3s$,
the largest sum in the two rows. At $j=s$ both copies of $x$ must
contribute their singleton $a_\ell$. We get
$a_\ell\Sq^s a_\ell=a_\ell a_\alpha$, and the split $s+2s$ is
the unique one giving $a_\alpha a_\beta$, with coefficient one.
In \eqref{eq:neighborhood-changes} the outer increment $2s$ allows
only $a_\ell a_\chi$ in the basis, since $(\alpha,\alpha)$ repeats
an index. Increment $3s$ allows only $a_\ell a_\alpha$. Larger
increments give nothing. This proves \eqref{eq:neighborhood-sources}
at all scales.

\smallskip\noindent\emph{Integrating the two sources.}
For every $j\in I_H$ put
$k_j=(\pi_{\mathcal P})_!h_j\in H^{\ell+j}(\mathcal P)$.
For $(j,i)=(H,\chi),(s,\alpha)$ we have $\ell<i<m$ and
$\deg h_j=\ell+i$. Thus the coefficients we need are scalars read
on an $H_0$-orbit. More explicitly,
\[
 [h_j]^G_{\ell,i}
   =(h_j)_{\{\ell,i\}}
   =\big((h_j)_{\{i\}}\big)_{\{\ell\}}
   =(\pi_{\mathcal P})_!\big((h_j)_{\{i\}}\big)
   =(k_j)_{\{i\}} .
\]
The second equality compares the coefficient of
$a_\ell\otimes a_i$ for two successive right translations and
their product. Only $a_\ell a_i$ has this coproduct term.
The third uses Lemma~\ref{lem:neighborhood-completions}(ii) in
degree $\ell$. The last uses naturality of integration, since the
action on the sphere bundle covers the one on $\mathcal P$ by
fibrewise isomorphisms. Integration for the product with $H_0$
acts on the first factor by the disk boundary formula. We conclude
\begin{equation}\label{eq:neighborhood-sum}
                 (k_H)_{\{\chi\}}+(k_s)_{\{\alpha\}}=1 .
\end{equation}

\smallskip\noindent\emph{What a zero integral would allow.}
Suppose $\zeta=(\pi_{\mathcal B})_!\gamma=0$. We now use
\eqref{eq:neighborhood-systems} before applying the outer operations.
For $V=\mathcal B,\mathcal P$ use the sphere cofiber sequence
\[
 \widehat V_+\xrightarrow{\ \pi_V\ }V_+
          \longrightarrow\Th(HA_V)
          \xrightarrow{\ \partial_V\ }\Sigma\widehat V_+ .
\]
For any spectrum $E'$ the operation on maps
\[
 [\widehat V_+,E']\longrightarrow[\Th(HA_V),\Sigma E'],
             \qquad f'\longmapsto(\Sigma f')\partial_V
\]
is natural for the pullback by $p$. For ordinary cohomology it
gives the sphere integral multiplied by the Thom class $u_V$.
For a defining system this operation retains the map to the
suspended homotopy fibre.

Apply it to \eqref{eq:neighborhood-systems}. The term from $\eta'$
vanishes by consecutive arrows. The image of $\gamma'$ projects
to $\zeta u_{\mathcal B}=0$ in maps to $\Sigma K_0$. By exactness
it therefore comes from a tuple $(g_j u_{\mathcal B})_j$ by
$(\Sigma\iota)_*$, with
$g_j\in H^{q+j-H}(\mathcal B)$. Pulling back, we find that
$((k_j+p^*g_j)u_{\mathcal P})_j$ maps to zero under
$(\Sigma\iota)_*$. The exact sequence here is induced by
\[
             K_0\xrightarrow{\ \theta\ }K_1
                \xrightarrow{\ \Sigma\iota\ }\Sigma E_\theta
                \longrightarrow \Sigma K_0 .
\]
Hence the tuple is $\theta$ applied to a single class $z u_{\mathcal P}$
with $z\in H^{q-H}(\mathcal P)=H^\ell(\mathcal P)$. Since
$w(HA_{\mathcal P})=1$, the Thom formula gives simultaneously
\[
                  k_j=\Sq^j z+p^*g_j\qquad(j\in I_H).
\]
This used exactness for the full tuple, so it applies to every choice
in \eqref{eq:neighborhood-systems}.

The base terms have zero positive coaction. Instability gives
$\Sq^H z=0$. In $\Sq^s z$ the coefficient of $a_\alpha$ is
$z_{\{\ell\}}$. Indeed we read it on an orbit, where the list for
$\alpha$ gives just $\Sq^s a_\ell=a_\alpha$ for $H\ge4$, and
$\Sq^1 a_1=a_2$ is the only possibility for $H=2$.
But $z_{\{\ell\}}=0$ by Lemma~\ref{lem:neighborhood-completions}(ii)
applied to $\pi_{\mathcal P}^*z$, which integrates to zero. Thus
both terms in \eqref{eq:neighborhood-sum} vanish, a contradiction.
Of the two possibilities for $\zeta$ only $a_{\mathcal B}^H$ remains.
\end{proof}

\subsection{Undoing the line disk attachment}

It remains to pass from $\widehat{\mathcal B}$ to $\widehat Y$.
The line Thom isomorphism shifts the degree by one. We need to undo
the shift even after taking squares. At the upper end of the range,
classes from the frame space can occur in the exact sequence. We
show that their restrictions already extend across the disk.

\begin{lemma}\label{lem:neighborhood-desuspension}
In either case of Construction~\ref{constr:neighborhood-attachment}
suppose $a_Y^\ell\ne0$. Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item The map $\widehat{\mathcal J}$ is injective on
$H^i(\widehat Y)$ for $q-1\le i\le q-1+H$ and is an isomorphism
onto $H^q(\widehat{\mathcal B})$ at $i=q-1$.
\item Suppose $\gamma\in H^q(\widehat{\mathcal B})$ satisfies
\[
 (\pi_{\mathcal B})_!\gamma=a_{\mathcal B}^{q-H+1},
 \qquad \Sq^j\gamma=\binom{q+1}{j}a^j\gamma
                       \quad(1\le j\le H).
\]
Then the unique $y\in H^{q-1}(\widehat Y)$ with
$\widehat{\mathcal J}(y)=\gamma$ satisfies \eqref{eq:angular}
with $t=H$.
\end{enumerate}
\end{lemma}

The integral and the exponent in the square formula both lose
one power of the line class. For the integral this comes from
$\mathcal J(1)=a_{\mathcal B}$. For squares it comes from the
total Stiefel--Whitney class $1+a$ of the attached line.

\begin{proof}
We first determine the kernel of the attachment in the required
degrees. We then commute integration and squares past the attachment.

\smallskip\noindent\emph{Extending the boundary classes.}
The sphere of the attached line over $\widehat Y$ is $N\times S^\ell$.
Its projection to $\widehat Y$ identifies $(x,v)$ with $(xS,-v)$.
By the pair sequence of $(\widehat{\mathcal B},M\times S^\ell)$
the kernel of $\widehat{\mathcal J}$ in degree $i$ is the image
of $H^i(M\times S^\ell)$ under restriction to $N\times S^\ell$,
then the disk boundary map and inverse Thom isomorphism. Indeed
the map of pairs from the attached disk and its sphere induces the
relative isomorphism by collapse. Thus it suffices to extend each
such restriction over the disk.

For $q-1\le i\le q-1+H$ we have $0<i-\ell\le q<m$. By K\"unneth
and the connectivity of $M$ every degree-$i$ class on $M\times S^\ell$
comes from $M$. We claim that each is pulled back from the quotient
of this product by $(x,v)\mapsto(xS,-v)$. Over $\RP^\ell$ the
quotient is the bundle
\[
                \Iso(k\eps\oplus(r+k)\lambda_0,\R^D),
\]
where $\lambda_0$ is the tautological line. Changing the representative
$v$ of $[v]$ reverses exactly the last $r+k$ columns.

To prove the claim we show that restriction from this bundle to a
frame fibre $M$ is surjective. Adjoin the domain lines
$\mu_1,\ldots,\mu_L$ one at a time, each trivial or
$\lambda_0$. Just before adjoining $\mu_j$, let $\xi_j$ be
the orthogonal complement of the preceding images. The next column
is a unit vector of $\mu_j\otimes\xi_j$. For example, at the
first tautological line, $j=k+1$, we have
\[
          (\lambda_0\otimes\xi_{k+1})\oplus k\lambda_0
                       \cong D\lambda_0 .
\]
In general
\[
 (\mu_j\otimes\xi_j)\oplus
           \bigoplus_{1\le i'<j}(\mu_j\otimes\mu_{i'})
                        \cong D\mu_j .
\]
By the Whitney formula all the Stiefel--Whitney classes of
$\mu_j\otimes\xi_j$ come from $\RP^\ell$. Its top class
vanishes since its rank is $D-j+1\ge m+1>\ell$. Gysin gives a
class of integral one at each stage. Its restriction to the tower
over a point of $\RP^\ell$ still has integral one by naturality.
Together with $1$ it therefore restricts to a basis on the sphere
of the new column. Successive applications of
Theorem~\ref{thm:leray} to these spheres show that the products of
the classes restrict to generators of $H^*(M)$.

We can now lift any given class on a slice $M\times\{v\}$ to the
diagonal quotient. Its pullback agrees on the whole product in
degree $i$, since the summand involving the sphere generator vanishes.
Restricting to $N\times S^\ell$ thus gives a pullback from
$\widehat Y$, which extends by disk projection. This proves
injectivity. We also have $H^q(M\times S^\ell)=0$ since
$0<q-\ell<q<m$. Exactness gives surjectivity in (i).

\smallskip\noindent\emph{The integral after desuspension.}
For the $y$ in (ii) we have
\[
             \mathcal J(\pi_! y)
                  =(\pi_{\mathcal B})_!\widehat{\mathcal J}(y).
\]
We check the equality before inverting the Thom isomorphism for
$HA_{\mathcal B}$. Write $\mathcal R=D(HA_{\mathcal B})$ and
$\mathcal R_M=\mathcal R|_M$. Take the boundary for the triple
\[
 \mathcal R\supset\widehat{\mathcal B}\cup\mathcal R_M
                         \supset\mathcal R_M .
\]
Collapsing $\mathcal R_M$ identifies the source with
$H^q(\widehat{\mathcal B},M\times S^\ell)$. Forgetting the condition
over $M$ commutes with this boundary by naturality.

On the attached piece the triple consists of
$D(A_Y)\times_Y D(HA_Y)$, the union of its boundary faces and the
face where the first disk is on its boundary. Write $u_1,u_2$
for the two Thom classes. The relative representative of
$\widehat{\mathcal J}(y)$ is $u_1 y$. The boundary for the
second disk takes it to
\[
                   u_1\,(\pi_!y)\,u_2 .
\]
Indeed $u_1$ extends across the second disk relative to the first
face. Multiplying a cochain extension by its cocycle multiplies
the coboundary by the same cocycle, with the two collared faces
giving the relative cup product. The factor $u_2$ is the restriction
of the Thom class of $HA_{\mathcal B}$. Forgetting the condition over
$M$ therefore gives that Thom class times $\mathcal J(\pi_!y)$.
This proves the equality by the disk definition of integration.

The right side is $a_{\mathcal B}^{q-H+1}=\mathcal J(a_Y^{q-H})$.
As $0<q-H<m$, Lemma~\ref{lem:neighborhood-disk}(ii) gives
$\pi_!y=a_Y^{q-H}$.

\smallskip\noindent\emph{The squares after desuspension.}
By the line Thom formula and naturality,
\[
         \Sq\widehat{\mathcal J}(y)
                      =\widehat{\mathcal J}\big((1+a)\Sq y\big).
\]
The attachment commutes with multiplication by $a$, since the
line extends over $\widehat{\mathcal B}$. By (i) we can compare
each degree through increment $H$ in the hypothesis of (ii).
This gives $(1+a)\Sq y=(1+a)^{q+1}y$ in that range. Dividing
as power series through the same increment gives the required
squares of $y$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:five-input}]
Take $\nu=5$ in Construction~\ref{constr:neighborhood-attachment}.
If $a_Y^{H-1}=0$, including when $N$ is empty, take $y=0$.
Otherwise Lemma~\ref{lem:neighborhood-disk} supplies the section
and Lemma~\ref{lem:neighborhood-value} supplies $\eta$.
By Lemmas~\ref{lem:neighborhood-squares}
and~\ref{lem:neighborhood-completions}, \eqref{eq:neighborhood-descent}
gives $\gamma$ with all positive squares zero.
Lemma~\ref{lem:neighborhood-integral} gives its integral
$a_{\mathcal B}^H$. Since $q-H+1=H$ and
$(1+a)^{q+1}=1+a^{2H}$, these are exactly the hypotheses of
Lemma~\ref{lem:neighborhood-desuspension}(ii). It gives
\eqref{eq:angular} over the original $Y$.
\end{proof}

For $H=2$, $k=1$, $D=11$, the class on $\widehat{\mathcal B}$ has
degree three and integral $a_{\mathcal B}^2$ when $a_Y\ne0$.
In all cases the class on the circle bundle $\widehat Y$ has
degree two and satisfies
\[
                  \pi_!y=a,\qquad \Sq^1 y=ay,\qquad
                  y^2=\Sq^2 y=a^2y=0 .
\]
Here $a^2$ pulls back to zero by Gysin. Since $N$ contains every
zero of $U$, Theorem~\ref{thm:norm} now requires a relative class
of degree ten with absolute image $b^4(ac)^3$ satisfying all four
square conditions in \eqref{eq:test}. It remains to rule out that
class. For the residual of Proposition~\ref{prop:frames} this will
force a zero of $F$, hence by Proposition~\ref{prop:residual} a
single rotation fitting all fifteen labels.
\section{Testing a relative class by reflections}\label{sec:10-reflections}

For fifteen labels in dimension eleven the norm predicts a relative
class of degree ten if there is no fit. Take an admissible configuration
and a smooth odd $f$. We have $H=2$, $k=1$ and $r=4$.
In Set-up~\ref{setup:frames} we choose a line $J$ perpendicular to the
first ten vectors and a six-plane $E$ containing $J$ and the last five.
On a frame beginning with the image of a unit vector of $J$, the right
action of $S$ fixes the first column and negates the other five.
The rotation $T=2ee^t-I$, with $e$ a unit vector in $E^\perp$, negates
all six columns. The signs on the paired error are $U(xS)=U(x)$ and
$U(xT)=-U(x)$. We need no sign rule for $F(gT)$.

Indeed, if there is no fit, Propositions~\ref{prop:residual}
and~\ref{prop:frames} give \eqref{eq:paired} with $F$ nowhere zero.
Choose $0<\delta<\min_G\|F\|$. Theorem~\ref{thm:five-input} gives
\eqref{eq:angular} for the invariant open set $\{\|U\|<\delta\}$.
It contains all the zeros of $U$, so Theorem~\ref{thm:norm} applies
with $q=3$ and $t=2$.
In the pair of Definition~\ref{def:tests} we have
\[
 V=B\oplus5C,\qquad X=\Iso(V,\R^{11}),\qquad
 \cylpair=\Cyl(X\to BK).
\]
With $\wpoly=(1+b)^4(1+a)^3(1+c)^3$ we must have
$P\in H^{10}(\cylpair,X)$ satisfying
\[
 \absmap(P)=p=b^4(ac)^3,\qquad
 \Sq^j P+[\wpoly]_jP\in(ac)^2H^*(\cylpair,X)
 \quad(1\le j\le4).
\]

Why keep the relative class? In $H^*(\cylpair)=H^*(BK)=\Ftwo[a,c]$
we already have $\Sq p=\wpoly p$ by Cartan. Also $p$ has a relative
lift. To see this, observe that over $X$ the image of $V$ has a
complement of rank five. Its sixth Stiefel--Whitney class vanishes.
On the base we compute
\[
 [w(V)^{-1}]_6
 =\left[\frac{(1+c)^3}{(1+b)(1+c^8)}\right]_6
 =b^6+b^5c+b^4c^2+b^3c^3=b^3a^3 .
\]
Multiplication by $bc^3$ gives $p$. Thus $p|_X=0$, and exactness gives
a lift. We shall prove that every lift fails at least one of the
square identities.

We compare the two ends of a path in the cylinder. The path starts
at a frame and ends at a rotation of it. Varying the rotation gives a
list of coefficients of $P$. We shall see that its absolute image
forces at least one of these coefficients to survive modulo the allowed
errors. Its squares force all the same coefficients to vanish.

\subsection{The two ends of the path}

\begin{definition}\label{def:reflections-difference}
Let $V$ be a Euclidean $L$-plane bundle over a connected CW complex
$B_0$, with $1\le L<D$. Put $m=D-L$ and write
\[
 p_0\colon X_0=\Iso(V,\R^D)\longrightarrow B_0,\qquad
 \cylpair_0=\Cyl(p_0),\qquad \omega_j=[w(V)^{-1}]_j ,
\]
with $\omega_j=0$ for $j<0$. We identify absolute cohomology of the
cylinder with $H^*(B_0)$. For $g\in\SO(D)$ and $\phi\in X_0$ go from
$\phi$ to $p_0(\phi)$ along the cylinder and return along the segment
to $g\phi$. Pullback along this map of pairs
\[
 ([0,1],\{0,1\})\times\SO(D)\times X_0
     \longrightarrow(\cylpair_0,X_0)
\]
followed by desuspension defines the \emph{rotation difference}
$\Delta\colon H^j(\cylpair_0,X_0)\to H^{j-1}(\SO(D)\times X_0)$.

For a line $\ell$ in $\R^D$ let $s_\ell$ negate $\ell$ and fix its
orthogonal complement. Fix a line $\ell_0$ and put
$g_\ell=s_\ell s_{\ell_0}$. Restriction of $\Delta$ along
$\ell\mapsto g_\ell$ gives the \emph{reflection difference} $\sigma$.
Let $x$ be the first class of the tautological line on $\RP^{D-1}$.
For $P\in H^j(\cylpair_0,X_0)$ write
\[
 \sigma(P)=\sum_{i=0}^{D-1}x^i Z_i(P)
       \quad\text{in } H^*(X_0)[x]/(x^D),\qquad
 Z_i(P)\in H^{j-1-i}(X_0).
\]
\end{definition}

These rotations act on the left, on the target of the isometry.
They commute with the changes of source used to form $X$.

\begin{lemma}\label{lem:reflections-difference}
In Definition~\ref{def:reflections-difference} let
$\rho(g,\phi)=g\phi$ and let $\partial$ denote the connecting map
from $H^*(X_0)$ for the cylinder pair. Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item Both differences are natural under base change, are
$H^*(B_0)$-linear and commute with Steenrod squares. We have $Z_0=0$
and $\Delta(\partial z)=\rho^*z+\operatorname{pr}_2^*z$ for every
$z\in H^*(X_0)$.
\item Each $Z_i$ preserves the filtration by base skeleta and induces
a map of bidegree $(0,-1-i)$ from the relative Serre spectral sequence
to the absolute one. On fibre cohomology it takes the coefficient of
$x^i$ in the difference on the fibre pair.
\end{enumerate}
\end{lemma}

In particular, adding a boundary to a lift changes its reflection
difference by the sum of two ordinary pullbacks.

\begin{proof}
The paths lie over single base points, and desuspension commutes with
squares. At $\ell_0$ we can contract the path to its starting point
by shortening both segments equally. For a boundary, naturality reduces
the computation to the connecting map of the interval relative to its
ends. After desuspension this adds the two endpoint values over $\Ftwo$.

The same path map acts over each skeleton and each successive pair of
skeleta. The interval isomorphism and the decomposition in powers of
$x$ are given by exterior products with fixed classes. They commute
with the connecting maps for the skeleta. Thus the coefficient maps
act on the spectral sequences, losing one fibre degree for the interval
and $i$ more for $x^i$. Trivializing over a cell gives the stated
fibre map.
\end{proof}

For instance, take the predicted $P$ in dimension eleven. Then
$\sigma(P)$ has degree nine, so $Z_{10}(P)=0$. In the first square,
the coefficient of $x^{10}$ is
\[
 \Sq^1 Z_{10}(P)+\binom91 Z_9(P)=Z_9(P).
\]
On the other side $[\wpoly]_1 Z_{10}(P)=0$, and a multiple of $(ac)^2$
cannot contribute in degree zero. Thus $Z_9(P)=0$. We shall return
to the smaller powers of $x$ once we know which of them matter.

\subsection{Relative classes from a line in the frame}

The complement of the frame accounts for the vanishing of $\omega_j$
on $X_0$ when $j>m$. We want lifts of these classes whose differences
we can compute. We restrict the frame to one line of its domain and
then integrate over all choices of the line.

\begin{lemma}\label{lem:reflections-classes}
In Definition~\ref{def:reflections-difference} there are classes
$t_j\in H^j(\cylpair_0,X_0)$ for all $j>m$, natural under base change,
with the following properties.
\begin{enumerate}[label=(\roman*)]
\item For the generators of Theorem~\ref{thm:frames} we have
\[
 \absmap(t_j)=\omega_j,\qquad
 \Delta(t_j)=\sum_{i=1}^{D-1}a_i\otimes p_0^*\omega_{j-1-i},\qquad
 Z_i(t_j)=p_0^*\omega_{j-1-i}\quad(1\le i<D).
\]
\item On the fibre pair $(\operatorname{cone} V_{D,L},V_{D,L})$
the restriction of $t_{i+1}$ is $\partial a_i$ for $m\le i<D$.
Under $(\ell,\phi)\mapsto g_\ell\phi$ on the frame fibre, $a_i$
pulls back to $a_i+x^i$.
\end{enumerate}
\end{lemma}

The power $x^{j-1}$ thus has coefficient one when $m<j\le D$.
All smaller powers have coefficients from the base.

\begin{proof}
We integrate a relative Euler class over the lines of $V$. To compute
the difference we glue the two ends of the path and read the coefficient
of the circle class.

\smallskip\noindent
\emph{Integration gives the absolute image.}
Pull the projective bundle of $V$ to the cylinder pair. Write $\lambda$
for the tautological line, $y=w_1(\lambda)$ and $p$ for the projective
projection. The classes $1,y,\ldots,y^{L-1}$ restrict to a basis on
each $\RP^{L-1}$, finite and free over $\Ftwo$. Thus
Theorem~\ref{thm:leray} \cite[Theorem~4D.1]{hatcher2002} applies over
both spaces. The same basis works over the relative groups by comparing
the two exact sequences of pairs under multiplication by these classes.
Let $p_!$ extract the coefficient of $y^{L-1}$. This commutes with
pullback and with the interval desuspension, since $y$ comes from
the projective bundle over $B_0$.

The quotient of $p^*V$ by $\lambda$ has rank $L-1$. Taking degree $L$
in $w(V)/(1+y)$ gives
\[
 y^L+w_1(V)y^{L-1}+\cdots+w_L(V)=0.
\]
Thus $p_!y^L=w_1(V)$ and $p_!y^{L+1}=w_1(V)^2+w_2(V)$.
Multiplying the relation by successive powers of $y$ gives the
recursion for the inverse of $w(V)$, with $p_!y^{L-1}=1$ and lower
powers integrating to zero. Hence $p_!y^{L-1+d}=\omega_d$ for $d\ge0$.

Over the projective bundle above $X_0$ we have the unit section $\phi|_\lambda$ of
$\operatorname{Hom}(\lambda,\R^D)$. Extend it by scaling to zero at
$B_0$ and pull back the Thom class to obtain a relative Euler class
$\mathcal E$. Here and below we use Theorem~\ref{thm:thom}
\cite[Theorems~4D.8 and~4D.10]{hatcher2002}
\cite[Theorems~8.3 and~8.7]{bruner2013} for real bundles of positive rank with
their canonical mod-two orientations. We can work over CW models
throughout, since the bundles over $B_0$ have compact manifold fibres
and the cylinders retract to their bases. Forgetting the boundary
condition, we can deform the section to zero. Thus the absolute image
of $\mathcal E$ is $y^D$, the top class of $D\lambda$. Set
\[
 t_j=p_!\bigl(y^{j-m-1}\mathcal E\bigr).
\]
Its degree is $j$ and its absolute image is $p_!y^{L-1+j}=\omega_j$.

\smallskip\noindent
\emph{Clutching computes the difference.}
Write $v$ for the generator on $S^1$. Glue a trivial $D$-plane at the
ends of the interval by $g$, varying $g$ in $\SO(D)$, and denote the
bundle on $S^1\times\SO(D)$ by $\xi_g$. It is trivial on a slice and
oriented, so
\[
 w(\xi_g)=1+v\sum_{i=1}^{D-1}\alpha_i,\qquad
 \alpha_i\in H^i(\SO(D)).
\]
Each $\alpha_i$ is primitive. Indeed, for two clutching matrices $g,g'$
the matrix $\operatorname{diag}(gg',I)$ deforms to
$\operatorname{diag}(g,g')$. In the product of the two block matrices
we conjugate the second by a quarter turn interchanging the blocks,
starting at angle zero. The Whitney product formula and $v^2=0$
give primitivity. The same deformation works for two reflections.
Clutching by $s_\ell$ tensors the varying line with the nontrivial
circle line and leaves its perpendicular unchanged. For $s_{\ell_0}$
the line is fixed. We obtain
\[
 w(\xi_{g_\ell})
 =\frac{1+x+v}{1+x}(1+v)
 =1+v(x+x^2+\cdots+x^{D-1}).
\]
Thus $\alpha_i$ restricts to $x^i$.

We use Theorem~\ref{thm:frames}
\cite[Chapter~2, Theorems~2.3--2.4 and Remark~2.4]{bruner2013}
over $\Ftwo$ for $1\le L<D$ and for $D-1$ columns, since $D\ge2$.
In the squarefree basis on $\SO(D)$ a product of two or more generators
has a coproduct term separating one factor from the rest. No other
basis product gives that tensor. Thus the primitive subspace in
degree $i$, $1\le i<D$, is spanned by $a_i$, and the nonzero test
on $\RP^{D-1}$ gives $\alpha_i=a_i$.

The sections at the ends of our path are $\phi|_\lambda$ and
$g\phi|_\lambda$. Gluing identifies them and gives a section of
$\operatorname{Hom}(\lambda,\xi_g)$ nonzero on the gluing slice.
Collapsing that slice gives the same quotient as collapsing both
ends of the interval product together. The relative Euler class
therefore pulls back on cutting the circle to the original interval
class. By K\"unneth, forgetting the slice identifies relative cohomology
with the summand multiplied by $v$. Desuspension extracts its coefficient.

The absolute Euler class of the glued bundle is
\[
 w_D\bigl(\operatorname{Hom}(\lambda,\xi_g)\bigr)
   =\sum_{h=0}^D y^{D-h}w_h(\xi_g).
\]
Indeed, successive projective bundles split $\xi_g$ into lines with
injective pullback by Theorem~\ref{thm:leray} as above. Tensoring adds
$y$ to each first class. The coefficient of $v$ is consequently
$\sum_{i=1}^{D-1}y^{D-1-i}a_i$. After multiplication by $y^{j-m-1}$
the exponent is $L-1+j-1-i$. Applying $p_!$ proves both difference
formulas.

\smallskip\noindent
\emph{The fibre classes are the frame generators.}
On a fibre the cylinder is a cone, so $t_{i+1}$ restricts to
$\partial z$ for a unique $z\in H^i(V_{D,L})$, since $i\ge m\ge1$.
By Lemma~\ref{lem:reflections-difference} the orbit map from $\SO(D)$
at the standard frame pulls $z$ back to $a_i$. This map forgets
columns and is injective on cohomology by the two squarefree bases of
Theorem~\ref{thm:frames}. Thus $z=a_i$ on the frame fibre, and the
endpoint formula gives the asserted reflection action.
\end{proof}

\subsection{The filtration over the base}

The restriction of a relative class to the fibre pair specifies a
class on the frame fibre. Its absolute image tells us the transgression
of that class.

\begin{lemma}\label{lem:reflections-filtration}
In Definition~\ref{def:reflections-difference} put $R_0=H^*(B_0)$ and
$M_0=V_{D,L}$. Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item For $X_0$ and $(\cylpair_0,X_0)$ the Serre second pages in
bidegree $(p,q)$ are respectively
\[
 R_0^p\otimes H^q(M_0),\qquad
 R_0^p\otimes\widetilde H^{q-1}(M_0).
\]
In the absolute sequence each $a_i$ with $m\le i<D$ survives to
page $i+1$ and $d_{i+1}a_i$ is represented by $\omega_{i+1}$.
The map $p_0^*$ is an isomorphism in degrees less than $m$.
\item Suppose $m\le i_0<D$, $\omega_{i_0+1}$ is a nonzero divisor
in $R_0$, and for each $m\le i<D$ other than $i_0$ there is
$Y_i\in H^i(X_0)$ restricting to $a_i$ on the fibre.
Then $H^*(X_0)$ is free over $R_0/(\omega_{i_0+1})$ via $p_0^*$,
with basis the squarefree products of these $Y_i$, including $1$.
\end{enumerate}
\end{lemma}

In (ii) the one missing generator imposes exactly one relation on
the base. We can therefore compare coefficients of the products in
cohomology itself.

\begin{proof}
We first identify the fibre terms and their differentials. We then
pass from the resulting filtration to the asserted module basis.

\smallskip\noindent
\emph{The fibre terms and transgressions.}
The classes $\partial a_i$ on the fibre pair are restrictions of the
global $t_{i+1}$ by Lemma~\ref{lem:reflections-classes}. Transport
therefore fixes each $a_i$, hence all their products. The system for
the pair is the suspension of the reduced fibre cohomology system.
Trivializing over the cells gives the two second pages. In particular
the relative groups vanish through degree $m$, since the first positive
degree on $M_0$ is $m$ by Theorem~\ref{thm:frames}. The isomorphism
below $m$ follows from the exact sequence of the pair.

We use normalized cochains. In degree $j$ the cylinder pair has the
cochain model
\[
 C^j(B_0)\oplus C^{j-1}(X_0),\qquad
 (u_0,u_1)\longmapsto (d u_0,p_0^*u_0+d u_1).
\]
Indeed, the cone of restriction from the cylinder to $X_0$ computes
relative cohomology by surjectivity of cochain restriction. Pullback
from $B_0$ to the cylinder induces an isomorphism on cohomology and
hence on the cones. The second entry represents the connecting map
when the first is zero. Right multiplication by a base cocycle acts
on the two entries by that cocycle and its pullback.

Represent $t_{i+1}$ by $(u_0,u_1)$. Then $[u_0]=\omega_{i+1}$ and
$u_1$ restricts to $a_i$ on the fibre. Choose $u_0$ vanishing on the
$i$-skeleton, possible since that skeleton has zero cohomology in
degree $i+1$. When we change $u_0$ by $d v_0$ we add $p_0^*v_0$ to
$u_1$. Thus $u_1$ is closed over the $i$-skeleton and its differential
on the next cells is $p_0^*u_0$. This gives the claimed transgression
by the definition of the filtered differential. No differential enters
column zero.

\smallskip\noindent
\emph{One transgression gives the module basis.}
Under (ii) all other generators lift. By the product rule there is
no differential before page $i_0+1$. On that page each basis product
containing $a_{i_0}$ maps to the product with that factor removed
times $\omega_{i_0+1}$. The products after removal are distinct,
and multiplication by $\omega_{i_0+1}$ is injective. The next page
is free on the remaining products over $R_0/(\omega_{i_0+1})$.
Their lifts make all later differentials zero.

The class $\omega_{i_0+1}$ already vanishes on $X_0$ by the absolute
image formula. Sending the formal basis products to the products of
the $Y_i$ thus defines a module map over the quotient ring. Filter
the source by degree of the base coefficient. This map induces the
isomorphism just computed on associated graded groups. Both filtrations
are finite in each degree, so the map is an isomorphism.
\end{proof}

\subsection{A coefficient forced by the absolute image}

In dimension eleven our calculation of $[w(V)^{-1}]_6$ gives the
particular lift $bc^3t_6$ of $p$. Its coefficient at $x^5$ is
$bc^3=ac^3+c^4$ by Lemma~\ref{lem:reflections-classes}. This survives
modulo $(ac)^2$, since we are still in degree four, below $m=5$,
by Lemma~\ref{lem:reflections-filtration}(i). Another lift can differ
by a boundary. Could all the coefficients from $x^5$ on disappear
after such a change?

We return to $BK$ with $a,b$ the classes of the independent characters of
Set-up~\ref{setup:frames}. We use $a,c$ as coordinates, with $b=a+c$.
For dyadic $H\ge2$, $1\le k<H$, $D=5H+k$ and $r=2H$ write
\[
 u=H-k,\qquad D=6H-u,\qquad
 V=kB\oplus(2H+k)C,\qquad m=D-\rank V=2H+u.
\]
In $R=\Ftwo[a,c]$ let $\mathfrak e$ be the ideal generated by $(ac)^H$.
We use the same notation for the ideal it generates after pullback.
To remove these errors we pass to $S(HA)$. On this sphere bundle
$a^H$ vanishes. If the absolute image of a relative class is $a^H h$,
we can still recover $h$ on $X$ by sphere integration.

\begin{lemma}\label{lem:reflections-detection}
Let $H\ge2$ be dyadic, $1\le k<H$, $D=5H+k$ and $r=2H$ in
Definition~\ref{def:tests}. Use the coefficients of
Definition~\ref{def:reflections-difference} for $X\to BK$.
Put $m=D-r-2k$, $R=\Ftwo[a,c]$ and $\mathfrak e=((ac)^H)$.
Let $\nu\ge0$ and $h\in R^\nu$. Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item If $h|_X\in\mathfrak e H^*(X)$, then $h\in(a^H,c^{4H})$.
\item If $P'\in H^{H+\nu}(\cylpair,X)$ has
$\absmap(P')=a^Hh$ and $Z_i(P')\in\mathfrak e H^*(X)$ for every
$m\le i<D$, then $h\in(a^H,c^{4H})$.
\end{enumerate}
\end{lemma}

For fifteen labels $h=p/a^2=b^4ac^3$ reduces to $ac^7$ modulo
$(a^2,c^8)$. Thus some coefficient from $Z_5$ through $Z_{10}$
must survive modulo $(ac)^2$, for every lift of $p$.

\begin{proof}
We choose relative classes whose coefficients separate the frame
generators. Over the sphere bundle all but one become boundaries.
We recover $h|_X$ by integration and use the resulting basis to show
that this integral must vanish under the hypothesis of (ii).

\smallskip\noindent
\emph{Separating the generators.}
Use $u=H-k$ and the bundle $V$ above. With the classes of
Lemma~\ref{lem:reflections-classes}, for $m\le i<D$ put
\[
 \tau_{i+1}=\sum_{j=m+1}^{i+1}w_{i+1-j}(V)t_j ,
 \qquad \omega=\frac1{w(V)},\qquad
 \omega_{\le m}=\sum_{j=0}^m\omega_j .
\]
For example, $\tau_{m+2}=t_{m+2}+w_1(V)t_{m+1}$ has coefficient
$Z_m$ equal to $\omega_1+w_1(V)=0$, and $Z_{m+1}=1$.
In general Lemma~\ref{lem:reflections-classes} gives
\[
 Z_d(\tau_{i+1})=\delta_{di}\quad(m\le d<D),\qquad
 \sum_{i=m}^{D-1}\absmap(\tau_{i+1})=1+w(V)\omega_{\le m}.
\]
Indeed, the first convolution takes degree $i-d$ of $w(V)\omega$.
The second gives $w(V)(\omega-\omega_{\le m})$, of degree at most
$\rank V+m=D$. All the $Z_d(\tau_{i+1})$ come from the base, even
for $d<m$.

\smallskip\noindent
\emph{Passage to the sphere kills the errors.}
Let $\pi_0\colon B_*=S(HA)\to BK$ and pull back the cylinder pair to
$(\cylpair_*,X_*)$ over $B_*$. Write $\pi_X\colon X_*\to X$ for the
sphere projection and $\pi^*$ for pullback on the pair. The bundle
$HA$ has rank $H>0$ and mod-two Euler class $a^H$ over the CW base
$BK$. By Theorem~\ref{thm:gysin}
\cite[Theorem~12.2 and the mod-two sequence on p.~144]{milnor1974},
we have $H^*(B_*)=R/(a^H)$, since $a^H$ is a nonzero divisor in $R$.
In particular $\mathfrak e$ pulls back to zero.

Using $(1+b)^H=1+b^H$ and $1+c^H=1+b^H+a^H$, we find
\[
 \omega=
 \frac{(1+b)^u(1+c)^u}{1+c^{4H}}
 \left(1+\frac{a^H}{1+b^H}\right).
\]
Indeed the powers of $1+b$ and $1+c$ in the denominator of
$1/w(V)$ are $H-u$ and $3H-u$. Since $2u\le m<4H$, modulo $a^H$
we have
\[
 \omega_{\le m}=(1+b)^u(1+c)^u=(1+c^{4H})\omega,\qquad
 1+w(V)\omega_{\le m}=c^{4H}.
\]
Thus $\absmap(\pi^*\tau_{4H})=\omega_{4H}|_{B_*}=c^{4H}$.
This is a nonzero divisor in $\Ftwo[a,c]/(a^H)$, and $m<4H\le D$.
For $m\le i<D$, $i\ne4H-1$, exactness gives $Y_i\in H^i(X_*)$
with $\partial Y_i=\pi^*\tau_{i+1}$. Only $t_{i+1}$ in $\tau_{i+1}$
has coefficient of degree zero. Hence $Y_i$ restricts to $a_i$.
The base $B_*$ is connected since $H\ge2$, and we use a CW model
for it. Lemma~\ref{lem:reflections-filtration}(ii) gives a free basis
of squarefree products of the $Y_i$ over
\[
                         R/(a^H,c^{4H}).
\]
In particular the coefficient of $1$ detects this entire quotient.
Pulling the hypothesis of (i) back to $X_*$ now proves (i).

\smallskip\noindent
\emph{Integration recovers the remaining factor.}
Since $\pi^*P'$ has zero absolute image it is a boundary. We claim
that we can choose $z$ with
\begin{equation}\label{eq:reflections-integral}
 \partial z=\pi^*P',\qquad (\pi_X)_!z=h|_X .
\end{equation}
Choose cocycles $e_0,h_0$ for $a^H,h$. In the cone model of the proof
of Lemma~\ref{lem:reflections-filtration} represent $P'$ by
$(e_0h_0,\gamma)$ with $d\gamma=(e_0h_0)|_X$. We may prescribe the first
entry since it represents $\absmap(P')$. The disk bundle of $HA$
is the mapping cylinder of $\pi_0$. Represent its Thom class by
$(e_0,\theta)$, possible by Theorem~\ref{thm:thom} since its absolute
image is $a^H$. Thus $d\theta=\pi_0^*e_0$. On $X_*$ take
\[
              z=\bigl[\pi_X^*\gamma+\theta|_{X_*}\,\pi_X^*(h_0|_X)\bigr].
\]
Both summands have differential $\pi_X^*((e_0h_0)|_X)$, so their sum
is closed. In the cylinder pair over $B_*$, adding
the coboundary of $(\theta\,\pi_0^*h_0,0)$ to $\pi^*(e_0h_0,\gamma)$
gives the boundary of $z$. In the disk pair over $X$, adding the
coboundary of $(\gamma,0)$ to the representative of the boundary of $z$
gives
\[
              \bigl((e_0h_0)|_X,\theta|_{X_*}\,\pi_X^*(h_0|_X)\bigr).
\]
This is the Thom class times $h|_X$. Inverse Thom is precisely the
last step of sphere integration, proving \eqref{eq:reflections-integral}.

\smallskip\noindent
\emph{The reflection coefficients detect every positive length.}
Under the reflection family each $Y_i$ pulls back to $Y_i$ plus
$\sigma(\pi^*\tau_{i+1})$ by Lemma~\ref{lem:reflections-difference}.
This added polynomial has base coefficients, with coefficient
$\delta_{di}$ at $x^d$ for $m\le d<D$.
By the hypothesis of (ii), $Z_d(\partial z)=0$ in this range.

Write $Y_I=\prod_{j\in I}Y_j$ for a basis product. Suppose a product
of positive length occurs in $z$. Choose one of maximal length, say
$Y_I$, and take $i\in I$. In the reflection difference all unchanged
products cancel. To leave $Y_{I\setminus\{i\}}$ we must replace exactly one factor
in a product of maximal length. At $x^i$ only replacement of $Y_i$
contributes, with coefficient one. Thus $Z_i(\partial z)$ contains
the chosen nonzero coefficient, a contradiction.
It follows that $z$ comes from $R$, hence pulls back from $X$.
Its sphere integral is zero by exactness in Theorem~\ref{thm:gysin}
for the pullback of $HA$ to $X$. Equation~\eqref{eq:reflections-integral}
gives $h|_X=0$, so (i) proves (ii).
\end{proof}

\subsection{Reading the square identities}

For the test of Definition~\ref{def:tests} write $\mathcal T^j$ for
the part raising degree by $j$ in
\[
                        \mathcal T=\wpoly^{-1}\Sq .
\]
The inverse is taken degree by degree. The ideal $\mathfrak e=((ac)^H)$
is stable under squares, since
$\Sq((ac)^H)=(ac)^H(1+a)^H(1+c)^H$.
By Lemma~\ref{lem:reflections-difference} we can apply $\sigma$ to
\eqref{eq:test} and then multiply by $\wpoly^{-1}$. In each degree
this only adds base multiples of errors of the same or lower increment.
We obtain
\begin{equation}\label{eq:reflections-errors}
 \mathcal T^j\sigma(P)\equiv0\pmod{\mathfrak e}
              \quad(1\le j\le2t)
              \qquad\text{in }H^*(X)[x]/(x^D).
\end{equation}

\smallskip\noindent
\emph{The calculation in dimension eleven.}
Write $Z_i=Z_i(P)$, of degree $9-i$. By
Lemma~\ref{lem:reflections-filtration}(i) we can read degrees below
$m=5$ in $\Ftwo[a,c]$. Through increment two we have
$\wpoly^{-1}=(1+a)(1+c)$, since
$\wpoly(1+a)(1+c)=((1+b)(1+a)(1+c))^4$.
Thus
\[
 \mathcal T^1 z=\Sq^1 z+bz,\qquad
 \mathcal T^2 z=\Sq^2 z+b\Sq^1 z+ac z.
\]
We know $Z_{10}=Z_9=0$. Put $Z_8=\alpha a+\beta c$ with
$\alpha,\beta\in\Ftwo$. At $x^8$ the first two equations of
\eqref{eq:reflections-errors} give
\[
 0=\mathcal T^1 Z_8+7Z_7,\qquad
 0=\mathcal T^2 Z_8+7\mathcal T^1 Z_7+15Z_6 .
\]
The coefficients $7$ and $15$ are $\binom71$ and $\binom62$.
There is no error in degrees two and three. We get
$Z_7=(\alpha+\beta)ac$ and $\mathcal T^1 Z_7=0$, since
$\Sq^1(ac)=bac$. Also $\mathcal T^2 a=ba^2+a^2c=a^3$ and
$\mathcal T^2 c=c^3$. Hence
\[
                         Z_6=\alpha a^3+\beta c^3.
\]
The fourth equation at $x^{10}$ gives a second value for $Z_6$.
Dropping the terms from $Z_{10},Z_9$ leaves
\[
 0=\binom82\mathcal T^2 Z_8+\binom73\mathcal T^1 Z_7+\binom64 Z_6
   =Z_6 .
\]
Thus $\alpha=\beta=0$. At $x^9$ in the same equation only
$\binom54 Z_5$ remains. Here the degree is four, so we conclude
$Z_5\equiv0$ modulo $(ac)^2$. This is enough to contradict
Lemma~\ref{lem:reflections-detection}(ii).

For larger $H$ we again need two ways of reaching one coefficient.
We arrange that the intermediate terms in Cartan's formula disappear
by reading a power one less than a power of two.

\begin{lemma}\label{lem:reflections-recurrence}
In Definition~\ref{def:tests} suppose $P$ satisfies \eqref{eq:test}.
Use the coefficients of Definition~\ref{def:reflections-difference}
for $X\to BK$ and let $\mathcal T^j$ denote the part of
$\wpoly^{-1}\Sq$ raising degree by $j$.
Let $N_0\ge D$ be dyadic and let $h,j$ be integers with
$N_0-D\le h$, $0\le j\le2t$ and $h+j\le N_0-2$. Then
\[
 \mathcal T^j Z_{N_0-1-h}(P)
 \equiv\binom hj Z_{N_0-1-h-j}(P)\pmod{(ac)^H H^*(X)} .
\]
\end{lemma}

Whenever $\binom hj$ is odd, we can compute the coefficient at
$x^{N_0-1-h-j}$ from the one at $x^{N_0-1-h}$ modulo the same ideal.

\begin{proof}
Work in the polynomial ring over $H^*(X)/\mathfrak e$ and take the
representative $s(x)$ of $\sigma(P)$ of degree less than $D$ in $x$.
We use $\Sq x=x+x^2$ in this polynomial ring. We shall read
$x^{N_0-1}$ in $\mathcal T^j(x^h s(x))$ before truncation.

By \eqref{eq:reflections-errors}, each positive increment through $j$
of $\mathcal T s(x)$ is a multiple of $x^D$. In
$\Sq(x^h)\mathcal T s(x)$ these terms start at least at $x^{h+D}$,
and $h+D\ge N_0$. Thus we get the right side from $\Sq^j(x^h)s(x)$.

Alternatively, apply $\mathcal T$ to each monomial of $x^h s(x)$.
An increment $v>0$ on the power of $x$ contributes the factor
$\binom{N_0-1-v}{v}$. Modulo two, $\binom{d}{v}$ is odd precisely
when every binary digit set in $v$ is set in $d$, by factoring
$(1+x)^d$ into the factors $1+x^{2^i}$ for the digits set in $d$.
Here $N_0-1-v$ has the complementary digits to $v$ below $N_0$.
All these factors vanish. The term with $v=0$ gives the left side.
\end{proof}

\subsection{Polynomials with the squares of powers}

In our range the first coefficients have degrees below $m$. We shall
see that multiplying by $ac$ turns the recurrence in these degrees
into the square identities for powers of a degree-one class.
The sequence
$a^\ell+b^\ell+c^\ell$ has this property and vanishes on both axes
$a=0$ and $c=0$. We show that these conditions leave only one scalar
to determine.

\begin{lemma}\label{lem:reflections-powers}
Let $H\ge2$ be dyadic and $1\le u<H$. For $u\le\ell\le2H+1$ let
$f_\ell\in\Ftwo[a,c]$ be homogeneous of degree $\ell$ and divisible
by $ac$. Suppose
\begin{equation}\label{eq:reflections-powers}
 \Sq^j f_\ell=\binom{\ell}{j}f_{\ell+j}
 \qquad (0\le j<2H,\quad u\le\ell\le\ell+j\le2H+1).
\end{equation}
Then there exists $\eta\in\Ftwo$ such that
\[
 f_\ell=\eta\bigl(a^\ell+(a+c)^\ell+c^\ell\bigr)
              \qquad(u\le\ell\le2H-1).
\]
\end{lemma}

We use the two extra degrees at the upper end to determine
$f_{2H-1}$. In dimension eleven the scalar corresponds to the
possibility $f_3=ac(a+c)$ before we compare the two values of $Z_6$.

\begin{proof}
We use square roots in even degrees and two derivatives in odd
degrees. First we determine $f_H$ and $f_{H+1}$. We then descend to
$u$ and use the row of binomial coefficients at $H-1$ to go back up.

\smallskip\noindent
\emph{Vanishing tests in even and odd degrees.}
An even-degree homogeneous polynomial has the form $P_1^2+acP_2^2$
by parity of the two exponents. Its first square is $ac(a+c)P_2^2$.
Thus if $\Sq^1$ kills it, it is a square. We can repeat the argument
using $\Sq^{2j}(P_1^2)=(\Sq^jP_1)^2$.

For dyadic $e\ge2$ put $D_e=a^e\partial_a+c^e\partial_c$. We have
\[
             D_2=\Sq^1,\qquad
             D_{2e}=\Sq^e D_e+D_e\Sq^e .
\]
Indeed, let $\Sq_v$ denote substitution of $z+vz^2$ for $z=a,c$.
The sum $\Sq_v D_e+D_e\Sq_v$ sends $z$ to
$(z+vz^2)^e+z^e=v^e z^{2e}$ and satisfies the product rule with
the undifferentiated factors acted on by $\Sq_v$. Its coefficient
of $v^e$ is therefore the indicated derivation. In particular if
$\Sq^1$ and $\Sq^2$ kill a polynomial, so do $D_2$ and $D_4$.
The determinant $a^2c^4+a^4c^2$ is nonzero, so both partial derivatives
vanish. An odd homogeneous polynomial with this property is zero,
since $a\partial_a+c\partial_c$ acts as its degree.

\smallskip\noindent
\emph{The two central degrees determine the scalar.}
For every dyadic index $\ell\le H$ in our range, $\binom{\ell}{j}$
is even for $0<j<\ell$. Thus \eqref{eq:reflections-powers} gives
$\Sq^j f_\ell=0$ for all dyadic $j<\ell$. Taking successive square roots makes
$f_\ell$ the $\ell$-th power of a linear form. Divisibility by $ac$
forces it to vanish, also for $\ell=1$. In particular
$f_H=0$ and $f_{2H}=\Sq^H f_H=0$.

For odd $\ell$ and dyadic $e\ge2$ with $u\le\ell$ and
$\ell+e-1\le2H+1$, we have
\[
                         D_e f_\ell=f_{\ell+e-1}.
\]
To see this, expand $D_e$ by the displayed recursion. Each composite
has total increment $e-1$ and uses only increments at most $e/2<2H$.
By \eqref{eq:reflections-powers} its scalar is the same as on the
single power $a^\ell$. There $D_e a^\ell=a^{\ell+e-1}$, giving the
formula. Hence $D_H f_{H+1}=f_{2H}=0$. The partial derivatives have
degree $H$. Since $a^H$ and $c^H$ are coprime, they must be
$\eta c^H$ and $\eta a^H$, respectively, for one $\eta\in\Ftwo$.
Put $\psi_\ell=a^\ell+(a+c)^\ell+c^\ell$. Odd homogeneity gives
\[
 f_{H+1}=\eta(ac^H+ca^H)=\eta\psi_{H+1}.
\]

\smallskip\noindent
\emph{Descent to the first index.}
The $\psi_\ell$ satisfy \eqref{eq:reflections-powers} by Cartan and are
divisible by $ac$ by evaluation on the axes. Put
$f'_\ell=f_\ell+\eta\psi_\ell$. For dyadic $d<H$ the coefficient
$\binom{H+d}{d}$ is odd, so
$f'_{H+2d}=\Sq^d f'_{H+d}$. Starting at $d=1$, we get
$f'_{H+d}=0$ for all dyadic $d\le H$. We also have $f'_H=0$.

Descend from $\ell=H-1$ to $u$. Dyadic indices already give zero.
Otherwise let $d$ be the largest power of two dividing $\ell$.
For each dyadic $j\le2d$, either $\ell+j\le H$ or $\ell+j=H+d$.
Indeed $H-\ell$ is a positive odd multiple of $d$.
Thus $f'_{\ell+j}=0$ by descent or by the preceding paragraph.
Equation~\eqref{eq:reflections-powers} gives $\Sq^j f'_\ell=0$ for
all these $j$. Those below $d$ let us write $f'_\ell=P_0^d$ by successive
square roots. The increments $d,2d$ now give
$\Sq^1 P_0=\Sq^2 P_0=0$, including when $d=1$.
The degree $\ell/d$ is odd, so the derivative test gives $P_0=0$.

\smallskip\noindent
\emph{The remaining upper indices.}
Since $u\le H-1$, we have $f'_{H-1}=0$. Every
$\binom{H-1}{j}$ with $0\le j\le H-1$ is odd. Hence all indices
from $H-1$ through $2H-2$ give zero. Applying $\Sq^H$ at $H$ and
$H+1$ gives $f'_{2H}=f'_{2H+1}=0$. Thus $\Sq^1$ and $\Sq^2$
kill $f'_{2H-1}$, and the odd-degree test gives the last vanishing.
\end{proof}

\subsection{Two values for the same coefficient}

\begin{theorem}\label{thm:five-test}
Let $H\ge2$ be dyadic and $1\le k<H$. For $D=5H+k$, $r=2H$,
$q=2H-1$ and $t=H$, there is no class $P$ satisfying \eqref{eq:test}.
\end{theorem}

This rules out the class predicted by the norm, including its full
allowance for errors.

\begin{proof}
Suppose such a $P$ exists. We first apply the polynomial calculation
in the degrees below the first frame generator. The two increments
$H$ and $2H$ will then force the scalar to vanish. We finish by
checking every coefficient required by
Lemma~\ref{lem:reflections-detection}.

\smallskip\noindent
\emph{The low degrees give a sequence of polynomials.}
Put $u=H-k$, so $1\le u<H$, $D=6H-u$ and $m=2H+u$. Since
$\deg P=6H-2$, it is convenient to read the coefficients in decreasing
order of the power of $x$. Write
\[
 z_\ell=Z_{6H-1-\ell}(P)\in H^{\ell-2}(X)
             \qquad(u\le\ell\le6H-2).
\]
We take groups in negative degrees to be zero. In
Lemma~\ref{lem:reflections-recurrence} take $N_0=8H$ and $h=2H+\ell$.
The lower bound on $h$ is $8H-D=2H+u$. Thus
\begin{equation}\label{eq:reflections-shift}
 \mathcal T^j z_\ell\equiv\binom{2H+\ell}{j}z_{\ell+j}
                       \pmod{\mathfrak e}
 \qquad(0\le j\le2H,\quad u\le\ell\le\ell+j\le6H-2).
\end{equation}

For any base polynomial $v_0\in R=\Ftwo[a,c]$ we have
\begin{equation}\label{eq:reflections-twist}
              \mathcal T^j v_0=\frac{\Sq^j(ac v_0)}{ac}
                              \qquad(0\le j\le2H).
\end{equation}
Indeed,
\[
 \wpoly(1+a)(1+c)=\bigl((1+b)(1+a)(1+c)\bigr)^{2H}.
\]
The factor inside the power has linear term $a+b+c=0$, so the
right side has no positive terms through degree $2H$. Thus
$\wpoly^{-1}$ agrees with $(1+a)(1+c)$ through that degree, and
$\Sq(ac)=ac(1+a)(1+c)$. We do the division in $R$ before pulling
back. We never cancel $ac$ in $H^*(X)$.

For $u\le\ell\le2H+1$ we have $\ell-2\le2H-1<m$.
Lemma~\ref{lem:reflections-filtration}(i) identifies $z_\ell$ with
a unique base polynomial in this range. Put $f_\ell=ac z_\ell$.
When both indices lie here, \eqref{eq:reflections-shift} is exact
since the error generator has degree $2H$. For $j<2H$ we have
$\binom{2H+\ell}{j}=\binom{\ell}{j}$ modulo two, by the factor
$1+x^{2H}$ in $(1+x)^{2H+\ell}$. Multiplying by $ac$ and using
\eqref{eq:reflections-twist} gives \eqref{eq:reflections-powers}.
Lemma~\ref{lem:reflections-powers} gives a single $\eta\in\Ftwo$ with
\[
         f_\ell=\eta(a^\ell+b^\ell+c^\ell)
                     \qquad(u\le\ell\le2H-1).
\]

\smallskip\noindent
\emph{The overlap at $2H+u$ forces $\eta=0$.}
In \eqref{eq:reflections-shift} use first $(\ell,j)=(u,2H)$,
then $(\ell,j)=(H+u,H)$. Both coefficients are odd, since
$2H+u$ has its $2H$ digit set and $3H+u$ has its $H$ digit set.
Both sources are in the polynomial range just determined.
By \eqref{eq:reflections-twist} we obtain, modulo $\mathfrak e$,
\[
 \begin{aligned}
 z_{2H+u}&\equiv \frac{\Sq^{2H} f_u}{ac}=0,\\
 z_{2H+u}&\equiv \frac{\Sq^H f_{H+u}}{ac}
              =\eta\,\frac{a^{2H+u}+b^{2H+u}+c^{2H+u}}{ac}.
 \end{aligned}
\]
The first square vanishes by instability. The second uses the odd
coefficient $\binom{H+u}{H}$.

Let $d_0$ be the largest power of two dividing $u$. In
$(a+c)^{2H+u}$ the smallest positive exponent of $a$ with odd
coefficient is $d_0$, by the binary criterion. The corresponding
power of $c$ is positive. Adding the two pure powers cancels just the
end terms. After division by $ac$ the monomial
$a^{d_0-1}c^{2H+u-d_0-1}$ therefore occurs with coefficient one.
Its $a$-exponent is less than $H$ and its total degree
$2H+u-2$ is less than $4H$. The quotient polynomial lies outside
$(a^H,c^{4H})$. By Lemma~\ref{lem:reflections-detection}(i) its
restriction cannot belong to $\mathfrak e H^*(X)$. The two congruences
now force $\eta=0$.

\smallskip\noindent
\emph{All the required coefficients vanish modulo the errors.}
We have $z_\ell=0$ for $u\le\ell\le2H-1$. For $0\le d<u$ use
increment $H$ at $H+d$ in \eqref{eq:reflections-shift}. The coefficient
$\binom{3H+d}{H}$ is odd, giving $z_{2H+d}\equiv0$.
For $2H+u\le\ell\le4H-u-1$ use increment $2H$ at $\ell-2H$.
The source lies between $u$ and $2H-1$, and $\binom{\ell}{2H}$ is
odd since $2H\le\ell<4H$. This proves vanishing modulo $\mathfrak e$
on the last interval as well. Together these ranges cover
$u\le\ell\le4H-u-1$, exactly $m\le6H-1-\ell<D$.

Finally the absolute image required in \eqref{eq:test} is $a^Hh_*$
with $h_*=b^{2H}a^{H-1}c^{2H-1}$. Since $b^{2H}=a^{2H}+c^{2H}$,
\[
               h_*\equiv a^{H-1}c^{4H-1}\ne0\pmod{(a^H,c^{4H})}.
\]
This contradicts Lemma~\ref{lem:reflections-detection}(ii).
\end{proof}

\begin{corollary}\label{cor:five-band}
Let $H\ge2$ be dyadic. For every integer $5H\le d\le6H$,
$n(d)\ge d+2H$.
\end{corollary}

The two endpoints use the central sign. In the interior the reflection
test lets us pass from paired errors to a zero of the residual itself.

\begin{proof}
For $d=5H$ take $(s,m)=(H,5)$ in Theorem~\ref{thm:even}, and for
$d=6H$ take $(s,m)=(2H,3)$. In both cases $s\ge2$ is dyadic, $m$
is odd and at least three, and $3s-1\ge2H$. This gives the bound at
both endpoints.

For $d=5H+k$ with $1\le k<H$ take $D=d$, $r=2H$. Then $D-k=5H$
is even and $r+2k<D$. Given an admissible configuration of $D+r$
vectors and a smooth odd $f$, use Propositions~\ref{prop:residual}
and~\ref{prop:frames} to obtain $F,U$ satisfying \eqref{eq:paired}.
If $F$ never vanishes, compactness of $G$ gives
$0<\delta<\min_G\|F\|$. The invariant open set $\{\|U\|<\delta\}$
contains every zero of $U$. By Theorem~\ref{thm:five-input} we have
\eqref{eq:angular} with $q=2H-1$ and $t=H$. Since $q\ge H=t$ and
$U$ has both required signs, Theorem~\ref{thm:norm} gives
\eqref{eq:test}, contrary to Theorem~\ref{thm:five-test}.
Thus $F$ has a zero, which gives a fit by
Proposition~\ref{prop:residual}.
\end{proof}

For our fifteen labels, a zero of $U$ alone would allow two nonzero
opposite errors at $g$ and $gS$. We have proved that all four errors
vanish at one rotation $g\in\SO(11)$. Thus one vector $b_0\in\R^{11}$
fits all fifteen values at this rotation. We have
\[
                    f(gv_i)=b_0\cdot gv_i\qquad(1\le i\le15).
\]
\section{A possible extra term in dimension \texorpdfstring{$7H+k$}{7H+k}}\label{sec:11-completions}

We return to the two residuals of Set-up~\ref{setup:frames}.
We now have $3H-1$ errors to make zero. As in
Section~\ref{sec:09-neighborhood}, we suppose that they never
vanish together. We will construct the class of
Definition~\ref{def:tests} over the whole neighborhood of the
zeros of their paired sum.

\begin{theorem}\label{thm:seven-input}
Let $H\ge2$ be dyadic, $1\le k<H$, $D=7H+k$, $r=3H-1$.
In Set-up~\ref{setup:frames} suppose \eqref{eq:paired} holds and
$F$ never vanishes. For any $0<\delta<\min_G\|F\|$ put
$N=\{x\in M:\|U(x)\|<\delta\}$. Then \eqref{eq:angular}
holds with $q=3H-2$ and $t=H$.
\end{theorem}

For $H=2$ and $k=1$ this concerns twenty labels in dimension fifteen.
Normalizing the five errors gives a point of $S^4$ for each rotation.
Over $Y=N/\langle S\rangle$ we want a class $y$ of degree three
on the circle bundle $S(2A)$ with
\[
             \pi_!y=a^2,\qquad \Sq^1 y=\Sq^2 y=0 .
\]
A frame has seven columns here. Its completions form a copy of
$\SO(8)=V_{8,7}$. By Theorem~\ref{thm:frames}
\cite[Chapter~2, Theorems~2.3--2.4 and Remark~2.4, and Chapter~6,
Corollaries~6.5--6.6]{bruner2013}, $a_4$ survives on this group.
Yet $\Sq^j a_4=0$ for $1\le j<4$ by the binomial formula, and
$\Sq^4 a_4=a_8=0$ by truncation. The test on the group alone
therefore leaves open a dependence on the completion.

There are two changes from Section~\ref{sec:09-neighborhood}.
The class we obtain from the residual can have one extra term
when we vary the completion. Also, after we remove this term,
the sphere integral on the attached space is a multiple of $a^H$
with coefficient of degree $H-1$. Previously the coefficient was
a scalar. The line is trivial on each completion orbit, so restriction
to one orbit would now lose the power of $a$ that we need.

We first compute a secondary value on the space of completions.
We then find and correct the possible extra term in the input.
The main calculation compares two coefficients of the secondary
value. Together they keep track of all changes of defining system.
We use this comparison to determine the integral, then undo the
attachment to obtain $y$.

\subsection{The two sphere bundles}

Write $a_Y$ for the class of $N\to Y$.
If $a_Y^{H-1}=0$, take $y=0$, since $q-H=2H-2$. This includes
the empty neighborhood. For the remaining case we use the following
notation.

\begin{setup}\label{setup:completions-data}
Take $\nu=7$ in Construction~\ref{constr:neighborhood-attachment}
and suppose $a_Y^{H-1}\ne0$. Write $\varpi,\widehat\varpi$ for
the two projections called $p,\widehat p$ there. Put
\[
 H=2u,\qquad p=H-1=\ell,\qquad
 r=2H+p,\qquad q=2H+p-1,\qquad m=4H+1-k .
\]
Thus the square of bundles is
\[
 \begin{array}{ccc}
 \widehat{\mathcal P}&\xrightarrow{\ \widehat\varpi\ }&
                    \widehat{\mathcal B}\\
 {\scriptstyle\pi_{\mathcal P}}\downarrow&&
                    \downarrow{\scriptstyle\pi_{\mathcal B}}\\
 \mathcal P&\xrightarrow{\ \varpi\ }&\mathcal B .
 \end{array}
\]
The horizontal fibres are $H_0=\SO(m)$, and the vertical fibres
are $S^p$. Use $A_V,a_V$ of the construction, omitting the
subscript for pullbacks when clear. Fix the family $X_i$ of
Lemma~\ref{lem:neighborhood-completions}(i), including the choice
$X_{2^e}=X_1^{2^e}$ for $2^e<H$. Put $x=X_p$.
\end{setup}

Here $D-k=7H$ is even and $D-L=m$ satisfies
$3H+2\le m\le4H$. The signs in \eqref{eq:paired} make $N$ invariant.
The attachment joins $x'$ and $x'S$ by an interval for each
$[x']\in Y$. Each interval meets the connected frame space $M$.
Thus $\mathcal B$ is connected, as are the total spaces since
$H_0$ and $S^p$ are connected.
We use the maps $\mathcal J,\widehat{\mathcal J}$
of Definition~\ref{def:neighborhood-thom} to return from this
attachment at the end. The bound on $\delta$ and our nonzero power
give all the hypotheses of Lemma~\ref{lem:neighborhood-disk}.
Thus there is a section $Z$ of $S(rA_{\mathcal P})$ obtained by
subtracting the mean along the intervals. Moreover
\[
 a_{\mathcal P}^H=0,\qquad a_{\mathcal B}^H\ne0,\qquad
 \pi_{\mathcal P}^*\ \text{is injective},\qquad
 \pi_{\mathcal B}^*\ \text{is an isomorphism through degree }p .
\]

We specify how the basis in the set-up applies here.
Theorem~\ref{thm:frames} gives the primitive generators
on $\SO(d')=V_{d',d'-1}$ for $d'=m,7H$, both greater than one.
In Lemma~\ref{lem:neighborhood-completions} we fix the first $k$
columns to apply Theorem~\ref{thm:lifts}(i) on
$(S^p\times\SO(7H))/\{\pm1\}$. The scale is the dyadic integer $H$
and the multiplier is the odd integer seven. The completion group
is a block in this $\SO(7H)$. All indices $i<m$ lie within the
restriction isomorphism through $7H-2$ over $V_{D,k}$ used in that
lemma. Thus we have the full range of lifts, with
\[
              \rho^*X_i=X_i\otimes1+1\otimes a_i
\]
for the right action $\rho$. Their products $X_I$ for distinct
indices restrict on every fibre to the basis $a_I$. The fibre has
finite free cohomology over $\Ftwo$, as required in
Theorem~\ref{thm:leray} \cite[Theorem~4D.1]{hatcher2002}.
We use the resulting module basis over $H^*(\widehat{\mathcal B})$.
We need no algebra splitting for these lifts.

As in Definition~\ref{def:neighborhood-coaction}, a class $z$ on
$\mathcal P$ or $\widehat{\mathcal P}$ is coinvariant if
$\rho^*z=z\otimes1$. We abbreviate its coefficients $z_{\{i\}}$
and $z_{\{i,i'\}}$ by $z[i]$ and $z[i,i']$ for distinct $i,i'$.
Thus $x[p]=1$. Lemma~\ref{lem:neighborhood-completions} gives
$(\pi_{\mathcal P})_!x=1$ and identifies $\widehat\varpi^*$ with
an injection onto the coinvariants.

We use CW models for the spaces of the construction and the
canonical mod-two orientations of all positive-rank real bundles.
Thus Theorems~\ref{thm:thom} and~\ref{thm:gysin} apply
\cite[Theorems~8.3, 8.5 and 8.7]{bruner2013}
\cite[\S4.D, The Gysin Sequence]{hatcher2002}.
In the square of bundles the two injections just obtained give
\begin{equation}\label{eq:completions-kernel}
 \ker\varpi^*=\ker\pi_{\mathcal B}^*
             =a_{\mathcal B}^H H^*(\mathcal B).
\end{equation}
The last equality is Gysin for $HA_{\mathcal B}$.
In particular $a_{\mathcal P}\ne0$, since $a_{\mathcal B}^H\ne0$
and the kernel has no part of degree one.

\subsection{A value before we forget the completion}

We split the $r$ coordinates into $H+p$ and $H$. Collapsing the
sphere of the first summand will add a Thom class for $(H+p)A$.
We first shift by $-pA$ so that what remains is the Thom class
of $HA$. On $\mathcal P$ this last class has no positive squares.

We use the Thom convention of Section~\ref{sec:06-even}. Write
$U_-$ for the Thom class of $-pA$ and put
\[
      T_p=(1+a)^{-p}\Sq,\qquad \Sq(zU_-)=(T_p z)U_- .
\]
We take a positive-rank complement of $pA$ in a trivial bundle over the compact
manifold $Y_0$ of Construction~\ref{constr:neighborhood-attachment}
and use its pullbacks. The shift means taking the Thom space of
the complement and desuspending by the rank of the trivial bundle.
The displayed formula follows from the Thom and Whitney formulas.
Two complements $\mu,\mu'$ in ranks $d_1,d_2$ give compatible
identifications after stabilization, since
\[
       \mu\oplus d_2\eps\cong\mu\oplus pA\oplus\mu'
                            \cong d_1\eps\oplus\mu'
\]
and the isomorphisms preserve mod-two Thom classes.
We write superscripts on $T_p$ for degree increments, taking
negative increments and groups of negative degree to be zero.
On $\mathcal P$ and on every space where $a^H=0$ we have
\begin{equation}\label{eq:completions-twist}
         T_p=(1+a)\Sq,\qquad T_p(a^p z)=a^p\Sq z .
\end{equation}
Indeed $(1+a)^H=1+a^H$ and $\Sq(a^p)=a^p(1+a)^p$.

\begin{definition}\label{def:completions-systems}
In Set-up~\ref{setup:completions-data} let $I_H$ be the powers of
two from $1$ through $H$, and put $b_j=2H-j$ and
$n_*=4H+p-2$. Use Definition~\ref{def:even-systems} in Thom degree
$2H-1$ with the relation
\[
                     \sum_{j\in I_H}\Sq^{b_j}\Sq^j=0
\]
and a fixed stable nullhomotopy. Let $V$ be of CW type with
a real line $A_V$ for which $pA_V$ has a complement in a finite
trivial bundle. Let $\eta\in H^q(V)$ satisfy
$T_p^j\eta=0$ for $j\in I_H$. We write $\Phi_V(\eta)$ for the
set of \emph{secondary values in ordinary degree} $n_*$, that is,
the classes $v$ with $vU_-\in\Phi(\eta U_-)$. Put
\[
           \mathcal I(V)=\sum_{j\in I_H}
                     T_p^{b_j}H^{q+j-1}(V).
\]
\end{definition}

We use the relation of Section~\ref{sec:06-even} at the dyadic
integer $H$. In the Adem expansion of $\Sq^H\Sq^H$ the term at
$j=0$ vanishes. For $1\le j\le H/2$ the coefficient is
$\binom{H-1-j}{j-1}$, odd exactly when $j$ and $j-1$ have disjoint
one-bits, that is, when $j$ is dyadic.
The inner tuple $\theta$ has components $\Sq^j$, and the outer
map $\varphi$ sums the operations raising degree by $b_j$.
The vanishing lets us choose a lift to $E_\theta$, the homotopy
fibre of $\theta$. By Lemma~\ref{lem:even-stable-cofiber}(i),
$\Phi_V(\eta)$ is a coset of $\mathcal I(V)$. For example, at $H=2$
the input has ordinary degree four and Thom degree three. We choose
contractions of $\Sq^1$ and $\Sq^2$ on the shifted input.
The result in ordinary degree seven can change by
$T_1^3 h_1+T_1^2 h_2$ with $h_1,h_2$ arbitrary in degrees four and
five. We will have to keep both choices even when we know the sum.

\begin{lemma}\label{lem:completions-section}
In Set-up~\ref{setup:completions-data} with
Definition~\ref{def:completions-systems}, there is a class
$\eta\in H^q(\mathcal P)$ with $T_p\eta=\eta$ and a value
$v\in\Phi_{\mathcal P}(\eta)$ such that
\begin{equation}\label{eq:completions-value}
 \pi_{\mathcal P}^*v
       =a^p\sum_{j\in I_H}\Sq^{b_j}(x\,\Sq^j x).
\end{equation}
\end{lemma}

The right side involves only primary squares. The factor $a^p$
comes from including an equator of codimension $p$.

\begin{proof}
We compute the restricted coset on that equator. We then use
the section $Z$ of Lemma~\ref{lem:neighborhood-disk} to obtain a
representative on $\mathcal P$.

\smallskip\noindent\emph{The collapse and its boundary.}
Over $\mathcal P$ put
\[
 R_0=S((H+p)A),\qquad R=S((H+p)A\oplus HA)
\]
with projections $s_0,s_R$. Write $i\colon R_0\to R$ for the
first sphere inclusion and $h\colon\widehat{\mathcal P}\to R_0$
for the first $H$ coordinates. We have a homotopy cofiber sequence
\[
 R_0^{-pA}\xrightarrow{i}R^{-pA}
     \xrightarrow{\kappa}\Th(HA|_{\widehat{\mathcal P}})
     \xrightarrow{\tau}\Sigma R_0^{-pA}.
\]
Indeed over the second sphere $\widehat{\mathcal P}$ the disk of
the first summand maps to $R$ by
$(v_0,v_1)\mapsto(v_0,\sqrt{1-\|v_0\|^2}\,v_1)$ with $\|v_1\|=1$.
Its boundary projects to $R_0$, and the map identifies this
attachment with $R$ in each bundle chart by compactness of the
fibres. Taking the product with the disk of the Thom complement
and collapsing its sphere adds that complement to the disk bundle.
The two boundary faces give the sphere for the maximum norm.
After desuspension the remaining bundle is $HA$.

Write $U_H$ for the Thom class of this bundle. For $z\in H^*(R_0)$
we have
\begin{equation}\label{eq:completions-boundary}
       \tau^*\Sigma(zU_-)=\pi_{\mathcal P}^*((s_0)_!z)\,U_H .
\end{equation}
The boundary first pulls $z$ to the product of the two spheres
over $\mathcal P$, then integrates over the first by the disk
boundary formula. The extra Thom class extends over that disk,
so it commutes with the boundary and multiplies the disk Thom
class to the class of the sum. This also explains the module
formula for integration used below.

\smallskip\noindent\emph{The preimages of the inner squares.}
Define $\alpha_0\in H^q(R)$ by
$\alpha_0 U_-=\kappa^*(x U_H)$. It vanishes under $i^*$ and
generates the top cohomology of each sphere fibre. Indeed $x$
integrates to one and collapsing the $S^{H+p-1}$ induces an
isomorphism in degree $q$ on the fibre since $H+p-1<q-1$.
As $w(HA)=1+a^H=1$ on $\mathcal P$, integration for $HA$ commutes
with squares by the disk boundary and the Thom formula.
Thus $(\pi_{\mathcal P})_!\Sq^j x=\Sq^j1=0$ for $j>0$.
Write $\Sq^j x=\pi_{\mathcal P}^*\omega_j$ by Gysin.

Choose $x_0\in H^{H+p-1}(R_0)$ with $(s_0)_!x_0=1$.
This is possible since $a^{H+p}=0$. We may arrange $h^*x_0=a^p x$.
In fact the inclusion of disk pairs pulls the Thom class of
$(H+p)A$ to that of $HA$ times the Euler class $a^p$ of the
complement $pA$. Hence $(\pi_{\mathcal P})_! h^*x_0=a^p$.
The difference from $a^p x$ is pulled back from $\mathcal P$,
and we add the corresponding pullback by $s_0$ to $x_0$.
Now \eqref{eq:completions-boundary} gives, for every $j>0$,
\[
 d_j=(x_0 s_0^*\omega_j)U_-,\qquad
 \tau^*\Sigma d_j=(\Sq^j x)U_H=\Sq^j(xU_H).
\]
Consequently $T_p\alpha_0=\alpha_0$ by the consecutive cofiber maps.

\smallskip\noindent\emph{Exactly the changes that extend.}
We use Theorem~\ref{thm:secondary-cofiber}
\cite[\S2, Proposition~2.1, p.~5]{grant2026} in the stable form
of Lemma~\ref{lem:even-stable-cofiber}(ii). Before desuspending
we have a cofiber sequence on pointed CW models of Thom spaces.
The representing spaces in the suspended degrees are products
of Eilenberg--Mac Lane spaces. The outer sum is an H-map by
additivity, the final degree is at least $4H-1>1$, and the
fixed nullhomotopy suspends with the relation. In the displayed
sequence the input $xU_H$ has degree $2H-1$, its inner squares
vanish after $\kappa^*$, and the $d_j$ have the required degrees
$2H+j-2$. Thus their outer sum represents the restriction along
$i$, with changes only from sources on $R^{-pA}$.
The sign in the cofiber comparison disappears over $\Ftwo$.

The two classes $1,\alpha_0$ restrict to a basis on every $S^q$
fibre, so Theorem~\ref{thm:leray} gives a basis over $\mathcal P$.
Since $i^*\alpha_0=0$, the image of $h^*i^*$ in ordinary cohomology
is exactly $\pi_{\mathcal P}^*H^*(\mathcal P)$. Pulling the $d_j$
to the equator and using \eqref{eq:completions-twist} now gives
\begin{equation}\label{eq:completions-coset}
 h^*i^*\Phi_R(\alpha_0)
    =a^p\sum_{j\in I_H}\Sq^{b_j}(x\,\Sq^j x)
                         +\pi_{\mathcal P}^*\mathcal I(\mathcal P).
\end{equation}

\smallskip\noindent\emph{A value from the section.}
Set $\eta=Z^*\alpha_0$. Then $T_p\eta=\eta$.
We show that $\alpha_0+s_R^*\eta$ has a secondary value restricting
to zero on $R_0$. A unit vector of $rA$ specifies an isometric
injection of the line into $\R^r$ by the metric. Hence $Z$ exhibits
the bundle with section as the pullback from $\RP^q$ of $S(r\lambda)$
with the section $\sigma$ given by inclusion of the tautological
line $\lambda$ into $\R^r$. The same line isometry in each coordinate
carries $R_0$ into $S((H+p)\lambda)$. For the shift over $\RP^q$
we can use the complement $p\lambda^\perp$ in $pr\eps$.

Stereographic projection from $\sigma$ identifies the complement
of the section with its perpendicular bundle. The inverse projection
on each open disk, identified radially with the perpendicular space,
extends by sending the boundary to the section. This is a map of
pairs over $\RP^q$ inducing a homeomorphism after collapse. Thus
the Thom identification respects multiplication by base classes.
The image $\omega_\perp$ of the Thom class of the rank-$q$ perpendicular
bundle has fibre value one and vanishes along $\sigma$.
For $t_\lambda=w_1(\lambda)$ the Thom formula gives
\[
       (1+t_\lambda)^{-p}\Sq\omega_\perp=(1+t_\lambda)^{r-p}\omega_\perp
                                      =(1+t_\lambda^{2H})\omega_\perp .
\]
All the inner operations vanish. Every value restricts to zero on
$S((H+p)\lambda)$, whose dimension is
$q+H+p-1=5H-4<n_*=5H-3$.
The pullback of $\omega_\perp$ to $R$ is $\alpha_0+s_R^*\eta$, since
its fibre value and its restriction to $Z$ determine the two
coefficients in the basis $1,\alpha_0$.

Pull back a system for $\omega_\perp$ and add the pullback by $s_R$
of any system for $\eta$ with value $v_0$. This gives a system
for $\alpha_0$ whose value on the equator is $\pi_{\mathcal P}^*v_0$.
By \eqref{eq:completions-coset} the difference from the stated
representative is the pullback of a member of $\mathcal I(\mathcal P)$.
Changing the system for $\eta$ by the corresponding tuple gives
\eqref{eq:completions-value}.
\end{proof}

\subsection{Correcting the dependence on the completion}

We ask what positive group degrees can occur in $\rho^*\eta$.
The highest one must have all positive squares zero. If it is
$2H$, a lower degree might still contribute a square landing on
$a_{2H}$. We deal with both possibilities at once.

\begin{lemma}\label{lem:completions-group}
Let $H\ge2$ be dyadic and let $m,d_0$ be integers with
$3H<m\le4H$ and $0<d_0<3H$.
Suppose $z\in H^{d_0}(\SO(m))$ satisfies
$\Sq^j z\in\Ftwo a_{2H}$ for every $j>0$.
Then $z$ is zero, $a_H$ or $a_{2H}$.
The only nonzero possibility killed by all positive squares is
$a_{2H}$.
\end{lemma}

For example, $a_H$ has $\Sq^H a_H=a_{2H}$.
We need to exclude cancellations between squares of products.

\begin{proof}
We separate the products by the variables they use in a polynomial
ring. Only a two-variable cancellation needs a separate calculation.

\smallskip\noindent\emph{One variable.}
Use the injection
\[
 H^*(\SO(m))\longrightarrow
 \Ftwo[t_1,\ldots,t_{m-1}]/(t_1^m,\ldots,t_{m-1}^m),
 \qquad a_i\longmapsto\sum_v t_v^i,\qquad |t_v|=1 .
\]
Indeed, the relations $a_i^2=a_{2i}$ with truncation reduce all
products to the basis of Theorem~\ref{thm:frames} and hold on the
right. The map commutes with squares by $\Sq t_v=t_v+t_v^2$ and
the binomial formula. In a nonzero sum choose a product with the
largest number of distinct indices $i_1<\cdots<i_l$. Only this
product gives $t_1^{i_1}\cdots t_l^{i_l}$, and it does so once.
This proves injectivity.

For $0<d'<3H$ let $b'$ be the largest power of two dividing $d'$.
The first possible positive square of $t^{d'}$ is
$\Sq^{b'}t^{d'}=t^{d'+b'}$. This follows by factoring $(1+t)^{d'}$
into the factors $1+t^{2^i}$ for its binary digits equal to one.
If $d'<2H$, then $2H-d'$ is a positive multiple of $b'$.
If $2H<d'<3H$, then $b'$ also divides $H$ and $3H-d'$.
In either case $d'+b'\le3H<m$. Thus only $t^{2H}$ is killed by
all positive squares, since $4H\ge m$.

\smallskip\noindent\emph{Terms using several variables.}
A square preserves the set of variables occurring in a monomial
unless it kills the term. In the image of $z$ every part using a
fixed set of at least two variables therefore has all positive
squares zero. We show that each such part vanishes.

Suppose one is nonzero. Take its least exponent of the first
variable. The coefficient of that power in every $\Sq^j$ of the
part is $\Sq^j$ of the coefficient, since powers cannot decrease.
Thus the nonzero coefficient is again killed by all positive
squares and uses every remaining variable. Repeating reduces us
to two variables. Taking the least exponent in either one now
leaves exponent $2H$ in the other by the one-variable calculation.
Thus for some $1\le d_2<H$ we have a polynomial
\[
          \sum_{i=d_2}^{2H} c_i t_1^i t_2^{2H+d_2-i},
             \qquad c_{d_2}=1 ,
\]
killed by every positive square.

For $H=2$ the first term is $t_1t_2^4$. To cancel $t_1^2t_2^4$
in $\Sq^1$ we must include $t_1^2t_2^3$. But then $\Sq^2$ contains
$t_1^2t_2^5$ just once. In general, if $d_2$ is odd, the coefficient
at exponents $(d_2+1,2H)$ in $\Sq^1$ gives $c_{d_2+1}=1$.
At $(d_2+1,2H+1)$ in $\Sq^2$ the only contribution is then
$\binom{2H-1}{2}c_{d_2+1}=1$. The mixed term has factor $2H$
and there is no term with first exponent $d_2-1$.
These powers survive since $m>3H$.

If $d_2$ is even, every odd $i$ has $c_i=0$. Indeed the coefficient
at $(i+1,2H+d_2-i)$ in $\Sq^1$ is $c_i$, as the other possible
term has even second exponent before applying $\Sq^1$.
Our polynomial is therefore a square. Its square root is killed by
all positive squares with truncation $\lceil m/2\rceil$, since
$\Sq^{2j}(f^2)=(\Sq^j f)^2$ and distinct monomials still have
distinct squares before truncation. The root has the displayed
form with $H,d_2$ halved. Here $H/2\ge2$ and
$3H/2<\lceil m/2\rceil\le4H/2$. Repeating reaches the odd case,
a contradiction.

\smallskip\noindent\emph{The remaining generators.}
The image is symmetric, so the only possible nonzero class left
is $a_{d_0}$. If $d_0\ne2H$, its first positive square must land
at $2H$. Thus $d_0=2H-b'$ with $b'$ the largest power of two
dividing $d_0$. If $b'<H$, then $2b'$ also occurs in the binary
expansion of $d_0$ and
$\Sq^{2b'}a_{d_0}=a_{2H+b'}\ne0$. This is forbidden.
Hence $b'=H$, giving $a_H$ as claimed.
\end{proof}

\begin{lemma}\label{lem:completions-descent}
In Set-up~\ref{setup:completions-data} suppose
$\eta\in H^q(\mathcal P)$ satisfies $T_p\eta=\eta$.
Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item There is a unique $\sigma\in H^{H-2}(\mathcal P)$ with
\[
             \rho^*\eta=\eta\otimes1+\sigma\otimes a_{2H}.
\]
It is coinvariant and $T_p\sigma=\sigma$. For $H=2$ it is zero.
\item For $H\ge4$ there is a unique $\xi\in H^1(\mathcal P)$ with
$\pi_{\mathcal P}^*\xi=X_1$. Put $\eta_0=\eta+\sigma\xi^{2H}$
in this case and $\eta_0=\eta$ for $H=2$. Then $\eta_0$ is
coinvariant and $T_p^j\eta_0=0$ for $1\le j\le H$.
\item There is a unique $\gamma\in H^q(\widehat{\mathcal B})$
with $\widehat\varpi^*\gamma=\pi_{\mathcal P}^*\eta_0$. It satisfies
\[
 \Sq^j\gamma=\binom pj a^j\gamma\quad(1\le j\le H),\qquad
 (\pi_{\mathcal B})_!\gamma\in a_{\mathcal B}^H H^p(\mathcal B).
\]
\end{enumerate}
\end{lemma}

For $H=4$ the possible extra term is $\sigma\otimes a_8$
with $\sigma$ of degree two. We remove it by adding
$\sigma\xi^8$ before passing to the sphere bundle of frames.

\begin{proof}
We first bound the group degrees in the coaction. We then remove
the surviving term and descend by the basis of lifts.

\smallskip\noindent\emph{The highest and the next group degrees.}
Since the line comes from $\mathcal B$, naturality and Cartan give
\[
                 (T_p\otimes\Sq)\rho^*\eta=\rho^*\eta .
\]
Suppose $d_0>0$ is the largest group degree present.
Write this part as a sum of $z_v\otimes f_v$ with the $z_v$
linearly independent. At total increment $j>0$ only this part
can contribute to group degree $d_0+j$. Thus
\[
                      \sum_v z_v\otimes\Sq^j f_v=0
\]
and every $\Sq^j f_v$ is zero.
Since $q=3H-2<3H$ and $3H<m\le4H$,
Lemma~\ref{lem:completions-group} leaves only $\sigma\otimes a_{2H}$
at the top.

If a positive group degree below $2H$ occurs, take the largest
such $d_1$. Write this part as a sum of $z'_v\otimes f'_v$
with the $z'_v$ linearly independent. In the same comparison
the term from $2H$ can now contribute, but only when $d_1+j=2H$,
since all positive squares of $a_{2H}$ vanish. Thus each
$\Sq^j f'_v$ lies in $\Ftwo a_{2H}$.
The lemma forces $d_1=H$, with part $\sigma'\otimes a_H$.
At increment $H$ in group degree $2H$ we obtain
$\sigma'=T_p^H\sigma$. This is zero by
\eqref{eq:completions-twist} and instability, since $|\sigma|=H-2$.
There is no such lower part.

The identity element gives the term $\eta\otimes1$.
Comparing the $a_{2H}$ coefficients now gives $T_p\sigma=\sigma$.
Coassociativity and primitivity give
$(\rho^*\sigma-\sigma\otimes1)\otimes a_{2H}=0$,
so $\sigma$ is coinvariant. Its uniqueness follows since $2H<m$.
For $H=2$, $\sigma$ is a scalar by connectedness, and
$T_1^1\sigma=a_{\mathcal P}\sigma=0$ forces $\sigma=0$ by
\eqref{eq:completions-kernel}.

\smallskip\noindent\emph{Cancellation and descent.}
For $H\ge4$ we have $1<p$, so Gysin gives the indicated
degree-one isomorphism for $\pi_{\mathcal P}^*$.
By injectivity and the coaction of $X_1$,
\[
 \rho^*\xi=\xi\otimes1+1\otimes a_1,\qquad
 \rho^*(\xi^{2H})=\xi^{2H}\otimes1+1\otimes a_{2H}.
\]
This cancels the extra term. The positive squares of $\xi^{2H}$
through increment $H$ vanish by Cartan, so
$T_p(\sigma\xi^{2H})=(T_p\sigma)\Sq(\xi^{2H})$ gives (ii).
In particular we have all the vanishing needed for a defining system.

Lemma~\ref{lem:neighborhood-completions}(i) now gives $\gamma$.
Injectivity of $\widehat\varpi^*$ gives $T_p^j\gamma=0$ for
$1\le j\le H$. Multiplying by $(1+a)^p$ gives the square formula.
Naturality of integration gives
\[
 \varpi^*(\pi_{\mathcal B})_!\gamma
       =(\pi_{\mathcal P})_!\pi_{\mathcal P}^*\eta_0=0 .
\]
This proves the last assertion by \eqref{eq:completions-kernel}.
\end{proof}

\subsection{Two coefficients that determine the integral}

By Lemma~\ref{lem:completions-descent}(iii) we can write
$(\pi_{\mathcal B})_!\gamma=a_{\mathcal B}^H e_0$
with $e_0\in H^p(\mathcal B)$. The desired integral $\pi_!y$
is $a_Y^{2H-2}$. Its image under the line attachment is
$\mathcal J(a_Y^{2H-2})=a_{\mathcal B}^{H+p}$ by
Lemma~\ref{lem:neighborhood-disk}(ii). Thus we need to identify
$e_0$ with $a_{\mathcal B}^p$ modulo the kernel of multiplication
by $a_{\mathcal B}^H$. We will read this information from the
secondary value.

Consider $H=4$ first. Restrict the sum in
\eqref{eq:completions-value} to a completion orbit before multiplying
by $a^3$. The product $a_5a_9$ comes from
$\Sq^6(a_3\Sq^2a_3)=\Sq^6(a_3a_5)$ by the split $2+4$.
To keep the factor $a^3$, we must read the coefficient in the
coaction before restricting to the orbit. A change $T_3^4 w$
with $|w|=13$ can affect it. For example, put $z=w[5,7]$ of
degree one. The term $z\otimes a_5a_7$ contributes
\[
 \begin{array}{c|c|c}
   &\text{square on }a_7&\text{contribution}\\ \hline
  {[5,9]}  & \Sq^2 a_7=a_9    & T_3^2 z=a z^2\\
  {[5,11]} & \Sq^4 a_7=a_{11} & z .
 \end{array}
\]
We can cancel this change by adding $a$ times the square of the
second coefficient to the first. We will check all the other
sources as well.

\begin{definition}\label{def:completions-coefficients}
In Set-up~\ref{setup:completions-data} and
Definition~\ref{def:completions-systems} put
\[
       \alpha=3u-1,\qquad \chi=4u-1,\qquad
       \beta=5u-1,\qquad \omega=6u-1 .
\]
For $v$ of degree $n_*$ on $\mathcal P$ or $\widehat{\mathcal P}$
define
\[
           \mathcal L(v)=v[\alpha,\beta]+a\,v[\alpha,\omega]^2 .
\]
For $z\in H^p(\mathcal P)$ use the module expansion
\[
                 \pi_{\mathcal P}^*z=\sum_I\widehat\varpi^*z_I' X_I .
\]
Define the \emph{empty coefficient} $\operatorname{pr}_0(z)\in H^p(\mathcal B)$
by $\pi_{\mathcal B}^*\operatorname{pr}_0(z)=z_\varnothing'$.
For $v\in H^{n_*}(\mathcal P)$ put
\[
           \Lambda(v)=a_{\mathcal B}^H
                           \operatorname{pr}_0(\mathcal L(v)).
\]
\end{definition}

All four indices are below $m$, since $\omega=3H-1$.
The coefficients in $\mathcal L$ have degrees $p$ and $u-1$,
so $\mathcal L$ takes values in degree $p$. The isomorphism for
$\pi_{\mathcal B}^*$ in that degree makes $\operatorname{pr}_0$
well defined. The maps are additive, including the squaring in
$\mathcal L$. We will always square the whole coefficient before
taking the empty term of the module expansion.

\begin{lemma}\label{lem:completions-comparison}
Use Set-up~\ref{setup:completions-data} and
Definitions~\ref{def:completions-systems}
and~\ref{def:completions-coefficients}. Let
$v\in H^{n_*}(\mathcal P)$, $v'\in H^{n_*}(\widehat{\mathcal B})$
and $h_j\in H^{q+j-1}(\widehat{\mathcal P})$ for $j\in I_H$ satisfy
\begin{equation}\label{eq:completions-changes}
       \pi_{\mathcal P}^*v=\widehat\varpi^*v'+
                        \sum_{j\in I_H}T_p^{b_j}h_j .
\end{equation}
Put $\kappa_j=(\pi_{\mathcal P})_!h_j$. If
\[
 \kappa_j[\chi]=\kappa_j[\beta]=0\quad(j\in I_H),\qquad
 \kappa_j[\alpha]=0\quad(j\in I_H,\ j<u),
\]
then
\[
                \Lambda(v)=a_{\mathcal B}^H
                              \operatorname{pr}_0(\kappa_u[\alpha]).
\]
\end{lemma}

For $v\in\mathcal I(\mathcal P)$ take $v'=0$ and pull each source
back by $\pi_{\mathcal P}$ to give $h_j$.
All the $\kappa_j$ vanish, so the lemma gives
\begin{equation}\label{eq:completions-ambiguity}
                       \Lambda(\mathcal I(\mathcal P))=0 .
\end{equation}
This uses every source on $\mathcal P$. When we compare systems
on the two different bases, we will arrange the hypothesis by
changing the tuple without changing \eqref{eq:completions-changes}.

\begin{proof}
We first compute $\mathcal L$ on each outer square. We then
replace the pairs that survive by single coefficients of the
integrals $\kappa_j$. In this replacement we keep the possible
errors from the basis over $\widehat{\mathcal B}$.

\smallskip\noindent\emph{The even indices at $H=2$.}
Here $(p,\alpha,\chi,\beta,\omega)=(1,2,3,4,5)$.
The sources $h_2,h_1$ have degrees five and four.
Among products with at least two distinct indices only
$a_1a_2,a_1a_3,a_1a_4,a_2a_3$ have degree at most five.
Single generators cannot give a pair.
Cartan and $\Sq^j a_i=\binom ij a_{i+j}$ give all contributions
to our two pairs in increments at most three,
\[
 \begin{array}{c|ccc}
  \text{output}&\Sq^1&\Sq^2&\Sq^3\\ \hline
  a_2a_4&a_1a_4,\ a_2a_3&a_1a_3&a_1a_2\\
  a_2a_5& - & a_2a_3 & a_1a_3 .
 \end{array}
\]
For instance $\Sq^2(a_1a_3)=a_1a_5+a_2a_4$.
In the coaction the remaining increment acts by $T_p$ on the
coefficient. For $w=h_2$ the two coefficients after $T_1^2$ are
\[
          w[1,3]+a(w[1,4]+w[2,3]),\qquad w[2,3].
\]
For $w=h_1$ they are $w[1,2]+a w[1,3]$ and $w[1,3]$ after
$T_1^3$. Each second coefficient has degree zero, so equals its
square. Hence
\[
 \mathcal L(T_1^2 h_2)=h_2[1,3]+a h_2[1,4]^2,\qquad
 \mathcal L(T_1^3 h_1)=h_1[1,2].
\]

\smallskip\noindent\emph{The odd indices at $H\ge4$.}
Now $u$ is even. We list all single generators that reach each
index. The column gives the increment.
\begin{equation}\label{eq:completions-sources}
 \begin{array}{c|ccc}
            &0&u&2u\\ \hline
   a_\alpha &a_\alpha&a_p&-\\
   a_\beta  &a_\beta&a_\chi&a_\alpha\\
   a_\omega &a_\omega&-&a_\chi
 \end{array}
\end{equation}
In fact to reach $d_3u-1$ for $d_3=3,5,6$ with increment $i$ we
need $2i\le d_3u-1$ and $\binom{d_3u-1-i}{i}$ odd. If $u\nmid i$,
subtracting $i$ clears its lowest one-bit in $d_3u-1$.
For $i=lu$ the parity is that of $\binom{d_3-1-l}{l}$, giving
the table. A product of more than two distinct generators can
give two only by reducing a repeated index. The new index is
even and stays even under further reductions. This cannot give
either odd pair. Nor can we use $(\alpha,\alpha)$ as a source,
since $a_\alpha^2=a_{2\alpha}$ is a single generator.

For $j\in I_H$ put $b'=b_j$ and $w=h_j$ of degree $n_*-b'$.
Using \eqref{eq:completions-sources} on both factors gives
\[
\begin{aligned}
 (T_p^{b'}w)[\alpha,\beta]
  &=T_p^{b'-u}\big(w[p,\beta]+w[\alpha,\chi]\big)\\
  &\quad +T_p^{b'-2u}w[p,\chi]+T_p^{b'-3u}w[p,\alpha],\\
 (T_p^{b'}w)[\alpha,\omega]
  &=T_p^{b'-2u}w[\alpha,\chi]+T_p^{b'-3u}w[p,\chi].
\end{aligned}
\]
Here $w[\alpha,\beta], w[\alpha,\omega], w[p,\omega]$ have
negative degrees since $b'\ge H>p$. The remaining degrees are
\[
 \begin{array}{c|ccc}
    & w[p,\beta],\ w[\alpha,\chi]&w[p,\chi]&w[p,\alpha]\\ \hline
    \text{degree}& u+p-b'&2u+p-b'&3u+p-b'.
 \end{array}
\]
For a class $z$ of degree $d'$,
\eqref{eq:completions-twist} and instability give
$T_p^{d'+1}z=a z^2$ and zero in higher increments.
At $b'=2u$ this gives $a w[\alpha,\chi]^2$ in the first
coefficient, canceled by the square of the second times $a$.
At $b'=3u$ the same cancellation removes $a w[p,\chi]^2$.
For $j\le u/2$ we have $b'=4u-j$ and $|w[p,\chi]|=j-1$.
Its increment $2u-j$ vanishes. Its increment $u-j$ vanishes
for $j<u/2$ and gives $a w[p,\chi]^2$ for $j=u/2$.
Thus the complete list is
\[
\begin{aligned}
 \mathcal L(T_p^{H}h_H)
     &=h_H[p,\chi]+a h_H[p,\beta]^2,\\
 \mathcal L(T_p^{3u}h_u)
     &=h_u[p,\alpha],\\
 \mathcal L(T_p^{4u-j}h_j)
     &=T_p^{u-j}\big(h_j[p,\alpha]\big)
        +\begin{cases}
          a^3 h_j[p,\chi]^4 & j=u/2,\\
          0 & j<u/2
        \end{cases}
           \qquad(j\in I_H,\ j\le u/2).
\end{aligned}
\]
In particular for $H=4$ the last row is
$T_3^1(h_1[3,5])+a^3 h_1[3,7]^4$. The fourth power matters
even when its argument has degree zero.
For $H=2$ the first two rows were proved separately and there
is no last row.

\smallskip\noindent\emph{What integration can change.}
Let $\mathfrak a$ be the kernel of multiplication by
$a_{\mathcal B}^H$ in $H^*(\mathcal B)$ and let $\mathfrak b$
be the ideal generated by its pullback to $\widehat{\mathcal P}$.
Both are stable under squares. Indeed, for $z\in\mathfrak a$,
\[
             0=\Sq(a_{\mathcal B}^H z)
              =a_{\mathcal B}^H(1+a_{\mathcal B}^H)\Sq z .
\]
We cancel the factor with constant term one degree by degree,
then use Cartan for the extended ideal.
If $\pi_{\mathcal P}^*z\in\mathfrak b$ for $z\in H^p(\mathcal P)$,
then $\operatorname{pr}_0(z)\in\mathfrak a$. To see this, expand
the multipliers of the generators of $\mathfrak b$ in the module
basis. Their empty coefficients have degree at most $p$, so come
from $\mathcal B$ by the isomorphism for $\pi_{\mathcal B}^*$.
The empty coefficient of the product thus comes from $\mathfrak a$.

Put $\mathfrak d=\pi_{\mathcal P}^*(\pi_{\mathcal P})_!$.
This is a derivation. Indeed $1,x$ give a basis over $\mathcal P$
by Theorem~\ref{thm:leray} on the $S^p$ fibres, and $x^2$ comes
from $\mathcal P$ since its integral is $\Sq^p1=0$.
In this basis $\mathfrak d$ sends $x$ to one and pullbacks to
zero, which gives the product rule. It commutes with squares
since $w(HA_{\mathcal P})=1$. It commutes also with taking coaction
coefficients by naturality of sphere integration. The action gives
a pullback square of sphere bundles, and on the product with $H_0$
the disk boundary integrates the first factor.

On classes from $\widehat{\mathcal B}$ the image of $\mathfrak d$
lies in $\mathfrak b$, by base change and exactness of Gysin on
$\mathcal B$. For $i<p$ we have $\mathfrak d X_i=0$ by degree.
For $1\le l\le p$ the class $\Sq^l X_p+X_{p+l}$ is coinvariant
by $\binom pl=1$ modulo two, and hence comes from
$\widehat{\mathcal B}$. All these indices exist since $2p<m$.
As $\mathfrak d\Sq^l X_p=\Sq^l1=0$, this gives
$\mathfrak d X_{p+l}\in\mathfrak b$.
Differentiating the basis expansion of any $z$ of degree at most
$2p$ now gives
\[
                       \mathfrak d z\equiv z[p]\pmod{\mathfrak b}.
\]
Indeed the only remaining term removes $X_p$ from a product
containing it, just as the coefficient of $a_p$ does in the
primitive coaction.

For $i\ne p$ we have $(h_j[i])[p]=h_j[p,i]$ by coassociativity,
since only $a_p a_i$ has the coproduct term $a_p\otimes a_i$.
Applying the preceding congruence to $h_j[i]$ gives
\[
      h_j[p,i]\equiv\pi_{\mathcal P}^*(\kappa_j[i])
                          \pmod{\mathfrak b}
               \qquad\text{if } |h_j[i]|\le2p .
\]
The degrees $|h_H[\chi]|, |h_H[\beta]|, |h_u[\alpha]|$
are $2p,p+u-1,2p$, respectively. In the last row the degrees
$|h_j[\alpha]|$ and $|h_{u/2}[\chi]|$ are $p+u+j-1$ and
$p+u/2-1$. All are at most $2p$.

\smallskip\noindent\emph{The one coefficient left.}
Apply $\mathcal L$ to \eqref{eq:completions-changes}.
The term from $\widehat{\mathcal B}$ has zero positive coaction.
The congruence and the hypotheses on $\kappa_j$ remove the
first row and every term of the last row modulo $\mathfrak b$,
including the fourth power. The second row gives
\[
           \pi_{\mathcal P}^*\mathcal L(v)
               \equiv \pi_{\mathcal P}^*(\kappa_u[\alpha])
                                     \pmod{\mathfrak b}.
\]
Taking the empty coefficient and multiplying by $a_{\mathcal B}^H$
removes this last ambiguity, as proved above.
\end{proof}

\subsection{The secondary value after correction}

We first evaluate $\Lambda$ using the section. We will then
evaluate it a second time by integrating the defining systems.

\begin{lemma}\label{lem:completions-correction}
Use Set-up~\ref{setup:completions-data} and
Definitions~\ref{def:completions-systems}
and~\ref{def:completions-coefficients}.
Let $\eta$ satisfy the conclusion of Lemma~\ref{lem:completions-section}
and let $\eta_0$ be as in Lemma~\ref{lem:completions-descent}.
For every $v_0\in\Phi_{\mathcal P}(\eta_0)$ we have
\[
                         \Lambda(v_0)=a_{\mathcal B}^{H+p}.
\]
\end{lemma}

Thus removing the extra term from the input preserves the part
of the value that we will use.

\begin{proof}
We compute both coefficients for the value in
\eqref{eq:completions-value}. We then construct a system for the
correction whose value is killed by $\Lambda$.

\smallskip\noindent\emph{The coefficient on an orbit.}
In the sum on the right of \eqref{eq:completions-value}, before
multiplication by $a^p$, the degree is $4H-2=\alpha+\beta$.
Thus the $[\alpha,\beta]$ coefficient is a scalar which we can
read on an orbit. There $x$ restricts to $a_p$.
For $H=2$ the only nonzero term is
$\Sq^3(a_1\Sq^1 a_1)=\Sq^3(a_1^3)=a_2a_4$.
For $H\ge4$ use \eqref{eq:completions-sources}. The inner square
of degree $H$ vanishes by instability. For $j<u$ the outer degree
exceeds $3u$, the largest sum of increments into $\alpha,\beta$.
For $j=u$ we have $\Sq^u a_p=a_\alpha$, and in
$\Sq^{3u}(a_p a_\alpha)$ exactly one term gives the desired pair,
\[
                  (\Sq^u a_p)(\Sq^{2u}a_\alpha)=a_\alpha a_\beta .
\]
Thus the coefficient is one. The $[\alpha,\omega]$ coefficient
is zero by degree since $\alpha+\omega=4H-2+u$.
Multiplication by $a^p$ respects the group coefficients. Injectivity
of $\pi_{\mathcal P}^*$ gives $\mathcal L(v)=a_{\mathcal P}^p$.
Hence $\Lambda(v)=a_{\mathcal B}^{H+p}$, and
\eqref{eq:completions-ambiguity} gives this equality for every
value of $\eta$. This also finishes the case $H=2$.

\smallskip\noindent\emph{A system for the correction.}
For $H\ge4$ use $\sigma,\xi$ of Lemma~\ref{lem:completions-descent}.
On $\mathcal P\times\RP^\infty$ pull the twist and $\sigma$ from
$\mathcal P$ and write $z$ for the projective class.
The input $\sigma z^{2H}$ has the required inner vanishing by
$T_p\sigma=\sigma$ and $\Sq z^{2H}=z^{2H}+z^{4H}$.
Take any secondary value. On the slice at a point of $\RP^\infty$
it is a value of zero, so belongs to $\mathcal I(\mathcal P)$.
Indeed the zero system gives zero. Subtract the pullback of this
restriction, an allowed change because each of its outer sources
pulls back. The new value vanishes on the slice, hence is divisible
by $z$ by K\"unneth. This decomposition is degreewise finite since
$\RP^\infty$ has one generator in each degree. Pulling back by the
graph of a classifying map for $\xi$ gives a value of
$\sigma\xi^{2H}$ divisible by $\xi$.

\smallskip\noindent\emph{Why divisibility suffices.}
Multiplication by $a_1$ on the group cannot give either pair
$[\alpha,\beta]$ or $[\alpha,\omega]$. It leaves index one or,
after reducing repeated factors, an index which is a power of two,
unless the term truncates to zero. Both desired pairs have odd
indices greater than one. Thus for $w\in H^{n_*-1}(\mathcal P)$
the coaction of $\xi$ gives
\[
       \mathcal L(\xi w)
          =\xi\big(w[\alpha,\beta]+a\xi\,w[\alpha,\omega]^2\big).
\]
The bracket has degree $p-1$. Pull it back by $\pi_{\mathcal P}^*$
and multiply its full module expansion by $X_1$. When an index
repeats we use $X_{2^i}^2=X_{2^{i+1}}$ starting at $i=0$.
Every new index is at most $p<H$, within our choice of lifts.
Every product still has a positive index, so its empty coefficient
is zero.
This proves $\Lambda(\xi w)=0$. By addition of systems in
Lemma~\ref{lem:even-stable-cofiber}(i) the value just constructed
can be added to $v$ to give a value of $\eta_0$. All other values
differ by $\mathcal I(\mathcal P)$, proving the assertion.
\end{proof}

\subsection{Recovering the integral from the defining systems}

The two inputs on $\widehat{\mathcal P}$ agree. The contractions
of their inner squares need not agree. We want the integrals of
the classes measuring this difference. Keeping the contractions
lets us identify these integrals as boundary preimages for a
single relative class.

\begin{lemma}\label{lem:completions-integral}
Use Set-up~\ref{setup:completions-data} and
Definitions~\ref{def:completions-systems}
and~\ref{def:completions-coefficients}.
Let $\eta_0\in H^q(\mathcal P)$ and
$\gamma\in H^q(\widehat{\mathcal B})$ satisfy
$\pi_{\mathcal P}^*\eta_0=\widehat\varpi^*\gamma$.
Suppose $T_p^j\eta_0=0$ and $T_p^j\gamma=0$ for $j\in I_H$.
Then for every $v_0\in\Phi_{\mathcal P}(\eta_0)$ we have
\[
                   (\pi_{\mathcal B})_!\gamma=\Lambda(v_0).
\]
\end{lemma}

In particular this comparison will determine the product
$a_{\mathcal B}^H e_0$ for any choice of its factor $e_0$.

\begin{proof}
We integrate the difference of the systems to obtain a relative
lift of the integral. We show how a change of this lift acts on
the tuple of differences. Finally we choose the lift using $x$
so that Lemma~\ref{lem:completions-comparison} reads the integral.

\smallskip\noindent\emph{The tuple before integration.}
Put $\zeta=(\pi_{\mathcal B})_!\gamma$. Since
$\varpi^*\zeta=(\pi_{\mathcal P})_!\pi_{\mathcal P}^*\eta_0=0$,
choose $e_0\in H^p(\mathcal B)$ with $\zeta=a_{\mathcal B}^H e_0$
by \eqref{eq:completions-kernel}.
Choose a system $\widetilde\eta_0$ giving $v_0$ and any system
$\widetilde\gamma$ giving a value $v'$. In the notation of
Definition~\ref{def:even-systems} we use
\[
 K_0=\mathcal H(2H-1),\qquad
 K_1=\prod_{j\in I_H}\mathcal H(2H-1+j),\qquad
 \iota\colon\Omega K_1\longrightarrow E_\theta .
\]
The difference of the systems projects to zero in maps to $K_0$.
Exactness gives $h_j\in H^{q+j-1}(\widehat{\mathcal P})$ with
\begin{equation}\label{eq:completions-systems}
 \widehat\varpi^*\widetilde\gamma-\pi_{\mathcal P}^*\widetilde\eta_0
    =\iota_*(h_j U_-)_{j\in I_H}
           \quad\text{in }[\widehat{\mathcal P}^{-pA},E_\theta].
\end{equation}
On the fibre the only path that varies is the chosen loop, so
$\widehat\varphi\iota\simeq\Omega\varphi$ as in the proof of
Lemma~\ref{lem:even-stable-cofiber}. Applying $\widehat\varphi_*$ gives
\eqref{eq:completions-changes} for $v=v_0$. The classes $h_j$
can involve any part of the cohomology of $\widehat{\mathcal P}$.

\smallskip\noindent\emph{The twist after integration.}
For $V=\mathcal P,\mathcal B$ the disk and sphere of $HA_V$
give the cofiber sequence
\[
   \widehat V^{-pA}\xrightarrow{\pi_V} V^{-pA}
         \longrightarrow V^A
         \xrightarrow{\tau_V}\Sigma\widehat V^{-pA}.
\]
Indeed the disk adds $HA$, so the remaining twist is
$(H-p)A=A$. Write $U_+$ for its Thom class.
As in \eqref{eq:completions-boundary}, the last map pulls
$\Sigma(z U_-)$ back to $((\pi_V)_!z)U_+$.
By stability of squares this gives
\begin{equation}\label{eq:completions-integrate}
       (\pi_V)_!T_p z=\mathcal T((\pi_V)_!z),\qquad
                       \mathcal T=(1+a)\Sq .
\end{equation}
In particular $\mathcal T^j\zeta=0$ for $j\in I_H$.
On $\mathcal B$ the factor $1+a$ comes from the positive Thom
shift. Here $a_{\mathcal B}^H\ne0$, so we cannot use
\eqref{eq:completions-twist} on this base.

\smallskip\noindent\emph{One relative class for all the boundaries.}
Let $C_\varpi=\Cyl(\varpi)$ with $\mathcal P$ at the free end.
It retracts to $\mathcal B$ and carries the line from $\mathcal B$.
Write $\partial$ for the boundary of this pair and also for the
boundary of $(\widehat C_\varpi,\widehat{\mathcal P})$ obtained
by taking the sphere bundle of $HA$. The latter cylinder retracts
to $\widehat{\mathcal B}$.
Set $\kappa_j=(\pi_{\mathcal P})_! h_j$ and
$\widetilde\zeta=(\Sigma\widetilde\gamma)\tau_{\mathcal B}$.
Suspend \eqref{eq:completions-systems} and precompose with
$\tau_{\mathcal P}$. The $\widetilde\eta_0$ term vanishes by
consecutive arrows. Naturality gives the homotopy commutative square
\[
 \begin{array}{ccc}
 \mathcal P^A&\xrightarrow{\ \varpi^A\ }&\mathcal B^A\\
 {\scriptstyle(\kappa_j U_+)_j}\downarrow&&
                         \downarrow{\scriptstyle\widetilde\zeta}\\
 K_1&\xrightarrow{\ \Sigma\iota\ }&\Sigma E_\theta .
 \end{array}
\]
Projection of the right side to $\Sigma K_0$ gives $\zeta U_+$.

The cofiber of the upper map is the relative Thom space
$(C_\varpi,\mathcal P)^A$, obtained by collapsing the Thom space
over the free end. The lower cofiber is $\Sigma K_0$ with next
map $\Sigma\theta$ up to sign, by rotation of the fibre sequence.
The square induces a map of these cofibers. Explicitly, in the
mapping cone we use the right vertical map on the base, run a
chosen commuting homotopy on the first half of the cone, and
use the cone of the left vertical map on the second half.
Collapsing the base then gives the suspension of the left map
up to reparametrization. This construction works on CW spectra
using mapping cylinders and homotopy cones. Thus the induced
class is $r_0 U_+$ with
\begin{equation}\label{eq:completions-relative}
 r_0\in H^{H+p}(C_\varpi,\mathcal P),\qquad
 \absmap(r_0)=\zeta,\qquad
               \partial\kappa_j=\mathcal T^j r_0\quad(j\in I_H).
\end{equation}
The last equations use the next maps of both cofiber sequences.
Here and below the mod-two Thom isomorphism for a pair follows
by applying Theorem~\ref{thm:thom} on the space and its subspace
in their exact sequences. The Thom class on the space restricts
to the one on the subspace, so multiplication commutes with the
boundary. This identifies the relative groups by exactness and
gives the same square formula by Cartan.

\smallskip\noindent\emph{Changing the relative lift.}
Suppose $r_1,\kappa'_j$ also satisfy
\eqref{eq:completions-relative} in place of $r_0,\kappa_j$.
By exactness $r_1-r_0=\partial m_0$ for some
$m_0\in H^{H+p-1}(\mathcal P)$. Since squares commute with the
boundary and $a$ extends over the pair, exactness again gives
\[
            \kappa'_j=\kappa_j+\mathcal T^j m_0+\varpi^*g_j,
                 \qquad g_j\in H^{H+p+j-1}(\mathcal B).
\]
All base terms have zero positive coaction. To realize the other
change choose $M_0\in H^{q-1}(\widehat{\mathcal P})$ with
$(\pi_{\mathcal P})_!M_0=m_0$, using
Lemma~\ref{lem:neighborhood-disk}(iii).
Replace $h_j$ by $h_j+T_p^j M_0$. This preserves
\eqref{eq:completions-systems} since the added tuple comes from
$\Omega\theta$ on $M_0 U_-$. In particular its outer sum is zero
by the relation on the Thom spectrum. By
\eqref{eq:completions-integrate} the new integrals agree with
$\kappa'_j$ in every positive group coefficient. We may therefore
use any such relative lift and tuple to check the hypotheses and
compute the answer in Lemma~\ref{lem:completions-comparison}.

\smallskip\noindent\emph{A relative Euler class fixed by $x$.}
Write $\pi_{C_\varpi}$ for the sphere projection on the pair.
We choose $\mathfrak e\in H^H(C_\varpi,\mathcal P)$ by
\[
                     \pi_{C_\varpi}^*\mathfrak e=\partial x .
\]
To see existence and uniqueness, the relative Gysin sequence is
the sequence of the disk bundle relative to the disk over
$\mathcal P$, with the sphere bundle adjoined to that subspace
for the Thom term. The quotient of this union by the disk over
$\mathcal P$ is the sphere bundle modulo $\widehat{\mathcal P}$.
The relative Thom isomorphism just described gives the two
groups flanking $\pi_{C_\varpi}^*$ in degree $H$ as
$H^0(C_\varpi,\mathcal P)$ and $H^1(C_\varpi,\mathcal P)$.
Both vanish by connectedness and injectivity of $\varpi^*$ in
degree one from \eqref{eq:completions-kernel}.

The absolute image of $\mathfrak e$ pulls back to zero under
$\pi_{\mathcal B}^*$, so is zero or $a_{\mathcal B}^H$.
If it were zero we could write $\mathfrak e=\partial z_0$.
Then $x+\pi_{\mathcal P}^*z_0$ would extend over
$\widehat C_\varpi$, hence would come from $\widehat{\mathcal B}$
under $\widehat\varpi^*$. It integrates to one, whereas every
degree-$p$ class on $\widehat{\mathcal B}$ comes from $\mathcal B$
and integrates to zero. Thus $\absmap(\mathfrak e)=a_{\mathcal B}^H$.

For $1\le i<H$ choose $\mu_i$ on $\mathcal P$ with
$\partial\mu_i=\Sq^i\mathfrak e$. This is possible since
$\Sq^i a_{\mathcal B}^H=0$. As
$\pi_{\mathcal P}^*\mu_i+\Sq^i x$ extends over $\widehat C_\varpi$,
it is coinvariant. From the coaction of $x=X_p$, $\binom pi=1$
modulo two and injectivity of $\pi_{\mathcal P}^*$ we get
\[
                  \rho^*\mu_i=\mu_i\otimes1+1\otimes a_{p+i}.
\]
Likewise, for $z\in H^*(\mathcal B)$ with $a_{\mathcal B}^H z=0$,
choose $\psi(z)$ with $\partial\psi(z)=\mathfrak e z$.
Now $\pi_{\mathcal P}^*\psi(z)+x\,\widehat\varpi^*\pi_{\mathcal B}^*z$
extends, so
\[
              \rho^*\psi(z)=\psi(z)\otimes1+\varpi^*z\otimes a_p .
\]
Both computations use injectivity also after tensoring with
$H^*(H_0)$.

\smallskip\noindent\emph{The coefficient of the integral.}
Take $r_1=\mathfrak e e_0$. Since $\mathfrak e$ has degree $H$,
\[
           \Sq^H\mathfrak e=\mathfrak e^2
                            =\mathfrak e a_{\mathcal B}^H .
\]
In a relative cup product one factor can be replaced by its
absolute image, as is seen by forgetting the relative condition
on that cochain. For $j\in I_H$ put
\[
       z_j=\mathcal T^j e_0+a_{\mathcal B}^H\mathcal T^{j-H}e_0
\]
with negative increments zero. Then
$a_{\mathcal B}^H z_j=\mathcal T^j\zeta=0$ since
$\Sq(a_{\mathcal B}^H)=a_{\mathcal B}^H+a_{\mathcal B}^{2H}$.
By Cartan, $\mathcal T(\mathfrak e e_0)=(\Sq\mathfrak e)\mathcal T e_0$.
Thus a tuple satisfying \eqref{eq:completions-relative} for $r_1$ is
\[
       \kappa'_j=\psi(z_j)+
            \sum_{i=1}^{\min(j,H-1)}\mu_i\,
                              \varpi^*(\mathcal T^{j-i}e_0).
\]
The first term can contribute only index $p$. In the sum the
indices are $p+i$ with $i<H$, strictly below $\chi=p+H$ and
$\beta=p+3u$. The index $\alpha=p+u$ first occurs for $j=u$,
with coefficient $\varpi^*e_0$. This includes $H=2$, when the
index comes from $\mu_1$ in $\kappa'_1$.
The change of lift above therefore gives a tuple for
\eqref{eq:completions-changes} satisfying the comparison lemma.
It gives
\[
       \Lambda(v_0)
          =a_{\mathcal B}^H\operatorname{pr}_0(\varpi^*e_0)
          =a_{\mathcal B}^H e_0=\zeta .
\]
The system for $v_0$ was arbitrary, and the last product is
independent of the choice of $e_0$.
\end{proof}

\subsection{Returning to the neighborhood}

\begin{proof}[Proof of Theorem~\ref{thm:seven-input}]
If $a_Y^{H-1}=0$, then $y=0$ has the required integral
$a_Y^{2H-2}$ and squares. Otherwise take
Set-up~\ref{setup:completions-data}, using the given $N$.
Lemma~\ref{lem:completions-section} supplies $\eta$, and
Lemma~\ref{lem:completions-descent} gives $\eta_0$ and $\gamma$.
Their pullbacks agree and their inner squares after the shift
vanish. For any $v_0\in\Phi_{\mathcal P}(\eta_0)$,
Lemma~\ref{lem:completions-integral} identifies the integral and
Lemma~\ref{lem:completions-correction} gives its value,
\[
           (\pi_{\mathcal B})_!\gamma
               =\Lambda(v_0)=a_{\mathcal B}^{H+p}
                             =a_{\mathcal B}^{q-H+1}.
\]
The square formula for $\gamma$ in
Lemma~\ref{lem:completions-descent}(iii) has exponent $p$.
Through increment $H$ it also has exponent $q+1$, since
$(1+a)^{q+1}=(1+a)^p(1+a^{2H})$.

We can now undo the disk attachment. In our range
$3H-3\le i\le4H-3$ we have $0<i-p\le q<m$.
The upper end can reach $m$, so connectivity alone would not
exclude a kernel of $\widehat{\mathcal J}$ from
$H^i(M\times S^p)$. Lemma~\ref{lem:neighborhood-desuspension}(i)
covers these degrees for $\nu=7$ by extension from the diagonal
quotient across the disk. Thus $\gamma=\widehat{\mathcal J}(y)$
for a unique $y\in H^{q-1}(\widehat Y)$, and the same injection
applies after each required square. The integral and square
identities just proved are the hypotheses of
Lemma~\ref{lem:neighborhood-desuspension}(ii).
It removes one power of $a$ in the integral and the line factor
$1+a$ in the total square. This gives \eqref{eq:angular} with
$t=H$ on the entire $\widehat Y$.
\end{proof}

We can now use the two sheets over the same neighborhood.
The signs in \eqref{eq:paired} hold and $N$ contains every zero
of $U$. Since $H\le q$ and $t=H$, Theorem~\ref{thm:norm} gives a
class $P$ satisfying \eqref{eq:test} in degree $9H-5$, with
absolute image $b^{3H-1}(ac)^{3H-2}$. For the twenty labels in
dimension fifteen this requires a degree-thirteen class with image
$b^5(ac)^4$ and four square conditions. Ruling out the relative
class will force a zero of $F$. For the residual of
Proposition~\ref{prop:frames}, Proposition~\ref{prop:residual}
then gives one rotation fitting all $D+3H-1$ labels.
\section{The obstruction between \texorpdfstring{$7H$}{7H} and \texorpdfstring{$8H$}{8H}}\label{sec:12-upper}

In dimension $15$ take $15$ independent labels and five more.
At each rotation we fit the first $15$ values of a smooth odd function $f$.
If $v_{15+j}=\sum_{i=1}^{15}\alpha_{ij}v_i$, the five remaining
errors are
\[
 F_j(g)=f(gv_{15+j})-\sum_{i=1}^{15}\alpha_{ij} f(gv_i)
                   \qquad(1\le j\le5).
\]
In Set-up~\ref{setup:frames} take $k=1$ and let $J$ be the line
perpendicular to the first $14$ labels. Their contributions cancel
in $F(g)+F(gS)$. Take a $7$-plane $E$ containing $J$ and the six
remaining labels. Begin an orthonormal basis of $E$ with a unit
vector of $J$. In Proposition~\ref{prop:frames} the first column
then has character $B$ and the other six have character $C$.

For dyadic $H\ge2$ we use Definition~\ref{def:tests} to fit
$3H-1$ extra labels throughout $7H\le d<8H$.
In our example $H=2$, $r=5$ and $q=4$.
If the five errors never vanished together,
Theorems~\ref{thm:seven-input} and~\ref{thm:norm} would give a class
$P\in H^{13}(\cylpair,X)$ with $\absmap(P)=b^5(ac)^4$.
Thus $b^5(ac)^4$ would vanish on $X$ by exactness. We first show
why it survives. For $k=1$ this settles every dyadic $H\ge2$.
For $k>1$ we keep the relative class. Its absolute image forces
one coefficient of its rotation difference to be nonzero modulo
$(ac)^H$, while its squares force that coefficient to vanish.

For $D=7H+k$, $1\le k<H$ and $r=3H-1$ we have $D-k$ even and
$m=D-L=4H+1-k>0$. Take $V=kB\oplus(r+k)C$ as in
Proposition~\ref{prop:frames}. In each case we simplify the inverse classes
$\omega_j=[w(V)^{-1}]_j$ by pulling back to a sphere bundle
$B_0=S(\xi)$ over $BK$. We use $p_0\colon X_0\to B_0$ and
$(\cylpair_0,X_0)$ as in Definition~\ref{def:reflections-difference}.
In both cases $\xi$ is a sum of at least two lines of types $B,C$.
The base $BK=(\RP^\infty)^2$ is a connected CW complex, and $B_0$
is connected since the sphere fibre is connected. We can take a CW
model for $B_0$ using the cellular action by coordinate signs on the
sphere. With its canonical mod-two orientation, $\xi$ has Euler
class $w_{\rank\xi}(\xi)$ by Theorem~\ref{thm:thom}. This is a
nonzero monomial in $H^*(BK)=\Ftwo[b,c]$, so multiplication by it
is injective. Hence pullback gives, by Theorem~\ref{thm:gysin}
\cite[Theorem~12.2 and the mod-two sequence on p.~144]{milnor1974},
\[
 R_0=H^*(B_0)=\Ftwo[b,c]/\bigl(w_{\rank\xi}(\xi)\bigr).
\]
For the frame fibres we use the squarefree basis of
Theorem~\ref{thm:frames} with $1\le L<D$
\cite[Chapter~2, Theorem~2.3]{bruner2013}.

\begin{lemma}\label{lem:upper-absolute}
Let $H\ge2$ be dyadic, $k=1$, $D=7H+1$, $r=3H-1$ and $q=3H-2$.
On $X$ of Proposition~\ref{prop:frames} we have $b^r(ac)^q\ne0$.
\end{lemma}

Thus even the absolute image required in \eqref{eq:test} rules
out a relative lift when $k=1$.

\begin{proof}
We arrange that just one frame generator has a nonzero transgression.
We then reduce the proposed absolute image modulo that transgression.

\smallskip\noindent\emph{The kernel of $p_0^*$.}
Here $L=3H+1$ and $m=4H$. Take $\xi=5H C$, so $c^{5H}=0$ in
$R_0$. Since $V=B\oplus 3H C$, we have
\[
 (1+b)w(V)^{-1}=\frac{1+c^H}{1+c^{4H}}=1+c^H+c^{4H}
 \quad\text{in } R_0 .
\]
Expanding in powers of $b$ gives
\[
 \omega_{m+1}=b^{4H+1}+b^{3H+1}c^H+bc^{4H},\qquad
 \omega_j=b^{j-m-1}\omega_{m+1}\quad(j>m).
\]
In particular $\omega_{m+1}$ is monic in $b$ over
$\Ftwo[c]/(c^{5H})$, hence a nonzero divisor in $R_0$.

For $m+1<j\le D$ the class
$t_j+b^{j-m-1}t_{m+1}$ of Lemma~\ref{lem:reflections-classes}
has zero absolute image. It equals $\partial Y_{j-1}$ for some
$Y_{j-1}\in H^{j-1}(X_0)$. On a fibre the second term vanishes
and the first restricts to $\partial a_{j-1}$. The connecting map
of the cone pair is an isomorphism in these degrees, so $Y_{j-1}$
restricts to $a_{j-1}$. Lemma~\ref{lem:reflections-filtration}(ii)
with $i_0=m$ now identifies the image of $p_0^*$ with
\[
                  \Ftwo[b,c]/(\omega_{m+1},c^{5H}).
\]

\smallskip\noindent\emph{A surviving coefficient.}
For $D=15$ we have $\omega_9=b^9+b^7c^2+bc^8$ and $c^{10}=0$.
Thus
\[
 b^5(ac)^4=b^9c^4+b^5c^8=b^7c^6+b^5c^8 .
\]
This is a nonzero remainder on division by the monic polynomial
$\omega_9$. In general we look for $b^{4H-1}$ in the remainder of
\[
 b^r(ac)^q=\sum_{i=0}^q\binom qi b^{3H-1+i}c^{2q-i}.
\]
Each use of $\omega_{m+1}=0$ lowers the exponent of $b$ by $H$ or $4H$.
Since $q<3H$, only $i=H,2H$ can contribute. The identity
$(1+z)^q=(1+z^{2H})(1+z)^{H-2}$ gives coefficients $0,1$,
respectively. For $i=2H$ we reduce $b^{5H-1}$ once, obtaining
$b^{4H-1}c^H+b^{H-1}c^{4H}$. The coefficient we seek is therefore
$c^{2q-H}=c^{5H-4}\ne0$. The class survives on $X_0$ and hence
on $X$.
\end{proof}

For the rest of the test we use the whole rotation group.
On $\SO(D)=V_{D,D-1}$ the generators of Theorem~\ref{thm:frames}
restrict to $x^i$ along $\ell\mapsto g_\ell$, by
Lemma~\ref{lem:reflections-classes}(ii) at the identity frame.
For instance $a_1a_2$ and $a_3$ both give $x^3$. We need to
distinguish such a product from the single generator.

\begin{definition}\label{def:upper-coefficients}
In Definition~\ref{def:reflections-difference}, for
$P\in H^n(\cylpair_0,X_0)$ and $1\le i<D$, let
$\Xi_i(P)\in H^{n-1-i}(X_0)$ be the \emph{coefficient of $a_i$}
in $\Delta(P)$ in the squarefree basis of $H^*(\SO(D))$ on the
first factor. We use the same notation over $BK$.
\end{definition}

For odd $i$, the coefficient of $a_i$ in a product of two
positive-degree classes on $\SO(D)$ is zero. Indeed, in reducing
the product to the basis, the last replacement $a_j^2=a_{2j}$
needed to obtain a single generator would give an even index
\cite[Chapter~2, Theorem~2.4, and Chapter~6, Corollaries~6.5--6.6]{bruner2013}.
This observation lets us control the ambiguity of the relative lift.

\begin{lemma}\label{lem:upper-coefficient}
Let $H\ge4$ be dyadic and $k$ an integer with $2\le k<H$.
Put $D=7H+k$, $r=3H-1$ and $q=3H-2$.
In Definition~\ref{def:tests} let $P\in H^{r+2q}(\cylpair,X)$ satisfy
$\absmap(P)=b^r(ac)^q$. Then for the coefficient of
Definition~\ref{def:upper-coefficients} we have
\[
             \Xi_{4H-1}(P)\notin (ac)^H H^*(X).
\]
\end{lemma}

The absolute image alone forces this nonvanishing. We will use
the squares in \eqref{eq:test} to force the opposite conclusion.

\begin{proof}
We pull back to make $a^{4H}$ the only transgression needed.
We then show that changing the lift cannot change the coefficient
there, and test it modulo $(ac)^H$.

\smallskip\noindent\emph{The transgression in degree $4H$.}
Put $u=H-k$, so $1\le u\le H-2$,
$D=8H-u$ and $m=3H+u+1<4H$. This time take
\[
             \xi=3H B\oplus C,\qquad
             R_0=\Ftwo[b,c]/(\mu),\qquad \mu=b^{3H}c .
\]
Here $a=b+c$ is a nonzero divisor since it is prime to $\mu$.
The relation $\mu=0$ kills $b^{4H}c^{4H}$, so
$(1+b^{4H})(1+c^{4H})=1+a^{4H}$ in $R_0$. Hence
\[
 \begin{aligned}
 (1+a^{4H})w(V)^{-1}
   &=(1+b)^{4H-k}(1+c)^{4H-r-k}\\
   &=(1+b^H+b^{2H}+b^{3H})(1+b)^u(1+c)^{u+1}.
 \end{aligned}
\]
The first three terms in the first factor give degree at most
$2H+2u+1\le m$. The last kills every positive power of $c$ and
gives degree at most $3H+u$. Consequently
\[
       \omega_j=a^{4H}\omega_{j-4H}\quad(j>m),
       \qquad \omega_{4H}=a^{4H},
\]
with negative subscripts giving zero.

For $m\le i<D$, $i\ne4H-1$, choose $Y_i\in H^i(X_0)$ with
\begin{equation}\label{eq:upper-lifts}
             \partial Y_i=t_{i+1}+\omega_{i+1-4H}t_{4H}.
\end{equation}
Indeed the right side has zero absolute image by
Lemma~\ref{lem:reflections-classes}(i). The correction vanishes
on the fibre, so part~(ii) and the cone pair give $Y_i|_{V_{D,L}}=a_i$.
We have $m\le4H-1<D$ and $\omega_{4H}$ is a nonzero divisor.
Lemma~\ref{lem:reflections-filtration}(ii) with $i_0=4H-1$ gives a
free basis of squarefree products of the $Y_i$ over
\[
                 R'=R_0/(a^{4H}).
\]
This basis includes $1$ and works in all degrees. Already for
$D=30,31$ the degree of $P$ is $31$.

\smallskip\noindent\emph{Independence of the lift.}
We rotate the image of a frame on the left, writing
$\rho(g,\phi)=g\phi$. By Lemma~\ref{lem:reflections-difference}(i),
$\Xi_{4H-1}(\partial v)$ is the coefficient of $a_{4H-1}$ in
$\rho^*v$. The constant coefficient is $v$ by restriction to the
identity. Thus $v\mapsto\Xi_{4H-1}(\partial v)$ is a derivation
by the odd-index observation above. It vanishes on base classes.
By \eqref{eq:upper-lifts} and Lemma~\ref{lem:reflections-classes}(i)
it takes $Y_i$ to
$\omega_{i+1-4H}+\omega_{i+1-4H}\omega_0=0$.
The free basis therefore gives $\Xi_{4H-1}(\partial v)=0$ for
every $v$ on $X_0$.

Let $P_0$ be the pullback of $P$ and put $\beta=b^r(ac)^{H-2}$.
In $R_0$ we have
\[
 \absmap(P_0)=\beta a^{2H}(a^{2H}+b^{2H})=a^{4H}\beta .
\]
Indeed $r+2H\ge3H$ and $H-2\ge1$, so $\mu$ divides the discarded
term. By exactness $P_0=\beta t_{4H}+\partial v$ for some
$v\in H^{r+2q-1}(X_0)$. As
$\Xi_{4H-1}(t_{4H})=\omega_0=1$, we get
$\Xi_{4H-1}(P_0)=\beta$ on $X_0$.

\smallskip\noindent\emph{Nonvanishing modulo the product.}
Taking the coefficient of $1$ splits the inclusion of $R'$ as
an $R'$-module. Thus it suffices to detect $\beta$ in
$R'/((ac)^H)$. Write $b=a+c$. In degree $5H-5$ add the
coefficients of
\[
                a^{4H-3}c^{H-2}\qquad\text{and}\qquad
                a^{H-3}c^{4H-2}.
\]
This functional kills multiples of $a^{4H}$ and of $(ac)^H$.
Modulo $(ac)^H$ we have
$\mu=(a^H+c^H)^3c\equiv a^{3H}c+c^{3H+1}$.
In a multiple of $\mu$ both indicated coefficients are the
coefficient of $a^{H-3}c^{H-3}$ in the multiplier. Their sum is zero.
For $\beta=(a+c)^{3H-1}(ac)^{H-2}$ the first coefficient is $1$
and the second is $0$. This proves nonvanishing on $X_0$.
By naturality of $\Delta$ in Lemma~\ref{lem:reflections-difference}(i),
divisibility on $X$ would imply divisibility on $X_0$.
\end{proof}

\begin{theorem}\label{thm:seven-test}
Let $H\ge2$ be dyadic and $1\le k<H$. For $D=7H+k$, $r=3H-1$,
$q=3H-2$ and $t=H$, there is no class $P$ satisfying \eqref{eq:test}.
\end{theorem}

For $k>1$ the square equations relate our coefficient to one
in degree only $2H-5$ on $X$. In that degree we can work entirely
with polynomials on $BK$.

\begin{proof}
Suppose $P$ exists. For $k=1$ exactness contradicts
Lemma~\ref{lem:upper-absolute}. Hence $2\le k<H$ and $H\ge4$.
We first relate three rotation coefficients by squares. We then
determine the one of lowest degree by reducing separately modulo
$a^H$ and $c^H$.

\smallskip\noindent\emph{Three coefficients linked by squares.}
We return to the original pair $(\cylpair,X)$. For $1\le j\le 2H$
the error in \eqref{eq:test} is $(ac)^H P_j$ with $P_j$ relative
on this pair. Its rotation difference is $(ac)^H\Delta(P_j)$
by Lemma~\ref{lem:reflections-difference}(i). We now take coefficients
in $H^*(X)/((ac)^H)$, which inherits the squares by the Cartan formula.
Put $\mathcal T=\wpoly^{-1}\Sq$ and write $\mathcal T^j$ for its
part raising degree by $j$. We abbreviate $Z_i(P),\Xi_i(P)$ to
$Z_i,\Xi_i$.

Consider $D=30,31$, where $H=4$ and $k=2,3$ respectively.
For reflections Lemma~\ref{lem:reflections-recurrence} with
$N_0=32$ and $h=4,8$ gives
\[
 \mathcal T^j Z_{27}=0\quad(0<j<4),\qquad
 \mathcal T^4 Z_{27}=Z_{23},\qquad
 \mathcal T^8 Z_{23}=Z_{15}.
\]
Here $32-D\le h$, $j\le 2t=8$ and $h+j\le16\le30$ for the
increments used. In general we take the dyadic $N_0=8H>D$ and
$h=H,2H$, with $8H-D=H-k\le h$ and $h+j\le4H\le8H-2$.

We check the corresponding equations for $\Xi_i$ before restricting
to reflections. Since $\Delta$ commutes with squares,
$\Sq\Delta(P)=\wpoly\Delta(P)$ through increment $2H$ in the
quotient. Multiply by $\wpoly^{-1}$ degree by degree. For odd
$1\le i<D$ and $0<j<i$, $j\le2H$, the coefficient of $a_i$ gives
\[
           0=\sum_{v=0}^j\binom{i-v}{v}\mathcal T^{j-v}\Xi_{i-v}.
\]
Indeed squares of products of two positive-degree classes stay
decomposable by Cartan. Only the terms $\Sq^v a_{i-v}$ can contribute
by Theorem~\ref{thm:frames}.

Take $(i,\ell)=(7H-1,H)$ or $(6H-1,2H)$. Both indices are below $D$,
and $i+1$ is an odd multiple of $\ell$. For $0<v<\ell$ the binary
digits of $i-v$ below $\ell$ complement those of $v$. Thus
$\binom{i-v}v$ is even, by expanding $(1+z)^{i-v}$ as a product
of $1+z^{2^p}$ over the nonzero digits. For $v=\ell$ the digit
at $\ell$ in $i-\ell$ is one. With $\gamma=\Xi_{7H-1}$ we obtain
\begin{equation}\label{eq:upper-squares}
 \mathcal T^j\gamma=0\quad(0<j<H),\qquad
 \Xi_{6H-1}=\mathcal T^H\gamma,\qquad
 \Xi_{4H-1}=\mathcal T^{2H}\Xi_{6H-1}.
\end{equation}

\smallskip\noindent\emph{The low-degree coefficient vanishes.}
Put $d_0=r+2q-7H=2H-5$, the degree of $\gamma$.
Since $d_0+H<3H<m=4H+1-k$, Lemma~\ref{lem:reflections-filtration}(i)
over $BK$ identifies $H^*(X)$ with $\Ftwo[a,b]$ through degree
$d_0+H$. The same holds after quotienting both rings by $(ac)^H$,
since the isomorphism also holds in the degrees of the multipliers.
In particular $\gamma$ has a unique polynomial representative
since $d_0<2H$.

Reduce first modulo $a^H$. If the reduction is nonzero, write its
term of lowest $a$-degree as $a^\nu b^{d_0-\nu}$, $0\le\nu<H$.
The operation $\mathcal T$ never lowers the exponent of $a$.
At this lowest exponent we may set $a=0$ in the multiplier
$(1+a)^\nu(1+b)^{d_0-\nu}\wpoly^{-1}$. Thus the coefficient of
$a^\nu b^{d_0+j-\nu}$ in $\mathcal T^j\gamma$ is
\[
             \binom{d_0-\nu-r-q}{j}=\binom{-4H-2-\nu}{j}.
\]
For any integer $\alpha$ we read $\binom\alpha j$ in the series
$(1+z)^\alpha$. Modulo $z^H$ this depends only on $\alpha\bmod H$, since
$(1+z)^H=1+z^H$. Of the representatives $0,\ldots,H-1$ only
zero gives the constant series $1$ modulo $z^H$. By
\eqref{eq:upper-squares} the coefficients vanish for $0<j<H$,
forcing $\nu=H-2$.

Put $s=H/2\ge2$. The polynomial
\[
                     g_a=b^{s-1}(ac)^{s-2}a^s
\]
has degree $d_0$ and lowest term $a^{H-2}b^{H-3}$. It satisfies
the same equations modulo $a^H$, since
\[
 \mathcal T(g_a)
   =g_a(1+a)^{-4s}(1+b)^{-5s}(1+c)^{-5s}
   \equiv g_a(1+b)^{-10s}\pmod{a^H}.
\]
Indeed $(1+a)^{4s}\equiv1$ modulo $a^H$. Also $a^s$ divides
$g_a$ and $c^s=b^s+a^s$, so we may replace $c^s$ by $b^s$ in
the multiplier. The final factor $(1+b^H)^{-5}$ has no positive
terms below degree $H$. If the reduction of $\gamma$ is nonzero,
adding $g_a$ cancels its lowest term. A nonzero sum would solve
the same equations with lowest exponent greater than $H-2$.
This proves uniqueness. Interchanging $a,c$ fixes $b$ and
$\wpoly$. We conclude that for some
$\epsilon_a,\epsilon_c\in\Ftwo$,
\[
 \gamma\equiv\epsilon_a g_a\pmod{a^H},\qquad
 \gamma\equiv\epsilon_c g_c\pmod{c^H},\qquad
 g_c=b^{s-1}(ac)^{s-2}c^s .
\]
For $D=30,31$ these polynomials are $ba^2$ and $bc^2$.

Compare the two reductions in $\Ftwo[a,c]/(a^H,c^H)$.
The coefficient of $a^{H-2}c^{H-3}$ is one in $g_a$ and zero in
$g_c$. The reversed exponents give the opposite values. Thus
$\epsilon_a=\epsilon_c=0$. The polynomial $\gamma$ is divisible
by the relatively prime powers $a^H$ and $c^H$, hence by $(ac)^H$.
Its degree is below $2H$, so it vanishes.

Now \eqref{eq:upper-squares} gives first $\Xi_{6H-1}=0$ and then
$\Xi_{4H-1}=0$ modulo $(ac)^H$. This contradicts the coefficient
forced by the absolute image in Lemma~\ref{lem:upper-coefficient}.
\end{proof}

\begin{corollary}\label{cor:seven-band}
Let $H\ge2$ be dyadic. For every integer $7H\le d<8H$,
$n(d)\ge d+3H-1$.
\end{corollary}

In particular the five errors in dimension $15$ vanish together
at some rotation, giving a fit to all $20$ labels.

\begin{proof}
Write $D=d=7H+k$ and $r=3H-1$. At $k=0$ apply
Theorem~\ref{thm:even} with $s=H$ and odd multiplier $7$.
For $1\le k<H$, take an admissible list of $D+r$ labels and a
smooth odd $f$. We have $D-k=7H$ even and $D-L=4H+1-k>0$.
The first $D-k$ labels have a common perpendicular space of
dimension at least $k$. Choose a $k$-plane $J$ in it. Together with
the remaining $r+k$ labels it spans at most $L=r+2k$ dimensions,
so we can choose an $L$-plane $E$ containing them all.
Proposition~\ref{prop:frames} gives \eqref{eq:paired} for the
residual $F$ of Proposition~\ref{prop:residual}.

If $F$ never vanishes, compactness gives
$0<\delta<\min_G\|F\|$. The open set $N=\{\|U\|<\delta\}$ is
invariant by the signs in \eqref{eq:paired} and contains every
zero of $U$. Theorem~\ref{thm:seven-input} gives \eqref{eq:angular}
on the sphere bundle over $N/\langle S\rangle$ with
$q=3H-2\ge H$ and $t=H$. Theorem~\ref{thm:norm} then gives
\eqref{eq:test} on $(\cylpair,X)$, contrary to
Theorem~\ref{thm:seven-test}. Thus $F$ itself vanishes at some $g$.
By Proposition~\ref{prop:residual} one linear functional fits all
$D+r$ values at this rotation.
\end{proof}
\section{The interval between \texorpdfstring{$12s$}{12s} and \texorpdfstring{$14s$}{14s}}\label{sec:13-middle}

We retain Set-up~\ref{setup:frames} and the two tests of
Definition~\ref{def:tests}. For dyadic $s$ and $D=12s+k$ with
$0<k<2s$, we want to fit $\lceil 4D/3\rceil$ labels. We argue in
two steps.

First suppose the residual never vanishes. Where $F(g)$ and $F(gS)$
nearly cancel, we subtract their average from $F(g)$ and normalize.
This gives a direction which changes sign under $S$. It still depends
on how we complete the frame to a rotation. We show how to remove
this dependence from a cohomology class of the direction.

The norm then gives a relative class with prescribed absolute image.
In the second step we test it by reflections. Among the coefficients
we need, the square identities leave just one undetermined modulo
the allowed error. Even with this coefficient the absolute image
misses a particular monomial. For $D=13$ it misses $b^6c^9$.

\begin{proposition}\label{prop:middle-input}
Let $s\ge1$ be dyadic, $1\le k<2s$, $H=4s$,
$D=12s+k$, $h=\lceil k/3\rceil$, $r=H+h$.
In Set-up~\ref{setup:frames} suppose \eqref{eq:paired} holds and
$F$ never vanishes. For any $0<\delta<\min_G\|F\|$ put
$N=\{x\in M:\|U(x)\|<\delta\}$. Then \eqref{eq:angular}
holds with $q=r$ and $t=H-1$.
\end{proposition}

The class we seek has degree $r-1$ and must integrate to $a^h$.
Two completions of the same frame differ by right multiplication
by an element of $\SO(m)$. Writing $u=2s-k$, we have
\[
 m=\dim W=D-r-2k=6s+u-h,\qquad
 1\le h\le s,\qquad 5s<m<8s,\qquad r-1<5s .
\]
We first determine which classes on this group can account for a
change of completion. Since $\SO(m)=V_{m,m-1}$ with $m>1$, we use
the generators $a_i$, their squarefree basis and their squares from
Theorem~\ref{thm:frames}
\cite[Theorem~2.4 and Corollaries~6.5--6.6]{bruner2013}.

\begin{lemma}\label{lem:middle-squares}
Let $s\ge1$ be dyadic, $H=4s$ and $5s<m<8s$. Let
$0\ne v\in H^i(\SO(m))$ with $1\le i<5s$. If
$\Sq^j v\in\Ftwo a_H$ for every $j>0$, then $v=a_H$ or $v=a_{2s}$.
\end{lemma}

All positive squares of $a_H$ vanish, since $H$ is dyadic and
$2H\ge m$. The other possibility has $\Sq^{2s}a_{2s}=a_H$.

\begin{proof}
We separate the generators from their products by mapping them to
power sums. We then rule out terms involving two or more variables
by examining the smallest exponents.

\emph{Power sums detect the classes.}
Give the variables $\xi_l$ degree one. There is an injection
\[
 \Phi\colon H^*(\SO(m))\longrightarrow
 \Ftwo[\xi_1,\ldots,\xi_{m-1}]/(\xi_1^m,\ldots,\xi_{m-1}^m),
 \qquad a_d\longmapsto\sum_{l=1}^{m-1}\xi_l^d .
\]
Indeed, squaring doubles the index, with all indices at least $m$
giving zero. These relations suffice since they reduce products to
the squarefree basis. In a nonzero sum of basis products choose a
longest product $a_{i_1}\cdots a_{i_p}$. Only this product supplies
$\xi_1^{i_1}\cdots\xi_p^{i_p}$, and it does so once, since the
indices are distinct. This proves injectivity. The substitution
$\Sq\xi_l=\xi_l+\xi_l^2$ gives
$\Sq^j\Phi(a_d)=\binom dj\Phi(a_{d+j})$, so $\Phi$ commutes with
squares by Cartan.

\emph{The terms in one variable.}
Every surviving monomial in a square uses exactly the variables of
its source. We may thus work separately with each set of variables
occurring with positive exponent. For an integer $d>0$ write
$\beta(d)$ for the largest power of two dividing $d$. Expanding
$(1+z)^d$ as a product of $1+z^{2^l}$ over the set bits of $d$
shows that $\binom dj$ is odd exactly when the set bits of $j$
are among those of $d$. The first positive such $j$ is $\beta(d)$.
If $d$ is less than a power of two, adding $\beta(d)$ takes it at
most to that power, since $\beta(d)$ divides the difference.

For $0<d<H$ this gives $d+\beta(d)\le H$. For $H<d<5s$ write
$d=H+e$. Then $\beta(d)=\beta(e)$ and $d+\beta(d)\le H+s<m$.
Thus among these positive degrees below $5s$ only $\xi_l^H$ is
killed by every positive square. To allow a nonzero square landing
in degree $H$, we must have $d=H-f$ with $f=\beta(d)\le 2s$.
If $f<2s$, then $f\le s$ and the binary expansion of $H-f$
also contains $2f$. Hence
$\Sq^{2f}\xi_l^{H-f}=\xi_l^{H+f}\ne0$, in degree above $H$.
This leaves $d=2s$ or $H$.

\emph{Terms involving several variables vanish.}
Fix a set of at least two variables. Its part of $\Phi(v)$ is
killed by all positive squares, since $\Phi(a_H)$ uses only
one variable in each term. Suppose this part is nonzero. Expand in
one of these variables, say $\xi_1$, and let $G_{d_0}$ be the
coefficient of the lowest power $\xi_1^{d_0}$ present. The
coefficient of $\xi_1^{d_0}$ in the $j$th square is $\Sq^j G_{d_0}$,
since squares never decrease an exponent. Thus $G_{d_0}$ is also
killed by all positive squares, with one fewer variable in every
term. We may repeat this reduction
until just two variables remain, both present in every term.

In two variables $\xi,\eta$ the same argument shows that the
coefficient at the least $\xi$-exponent must be $\eta^H$.
Interchanging the variables gives the same conclusion for $\xi$.
Thus for some $1\le e<s$ we have a polynomial
\[
 g=\sum_{d=e}^{H}\mu_d \xi^d\eta^{H+e-d},
 \qquad \mu_e=1,\qquad \Sq^j g=0\quad(j>0).
\]
If $e$ is odd, the coefficient of $\xi^{e+1}\eta^H$ in $\Sq^1 g$
is $e\mu_e+(H-1)\mu_{e+1}$, so $\mu_{e+1}=1$. But the coefficient
of $\xi^{e+1}\eta^{H+1}$ in $\Sq^2 g$ is
\[
             eH\mu_e+\binom{H-1}{2}\mu_{e+1}=1 .
\]
Here $H-1\equiv3\pmod4$, there is no term with $d=e-1$, and
$H+1<m$, so this is a contradiction.

For $e$ even and $d$ odd, the coefficient of
$\xi^{d+1}\eta^{H+e-d}$ in $\Sq^1 g$ is $\mu_d$, since
$H+e-d-1$ is even. Thus $\mu_d=0$ for odd $d$ and $g=g_0^2$,
where we obtain $g_0$ by halving both exponents in each surviving
term. All positive squares of $g_0$ vanish at truncation $\lceil m/2\rceil$.
Indeed, $\Sq^{2j}(g_0^2)=(\Sq^j g_0)^2$, and distinct monomials
below that truncation have distinct nonzero squares at truncation $m$.
We may repeat with $e,s,H$ halved and $m$ replaced by $\lceil m/2\rceil$.
The new truncation is still greater than $5(s/2)$ and at most
$8(s/2)$, the two bounds used above. Eventually $e$ is odd.

Only the terms in one variable remain. Symmetry gives the same
coefficient on each variable, so injectivity of $\Phi$ proves the
claim.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:middle-input}]
We construct the class over completed frames, find the part that
changes with the completion, and subtract it before integrating.

\emph{A class over completed frames.}
The two signs of $U$ make $N$ invariant and it is open. For $N$
empty take $y=0$. Otherwise put $Y_0=M/\langle S\rangle$ and
$Y=N/\langle S\rangle$. We have a principal $H_0$-bundle
$Q=G/\langle S\rangle\to Y_0$. Indeed, $S$ negates the last $r+k$
columns of a frame and centralizes $H_0$, so a local choice of sheet
in $M$ followed by a local completion gives a trivialization.
Let $p\colon Q_Y\to Y$ be its restriction. The line $A$ of the
cover $M\to Y_0$ pulls back to the line of $G\to Q$, since
exactly one of $g,gS$ projects to a chosen sheet. On $Y$ this is
the sign convention of Definition~\ref{def:tests}.

A hat denotes the sphere bundle of $HA$ pulled back to the
indicated space. Thus we have a pullback square
\[
\begin{array}{ccc}
 \widehat{Q_Y}&\xrightarrow{\ \widehat p\ }&\widehat Y\\
 {\scriptstyle\pi_{Q_Y}}\downarrow&&\downarrow{\scriptstyle\pi}\\
 Q_Y&\xrightarrow{\ p\ }&Y .
\end{array}
\]
On $Q_Y$ the direction promised above gives a section of $S(rA)$.
In the sheet $g$ it is
\[
 Z(g)=\frac{F(g)-U(\pi_M g)/2}{\|F(g)-U(\pi_M g)/2\|}.
\]
The numerator changes sign by \eqref{eq:paired} and has norm
greater than $\delta/2$.

Cut $S(rA)$ along the equator perpendicular to $Z$. The hemisphere
containing $Z$ retracts onto the section. Thus the cohomology
relative to the section is that of the opposite disk bundle
$D(Z^\perp)$ relative to $S(Z^\perp)$, by excision using a collar
of the equator. We use the Thom isomorphism of
Theorem~\ref{thm:thom} \cite[Theorems~8.3 and~8.7]{bruner2013}
and the Gysin sequence of Theorem~\ref{thm:gysin}
\cite[Theorem~12.2, pp.~143--145]{milnor1974}. The bundles have
positive ranks and canonical mod-two orientations. The bases are
manifolds, so we can pull back to homotopy equivalent CW complexes.

The Thom class of $Z^\perp$ gives an absolute class
$\alpha\in H^{r-1}(S(rA|_{Q_Y}))$ restricting to the generator
on each sphere. Since $Z$ spans a trivial line,
$\Sq\alpha=(1+a)^r\alpha$. Pull $\alpha$ back to
$\widehat{Q_Y}$ by using the first $H$ coordinates of $rA$,
and call the result $z$. We obtain
\begin{equation}\label{eq:middle-section}
      \Sq z=(1+a)^h z,\qquad (\pi_{Q_Y})_!z=a^h .
\end{equation}
Indeed, $HA$ has a tautological unit vector on its sphere bundle,
so $a^H=0$ there and $(1+a)^H=1$. For the integral, the boundary
of $\alpha$ in the disk pair of $rA$ is the Thom class by its
restriction to every fibre. The Thom class of $HA\oplus hA$ is
the product of the two Thom classes, as the product gives the
generator in each fibre. Restricting to $HA$ puts the second
factor on its zero section. We therefore get the Thom class of
$HA$ times $a^h$, which gives the second equality by the definition
of sphere integration.

\emph{The coinvariants come from $\widehat Y$.}
We use coinvariants in the sense of Definition~\ref{def:neighborhood-coaction}
for the right action $\rho$ of $H_0$ on $\widehat{Q_Y}$ fixing
the sphere vector. Choose an orthonormal basis of $J^\perp$
ending with a basis of $W$, so that
$H_0=\SO(m)$ is a block in $\SO(3H)$. Recording the images of
an orthonormal basis of $J$ gives a bundle
\[
 \widehat Q\longrightarrow V_{D,k}
 \quad\text{with fibre}\quad
          (S^{H-1}\times\SO(3H))/\{\pm1\}.
\]
In fact $D-k=3H$ and the change of sheet negates both the sphere
vector and the remaining $3H$ columns. This description follows
in local trivializations of $G\to V_{D,k}$. The base is
$(3H-1)$-connected by successively choosing frame vectors, with
sphere dimensions from $D-1$ down to $3H$. Hence restriction to
the fibre is an isomorphism through degree $3H-2$ by the Serre
spectral sequence. Only column zero occurs in this range and any
outgoing differential lands in a positive column at most $3H-1$.

Theorem~\ref{thm:lifts} applies to this fibre with dyadic $H\ge4$
and odd multiplier $3$. At a fixed sphere vector its lifts restrict
to the generators of $\SO(3H)$. By block compatibility in
Theorem~\ref{thm:frames} they restrict further to $a_i$ on
$\SO(m)$ for $1\le i<m$. Since $m-1\le3H-2$, these lifts extend
to $\widehat Q$. They give the same classes on every $H_0$-orbit,
since a path in the connected space $\widehat Q$ gives a homotopy
of orbit maps. Restrict the lifts to $\widehat{Q_Y}$ and denote
them by $X_i$. Their squarefree products restrict to a basis on
each fibre of $\widehat p$. This basis is finite over $\Ftwo$,
so Theorem~\ref{thm:leray} \cite[Theorem~4D.1]{hatcher2002} makes
these products a free basis over $H^*(\widehat Y)$.

In particular $\widehat p^*$ is injective. Its image consists
exactly of the coinvariants. Indeed, base classes are coinvariant.
In the coaction on a squarefree product $X_I$ indexed by $I$
the term of highest group degree is
$1\otimes a_I$, by restriction to the orbits. If a basis expansion
uses products of positive degree, take the largest such degree.
The coefficients of the corresponding $a_I$ cannot cancel, by
independence and injectivity of $\widehat p^*$. In particular
\begin{equation}\label{eq:middle-power}
 \rho^*X_1=X_1\otimes1+1\otimes a_1,\qquad
 \rho^*(X_1^H)=X_1^H\otimes1+1\otimes a_H ,
\end{equation}
using $a_1^H=a_H$ and $H<m$.

\emph{Only the term in $a_H$ can depend on the completion.}
Write
\[
 \Theta=\rho^*z+z\otimes1,\qquad \mathcal L=(1+a)^{-h}\Sq
       \quad\text{on } H^*(\widehat{Q_Y}).
\]
The inverse is finite since $a^H=0$. Let $\Theta_i$ denote the
part of $\Theta$ of group degree $i$, and $\mathcal L^j$ the
part of $\mathcal L$ raising degree by $j$. We have $\Theta_0=0$
by the identity element. Since $a$ comes from $\widehat Y$,
Cartan and \eqref{eq:middle-section} give
\[
                  (\mathcal L\otimes\Sq)\Theta=\Theta .
\]
If $\Theta\ne0$, take its largest group degree $d$. At total
increment $j>0$ and group degree $d+j$ the only contribution is
$(1\otimes\Sq^j)\Theta_d$, so this vanishes. Expand with linearly
independent coefficients on the left. Every class on the right
is killed by all positive squares. As $d\le r-1<5s$ and $5s<m<8s$,
Lemma~\ref{lem:middle-squares} gives
\[
             d=H,\qquad \Theta_H=\gamma\otimes a_H,\qquad
             \gamma\in H^{h-1}(\widehat{Q_Y}).
\]
Take $\gamma=0$ if $\Theta=0$.

If there are lower terms, let $i$ be the largest positive group
degree below $H$ occurring in $\Theta$. Comparing increment $j>0$
in group degree $i+j$ now gives
\[
 (1\otimes\Sq^j)\Theta_i=
 \begin{cases}
    \mathcal L^j\gamma\otimes a_H & i+j=H,\\
    0 & i+j\ne H .
 \end{cases}
\]
Only group degrees at least $i$ can contribute, and $a_H$ has no
positive square. Applying the lemma to the right factors again
gives $i=2s$ and $\Theta_{2s}=\gamma'\otimes a_{2s}$ for some
$\gamma'\in H^{r-1-2s}(\widehat{Q_Y})$.

Thus there are no terms strictly between $2s$ and $H$. In group
degree $H$ the increments $1\le j<2s$ give
$\mathcal L^j\gamma=0$. Multiplying back by $(1+a)^h$ gives
$\Sq^j\gamma=\binom hj a^j\gamma$ in this range. For $j\ge2s$
both sides vanish by instability and $h\le s$. Hence
$\mathcal L\gamma=\gamma$. The equation for $i=j=2s$ would now
give $\gamma'\otimes a_H=0$, contradicting the choice of $i$.
We have proved
\[
          \rho^*z=z\otimes1+\gamma\otimes a_H,\qquad
          \Sq\gamma=(1+a)^h\gamma .
\]

\emph{The correction preserves the integral.}
Associativity of the action gives $\rho^*\gamma=\gamma\otimes1$
by comparing the coefficients of $a_H$ in the last factor of
the two iterated coactions, since $a_H$ is primitive.
By \eqref{eq:middle-power}, the coaction on $\gamma X_1^H$ adds
exactly $\gamma\otimes a_H$. The sum $z+\gamma X_1^H$ is
coinvariant, so there is a unique $y\in H^{r-1}(\widehat Y)$ with
\[
                  \widehat p^*y=z+\gamma X_1^H .
\]
The total square of $X_1^H$ is $X_1^H+X_1^{2H}$. Thus through
increment $H-1$ the correction has the same square formula as $z$.
By injectivity and $(1+a)^H=1$ on $\widehat Y$ we obtain
$\Sq^j y=\binom rj a^j y$ for $1\le j<H$.

Both $X_1$ and $\gamma$ have degree below $H-1$, so they pull back
from $Q_Y$ by the Gysin sequence. Hence $\gamma X_1^H$ pulls
back too and integrates to zero. By naturality and
\eqref{eq:middle-section},
\[
                     p^*(\pi_!y)=p^*(a^h).
\]
In degree $h<H$ the map $\pi^*$ is injective by the same sequence.
Since $\pi_{Q_Y}^*p^*=\widehat p^*\pi^*$, the map $p^*$ is
injective there as well. This proves $\pi_!y=a^h$ and completes
\eqref{eq:angular}.
\end{proof}

We now pass from the neighborhood of the zeros of $U$ to the
whole frame bundle. If there is no fit, the preceding proposition
and Theorem~\ref{thm:norm} will give a class $P$ as in \eqref{eq:test}.
To rule it out we need to recover information about $\absmap(P)$
from the coefficients $Z_i(P)$ of
Definition~\ref{def:reflections-difference}. The next lemma explains
why we can afford to leave one coefficient undetermined.

\begin{lemma}\label{lem:middle-recovery}
Let $s\ge1$ be dyadic, $1\le k<2s$, $H=4s$, $D=12s+k$,
$h=\lceil k/3\rceil$ and $r=H+h$. In Set-up~\ref{setup:frames}
let $V=kB\oplus(r+k)C$ over $BK$ and $m=D-r-2k$. Write
$p_0\colon X=\Iso(V,\R^D)\to BK$ for the projection and use
$\omega_j,Z_i$ of Definition~\ref{def:reflections-difference}
for the pair $(\cylpair,X)$ of Definition~\ref{def:tests}. Put
\[
 R=H^*(BK)=\Ftwo[b,c],\qquad I=(\omega_j:j>m),\qquad
 \tau=(ac)^H,\qquad
 R_*=\sum_{j=m+1}^{8s+1}w_{8s+1-j}(V)\,\omega_j .
\]
Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item In degrees at most $2m$ we have $\ker p_0^*=I$.
\item If $P\in H^{3r}(\cylpair,X)$ and
$Z_i(P)\in\tau H^*(X)$ for all $m\le i<D$ except possibly $i=8s$,
then there exists $\chi\in R^{4s+3h-1}$ with
\[
        p_0^*\chi=Z_{8s}(P),\qquad
        \absmap(P)\equiv\chi R_* \pmod{I^2+\tau I}.
\]
\end{enumerate}
\end{lemma}

The ideal $I$ records the relations imposed by the complementary
$m$-plane on $X$. In (ii) the ambiguity in each polynomial
coefficient acquires a further factor in $I$ when we take the
absolute image.

\begin{proof}
We use the Serre filtration to express the relative class in
terms of the $t_j$ of Lemma~\ref{lem:reflections-classes}. We then
invert the formula for their reflection differences. The characters
of $B,C$ are independent, so we take $BK$ to be a product of two infinite
real projective spaces with $a=b+c$. This base is a connected CW
complex, and the Euclidean bundle $V$ has rank $L=r+2k$ with
$1\le L<D$ since $5s<m<8s$. Thus the reflection lemmas apply
with $X_0=X$ and $\cylpair_0=\cylpair$.

\emph{Small degrees require only single generators.}
By Lemma~\ref{lem:reflections-filtration}(i) the relative second
page is $R$ tensored with the suspension of
$\widetilde H^*(V_{D,L})$. We use the squarefree basis with
$m\le i<D$ from Theorem~\ref{thm:frames}
\cite[Theorem~2.3]{bruner2013}. A product of two distinct
generators has degree at least $2m+1$ before suspension. Hence
in total degrees through $2m$ every term is a polynomial times
a suspended $a_i$.

Such a term with polynomial $f\in R^p$ is represented by
$f t_{i+1}$, since $t_{i+1}$ restricts to $\partial a_i$ on
the fibre pair by Lemma~\ref{lem:reflections-classes}(ii).
Indeed, represent $f$ relative to the $(p-1)$-skeleton. Over
each $p$-cell the product gives the cellular coefficient of $f$
times this fibre restriction. These products thus span each
limiting subquotient, even if some terms are hit by differentials.
Subtracting products representing the first nonzero filtration
term raises the filtration, which is finite in each degree.
This expresses every relative class in the indicated degrees
as a sum of the products. Since $\absmap(t_j)=\omega_j$,
exactness for the cylinder pair proves (i).

\emph{The reflections exclude products in degree $3r$.}
Suppose $P$ satisfies the hypothesis of (ii). We have
$3r-1<3m$ since $r\le5s<m$. If its leading nonzero term has
fibre degree $d\ge2m$ before suspension, its base filtration is
$p=3r-1-d<m$. A representative on the second page can involve
only single generators and products of two distinct generators.
For example, on the fibre pair the difference of
$\partial(a_i a_j)$ is
\[
         (a_i+x^i)(a_j+x^j)+a_i a_j
           = x^i a_j+x^j a_i+x^{i+j}\pmod{x^D}
\]
by Lemmas~\ref{lem:reflections-difference}(i)
and~\ref{lem:reflections-classes}(ii). For any pair occurring
with nonzero coefficient, choose the index $i\ne8s$ in that
pair, interchanging the indices if necessary. Only this pair
supplies $x^i a_j$. Thus the image under $Z_i$ on the second
page is nonzero.

This image survives. In the absolute sequence the generators
survive to their respective pages $i+1$ by
Lemma~\ref{lem:reflections-filtration}(i). The product rule
therefore gives zero differentials through page $m$, and no
later differential can enter column $p<m$. By
Lemma~\ref{lem:reflections-difference}(ii) the map $Z_i$ preserves
this column and commutes with differentials. A representative
surviving on the source side maps to a cycle on each page, with
no incoming boundary on the target side. We would obtain a
nonzero term of $Z_i(P)$ in filtration $p<m$, whereas every
multiple of $\tau$ has filtration at least $8s$. This excludes
all pairs. A single $a_d$ with $d\ge2m$ gives $x^d$ and
$d>8s$, leading to the same contradiction. Thus the leading
fibre degree is below $2m$, and higher filtrations have still
lower fibre degrees. The subtraction just used for (i) yields
\[
             P=\sum_{j=m+1}^D f_j t_j,\qquad f_j\in R^{3r-j},
\]
with zero terms in negative coefficient degrees. This also
holds for $P=0$.

\emph{Recovering the absolute image.}
For $m\le i<D$ put
\[
                  z_i=\sum_{j=i+1}^D f_j\omega_{j-1-i}.
\]
Then $p_0^*z_i=Z_i(P)$ by Lemma~\ref{lem:reflections-classes}(i)
and base linearity. For $i\ne8s$ we get $z_i\in I+(\tau)$.
Indeed, the degree $3r-1-i$ is below $2m$ and the factor left
after removing $\tau$ has degree below $2m-8s<m$. Thus it comes
from $R$ by Lemma~\ref{lem:reflections-filtration}(i), or is
zero in negative degree. Subtracting the corresponding multiple
of $\tau$ leaves an element of $I$ by (i).

For instance, $z_{D-1}=f_D$ and $z_{D-2}=f_{D-1}+\omega_1 f_D$,
so $f_{D-1}=z_{D-2}+w_1(V)z_{D-1}$. In general the convolution
of the $w_i(V)$ with the $\omega_i$ vanishes in every positive
degree and equals one in degree zero. Thus
\[
 f_j=\sum_{i=j-1}^{D-1}w_{i+1-j}(V)z_i,\qquad
 \absmap(P)=\sum_{j=m+1}^D f_j\omega_j .
\]
Each $z_i$ other than $z_{8s}$ therefore contributes only to
$I^2+\tau I$ in the absolute image.
Since $m<8s<D$, the coefficient of $\chi=z_{8s}$ is precisely
$R_*$, and $\deg\chi=3r-1-8s=4s+3h-1$.
\end{proof}

\begin{theorem}\label{thm:middle}
Let $s\ge1$ be dyadic and $1\le k<2s$. Put $H=4s$, $D=12s+k$,
$r=H+\lceil k/3\rceil$, $q=r$ and $t=H-1$.
Then no $P$ satisfies \eqref{eq:test}, and $n(D)\ge D+r$.
\end{theorem}

The choice $q=r$ makes the three exponents in $\absmap(P)$ equal.
The obstruction to this relative class will give a fit to all
$D+r$ labels, in particular to eighteen labels in dimension thirteen.

\begin{proof}
Suppose we have $P$ as in \eqref{eq:test}. We first use increment
$H$ to kill the coefficients of the highest powers of $x$ in
$\sigma(P)$. Smaller increments and one more use of $H$ will give
the hypothesis of Lemma~\ref{lem:middle-recovery}(ii). We then
bound the contribution of the remaining coefficient and compare
with $(bac)^r$.

\emph{The relations in the base.}
Use $R,I,\tau,R_*$ and $p_0$ of Lemma~\ref{lem:middle-recovery},
with $h=\lceil k/3\rceil$, $u=2s-k$ and $m=6s+u-h$. Recall
$5s<m<8s$. We will use
\[
 3h\le k+2\le 2s+1,\qquad
 h\le s-1\quad\text{if }s\ge2 ,
\]
the latter since $2s-1\le3(s-1)$ in this case.
For $\alpha=2s+u-h$ the two summands of $V$ have ranks
$2s-u$ and $8s-\alpha$. Hence
\[
 \sum_{j\ge0}\omega_j
       =\frac{(1+b)^u(1+c)^\alpha}{(1+b^{2s})(1+c^{8s})}.
\]
We claim
\begin{equation}\label{eq:middle-ideal}
 I\subseteq(b^{6s},c^{8s},b^{4s+1}c^{2s-h+1}),
       \qquad b^{4s+1}\mid R_* .
\end{equation}
In degrees above $m$ consider a term with neither $b^{6s}$ nor
$c^{8s}$ as a factor. The geometric series in the denominator
must supply $b^{4s}$, since $2s+u+\alpha<m$. The numerator
must supply degree greater than $m-4s=\alpha$, hence at least
one $b$ and at least $\alpha+1-u=2s-h+1$ copies of $c$.
This proves the inclusion. Modulo $b^{4s+1}$ the only terms
above $m$ through degree $8s+1$ therefore come from $c^{8s}$
in the geometric series. They are
\[
          \omega_{8s}\equiv c^{8s},\qquad
          \omega_{8s+1}\equiv c^{8s}w_1(V) .
\]
They cancel in $R_*$, proving the divisibility.

\emph{A first reflection coefficient.}
Write $\mathcal T^j$ for the increment $j$ of $\wpoly^{-1}\Sq$
on the base or on $X$, with $\wpoly=(1+b)^r(1+a)^r(1+c)^r$.
We use only $j\le H$, allowed since $2t=2H-2\ge H$.
For example, take $s=1$. Then $D=13$, $k=h=1$, $r=5$,
$m=6$, and $Z_{12}(P)$ has degree two. It is represented by
a unique quadratic in $b,c$ by Lemma~\ref{lem:reflections-filtration}(i).
Use Lemma~\ref{lem:reflections-recurrence} with $N_0=16$ and
index $16-1-12=3=N_0-D$. Since $\binom34=0$ and
$\deg\tau=8$, we get $\mathcal T^4 Z_{12}(P)=0$ in degree six.
This equality holds on polynomials by
Lemma~\ref{lem:middle-recovery}(i), since $I$ starts above degree six.

Here $[\wpoly]_1=0$. Through degree four we have
$\wpoly=1+\lambda+\mu$ with $\lambda=b^2+bc+c^2$ and
$\mu=bac$, since $a^4+b^4+c^4=0$. On a quadratic $f$ this gives
\[
 \mathcal T^4 f=\lambda^2 f+\mu\Sq^1 f+\lambda f^2 .
\]
For instance $\Sq^1(bc)=\mu$, so the terms in $b^3c^3$ from
$\lambda^2bc$ and $\lambda b^2c^2$ cancel. The three images are
\[
\begin{aligned}
 \mathcal T^4(b^2)&=b^5c+b^2c^4,\\
 \mathcal T^4(bc)&=b^5c+bc^5,\\
 \mathcal T^4(c^2)&=b^4c^2+bc^5 .
\end{aligned}
\]
The coefficients of $b^2c^4$ and $b^4c^2$ first eliminate $b^2$
and $c^2$, and the middle image is nonzero. Thus $Z_{12}(P)=0$.
Increments $1,2,3$ at the same index give the vanishing of
$Z_{11}(P), Z_{10}(P), Z_9(P)$, since all three binomial
coefficients are odd and the output degrees are below eight.

\emph{The first $k$ coefficients vanish at every scale.}
To count from the highest powers of $x$ downwards, set
\[
 \psi_\ell=Z_{16s-1-\ell}(P)\in H^{\ell-H+3h}(X),
       \qquad H-k\le\ell\le16s-2 .
\]
The index starts at $16s-D=H-k=2s+u$. Since $16s$ is dyadic
and exceeds $D$, Lemma~\ref{lem:reflections-recurrence} gives
\begin{equation}\label{eq:middle-recurrence}
 \mathcal T^j\psi_\ell\equiv\binom{\ell}{j}\psi_{\ell+j}
          \pmod{\tau H^*(X)}
 \qquad(1\le j\le H,\ \ell+j\le16s-2).
\end{equation}
For $\ell=H-\nu$ with $1\le\nu\le k$, the degree $3h-\nu$
is below $m$. Thus $\psi_\ell=p_0^*f$ for a unique
$f\in R^{3h-\nu}$ by Lemma~\ref{lem:reflections-filtration}(i).
Taking $j=H$ gives zero on $X$, since
$\ell<H$ and the output degree is $H+3h-\nu<8s=\deg\tau$.
This is below $2m$, so
\begin{equation}\label{eq:middle-first}
                      \mathcal T^H f\in I
\end{equation}
by Lemma~\ref{lem:middle-recovery}(i). For $s=1$ we have just
seen that $f=0$. We give the argument for $s\ge2$.

We divide by $\Lambda=(bac)^h$ to remove the twist. On
$\Ftwo(b,c)$ let $\Sq^j$ take the coefficient of $z^j$ after
substituting $b+b^2z,c+c^2z$ for $b,c$ and expanding at $z=0$.
This agrees with the squares on $R$ by Cartan. For any polynomial
$g$ we have
\begin{equation}\label{eq:middle-twist}
             \mathcal T^j g=\Lambda\Sq^j(g/\Lambda)
                         \qquad(0\le j\le H).
\end{equation}
Indeed the substitution takes $\Lambda$ to
$\Lambda(1+bz)^h(1+az)^h(1+cz)^h$. The remaining product
$(1+bz)^H(1+az)^H(1+cz)^H$ is $1$ through degree $H$ in $z$,
since $b^H+a^H+c^H=0$.

Consider the Laurent expansion of $\varphi=f/\Lambda$ in $b$
over $\Ftwo(c)$. Its least exponent is at least $-h$ if it is
nonzero. By homogeneity it is $c^{-\nu}$ times a function of $b/c$.
Separate the terms with nonnegative exponent of $c$ by writing
\[
       \varphi=\sum_{e=\nu}^{h}d_e b^{-e}c^{e-\nu}
                          +\varphi',\qquad d_e\in\Ftwo .
\]
Since $e\le h$ in the sum, multiplication by $\Lambda$ clears
each denominator, so $\Lambda\varphi'$ is a polynomial.
On each displayed monomial $\Sq^H$ is multiplication by $b^H$.
Indeed, the coefficient for increment $i$ on $c$ is
$\binom{-e}{H-i}\binom{e-\nu}{i}$. We may replace $-e$ by $2H-e$ through
increment $H$, since $(1+z)^{2H}=1+z^{2H}$. At $i=0$ the
$H$-bit gives coefficient one. For $1\le i\le e-\nu$,
the digits below $H$ in $2H-e$ and $H-i$ are the complements
of those in $e-1$ and $i-1$, respectively. Odd parity would
require every set bit of $e-1$ to occur in $i-1$, impossible
since $i<e$.

If $\varphi'\ne0$, let $v$ be its least exponent of $b$.
The subtraction gives $v\ge1-\nu$, and
$h+v\le3h-\nu$ by the degree of $\Lambda\varphi'$. Its first
term before multiplication by $\Lambda$ is $b^v c^{-\nu-v}$.
The coefficient of $b^v$ in $\Sq^H\varphi'$ is
\[
                 \binom{-\nu-v}{H}c^{H-\nu-v}
                         =c^{H-\nu-v}.
\]
Indeed $1\le\nu+v\le2h<H$, so adding $2H$ again gives odd
parity. No higher term contributes, since the substitution on
$b$ multiplies each power, even a negative one, by a series
with no negative powers of $b$. It follows that
$\Lambda\Sq^H\varphi'$ has least $b$-exponent $h+v< H$.
The separated terms contribute only multiples of $b^H$ after
multiplication by $\Lambda$. This contradicts
\eqref{eq:middle-first} and \eqref{eq:middle-ideal}, which
require divisibility by $b^{H+1}$ in degrees below $8s$.

We are left with $\varphi'=0$ and $\mathcal T^H f=b^Hf$.
If any $d_e$ is nonzero, choose the least such $e$. The term of
lowest $c$-degree in $b^H f$ is
\[
                    b^{H+2h-e}c^{h+e-\nu}.
\]
It comes only from this $e$ and the term $b^h$ in $a^h$.
Its $b$-exponent is below $6s$, and its $c$-exponent is at most
$2h-1<2s-h+1$ since $3h\le2s+1$. This misses every generator
of the ideal on the right of \eqref{eq:middle-ideal}.
Thus $f=0$, proving $\psi_\ell=0$ for $H-k\le\ell<H$.

\emph{Propagation leaves only $Z_{8s}(P)$.}
Every $\mathcal T^j$ preserves $\tau H^*(X)$, since $\Sq\tau$
is a multiple of $\tau$ by Cartan. For $H\le\ell\le8s-2$ let
$j$ be the largest power of two dividing $\ell+1$. Then
$j\le2s$, so $j$ divides $H$ and $\ell-j\ge H-1$.
Also $\ell-j\equiv-1\pmod{2j}$, so $\binom{\ell-j}{j}$ is odd.
Induction in \eqref{eq:middle-recurrence} from $\ell-j$ gives
$\psi_\ell\in\tau H^*(X)$. For $8s\le\ell\le12s-2$ take
increment $H$ from $\ell-H$. This index lies between $H$ and
$8s-2$ and has its $H$-bit set. We obtain the same conclusion
throughout this second range.

Since $16s-1-m\le12s-2$, we have covered all $m\le i<D$ except
$i=8s$, corresponding to $\ell=8s-1$. Applying
\eqref{eq:middle-recurrence} at this index gives
\[
      \mathcal T^j Z_{8s}(P)\in\tau H^*(X)
                         \qquad(1\le j<H).
\]
Lemma~\ref{lem:middle-recovery}(ii) provides a polynomial
$\chi$ of degree $4s+3h-1$ representing $Z_{8s}(P)$ with
\begin{equation}\label{eq:middle-image}
                  (bac)^r\equiv \chi R_*\pmod{I^2+\tau I}.
\end{equation}
We use the two smallest increments to bound $\chi$ when
$s\ge2$. In dimension thirteen we use just the first.

\emph{Divisibility of $\chi$ for $s\ge2$.}
As $h\le s-1$, the degrees of $\mathcal T^1\chi$ and
$\mathcal T^2\chi$ are at most $4s+3h+1<8s<2m$.
They vanish on $X$ and hence belong to $I$ by
Lemma~\ref{lem:middle-recovery}(i). By \eqref{eq:middle-ideal}
both are divisible by $b^{H+1}$. We show that $b^H$ divides
$\chi$.

Suppose $\chi$ has least $b$-exponent $d<H$. In $\mathcal T^1\chi$
the coefficient of $b^d c^{4s+3h-d}$ is
\[
                   \binom{4s+3h-1-d-2h}{1}=0
                         \quad\text{in }\Ftwo .
\]
Indeed, after we extract $b^d$ we set $b=0$, so the two remaining
forms $a,c$ coincide, and the twist contributes exponent $-2h$
through increment one. Thus $d-h$ is odd. We use the second
square to detect this odd exponent in $\varphi_0=\chi/\Lambda$.

On the rational function field the two operators
\[
 \Sq^1=b^2\partial_b+c^2\partial_c,\qquad
 \Sq^1\Sq^2+\Sq^2\Sq^1=b^4\partial_b+c^4\partial_c
\]
follow from the substitution defining the squares. The first
formula is the coefficient of $z$. For the second, apply the first
derivation before and after substitution and add. By the chain
rule, the coefficient of the substituted $b$-derivative is
$b^2+(b+b^2z)^2=b^4z^2$, and the other is $c^4z^2$. Taking the
coefficient of $z^2$ gives the formula.

By \eqref{eq:middle-twist}, multiplying the two operators on
$\varphi_0$ by $\Lambda$ gives $\mathcal T^1\chi$ and
$(\mathcal T^1\mathcal T^2+\mathcal T^2\mathcal T^1)\chi$.
Both are divisible by $b^{H+1}$, since each $\mathcal T^j$
preserves this ideal. Adding $c^2$ times the first to the second
gives
\[
               b^2(b^2+c^2)\Lambda\,\partial_b\varphi_0 .
\]
Its least $b$-exponent is $d+1$, since $\varphi_0$ starts at
the odd exponent $d-h$ and differentiation lowers it by one.
This contradicts $d+1\le H$, proving the divisibility.

\emph{The missing monomial for $s\ge2$.}
Since $b^{H+1}$ divides $R_*$, the term $\chi R_*$ is divisible
by $b^{8s}$. By \eqref{eq:middle-image} and
\eqref{eq:middle-ideal} we obtain
\[
 (bac)^r\in
 (b^{8s},\,c^{16s},\,b^{6s}c^{8s},\,
        b^{4s+1}c^{10s-h+1},\,b^{4s}c^{12s}).
\]
Indeed, products of two $b$-divisible generators in
\eqref{eq:middle-ideal} contribute multiples of $b^{8s}$.
Multiplying by $c^{8s}$ gives the next three generators.
Since $\tau=c^{8s}+b^{4s}c^{4s}$, the only additional product
to keep is $b^{4s}c^{12s}$.

But $(bac)^r$ contains
\[
                         b^{4s+2h}c^{8s+h}
\]
with coefficient one. We take $c^{4s}$ from $a^{4s}$ and $b^h$
from $a^h$, since the other term of $a^{4s}$ already gives at
least $8s$ copies of $b$ in the product. Here $4s+2h<6s$ and
$8s+h<10s-h+1<12s$, so none of the five generators divides
this monomial. This rules out $P$ for $s\ge2$.

\emph{The missing monomial for $D=13$.}
Now $s=k=h=1$, $H=4$, $r=5$, $m=6$ and $V=B\oplus6C$.
In this case
\[
              \sum_{j\ge0}\omega_j
                     =\frac{1+c^2}{(1+b)(1+c^8)} .
\]
Put $f_0=b^5a^2$. In degree $j\ge7$ the terms obtained without
using the $c^8$ factor of the geometric series sum to
$b^{j-2}a^2$. Hence $I\subseteq(f_0,c^8)$ and
\[
 \omega_7=f_0,\qquad
 \omega_8=b f_0+c^8,\qquad
 \omega_9=b^2 f_0+b c^8 .
\]
As $w_1(V)=b$ and $w_2(V)=c^2$, this gives
$R_*=c^2\omega_7+b\omega_8+\omega_9=c^2 f_0$.

Here $\chi$ has degree six. Since $[\wpoly]_1=0$, we have
$\Sq^1\chi=\mathcal T^1\chi\in I$ by the vanishing on $X$ in
degree seven and Lemma~\ref{lem:middle-recovery}(i).
The coefficient of $bc^6$ in $\Sq^1\chi$ is therefore zero.
It equals the coefficient of $bc^5$ in $\chi$, since
$\Sq^1(c^6)=0$ and $\Sq^1(bc^5)=b^2c^5+bc^6$.
Consequently $\chi R_*=\chi(b^7c^2+b^5c^4)$ has zero
coefficient at $b^6c^9$.

In degree fifteen the ideal $I^2+\tau I$ contributes only
linear multiples of $f_0^2$ and scalar multiples of $f_0c^8$
and $\tau f_0$. The former have $b$-exponent at least ten.
The latter have only odd $b$-exponents, since
$\tau=c^8+b^4c^4$. Thus the right side of \eqref{eq:middle-image},
including its ambiguity, has zero coefficient at $b^6c^9$.
The left side $(bac)^5$ has coefficient $\binom51=1$ there.
This rules out $P$ at the last scale.

\emph{A fit.}
Take any admissible configuration of $D+r$ labels and any smooth
odd function. Since $D-k=3H$ is even and $L=D-m<D$, we may
choose $J,E$ as in Proposition~\ref{prop:frames}. The residual
then satisfies \eqref{eq:paired}. If it never vanished,
compactness of $G$ would allow $0<\delta<\min_G\|F\|$.
Proposition~\ref{prop:middle-input} would give \eqref{eq:angular}
on the indicated invariant open $N$ with $q=r$ and $t=H-1$.
This $N$ contains every zero of $U$, and $U$ has the two
required signs. Since $q\ge H\ge2$ and $1\le t\le q$,
Theorem~\ref{thm:norm} would give the class $P$ just excluded.
Thus the residual vanishes at some rotation. By
Proposition~\ref{prop:residual} this rotation gives a fit to
all the labels. We conclude that
\[
              n(D)\ge D+r=D+4s+\lceil k/3\rceil
                         =\lceil 4D/3\rceil .
\]
\end{proof}
\section{An odd winding on a component of five-frames}\label{sec:14-winding}

A five-frame in $\R^7$ leaves a circle of completions. In
Set-up~\ref{setup:frames} with $(D,k,r)=(7,1,3)$ this is the circle
$gH_0$ over $x=g|_E$. For ten spanning labels,
Propositions~\ref{prop:residual} and~\ref{prop:frames} give three
errors. If their paired sum $U(x)$ vanishes, then $F(gS)=-F(g)$
all around the circle. Unless we have a fit, these two error vectors
give opposite points of $S^2$ after normalization. We lift them to
two columns in $\mathbb C^2$ and measure the winding of their
determinant.

We need one connected component of zeros on which this winding is
odd. The exchange of the columns uses $S$. To force winding zero we
will use the rational Euler class of the complementary plane on a
component stable under $T$, which sends a frame to its negative.
The two conclusions must hold on the same component. We therefore
keep both actions when we select it.

\begin{theorem}\label{thm:component}
In Set-up~\ref{setup:frames} take $(D,k,r)=(7,1,3)$.
Let $U$ have the signs in \eqref{eq:paired} and put $Z=U^{-1}(0)$.
Suppose an isometric injection into $\R^7$ of some two-plane of $E$
does not extend to any $x\in Z$.
Then $Z$ has a connected component $D_0$ invariant under $S$ and $T$
such that
\[
 \gamma=\rho_4 c_1(C\otimes_{\R}\mathbb C)
 \in H^2(M/\langle S\rangle;\Z/4)
\]
is nonzero on every open neighborhood of $D_0/\langle S\rangle$.
Here $\rho_4$ is reduction modulo four.
\end{theorem}

We say that a class \emph{persists} on a set if it is nonzero on
every open neighborhood of the set. We work with neighborhoods
because $U$ is only continuous. In particular we cannot assume its
zeros form a manifold. An even winding will make $\gamma$ vanish
on an open set. To exclude this we will find a component in $Z/K$
whose inverse image stays connected through two successive double
covers and on whose first inverse image $\gamma$ persists.

\subsection{Reflections of five-frames}

Fixing the two prescribed images leaves a five-plane in which we
can reflect. Letting the reflecting line vary gives a family of
frames outside the zeros parametrized by $\RP^4$. We will evaluate
a degree-four class on this family. To calculate how the evaluation
changes under squares we first allow all lines in $\R^7$.

\begin{definition}\label{def:winding-reflections}
Use Set-up~\ref{setup:frames} with $(D,k,r)=(7,1,3)$ and put
\[
 \bar M=M/K,\qquad Y=M/\langle S\rangle,\qquad V=B\oplus4C .
\]
Use $X=\Iso(V,\R^7)$ over $BK$ from Proposition~\ref{prop:frames}
and the cylinder pair $(\cylpair,X)$ of Definition~\ref{def:tests}.
Here $Y$ is the quotient in that definition with $N=M$.
Write $\partial$ for the connecting map, with the pair understood.
For a line $\ell\subset\R^7$ let $R_\ell$ negate $\ell$ and fix
$\ell^\perp$. Fix a line $\ell_*$ and act on the target of a frame
by $R_\ell R_{\ell_*}$, with $\ell$ varying over $\RP^6$.
Write $z$ for the generator of $H^1(\RP^6)$.

For $h\in H^n(\cylpair,X)$ take the path down the cylinder from
a frame to its base point and back up to the reflected frame. Pull
$h$ back by this family of paths relative to the two ends of the
interval and desuspend. We call the $\sigma_i h$ in the result
\[
        \sigma h=\sum_{i=1}^6 z^i\sigma_i h,\qquad
        \sigma_i h\in H^{n-1-i}(X),
\]
its \emph{reflection coefficients}. For $\alpha\in H^*(X)$ we use
$\sigma_i\alpha$ for the positive coefficients of its pullback by the
reflection action.
\end{definition}

At $\ell=\ell_*$ the path retraces itself, so the constant term
after desuspension is zero. For a connecting class $\partial\alpha$
the interval boundary adds the two endpoint values. Thus
$\sigma_i\partial\alpha=\sigma_i\alpha$ for $1\le i\le6$.
Each path projects to a point of $BK$, so the operations are linear over
$H^*(\cylpair)=\Ftwo[b,c]$. They commute with base change.
By stability we have $\sigma\Sq=\Sq\sigma$ on relative classes.
In particular, for any such $h$ we have
\begin{equation}\label{eq:winding-fourth}
\begin{aligned}
 \sigma_4\Sq^1 h&=\Sq^1\sigma_4 h+\sigma_3 h,\\
 \sigma_4\Sq^2 h&=\Sq^2\sigma_4 h+\Sq^1\sigma_3 h+\sigma_2 h .
\end{aligned}
\end{equation}
Indeed $\Sq^1 z^3=\Sq^2 z^2=z^4$.

\begin{lemma}\label{lem:winding-frames}
Use the pair and coefficients of Definition~\ref{def:winding-reflections}.
Then there are classes $T_j\in H^j(\cylpair,X)$ for $3\le j\le7$
and $x_i\in H^i(X)$ for $4\le i\le6$ with the following properties.
\begin{enumerate}[label=(\roman*)]
\item The relative classes satisfy
\[
 (\absmap T_3,\ldots,\absmap T_7)=(b^3,c^4,0,0,0),\qquad
 \sigma_l T_j=\delta_{l,j-1}\quad(2\le l\le6).
\]
\item We have $\partial x_i=T_{i+1}$ for $4\le i\le6$, and
$H^*(X)$ is free over $\Ftwo[b,c]/(b^3,c^4)$ on the squarefree
products of $x_4,x_5,x_6$.
\end{enumerate}
\end{lemma}

Through degree six on $X$ we have only base classes and base
multiples of single $x_i$. For $2\le l\le6$ we have
\[
             \sigma_l x_i=\sigma_l\partial x_i
                          =\sigma_l T_{i+1}=\delta_{l,i}.
\]
Thus a boundary from this range can change the fourth coefficient
of a relative class, but its second and third coefficients vanish.

\begin{proof}
We obtain relative classes by restricting a frame to a line. We
compute their coefficients by gluing the two ends of the interval,
then use their absolute images to determine the differentials for
the frame bundle.

\smallskip\noindent\emph{Relative classes from a line.}
On the projective bundle of $V$ pulled back to $\cylpair$ write
$\lambda$ for the tautological line and $u=w_1(\lambda)$. Let
$p_!$ take the coefficient of $u^4$ in the basis $1,u,\ldots,u^4$.
These powers restrict to a basis of the finite-dimensional
cohomology of $\RP^4$. Thus Theorem~\ref{thm:leray}
\cite[Theorem~4D.1]{hatcher2002} gives a free module basis over
both $\cylpair$ and $X$. The exact sequences of the two pairs and
the five lemma give the same basis over $H^*(\cylpair,X)$ for
the projective bundle pair. The tautological line is unchanged
along the interval. Thus the pullback and desuspension used in
$\sigma$ act on the coefficients of this basis and commute with $p_!$.

Write $w=w(V)=(1+b)(1+c^4)$ and $\omega=w^{-1}$, with subscripts
denoting homogeneous parts and negative parts zero. Since
$V/\lambda$ has rank four, the degree-five part of $w/(1+u)$ gives
\[
                   u^5=b u^4+c^4u+bc^4 .
\]
Thus $p_!u^5=b$, $p_!u^6=b^2$ and $p_!u^7=b^3$.
In general multiplying the relation by successive powers of $u$
gives $p_!u^{4+h}=\omega_h$ for $h\ge0$. The initial value is $1$
and the recurrence is multiplication by $w$ with all positive
coefficients of the product zero.

The frame restricts to a nonzero element of
$\operatorname{Hom}(\lambda,\R^7)$ over the free end. Scale this
section to zero at $BK$ and pull back the Thom class relative to
the free end. Denote the result by $\mathcal E$. We use
Theorem~\ref{thm:thom}
\cite[Theorems~8.3, 8.5 and 8.7]{bruner2013}
with the mod-two orientation of this real rank-seven bundle.
We use the Thom class on the total space relative to the nonzero
vectors. Restriction to the disk and sphere induces the same
cohomology by radial retraction on each space.
The bases have CW type, since $\cylpair$ retracts to $BK$, $X$ has
the type of the manifold $\bar M$ and we take projective bundles
over them. We may pull back to CW models to apply the theorem.
The absolute Euler class is $u^7$. Hence
\[
       t_j=p_!(u^{j-3}\mathcal E)\in H^j(\cylpair,X),
       \qquad \absmap t_j=\omega_j\qquad(3\le j\le7).
\]

\smallskip\noindent\emph{The coefficients from the two reflections.}
Glue the ends of the interval in the target $\R^7$ by
$R_\ell R_{\ell_*}$, taking the initial frame to the final frame.
Call the resulting bundle over $S^1\times\RP^6$ $V'$, and write
$v_\circ$ for the circle generator. For $R_\ell$ alone the varying line
is tensored with the nontrivial line over the circle. Its factor
$1+z$ in the total class becomes $1+z+v_\circ$. For $R_{\ell_*}$ alone
the new factor is $1+v_\circ$. For the product we can add a trivial
seven-plane and move the second reflection to that summand by
conjugating it along a path of block rotations through a right
angle. This homotopes the stabilized gluing map to the direct sum
of the two reflections. It follows that
\[
 w(V')=\left(1+\frac{v_\circ}{1+z}\right)(1+v_\circ)
       =1+v_\circ\sum_{i=1}^6 z^i .
\]
The glued section is nonzero along the seam. Its relative Euler
class pulls back to the interval class. Collapsing the seam gives
the same quotient as collapsing both ends of the interval together.
By the circle product formula, forgetting the seam identifies its
relative cohomology with the summand divisible by $v_\circ$. Thus the
interval desuspension takes the coefficient of $v_\circ$ in
\[
 w_7(\operatorname{Hom}(\lambda,V'))
     =\sum_{h=0}^7 u^{7-h}w_h(V')
     =u^7+v_\circ\sum_{i=1}^6 z^i u^{6-i}.
\]
The first equality follows by splitting $V'$ into lines after
successive projectivizations, each with injective pullback by the
same basis argument \cite[Proposition~3.3]{hatcher2017}.
Multiplying by $u^{j-3}$ and applying $p_!$ gives
\[
                  \sigma_i t_j=\omega_{j-1-i}|_X
                       \qquad(1\le i\le6).
\]

For example, $t_3$ has second coefficient $1$ and $t_4$ has second
coefficient $b$. Thus $t_4+b t_3$ has only the third coefficient
among powers $z^i$ with $i\ge2$. In general put
\[
             T'_j=\sum_{h=3}^j w_{j-h}t_h .
\]
For $i\ge2$ convolution with $\omega$ gives
$\sigma_i T'_j=\delta_{i,j-1}$. The sum of the absolute images is
\[
       1+w(1+b+b^2)=b^3+c^4+b^3c^4 .
\]
Indeed we omitted $\omega_0,\omega_1,\omega_2$ from the convolution
and retained degrees through seven. Take $T_j=T'_j$ for $j<7$ and
$T_7=T'_7+c^4T_3$. This kills the last absolute image and leaves
the coefficients unchanged since $c^4=\absmap T_4$ vanishes on $X$.

\smallskip\noindent\emph{The two transgressions.}
On a fibre pair $(\operatorname{Cone} M,M)$ over $BK$ let
$y_i\in H^i(M)$ correspond to $T_{i+1}$ by the connecting
isomorphism, for $2\le i\le6$. The reflection action pulls $y_i$
back to $y_i+z^i$. Indeed even the first coefficient vanishes on
the fibre by the formula for $t_j$. Their squarefree products are
independent. In a relation take as many successive reflection
families as the largest number of factors in a product. Retain the
terms positive in every projective variable. Each longest product
gives every permutation of its distinct exponents once, and no other
product gives these terms. The unit alone is independent. This gives
a basis, since $M=V_{7,5}$ has total cohomology dimension $2^5$ by
Theorem~\ref{thm:frames} \cite[Theorem~2.3]{bruner2013}.

The $y_i$ are invariant under monodromy since their connecting
images come from global relative classes. In the Serre sequence of
$X\to BK$ they transgress to the absolute images of $T_{i+1}$.
To see this, represent the absolute image on $BK$ by a cocycle
vanishing on its $i$-skeleton. Its pullback to $\cylpair$ differs
from a relative representative by a coboundary. The corresponding
degree-$i$ cochain restricted to $X$ represents $y_i$ on each fibre
over a vertex, by the cone boundary. Its coboundary on $X$ is the
pullback of the base cocycle. This gives survival through page
$i+1$ and the asserted differential there.

Thus $d_3 y_2=b^3$. It removes the products containing $y_2$ and
imposes $b^3=0$ on the others, since multiplication by $b^3$ is
injective in $\Ftwo[b,c]$. Next $d_4 y_3=c^4$ does the same for
$y_3$, since $c^4$ is regular modulo $b^3$. The other three
generators lift to $x_i$ by exactness and their products survive.
The relations $b^3=c^4=0$ hold in $H^*(X)$ itself by $T_3,T_4$.
The products of the lifts therefore give the claimed free basis
by the filtration in each degree.
\end{proof}

\subsection{Keeping both actions on one component}

The mod-two Euler class of $3B$ on $X$ is $b^3=0$. The Euler
class localized at part of the zeros could still be nonzero after
we forget supports. We must allow for this term if we want to
separate the components.

\begin{proof}[Proof of Theorem~\ref{thm:component}]
We assign a number in $\Ftwo$ to each open and closed part of
$\bar Z=Z/K$. We show that the numbers add and that the whole set
has number one. Two vanishing tests will then give persistence on
one component, first for $b^2$ downstairs and then for $\gamma$ on
the double cover.

\smallskip\noindent\emph{A family missing all the zeros.}
Use Definition~\ref{def:winding-reflections}. We have the covers
\[
             M \longrightarrow Y \longrightarrow \bar M
\]
with lines $C$ on $Y$ and $B$ on $\bar M$, respectively. We use
the same letters for subsets of $\bar M$ and their inverse images
in $X$. Tildes denote inverse images under the $b$-cover
$f\colon\widetilde{\cylpair}\to\cylpair$.
The map $X\to\bar M$ is the bundle associated to the free $K$-action
with contractible fibre $EK$. Over open subsets and on the covers
it is again a homotopy equivalence. Thus we can do the cohomology
calculations on $X$ and $\widetilde X$, and take components in the
compact space $\bar Z\subset\bar M$.

Extend the prescribed isometry of a two-plane to $x_*\in M$. Let
$V_*$ be the five-plane perpendicular to the prescribed images.
Lemma~\ref{lem:winding-frames} holds for every choice of $\ell_*$.
We take $\ell_*\subset V_*$ and use the family
\[
       j\colon\RP(V_*)\longrightarrow M,\qquad
       j(\ell)=R_\ell R_{\ell_*}x_* .
\]
Both reflections fix the two images. Hence $j$ misses $Z$, and its
projection misses $\bar Z$ by invariance. View $M$ as a fibre of $X$
and extend $j$ to its cone in $\cylpair$ by the cylinder paths.
Write $j_{\mathrm{cone}}$ for this map of pairs. For
$h\in H^n(\cylpair,X)$, $n=3,5$, we have
\begin{equation}\label{eq:winding-cone}
      j_{\mathrm{cone}}^*h=\partial\big((\sigma_{n-1}h)z^{n-1}\big).
\end{equation}
Indeed on the cone of $M$ the class is a boundary. Its two endpoints
in the reflection calculation at $x_*$ give $j$ and a constant map,
so only $j$ contributes in positive degree. Here $\sigma_{n-1}h$
is a scalar since $X$ is connected. The same formula holds on the
cover by choosing a lift of the base point in $BK$, since
$\widetilde X$ also has connected base and fibre.

\smallskip\noindent\emph{An additive number on parts of the zeros.}
The signs of $U$ give a section of $3B$ over $X$. Let $P$ be open
and closed in $\bar Z$. Write
\[
           \tau_P\in H^3(X,X\setminus P)
\]
for the Thom pullback localized at $P$. We restrict to the open set
missing $\bar Z\setminus P$ and excise that closed complement.
The classes add on disjoint parts after enlarging supports to their
union, by excising to disjoint neighborhoods of the parts.
Theorem~\ref{thm:thom} for $3B$ with mod-two coefficients gives
\[
             \Sq^1\tau_P=b\tau_P,\qquad
             \Sq^2\tau_P=b^2\tau_P .
\]
By Lemma~\ref{lem:winding-frames}, the images of $c^3,bc^2,b^2c$
under $\Sq^1+b$ on $X$ are $bc^3,0,b^2c^2$, respectively. The two
nonzero images are independent. Thus
\[
                   \absmap\tau_P=\eta_P b c^2,\qquad
                   \eta_P\in\Ftwo .
\]

We lift $\tau_P$ to a class $\xi_P\in H^3(\cylpair,X\setminus P)$
with absolute image exactly $\eta_P b c^2$ in $\Ftwo[b,c]$.
This polynomial vanishes on $X\setminus P$, so it has a relative
lift. Its restriction to $(X,X\setminus P)$ differs from $\tau_P$
by a boundary from $X\setminus P$. Add the same boundary on the
larger pair. The resulting lift is unique. Indeed a difference
comes by the triple sequence from $H^3(\cylpair,X)$ and has zero
absolute image. It therefore comes from $H^2(X)$ by $\partial$,
which is zero since every class there comes from $BK$. In particular
the lifts add on disjoint parts after we enlarge supports.

Both $\Sq^1\xi_P+b\xi_P$ and $\Sq^2\xi_P+b^2\xi_P$ vanish on
$(X,X\setminus P)$, so both come from the full pair $(\cylpair,X)$.
The first has zero absolute image since $\Sq^1(bc^2)=b^2c^2$.
Also $\partial H^3(X)=0$, again by the lemma. Thus we have
\begin{equation}\label{eq:winding-defects}
 \Sq^1\xi_P=b\xi_P,\qquad
 \Sq^2\xi_P+b^2\xi_P=\Delta_P|_{(\cylpair,X\setminus P)}
\end{equation}
for some $\Delta_P\in H^5(\cylpair,X)$. Its absolute image is
$\eta_P(bc^4+b^3c^2)$, so for some $\zeta\in H^4(X)$
\[
              \Delta_P=\eta_P(bT_4+c^2T_3)+\partial\zeta .
\]
We take
\[
                         \kappa(P)=\sigma_4\Delta_P .
\]
The choice of $\Delta_P$ cannot change this number.
By \eqref{eq:winding-cone} it is the coefficient of $\partial z^4$
on the cone of $j$, whose boundary misses $P$. Thus it is already
determined by the second expression in \eqref{eq:winding-defects}.
This description and the additivity of $\xi_P$ prove additivity
of $\kappa$.

\smallskip\noindent\emph{The whole set has number one.}
For $\bar Z$ the absolute class on $X$ is $b^3=0$, so
$\eta_{\bar Z}=0$. Scale $U$ down to zero at the base of the
cylinder. Its Thom pullback relative to $X\setminus\bar Z$ restricts
to $\tau_{\bar Z}$ and has absolute image $b^3$ on $\cylpair$.
Adding the image of $T_3$ cancels $b^3$ without changing the
restriction, giving $\xi_{\bar Z}$ by uniqueness.

On the cone of $j$ the scaled section is a section of a trivial
three-plane. Its relative Euler class is the boundary of the
pullback of the generator of $H^2(S^2)$ by $Uj/\|Uj\|$, since the
Thom class on a three-disk is the boundary of that generator.
This pullback vanishes. Its square is zero, and $(z^2)^2$ is
nonzero on $\RP^4$. The term $T_3$ contributes $\partial z^2$
by \eqref{eq:winding-cone}. Since $b$ vanishes on the cone, we get
\[
 j_{\mathrm{cone}}^*\Delta_{\bar Z}
       =\Sq^2\partial z^2=\partial z^4,\qquad \kappa(\bar Z)=1 .
\]

\smallskip\noindent\emph{Vanishing of $b^2$ near $P$ forces $\kappa(P)=0$.}
Let $O$ be an open neighborhood of $P$ in $\bar M$. We multiply
$\xi_P$ by classes relative to $O$. These products are relative to
all of $X$, since $X\setminus P$ and $O$ cover $X$ by open sets.
This is the relative cup product for an excisive triad, or we can
thicken both sets by an end collar. If a factor is already relative
to $X$, the other acts by its absolute image, by naturality.

In particular, for any $u_2\in H^2(\cylpair,O)$ we have
\begin{equation}\label{eq:winding-product}
                   \sigma_4(\xi_P u_2)=0 .
\end{equation}
On the cone of $j$ the first factor already has the full boundary
condition. The absolute image of the second is zero there by
contractibility. This proves \eqref{eq:winding-product} by
\eqref{eq:winding-cone}, also for the analogous product upstairs.

Suppose now that $b^2|_O=0$ and take $u_2$ with absolute image
$b^2$. Put $L_5=\xi_P u_2$. Then $\absmap L_5=\eta_P b^3 c^2$.
Subtracting $\eta_P c^2 T_3$ leaves a boundary from $H^4(X)$.
By Lemma~\ref{lem:winding-frames} and \eqref{eq:winding-product},
\[
          \sigma_2 L_5=\eta_P c^2,\qquad
          \sigma_3 L_5=\sigma_4 L_5=0 .
\]
We have $\Sq^2u_2=u_2^2=b^2u_2$ by forgetting the relative
condition on one factor. Hence Cartan and \eqref{eq:winding-defects}
give
\[
\begin{aligned}
 \Sq^2 L_5 &= b^2\Delta_P+b\xi_P\Sq^1u_2,\\
 b\Sq^1 L_5 &= b^2 L_5+b\xi_P\Sq^1u_2 .
\end{aligned}
\]
Adding eliminates the unknown $\Sq^1u_2$. Since $\sigma_3 L_5$
and $\sigma_4 L_5$ vanish, taking the fourth coefficient by
\eqref{eq:winding-fourth} gives
$\eta_P c^2=b^2\kappa(P)$. Since $b^2,c^2$ are independent, this
forces $\kappa(P)=0$.

\smallskip\noindent\emph{Vanishing of $\gamma$ upstairs also forces $\kappa(P)=0$.}
Suppose $\gamma$ vanishes on a neighborhood in $Y$ of the inverse
image of $P$. Intersect this neighborhood with its deck translate.
It is now the inverse image of some open $O\supset P$ in $\bar M$,
so $\gamma$ vanishes on $\widetilde O$ in the bundle model.
We orient $2C$ as the complex line $C\otimes_{\R}\mathbb C$,
using $c_1$ equal to the integral Euler class of the oriented plane.
We need a class of fibre degree one for $S(2C)$ whose first square
vanishes.

On the disk bundle over $\widetilde O$ reduce the integral Thom
class modulo four. Its absolute image is zero since the disk
retracts to the zero section and $\gamma=0$ there. By exactness
it is the boundary of a class in
$H^1(S(2C)|_{\widetilde O};\Z/4)$. Write $y$ for the mod-two
reduction of this class and $\pi$ for the circle projection.
Then $\pi_!y=1$ by Theorem~\ref{thm:gysin}
\cite[Theorem~12.2, pp.~143--145]{milnor1974} for this rank-two
bundle over a space of CW type. Indeed $\widetilde O$ has the type
of an open manifold, and the boundary of $y$ is the mod-two Thom
class. Also $\Sq^1 y=0$ since $y$ lifts modulo four. In degree one
this follows directly by lifting a binary cocycle to values $0,1$.
On a triangle half its integral coboundary modulo two is the product
of its values on the first and last edges, giving $y^2=\Sq^1 y$.
A lift to a cocycle modulo four makes this Bockstein zero.

On the $b$-cover, $B$ is trivial and $A=B\otimes C$ identifies
with $C$. Thus $y$ satisfies \eqref{eq:angular} for $H=q=2$ and
$t=1$. We apply Proposition~\ref{prop:norm} to $X\to BK$ and
the open set $O$ in $X$. It gives
\[
 u_C\in H^2(\widetilde{\cylpair},\widetilde O),\qquad
 R=N_f(u_C)\in H^4(\cylpair,O),\qquad
 \absmap u_C=c^2,\quad \absmap R=(ac)^2 .
\]
The possible errors in the squares of $R$ are $(ac)^2$ times
boundaries from $O$. They vanish since $(ac)^2|_O=0$ and a base
class acts on a boundary by its restriction. As
$(1+b+ac)^2=1+b^2+(ac)^2$, we obtain
\begin{equation}\label{eq:winding-norm}
       \Sq^1 R=0,\qquad \Sq^2 R=b^2 R,\qquad f^*R=c^2 u_C .
\end{equation}
For the last equality we return to the definition of the norm
used in Proposition~\ref{prop:norm}. Let $\iota$ be the deck
involution and $\varphi\colon\widetilde{\cylpair}\to EC_2$ the
equivariant map used to form $R$.
The norm pulls the external square of $u_C$ back by the map
\[
           f(w)\longmapsto [\varphi(w),w,\iota w]
\]
into the Borel construction for interchange of the two factors
of $\widetilde{\cylpair}\times\widetilde{\cylpair}$, relative to
the subspace where either factor lies in $\widetilde O$.
After precomposition with $f$ we have an ordered pair of lifts.
We can therefore contract the $EC_2$ coordinate to a point, keeping
$(w,\iota w)$ fixed. This is a homotopy of pairs since $\iota$
preserves $\widetilde O$. On the resulting fibre the external square
restricts to $u_C\times u_C$ by its defining tensor cocycle.
Pulling back along $w\mapsto(w,\iota w)$ gives
\[
                f^*R=u_C\,\iota^*u_C=c^2u_C .
\]
Indeed we can forget the relative condition on the second factor,
whose absolute image is $c^2$ since $c$ comes from downstairs.

Set $L_7=\xi_P R$. The two terms in its absolute image are
$\eta_P(b^3 c^4+b c^6)$. Subtracting
$\eta_P(c^4 T_3+b c^2 T_4)$ leaves a boundary from $H^6(X)$.
Since $c^4=0$ on $X$, Lemma~\ref{lem:winding-frames} gives
\[
 \sigma_2 L_7=0,\qquad \sigma_3 L_7=\eta_P b c^2,\qquad
 \beta_2=\sigma_4 L_7=\alpha b^2+\mu bc+\delta c^2
\]
for $\alpha,\mu,\delta\in\Ftwo$. By
\eqref{eq:winding-defects} and \eqref{eq:winding-norm} the two
terms $b^2L_7$ cancel in $\Sq^2 L_7$, giving
\[
            \Sq^1 L_7=b L_7,\qquad \Sq^2 L_7=(ac)^2\Delta_P .
\]
Now $(ac)^2=b^2c^2$ on $X$. Taking fourth coefficients by
\eqref{eq:winding-fourth} gives
\[
          \Sq^1\beta_2+\eta_P b c^2=b\beta_2,\qquad
          \beta_2^2+\eta_P b^2c^2=b^2c^2\kappa(P).
\]
In the first equality compare $bc^2$, using
$\Sq^1(bc)=b^2c+bc^2$. In the second use
$\beta_2^2=\mu b^2c^2$. Together they give
\[
                    \delta=\mu+\eta_P=\kappa(P).
\]
Thus the term from the absolute localized Euler class has the
same effect in both equalities.

We now use the pullback in \eqref{eq:winding-norm}. On the cover
$b=0$ and
\[
       \kappa(P)c^2=f^*\beta_2=c^2\sigma_4\big((f^*\xi_P)u_C\big)=0
\]
by \eqref{eq:winding-product} upstairs. But $c^2$ survives on
$\widetilde X$. Indeed Theorem~\ref{thm:gysin} for the line $B$
on $X$ with mod-two coefficients gives kernel $bH^1(X)$ in
degree two, and $c^2$ is independent of $b^2,bc$.
This proves the second vanishing test.

\smallskip\noindent\emph{One component survives both tests.}
In the compact metric space $\bar Z$ each component has arbitrarily
small neighborhoods open and closed in $\bar Z$. Indeed intersect
all open and closed sets containing a given point. If the intersection
split into two disjoint nonempty compact sets, take disjoint open
neighborhoods of them. By compactness a finite intersection already
lies in their union. Cutting it by the neighborhood of the given
point produces an open and closed set excluding the other part,
a contradiction. The intersection is therefore the component,
and the same finite intersection argument gives the neighborhood
assertion.

Suppose each component failed one of the two persistence conditions.
Intersecting with the deck translate in the second case as above,
we obtain for each component an open neighborhood downstairs to
which one of the vanishing tests applies. Choose smaller open and
closed neighborhoods in $\bar Z$,
take a finite subcover and successively subtract the preceding sets.
Each part of this partition has $\kappa=0$. This contradicts
$\kappa(\bar Z)=1$. Hence there is a component on which $b^2$
persists in $\bar M$ and on whose inverse image $\gamma$ persists
in $Y$.

A disconnected double cover over a compact connected set splits
into two sections. In a nontrivial open and closed partition of the
cover, the number of points of each fibre in each part is locally
constant and thus equal to one for each part. Moreover the splitting
extends to an open neighborhood. Take disjoint open neighborhoods
of the two compact sheets in the ambient cover, and intersect the
first with the deck translate of the second. Its projection is open
and it is disjoint from its translate, giving the required section.
For $Y\to\bar M$ this would kill $b$ near our component, contrary
to persistence of $b^2$. Hence its inverse image in $Y$ is connected.
For $M\to Y$ a splitting there would trivialize $C$ nearby, contrary
to persistence of $\gamma$. The full inverse image $D_0$ is therefore
connected. It is invariant under both actions and is a component of
$Z$, since any connected enlargement in $Z$ projects into the same
component of $\bar Z$.
\end{proof}

\subsection{The phase of the two errors}

We now return to the errors on a completion circle. We orient $W$
by a choice of ordered orthonormal basis $e,e'$ starting with the
vector used for $T$. The positive rotation $h_\theta\in H_0$ sends
$e$ to $e\cos\theta+e'\sin\theta$. We traverse the circle by
$gh_\theta$ for $0\le\theta\le2\pi$.

\begin{proposition}\label{prop:winding}
Under the assumptions of Theorem~\ref{thm:component} suppose
$F\colon\SO(7)\to\mathbb C\times\R$ never vanishes and
\eqref{eq:paired} holds. Then $F/\|F\|$ has a continuous lift $L_0$
through the Hopf map $(z_1,z_2)\mapsto(2\overline z_1z_2,|z_1|^2-|z_2|^2)$.
For every such lift and every component $D_0$ as in the conclusion of
that theorem, the phase
\[
          g\longmapsto \det_{\mathbb C}(L_0(g),L_0(gS))
          \quad\text{on }\pi_M^{-1}(D_0)
\]
takes values in $S^1$ and has odd winding on each completion circle.
\end{proposition}

The determinant changes sign when $S$ exchanges the two columns.
We will use this sign to compare two circle bundles over
$M/\langle S\rangle$. Their Euler classes agree modulo two. This
is why an even winding will force vanishing modulo four.

\begin{proof}
We lift the normalized errors on the whole rotation group, extend
the phase to a neighborhood of the zeros, and compute the Euler
class identity there.

\smallskip\noindent\emph{A lift on all rotations.}
For $(z_0,t)\in S^2\subset\mathbb C\times\R$ the matrix
\[
             \frac12
             \begin{pmatrix}1+t&\overline{z_0}\\ z_0&1-t\end{pmatrix}
\]
is an orthogonal projector of rank one. Its unit image vectors
are exactly the Hopf lifts of $(z_0,t)$, as we see by writing the
projector as a column times its conjugate transpose. We need a
unit section of the complex line pulled back by $F/\|F\|$.

We adapt the cup-square argument in Chen's proof of
\cite[Proposition~5(ii)]{chen2026} to show that every integral class
of degree two on $S^2$ pulls back to zero on $G=\SO(7)$.
For $4\le n\le7$ project $\SO(n)$ onto its first
column in $S^{n-1}$. The base is simply connected, and in total
degree two the integral Serre sequence has only base degree zero.
Thus restriction to the fibre $\SO(n-1)$ is injective in degree
two. Iterating, $H^2(G;\Z)$ injects into $H^2(\SO(3);\Z)=\Z/2$.
Here we use $\SO(3)=\RP^3$ as in the proof of
Lemma~\ref{lem:frames-two-errors}.
Reduction modulo two is consequently injective on
$H^2(G;\Z)$. By Theorem~\ref{thm:frames} for $G=V_{7,6}$
\cite[Theorem~2.4 and Corollary~6.6]{bruner2013}, the only nonzero
class in $H^2(G)$ is $a_2$ and $a_2^2=a_4\ne0$. A class pulled
back from $S^2$ has square zero. This proves the assertion and in
particular kills the first Chern class of the pulled-back line.
Since $G$ has the homotopy type of a finite CW complex, the line
is trivial by \cite[Proposition~3.10]{hatcher2017}. A unit section
gives the required lift $L_0$.

\smallskip\noindent\emph{A phase near the zeros.}
Take any such lift. On $\pi_M^{-1}(Z)$ the normalized errors at
$g$ and $gS$ are opposite by \eqref{eq:paired}. The corresponding
projectors sum to the identity, so the lifted columns are orthogonal
and their determinant has modulus one. The zero set of the
determinant in $G$ is compact and projects away from $Z$. Removing
its projection and all translates gives a $K$-invariant open
neighborhood $N_0$ of $Z$ on whose completions we can divide the
determinant by its modulus. Write $v$ for the resulting phase.
Then $v(gS)=-v(g)$.

The winding of $\theta\mapsto v(gh_\theta)$ is independent of the
starting point on the circle. It is locally constant in $x=\pi_M g$
by local triviality. It agrees at $x$ and $xS$, since $S$ commutes
with $H_0$ and multiplication by $-1$ preserves degree. Thus for
any $D_0$ in the proposition there is an open neighborhood $O_0$
of $D_0/\langle S\rangle$ in $N_0/\langle S\rangle$ with constant
winding $m$, by connectedness.

\smallskip\noindent\emph{The relation modulo four.}
Over $Y=M/\langle S\rangle$ let $Q$ have fibre $x(E)^\perp$,
oriented by $ge,ge'$ for $g|_E=x$. Changing the completion rotates
this basis, and replacing $g$ by $gS$ negates both vectors.
If $s_x$ is the unit vector of $C$ corresponding to the sheet $x$,
then $s_{xS}=-s_x$. Thus
\[
 G/\langle S\rangle\ \longrightarrow\ S(Q\otimes C),\qquad
             [g]\longmapsto ge\otimes s_x
\]
identifies the completion circles over $Y$ with this sphere bundle.
Indeed for a chosen sheet the first vector determines the oriented
completion. We orient $Q\otimes C$ using either sign of $s_x$.
Likewise $v(g)s_x$ in $C\otimes_{\R}\mathbb C$ is independent of
the representative. Over $O_0$ we obtain a bundle map
\[
                   S(Q\otimes C)\longrightarrow S(2C)
\]
of degree $m$ on each fibre.

Extend the map radially to disk bundles. The pullback of the integral
Thom class is $m$ times the source Thom class, by restriction to each
oriented disk pair and Theorem~\ref{thm:thom}. Both bundles are
oriented planes over an open manifold. Pulling back by the zero
sections gives, on $O_0$,
\[
                 c_1(C\otimes_{\R}\mathbb C)=m\,e_{\Z}(Q\otimes C).
\]
Here $Q$ complements $\eps\oplus4C$ in the trivial seven-plane,
by the signs of the five columns under $S$. Hence
$w_1(Q)=w_2(Q)=0$ since $(1+c)^4=1+c^4$. By splitting $Q$ into
two lines after projectivization we obtain
\[
        w_2(Q\otimes C)=w_2(Q)+cw_1(Q)+c^2=c^2=w_2(2C).
\]
These are the reductions of the two integral Euler classes, by
reduction of the Thom classes. If $m$ is even, the Euler identity
first gives $c^2=0$ on $O_0$. Thus $e_{\Z}(Q\otimes C)$ itself is twice
an integral class by the coefficient exact sequence. The identity
now makes $c_1(C\otimes_{\R}\mathbb C)$ divisible by four on $O_0$.
This contradicts the persistence of $\gamma$ and proves that $m$
is odd.
\end{proof}

For the residual of Proposition~\ref{prop:residual}, failure of a
fit by rotations would therefore give a circle-valued function of
odd fibre degree over a single component stable under frame
negation, whenever the two-plane prescription is missing. To force
a fit it will suffice to rule out such a degree on that same
component.
\section{The complementary plane in dimension seven}\label{sec:15-plane}

We use Set-up~\ref{setup:frames} with $(D,k,r)=(7,1,3)$ to fit ten
labels. Suppose the residual $F$ never vanishes. Over a five-frame
where the paired sum vanishes, $F(g)$ and $F(gS)$ are opposite for
every completion $g$. We will arrange that Theorem~\ref{thm:component}
selects a component of these frames. By Proposition~\ref{prop:winding}
the determinant phase then has odd degree on every completion circle
over that component.

Each completion amounts to choosing a unit vector in the plane
perpendicular to the frame. We will show that the rational Euler class
of this plane is nonzero on the very same component. The Gysin sequence
then forces the winding to be zero. To see where the geometry enters,
consider a list in general position. Six labels cancel in the paired
sum. For the other four, vanishing of the sum says that four real
numbers agree. Each reading uses just two vectors of the frame.

\begin{theorem}\label{thm:plane}
Let $E$ be an oriented Euclidean five-space with a basis of unit
vectors $p,w_1,\ldots,w_4$, with $p\perp w_i$ for every $i$.
On $M=\Iso(E,\R^7)$ set $f_i(x)=\varphi_i(xp,xw_i)$, where
$\varphi_i$ is smooth on $V_{7,2}$ and
$\varphi_i(-n,-z)=-\varphi_i(n,z)$.
For every subset of three or four indices, suppose the differences
from one chosen reading in that subset have surjective joint
differential at every common zero.
Let $D_0$ be a connected component of $\{f_1=f_2=f_3=f_4\}$
invariant under $x\mapsto-x$. Orient the plane $Q_x=x(E)^\perp$
by placing $x(E)$ first. Then $e(Q)|_{D_0}\ne0$ in $H^2(D_0;\mathbb Q)$.
Every continuous map $S(Q|_{D_0})\to S^1$ has winding zero on each fibre.
\end{theorem}

The vectors $w_i$ need not be orthogonal to one another. When we
forget one of them, we can still vary its image on a two-sphere.
The tangent planes of this sphere are precisely the planes $Q_x$.

\begin{proof}
We use rational coefficients. Suppose $e(Q)|_{D_0}=0$. After forgetting
one reading, we will use the Euler number of the sphere of extensions
to show that $D_0$ separates the sphere bundle and that both sides
meet every fibre. Thus $D_0$ projects onto a whole component of the
locus where the other three readings agree. We then use all four
projections at a maximum of the common value.

\emph{Forgetting a reading gives a sphere bundle.}
Fix $i$ and put
\[
 E_i=\operatorname{span}\{p,w_j\mid j\ne i\},\qquad
 M_i=\Iso(E_i,\R^7),\qquad r_i(x)=x|_{E_i}.
\]
Choose a unit $\nu_i\in E$ perpendicular to $E_i$. Orient $E_i$ so
that appending $\nu_i$ gives the orientation of $E$. For $y\in M_i$
orient $\xi_{i,y}=y(E_i)^\perp$ by placing $y(E_i)$ first. Then
\[
             x\longmapsto (r_i(x),x\nu_i)
\]
identifies $M$ with $S(\xi_i)$ over $M_i$. Indeed the last unit vector
determines the extension on $E_i\oplus\R\nu_i$. For instance, write
$w_i=w_i'+h_i\nu_i$ with $w_i'\in E_i$ and $h_i\ne0$. Over $y$ the
possible images $xw_i$ form the sphere with centre $yw_i'$ and radius
$|h_i|$ in $yw_i'+\xi_{i,y}$. Local orthonormal frames of $\xi_i$
give local product charts for $r_i$.

For $j\ne i$ write $f_j^{(i)}(y)=\varphi_j(yp,yw_j)$, so that
$f_j=f_j^{(i)}\circ r_i$. The two differences for this triple have
independent differentials at their common zeros on $M_i$, since
they do after pullback by the surjective submersion $r_i$. Let $B_i$
be the component of that zero set containing $r_i(D_0)$. It is a
compact smooth manifold. Set
\[
 P_i=r_i^{-1}(B_i),\qquad \pi_i=r_i|_{P_i}\colon P_i\to B_i.
\]
The sphere bundle $P_i$ is connected since its base and fibres are.
Negation $\tau$ preserves $B_i$ and $P_i$, since it preserves $D_0$
and negates every reading.

Choose $j\ne i$. Inside $P_i$ the last equation is $f_i-f_j=0$.
Changing the reference reading makes an invertible linear change of
the differences. Thus the full rank hypothesis makes $d(f_i-f_j)$
nonzero on the tangent space of $P_i$ at each zero there. The
four-reading locus in $P_i$ is a union of components of that locus
in $M$, since the image of any connected component lies in just one
component for the triple. In particular $D_0$ is a closed connected
smooth hypersurface in $P_i$. The last difference coorients it, and
$\tau$ reverses the coorientation.

\emph{The sphere has Euler number two.}
At $x$ over $y$, the tangent plane to the fibre is the perpendicular
to $x\nu_i$ in $\xi_{i,y}$. This is $Q_x$ with its given orientation,
since we put the outward normal $x\nu_i$ first in the three-plane.
Negating the four retained vectors preserves the orientation of
$y(E_i)$. The map to the fibre over $-y$ is antipodal in the same
oriented three-plane, so it reverses the sphere orientation. Thus for
$\alpha=e(Q)|_{P_i}$ we have $\tau^*\alpha=-\alpha$.

We use the Thom isomorphism and the Gysin sequence of
Theorems~\ref{thm:thom} and~\ref{thm:gysin}
(\cite[Theorems~4D.8 and~4D.10]{hatcher2002},
\cite[Theorem~12.2]{milnor1974}) for oriented bundles over compact
smooth manifolds. For the CW hypothesis, each base here is a retract
of a finite complex. Indeed, in the ambient Euclidean space, addition
of a normal vector is locally invertible along the zero section and
injective on that section. By compactness it is injective on a
neighborhood as well. For a sufficiently fine grid the closed cubes
meeting the base form a finite complex on which normal projection
gives a retraction. Pulling back along this retraction and then
restricting to the base gives the Thom isomorphism and the exact
sequence there as retracts of those on the finite complex.

On a sphere fibre project a fixed unit vector $v$ of its three-plane
onto the tangent planes. The section
\[
                  u\longmapsto v-(v\cdot u)u
\]
has zeros $v,-v$ with derivatives $-I,I$ on their tangent planes.
Both local degrees are $+1$. We may represent the Thom class relative
to the complement of the zero section, since punctured disks retract
to their boundary spheres. Pulling back by the displayed section
gives the Euler class after forgetting supports, by homotopy to the
zero section. Excision to two small disks about the zeros gives the
sum of the local degrees as the Euler number. Hence $(\pi_i)_!\alpha=2$.
Here and below the Gysin map in the fibre dimension evaluates on
each oriented fibre, by naturality over a point and the boundary
orientation of the sphere.

\emph{The component separates $P_i$.}
Flow along the gradient of $f_i-f_j$ in $P_i$ for short times to
obtain a product collar of the compact hypersurface $D_0$. Let
$\delta\in H^1(P_i)$ be the image of its normal Thom class under
\[
        H^1(P_i,P_i\setminus D_0)\longrightarrow H^1(P_i).
\]
By excision we can multiply the Thom class by $\alpha$ on this
collar. There $\alpha$ restricts to zero by our assumption on
$D_0$. Thus $\alpha\smile\delta=0$.
Since $\xi_i|_{B_i}$ has rank three, Gysin gives an isomorphism
$\pi_i^*\colon H^1(B_i)\to H^1(P_i)$. Write
$\delta=\pi_i^*\delta_i$. Let $p_i$ project the disk bundle of
$\xi_i|_{B_i}$ to $B_i$ and let $u_i$ be its Thom class. The
connecting map for the disk and sphere bundles gives
\[
  0=\partial(\alpha\smile\pi_i^*\delta_i)
    =(\partial\alpha)\smile p_i^*\delta_i
    =2u_i\smile p_i^*\delta_i .
\]
The second factor extends over the disks, which gives the middle
equality by the cochain product rule. The last uses
$(\pi_i)_!\alpha=2$. The Thom isomorphism over $\mathbb Q$ now
gives $\delta_i=0$ and hence $\delta=0$.

If $P_i\setminus D_0$ were connected, we could join the ends of a
short transverse segment in this complement. The resulting loop
would pair to $\pm1$ with $\delta$, by the normal Thom class.
Every component of the complement has closure meeting $D_0$, since
otherwise it would be open and closed in $P_i$. The two halves of
the punctured collar are connected, so there are exactly two
components $P_+,P_-$. Reversal of the coorientation interchanges them.

\emph{Every fibre meets both sides.}
Lift $\alpha$ to $H^2(P_i,D_0)$ by exactness. If $\beta$ is a lift,
then $(\beta-\tau^*\beta)/2$ is an anti-invariant lift. Write
$\overline P_\pm=P_\pm\cup D_0$. The collar gives
\[
 H^2(P_i,D_0)\cong
 H^2(\overline P_+,D_0)\oplus H^2(\overline P_-,D_0),
\]
since collapsing $D_0$ gives the wedge of the two quotients. Take
the two summands of the anti-invariant lift separately in
$H^2(P_i,D_0)$ and write $\alpha_+,\alpha_-$ for their images in
$H^2(P_i)$. We have
\[
 \alpha=\alpha_++\alpha_-,\qquad
 \tau^*\alpha_+=-\alpha_-,\qquad
 \alpha_\pm|_{\overline P_\mp}=0.
\]
The integrals of $\alpha_+$ and $\alpha_-$ over the sphere fibres
are constant on the connected base $B_i$. They agree, since $\tau$
reverses the fibre orientation and pulls $\alpha_+$ back to
$-\alpha_-$. They sum to two, so each is one. A fibre missing
$P_+$ would lie in $\overline P_-$ and have integral zero for
$\alpha_+$. The same argument applies to $P_-$. Each connected
fibre thus meets $D_0$, proving $r_i(D_0)=B_i$.

\emph{The four projections contradict stationarity.}
By compactness choose $x_*\in D_0$ maximizing the common reading.
There is a unique tuple of real multipliers satisfying
\[
           \sum_{j=1}^4 \mu_j=1,\qquad
           \sum_{j=1}^4 \mu_j\,df_j(x_*)=0
                       \quad\text{on }T_{x_*}M .
\]
Indeed $df_4(x_*)$ vanishes on $T_{x_*}D_0$. The three independent
differentials $d(f_j-f_4)(x_*)$ for $j<4$ span the annihilator of
$T_{x_*}D_0$. Expanding $-df_4(x_*)$ in that basis gives
$\mu_1,\mu_2,\mu_3$, and the sum condition gives $\mu_4$.

For each $i$, surjectivity onto $B_i$ makes $r_i(x_*)$ a maximum
of the common value of the three remaining readings on $B_i$.
Their two independent differences give, by the same argument,
three multipliers summing to one whose combination of the
$df_j^{(i)}$ vanishes on $T_{r_i(x_*)}M_i$. Pull this equation
back by $r_i$ and insert zero at index $i$. Uniqueness forces
$\mu_i=0$. All four multipliers would vanish, contrary to their sum.
This proves $e(Q)|_{D_0}\ne0$.

\emph{The winding vanishes.}
For the oriented plane $Q|_{D_0}$ and its circle projection $\pi$,
Theorem~\ref{thm:gysin} gives the exact sequence over $\mathbb Q$
\[
  H^1(S(Q|_{D_0}))\xrightarrow{\ \pi_!\ } H^0(D_0)
       \xrightarrow{\ \smile e(Q)|_{D_0}\ } H^2(D_0).
\]
The second arrow is injective since $D_0$ is connected and the
Euler class is nonzero. For a map to $S^1$, pull back the integral
generator of $H^1(S^1;\Z)$ and pass to rational coefficients.
Its image under $\pi_!$ is the winding on each fibre. Thus this
integer is zero.
\end{proof}

We now pass from equality of four readings to a zero of the residual.
We separate this step from the choice of labels so that we can vary
the four readings independently.

\begin{lemma}\label{lem:plane-readings}
Use Set-up~\ref{setup:frames} with $(D,k,r)=(7,1,3)$. Fix a unit
$p\in J$ and a basis $w_1,\ldots,w_4$ of $E\cap J^\perp$ consisting
of unit vectors. Let $b_1,\ldots,b_4\in\R^3$ sum to zero, with any
three independent. For $1\le i\le4$ let
$\varphi_i\colon V_{7,2}\to\R$ be continuous, odd in the first vector
and even in the second. Suppose $F\colon\SO(7)\to\R^3$ is continuous
and satisfies
\[
 F(g)+F(gS)=\sum_{i=1}^4 b_i\varphi_i(gp,gw_i)
                   \qquad(g\in\SO(7)).
\]
Then $F$ has a zero.
\end{lemma}

The sum relation on the $b_i$ makes equality of the readings equivalent
to cancellation of the two residuals. The lemma gives a single rotation
at which the residual itself vanishes.

\begin{proof}
Suppose $F$ never vanishes. We first arrange smooth readings for
which the hypotheses of Theorems~\ref{thm:component} and~\ref{thm:plane}
hold simultaneously. We then compute the parity of the winding in two
ways on the selected component.

\emph{The paired identity survives perturbation.}
For any four continuous readings $\psi_i$ of the stated parities put
\[
           U_\psi(x)=\sum_{i=1}^4 b_i\psi_i(xp,xw_i).
\]
The kernel of the matrix with columns $b_i$ is spanned by
$(1,1,1,1)^t$, so $U_\psi(x)=0$ precisely when the readings agree.
Since $S$ fixes $p$ and negates the $w_i$, while $T$ negates $E$,
we have $U_\psi(xS)=U_\psi(x)$ and $U_\psi(xT)=-U_\psi(x)$.
Consequently
\[
        F_\psi=F+\tfrac12(U_\psi-U_\varphi)\circ\pi_M
\]
satisfies \eqref{eq:paired} with $U_\psi$. The correction occurs
twice in the paired sum. By compactness of $\SO(7)$, the minimum
of $\|F\|$ is positive, so $F_\psi$ still has no zero for sufficiently
small uniform changes of the readings.

\emph{A prescription on two vectors excludes equality.}
Approximate each $\varphi_i$ uniformly by a smooth function on the
compact manifold $V_{7,2}$. We may use a smooth partition of unity on
a finite cover of small oscillation and take a sampled value on each
member. To restore the parities, replace each approximation $h$ by
\[
    (n,z)\longmapsto
    \frac14\sum_{\epsilon,\eta=\pm1}\epsilon\,h(\epsilon n,\eta z).
\]
This fixes $\varphi_i$ and does not increase the uniform error.
Write $\psi_i^0$ for the resulting functions. Vary them by
\[
  \psi_i^\zeta(n,z)=\psi_i^0(n,z)+\zeta_i\cdot n,\qquad
  \zeta=(\zeta_1,\ldots,\zeta_4)\in(\R^7)^4 .
\]
These variations preserve both parities.

Fix a unit $n_0\in\R^7$. The maximum of $\psi_i^\zeta(n_0,z)$
over unit $z\perp n_0$ changes from its value at $\zeta=0$ by
$\zeta_i\cdot n_0$. Thus every ball about zero contains a nonempty
open set of parameters for which the first two maxima differ.
If the larger belongs to index $i$ and is attained at $z_i$, prescribe
$xp=n_0$ and $xw_i=z_i$. This gives an isometry on
$\operatorname{span}\{p,w_i\}$. In every extension the $i$th reading
exceeds the other of the first two readings. Such an extension cannot
be a zero of $U_{\psi^\zeta}$.

\emph{All the differences can be made regular at once.}
For a subset $I\subseteq\{1,2,3,4\}$ of size three or four, fix
$j_0\in I$. Write $R_j(x,\zeta)=\psi_j^\zeta(xp,xw_j)$ and form
\[
  \Psi_I(x,\zeta)=
       \bigl(R_j(x,\zeta)-R_{j_0}(x,\zeta)\bigr)_{j\in I\setminus\{j_0\}} .
\]
For $j\in I\setminus\{j_0\}$, adding $t\,xp$ to $\zeta_j$ adds $t$
to the $j$th coordinate alone. Thus $d_\zeta\Psi_I$ is onto everywhere.
By the implicit function theorem $\Psi_I^{-1}(0)$ is a smooth submanifold of
$M\times\R^{28}$. It is second countable and has no boundary.
Its projection to $\R^{28}$ is smooth, so its critical values have
measure zero by Theorem~\ref{thm:sard}
(\cite[Theorem~8.4, p.~241]{cohen2026}).

At a regular value $\zeta$ of the projection, every parameter
variation $\dot\zeta$ lifts at each zero to a tangent vector
$(\dot x,\dot\zeta)$ of this submanifold. In particular
\[
         d_x\Psi_I(\dot x)=-d_\zeta\Psi_I(\dot\zeta).
\]
The right side ranges over the whole target. This proves the required
surjectivity in the frame variables. Only finitely many $I$ occur,
so we can choose a common regular value in the open set of unequal
maxima, close enough to zero to preserve nonvanishing. Fix
$\psi=\psi^\zeta$ for this choice.

\emph{The two winding conclusions apply on one component.}
The signs of $U_\psi$ and the excluded prescription give the hypotheses
of Theorem~\ref{thm:component}. Take the component $D_0$ of
$U_\psi^{-1}(0)$ it supplies. It is invariant under $S,T$, and the
class $\gamma$ of that theorem is nonzero on every open neighborhood
of $D_0/\langle S\rangle$. Identify $\R^3$ with $\mathbb C\times\R$.
Since $F_\psi$ never vanishes and satisfies \eqref{eq:paired},
Proposition~\ref{prop:winding} gives a global Hopf lift $L_0$ of
$F_\psi/\|F_\psi\|$ for which
\[
  \Delta(g)=\det_{\mathbb C}\bigl(L_0(g),L_0(gS)\bigr),
                 \qquad g\in\pi_M^{-1}(D_0),
\]
has modulus one and odd winding on every completion circle.
Both columns take values in the same fixed $\mathbb C^2$. We keep
the full inverse image, where $g$ and $gS$ are distinct points.
Thus $\Delta$ is a continuous map to a fixed $S^1$ even though
$\Delta(gS)=-\Delta(g)$.

Orient $E$ and complete the vector $e$ of Set-up~\ref{setup:frames}
to an orthonormal basis $e,e'$ of $W$ so that $E$ followed by $e,e'$
orients $\R^7$. For the complementary plane $Q$ of
Theorem~\ref{thm:plane} we have a bundle identification
\[
   \pi_M^{-1}(D_0)\longrightarrow S(Q|_{D_0}),\qquad
                 g\longmapsto (\pi_M g,ge).
\]
Indeed $ge'$ is the positive quarter-turn of $ge$ in $Q_{\pi_M g}$.
This gives the continuous inverse, and rotating $e$ towards $e'$
parametrizes the oriented fibre. The readings $\psi_i$ are smooth
and jointly odd under $(n,z)\mapsto(-n,-z)$. Their differences have
the required ranks. Their common-value locus is $U_\psi^{-1}(0)$,
and $xT=-x$ preserves $D_0$. Thus Theorem~\ref{thm:plane} forces
the winding of $\Delta$ on each of these very circles to be zero.
This contradiction proves the lemma.
\end{proof}

\begin{theorem}\label{thm:seven}
We have $n(7)\ge10$.
\end{theorem}

We obtain the fit with a rotation, even for a continuous odd function.

\begin{proof}
Fix an admissible list $v_1,\ldots,v_{10}$ and a continuous odd
$f\colon\R^7\to\R$. We first put the paired residual in the form
of Lemma~\ref{lem:plane-readings} for lists in general position.
We then pass to a limit of fitting rotations.

\emph{The last four labels give the four readings.}
Assume every seven vectors are independent. Choose a unit $p$
perpendicular to the first six. Assume also that the projections
of the last four onto $p^\perp$ are independent. For $1\le i\le4$
put
\[
 t_i=p\cdot v_{6+i},\qquad \ell_i=\|v_{6+i}-t_i p\|,\qquad
 w_i=(v_{6+i}-t_i p)/\ell_i .
\]
Each $t_i$ is nonzero since $v_{6+i}$ is independent of the first six,
which span $p^\perp$. Each $\ell_i$ is positive by the projection
hypothesis. Take $J=\R p$
and $E=\operatorname{span}\{p,w_1,\ldots,w_4\}$ in
Set-up~\ref{setup:frames}. Then $\dim E=5$ and $S=2pp^t-I$.

Write $V$ for the matrix with columns $v_j$. Take the columns $C_j$
of a relation matrix as in Proposition~\ref{prop:residual}. Any three
$C_j$ are independent. Otherwise a nonzero combination of the relation
rows would vanish in those three positions, giving a nontrivial
relation among the other seven vectors. Put $b_i=2t_iC_{6+i}$.
Any three $b_i$ are independent and
\[
          \sum_{i=1}^4 b_i=2\sum_{j=1}^{10} C_j(p\cdot v_j)=0
\]
by taking the $p$-component of each relation.

The residual $F$ of Proposition~\ref{prop:residual} has the paired
sum of Proposition~\ref{prop:frames}, since the first six vectors
are perpendicular to $J$ and the others lie in $E$. The first six
terms cancel by oddness. For example, $v_7=t_1 p+\ell_1 w_1$ and
$Sv_7=t_1 p-\ell_1 w_1$, so the contribution of this label is
\[
          C_7\bigl(f(t_1gp+\ell_1gw_1)+f(t_1gp-\ell_1gw_1)\bigr).
\]
For all four labels we therefore take
\[
        \varphi_i(n,z)=
        \frac{f(t_i n+\ell_i z)+f(t_i n-\ell_i z)}{2t_i}.
\]
Interchanging the summands gives evenness in $z$, and oddness of $f$
then gives oddness in $n$. Since $b_i=2t_iC_{6+i}$ we obtain
\[
              F(g)+F(gS)=\sum_{i=1}^4 b_i\varphi_i(gp,gw_i).
\]
Lemma~\ref{lem:plane-readings} gives a zero of $F$, hence a fit by
Proposition~\ref{prop:residual}.

\emph{The fit passes to the original list.}
We can approximate the first six unit vectors by independent ones
and choose a unit normal to them. Choose the last four successively on
the unit sphere, avoiding every span of at most six earlier vectors
and also the span of this normal with the previously chosen vectors among
the last four. These are finitely many proper subspaces, each meeting
the sphere in a closed set with empty interior. The first exclusions
ensure independence of every seven vectors. The last exclusion keeps
each new projection outside the span of the earlier projections.

Take such matrices $V_m\to V$ and corresponding fitting rotations
$g_m$. By compactness we may pass to a subsequence with $g_m\to g$
in $\SO(7)$. For a rank-seven matrix $V$ the orthogonal projection
onto its kernel is
\[
                I_{10}-V^t(VV^t)^{-1}V .
\]
It depends continuously on $V$. For $V_m$ it kills the column of
values of $f$ on the columns of $g_m V_m$, since this value column
lies in the row space of $g_m V_m$, equal to that of $V_m$.
By continuity the limiting projection kills $(f(gv_j))_{j=1}^{10}$.
Thus this last column is in the row space of $gV$. A single vector
$b_0\in\R^7$ gives $f(gv_j)=b_0\cdot gv_j$ at all ten labels.
\end{proof}
\section{A degree carried by thirteen-frames}\label{sec:16-degree}

We use Set-up~\ref{setup:frames} in dimension nineteen. For a spanning
list of twenty-six vectors there are seven errors to annul. By
Propositions~\ref{prop:residual} and~\ref{prop:frames} we can arrange
that the sum of the errors at $g$ and $gS$ depends on just thirteen
columns. Indeed we take $J$ perpendicular to the first sixteen vectors
and include $J$ and the last ten vectors in $E$. Once we have placed
$E$, we can still complete its frame by any oriented orthonormal basis
of the six-dimensional complement.

Suppose we have no fit. At a zero of the sum the two vectors of errors
point in opposite directions for \emph{every} completion. We vary the
completion by two reflections in $W$. If we let one reflecting line
move out of $W$ in one further direction, we obtain two disks of error
directions which, after a change of sign, agree on the boundary. We
measure the obstruction to making them agree throughout. The next
section will deform the pairing until they do agree throughout.
Here we find a part of the zero set where the obstruction is
nonzero at both a frame and its negative. We show that this part
carries the full Euler class on the quotient by frame negation.

\begin{definition}\label{def:degree}
Take $(D,k,r)=(19,3,7)$ in Set-up~\ref{setup:frames}, assume
\eqref{eq:paired} and $F\ne0$ everywhere, and put $\phi=F/\|F\|$.
Choose a unit $p\in E$ and a line $\ell_0\subset W$.
For a line $\ell$ let $R_\ell$ negate it and fix its perpendicular,
and put $\rho_\ell=R_{\ell_0}R_\ell$.
Use the hemisphere in $S(W\oplus\R p)$ with nonnegative $p$ coordinate
as an oriented disk, taking $\ell$ to be the line of its variable point.
For $U(x)=0$ and $\pi_M(g)=x$, write $\kappa(x)$ for the degree into
$S^6$ obtained by gluing
\[
                     \phi(g\rho_\ell),\qquad -\phi(gS\rho_\ell)
\]
on two copies of the disk, reversing orientation on the second.
\end{definition}

We orient $W$ once and orient $E$ so that $E$ followed by $W$
has the standard orientation. We use the unit ball of $W$ as the
first disk by $w\mapsto w+\sqrt{1-\|w\|^2}\,p$. We give $S^6$ the boundary
orientation of the standard ball in $\R^7$. On the boundary of our
disk, $\rho_\ell\in H_0=\SO(W)$ commutes with $S$. Thus
\eqref{eq:paired} at $g\rho_\ell$ gives the required agreement.

By \eqref{eq:paired}, $U$ gives a section of $7B$ on
$M/\langle T\rangle$. We use Construction~\ref{constr:norm-localization}
for this real bundle of rank seven. It lets us retain the Euler
class on an open and closed part of the zeros, with no smoothness
assumption on the zero set. The point is to determine how much of
the absolute class survives this restriction.

\begin{theorem}\label{thm:localized}
Under the hypotheses of Definition~\ref{def:degree} the degree is
well defined for fixed orientations, even and locally constant on
$Z=U^{-1}(0)$. Put
\[
 Z_*=\{x\in Z:\ \kappa(x)\equiv\kappa(xT)\equiv2\pmod4\}.
\]
On $M/\langle T\rangle$ the mod-two Euler class of $7B$ localized by
$U$ at $Z_*/\langle T\rangle$ has absolute image $b^7\ne0$.
\end{theorem}

We read the parity of $\kappa/2$ on a circle obtained by pairing
the ends of a path from $g$ to $gS$.
When we pass from rotations to frames this same parity
occurs as the error in a formula for $\Sq^1$. The norm from the two
sheets multiplies their parities. It puts the Euler class supported
on the selected zeros into a formula for $\Sq^2$. To recover the
Euler class on the $T$ quotient we need just one coefficient, that
of $c^7$ with no $a$ in it. We find it by varying a frame by a
reflection pair and comparing coefficients of Steenrod squares.

\subsection{Reading the degree on a circle}

\begin{definition}\label{def:degree-coincidence}
Let $\zeta$ be a Euclidean seven-plane bundle over a CW complex
and let $f_1$ be a section of $S(\zeta)$. Stereographic projection
from $f_1$ identifies its complement with $f_1^\perp$, taking $-f_1$
to zero. For the \emph{class of the opposite section}
$\alpha(f_1)\in H^6(S(\zeta))$ we take the Thom class of $f_1^\perp$,
extend by excision relative to the complement of $-f_1$, and forget
supports.
\end{definition}

Equivalently we collapse the section $f_1$ to form the Thom space.
Here Theorem~\ref{thm:thom}
\cite[Theorems~8.3, 8.5 and 8.7]{bruner2013} applies to the real
bundle $f_1^\perp$ of rank six over the given CW complex, with its
mod-two orientation. The class restricts to the
generator on each sphere. Its pullback by another section counts
coincidences with $-f_1$ by the Thom construction.

\begin{lemma}\label{lem:degree-parity}
Under the hypotheses of Definition~\ref{def:degree}, let $x\in Z=U^{-1}(0)$,
choose $g$ over $x$ and take any path $g_t$ from $g$ to $gS$ in $G$.
Let $L_\circ$ be the line on $S^1=[0,1]/(0\sim1)$ glued by $-1$.
On $S^1\times\RP(W)$ take the sections of $S(7L_\circ)$ given by
\[
 f_1(t,\ell)=\phi(g_t\rho_\ell),\qquad v(t,\ell)=v_0(t),
\]
with $v_0(t)$ any path between antipodes in the equator
$S^5=S^6\cap(\R^6\times\{0\})$.
Then $\kappa$ is well defined, locally constant and $S$-invariant
on $Z$, and
\[
 \kappa(x)\equiv
 2\big\langle v^*\alpha(f_1),[S^1\times\RP(W)]\big\rangle\pmod4 .
\]
\end{lemma}

Thus we can detect an integer degree modulo four by a mod-two
calculation on the lines in the completion space.

\begin{proof}
We check the choices, make the first disk constant, and count the
contribution from the boundary of the moving disk.

\smallskip\noindent\emph{Independence of completion.}
The representatives of $x$ are $gH_0$. Since $H_0$ is connected
and centralizes $S$, changing representative gives a homotopy of
the glued maps. The unit $p$ and the line $\ell_0$ also vary in
connected spaces, with the fixed ball parametrization above.
Replacing $g$ by $gS$ interchanges the two disks and negates the
target. Both maps reverse orientation, so the degree is unchanged.
Locally we complete a frame continuously by projecting a fixed
complementary basis and orthonormalizing, with the final orientation
chosen positive. On $Z$ the glued maps then vary uniformly by
compactness of the disks. Two sufficiently close maps are homotopic
by normalizing the straight segment. This proves local constancy
even if nearby zeros cannot be joined by a path in $Z$.

\smallskip\noindent\emph{The first disk can be contracted.}
Write $Q_t(\ell)=\phi(g_t\rho_\ell)$ on
$\RP(W\oplus\R p)=\RP^6$. The first map $Q_0$ extends to all lines in
$\R^{19}$. The generator in degree six on $S^6$ has square zero,
whereas the nonzero class in $H^6(\RP^{18})$ has nonzero square.
Hence $Q_0$ pulls the generator back to zero. The integral class
also pulls back to zero since $H^6(\RP^6;\Z)=\Z/2$ reduces injectively.

In detail, we can make $Q_0$ constant on $\RP^5$ by connectivity.
On the collapsed top cell its degree is even, since the cellular
boundary of the six-cell has coefficient two. A self-homotopy of
the constant map on $\RP^5$, fixed on $\RP^4$, can have any degree
on the suspended five-cell. Extending it over $\RP^6$ changes the
disk degree by twice that integer up to sign, by the same attaching
coefficient on the side of the cell times an interval. We can
therefore make the degree zero and contract to a pole $q_0$ off the
equator.

During this contraction prescribe $Q_1=-Q_0$ on $\RP^5$ and extend
the change over $\RP^6$, then extend the changes of both ends over
$[0,1]\times\RP^6$. These are homotopy extensions for subcomplexes.
They preserve the gluing of the disks and the section condition on
the circle. Thus neither number in the congruence changes.

\smallskip\noindent\emph{The boundary contributes twice the circle degree.}
Orient $\RP(W)=\RP^5$ so that $S(W)\to\RP(W)$ has degree two.
After the contraction the cylinder $[0,1]\times\RP(W)$ has end
values $q_0,-q_0$. Let $n_0$ be its relative degree, evaluated with
the unique lift of the sphere generator to
$H^6(S^6,\{q_0,-q_0\};\Z)$. Its reduction is the pairing in the
lemma. Indeed we may count coincidences of $Q_t$ with $-v_0(t)$
on the cut cylinder, since the ends miss the equator. In the
trivialization on the cylinder we are pulling back the Thom class
of the antidiagonal in $S^6\times S^6$ along $(Q_t,v_0(t))$.
Excision allows us to cut at the seam and then homotope $-v_0(t)$
in the equator to a point without meeting an end value. The
resulting mod-two point class relative to the poles is the reduction
of our lift.

On the boundary of the product of the interval with the six-disk
the degree is zero, since $Q_t$ extends over the product. The side
contributes $2n_0$ up to sign by the double cover of $\RP(W)$.
The initial disk is constant. The final disk contributes
$\pm\kappa(x)$ since the first disk is constant and negation has
degree $-1$. We can add these relative degrees because the seams
map to the poles. Thus $\kappa(x)=\pm2n_0$, proving the congruence.
\end{proof}

\subsection{Passing from completions to frames}

\begin{setup}\label{setup:degree-neighborhood}
Under the hypotheses of Definition~\ref{def:degree} choose
$0<\delta<\min_G\|F\|$ and put
\[
 N=\{x\in M:\|U(x)\|<\delta\},\qquad
 Y=N/\langle S\rangle,\qquad Y_0=M/\langle S\rangle .
\]
The signs in \eqref{eq:paired} make $N$ invariant under $K$.
Write $Z=U^{-1}(0)\subset N$ and use $A$ for the line of the
$S$-cover. A hat denotes the sphere bundle of $6A$ and $\pi$ its
projection.
\end{setup}

We want a class integrating to one over the five-sphere. For
$q=H=6$ the first two square identities of
Definition~\ref{def:tests} would be $\Sq^1 y=0$ and
$\Sq^2 y=a^2y$. We keep track of the term that prevents the first
identity.

\begin{lemma}\label{lem:degree-descent}
In Set-up~\ref{setup:degree-neighborhood} there are classes
\[
 \psi_6\in H^6(Y_0),\qquad \theta\in H^0(Y),\qquad y\in H^5(\widehat Y)
\]
with the following properties.
\begin{enumerate}[label=(\roman*)]
\item $\psi_6$ pulls back to the nonzero generator of $H^6(M)$ and
$\theta([x])=\kappa(x)/2\bmod 2$ for all $x\in Z$.
\item On the indicated sphere bundle we have
\[
          \pi_!y=1,\qquad \Sq^1 y=\theta \psi_6,\qquad
          \Sq^2 y=a^2y .
\]
\end{enumerate}
\end{lemma}

In particular the parity extends over a neighborhood of all the zeros.
We shall need its values on both sheets over $N/K$.

\begin{proof}
We join the two sheets over $N$ by line intervals. This lets us use
the map $\phi$ on the whole rotation group while imposing the sign
condition only over $N$. We then remove the dependence on the
completion from a sphere class, compute its squares, and evaluate
the remaining coefficient on the circle of Lemma~\ref{lem:degree-parity}.

\smallskip\noindent\emph{Attaching the intervals records the sign.}
Let $\mathcal B$ be the double mapping cylinder of
$M\leftarrow N\to Y$. Thus we attach $D(A|_Y)$ to $M$ along its
sphere $N$. There is a map to $Y_0$ by quotient on $M$ and
projection on the disk. Since $S$ commutes with $H_0$,
\[
 Q=G/\langle S\rangle\longrightarrow Y_0
\]
is a principal right $H_0$-bundle. Local choices of sheet and
completion give trivializations. Let $\mathcal P\to\mathcal B$ be
its pullback. Over $M$ this is $G$, since the sheet specifies the
representative in $G$. We use the same description after adjoining
the sphere of $6A$. The compact bundle fibres preserve the gluing
in local product charts. These spaces have CW type, by the manifold
and double mapping cylinder descriptions, and the bundles are
pulled back from numerable bundles. We can use CW models in the
Thom and sphere sequences. The spaces $\mathcal B,\mathcal P$ and
their hatted versions are connected since each interval meets $M$
and the fibres are connected.

Let
\[
 J_A\colon H^i(Y)\longrightarrow H^{i+1}(\mathcal B),\qquad
 \widehat J_A\colon H^i(\widehat Y)\longrightarrow
                    H^{i+1}(\widehat{\mathcal B})
\]
be the Thom maps of the attached line followed by forgetting
relativity. Indeed, relative to $M$ or $M\times S^5$ the attachment
gives the disk modulo its sphere by the boundary cofibration.
Extending the chosen unit over $M$ by the tautological disk vector
shows $J_A(1)=a$. The maps respect multiplication by classes from
the ambient space. For $u\in H^*(\widehat Y)$ we have
\begin{equation}\label{eq:degree-attachment}
 \Sq\widehat J_A(u)=\widehat J_A((1+a)\Sq u),\qquad
 \pi_!\widehat J_A(u)=J_A(\pi_!u).
\end{equation}
The first formula is the Thom identity. For the second we use
Theorem~\ref{thm:gysin}
\cite[Theorem~12.2]{milnor1974} for $6A$ with its mod-two
orientation. The connecting map of its disk and sphere commutes
with multiplication by the line Thom class on the attachment.
The two Thom classes multiply to that of the sum, as is seen
on each fibre. Forgetting the relative condition commutes with the
connecting map and Thom isomorphism.

We need injectivity of both attachments in degree zero and of
$\widehat J_A$ in degrees six and seven. By exactness it suffices
that the connecting maps from $M$ or $M\times S^5$ vanish in
these degrees. By naturality for the attached disk pair we need
only extend the restrictions of the classes to the boundary across
the disk. In degree zero we extend constants. In degrees six and seven all
classes on $M\times S^5$ come from $M$, since $M=V_{19,13}$ is
$5$-connected by the tower of choices of one column at a time.
By Theorem~\ref{thm:frames}
\cite[Chapter~2, Theorems~2.3--2.4 and Remark~2.4, Chapter~5,
proof of Theorem~5.1, Corollary~5.5 and Proposition~5.6, Chapter~6,
Corollaries~6.5--6.6]{bruner2013}, each of these two groups
on $M$ has one generator.

Both generators lift to $Y_0$. To see this use the $S$-action in
Proposition~\ref{prop:frames}. Over $\RP^\infty$ we place three
ordinary columns and then ten sign columns. For the $i$-th sign
column the remaining complement tensored with $A$ has rank $17-i$.
Adding $3A\oplus(i-1)\eps$ gives $19A$, so its total class is
$(1+a)^{16}$. For $i=9,10$ the ranks are eight and seven and both
Euler classes vanish. Gysin gives classes integrating to one in
degrees seven and six respectively. The degree-seven class survives
the last sphere projection by the same sequence. Restricting this
construction to a point of $\RP^\infty$ gives the two nonzero
classes on $M$ by naturality. Thus the restrictions to $N\times S^5$
come from $\widehat Y$ and extend over the disk by projection.
This proves the claimed injectivity.

\smallskip\noindent\emph{A sphere class before descent.}
On $\mathcal P$ we have a section $f_0$ of $S(7A)$. Use $\phi$ on
$G$ and normalize
\[
                   F(g)-\tfrac{t}{2}U(\pi_M g)
\]
on each half interval, in its sheet coordinates, with $t$ running
from zero at the boundary to one at the center. Its norm is at least
$\min_G\|F\|-\delta/2$, and at the center the expression changes sign
under $g\mapsto gS$ by \eqref{eq:paired}. Restrict $\alpha(f_0)$
of Definition~\ref{def:degree-coincidence} to the first six
coordinates to get $z\in H^6(\widehat{\mathcal P})$.
Then
\begin{equation}\label{eq:degree-sphere}
                  \Sq z=(1+a)^7z,\qquad \pi_!z=a.
\end{equation}
Indeed $f_0^\perp\oplus\eps=7A$. Before restriction the disk
boundary of $\alpha(f_0)$ is the Thom class of $7A$, since it is
so on each fibre. Restricting to the disk of $6A$ multiplies its
Thom class by the Euler class $a$ of the omitted line.

On $G\times S^5$ the class $z$ vanishes. In the sheet trivialization
it pulls back from $S^6\times S^6$ by $\phi$ and the equator
inclusion. The latter kills degree six. The pullback by $\phi$
has square zero, and squaring on $H^6(\SO(19))$ is injective.
In fact Theorem~\ref{thm:frames} doubles each index of a squarefree
basis monomial, leaving distinct indices at most twelve.

\smallskip\noindent\emph{Classes detecting the completion.}
We construct $\chi_i\in H^i(Q)$ for $1\le i\le5$ which under the
right $H_0$-action pull back to
\[
                     \chi_i\otimes1+1\otimes a_i .
\]
Here $a_i$ are the primitive generators on $\SO(6)$.
Recording the three fixed columns fibres $Q$ over $V_{19,3}$
with fibre $\PSO(16)$. The base is $15$-connected by the sphere
tower. The Serre sequence gives an isomorphism by fibre restriction
through degree fourteen, also after product with $H_0$ by K\"unneth.
On this fibre $A$ is the central sign line. Adjoining its sphere
$S(16A)$ preserves cohomology in the same range by Gysin.
We can therefore transport the lifts of Theorem~\ref{thm:lifts}
with $s=16$, $m=1$. Its right action restricts to the block
$\SO(6)\subset\SO(16)$, so Theorem~\ref{thm:frames} gives the
displayed pullbacks. The algebra isomorphism in
Theorem~\ref{thm:lifts}(i) gives $\chi_2=\chi_1^2$ and
$\chi_4=\chi_2^2$. Hence by Cartan
\[
       \Sq^1\chi_2=\Sq^1\chi_4=0,\qquad
       \Sq^2\chi_2=\chi_4,\qquad
       \Sq^2\chi_4=(\Sq^1\chi_2)^2=0.
\]
By Theorem~\ref{thm:lifts}(ii) we have, for scalars $e_i$,
\[
 \Sq^1\chi_3=\chi_4+e_4a^4,\qquad
 \Sq^2\chi_3=\chi_5+e_5a^5,\qquad
 \Sq^2\chi_5=e_7a^7 .
\]
In the last formula $\binom52$ is even.

The products of distinct $\chi_i$ restrict to a basis on each orbit.
The fibre has finite-dimensional cohomology, so
Theorem~\ref{thm:leray} \cite[Theorem~4D.1]{hatcher2002} gives
a free basis over the base for $Q\to Y_0$ and its pullbacks to
$\mathcal B$ and $\widehat{\mathcal B}$. In particular base pullback
is injective. Its image consists exactly of classes $u$ with action
pullback $u\otimes1$. Indeed in any expansion involving a nonempty
index set of maximal size, the coefficient of the corresponding
product in the group factor recovers its base coefficient.

Since $\Sq^1 a_5=0$ on $\SO(6)$, $\Sq^1 \chi_5$ comes from a class
$\psi_6$ on $Y_0$. Pulled to $G$ and restricted to the $\SO(16)$
completing the first three columns, it is $\Sq^1 a_5=a_6\ne0$.
Thus $\psi_6$ pulls back nontrivially to $M$.

\smallskip\noindent\emph{Removing the completion leaves one error.}
We claim that the action on $\widehat{\mathcal P}$ pulls $z$ back to
\begin{equation}\label{eq:degree-action}
          z\otimes1+\sum_{i=1}^5\gamma_{6-i}\otimes a_i .
\end{equation}
The part of group degree six is constant in the first factor, so
it vanishes by restriction to $G\times S^5$. To exclude products
in group degree five, consider $a_1a_4$ and $a_2a_3$. We have
\[
 \Sq^2(a_1a_4)=0,\qquad
 \Sq^2(a_2a_3)=a_3a_4+a_2a_5,\qquad
 \Sq^1(a_1a_4)=\Sq^1(a_2a_3)=a_2a_4 .
\]
In group degree seven of the $\Sq^2$ identity in
\eqref{eq:degree-sphere} the two distinct products force the
coefficient of $a_2a_3$ to vanish. Group degree six of the
$\Sq^1$ identity now removes $a_1a_4$. In general, reading group
degree $i+j$ in the $\Sq^j$ identity only uses input group degrees
at least $i$. Higher degrees already contain only single generators,
whose squares remain single generators or vanish. Thus we remove
the remaining products in descending order by
\[
       \Sq^1(a_1a_3)=a_2a_3+a_1a_4,\qquad
       \Sq^2(a_1a_2)=a_1a_4 .
\]
This proves \eqref{eq:degree-action}.

Associativity of the action and primitivity of $a_i$ show, by
reading $a_i$ in the last tensor factor, that $\gamma_{6-i}$ pulls
back under the action to $\gamma_{6-i}\otimes1$. We can thus regard
all $\gamma_{6-i}$ as classes on $\widehat{\mathcal B}$. They vanish
on $M\times S^5$ since $z$ vanishes over it and base pullback is
injective there. Comparing $a_5$ in the first two square identities
gives
\[
                \Sq^1\gamma_1=a\gamma_1,\qquad
                \gamma_3=a^2\gamma_1 .
\]
Indeed $\Sq^1 a_4=0$, $\Sq^2 a_3=a_5$ and $\Sq^2\gamma_1=0$.

By \eqref{eq:degree-action} there is a unique
$z_0\in H^6(\widehat{\mathcal B})$ with pullback
\[
                  z+\sum_{i=1}^5\gamma_{6-i}\chi_i .
\]
Each $\gamma_{6-i}$ comes
from $\mathcal B$ by Gysin. For degree five its integral is a
constant which vanishes over $M$, and in lower degrees the target
is zero. The corrections therefore integrate to zero, giving
$\pi_!z_0=a$ by \eqref{eq:degree-sphere} and injectivity over
$\mathcal B$. We also have
\begin{equation}\label{eq:degree-defects}
 \Sq^1 z_0+a z_0=\gamma_1\psi_6,\qquad
 \Sq^2 z_0+a^2z_0=a\gamma_1\psi_6 .
\end{equation}
To check this, pull back to $\widehat{\mathcal P}$. The terms
in $z$ cancel by \eqref{eq:degree-sphere}. All terms with $\chi_i$
cancel because the result comes from the base and we have a free
basis. Of the remaining terms, $\Sq^1 \chi_5$ gives $\gamma_1 \psi_6$
and $(\Sq^1\gamma_1)\psi_6$ respectively. The possible errors
$e_4a^4\gamma_3$, $e_4a^4\Sq^1\gamma_3$, $e_5a^5\gamma_3$ and
$e_7a^7\gamma_1$ vanish since $\gamma_3=a^2\gamma_1$,
$\Sq^1\gamma_3=a^3\gamma_1$ and $a^6=0$ on the sphere of $6A$.

Both $\gamma_1$ and $z_0$ vanish on $M\times S^5$. By exactness
write
\[
              \gamma_1=\widehat J_A(\theta),\qquad
              z_0=\widehat J_A(y).
\]
The connected sphere fibre identifies $H^0(\widehat Y)$ with
$H^0(Y)$, and $\theta$ is unique. Integrating gives
$J_A(\pi_!y)=a=J_A(1)$. By \eqref{eq:degree-attachment} the two
left sides of \eqref{eq:degree-defects} are the attachments of
$\Sq^1 y$ and $\Sq^2 y+a\Sq^1 y+a^2y$. Injectivity in degrees
zero, six and seven now gives (ii). In particular $a^6=0$ on $Y$
by exactness of Gysin at $\pi_!y=1$.

\smallskip\noindent\emph{The error measures the half-degree.}
For $x\in Z$ take the path $g_t$ of Lemma~\ref{lem:degree-parity}
in the part $G$ of $\mathcal P$. Return from $gS$ to $g$ along
the line interval over their common class in $Q$. Lift this loop
to $\widehat{\mathcal P}$ using $v_0(t)$ on the path and constant
vectors in sheet coordinates on the two halves of the return.
The antipodal endpoint values agree at the center in the line
bundle. On the projected loop $\gamma_1$ evaluates to $\theta([x])$
since the return crosses the zero of that line interval once.

Act on the lifted loop by $\rho_\ell$ for $\ell\in\RP(W)$.
The pullback of $a_5$ to $\RP(W)$ is the top generator. To see
this apply Lemma~\ref{lem:reflections-classes}(ii) to
$\SO(W)=V_{6,5}$ over a point, evaluating the left action at the
identity. The reflections in Definition~\ref{def:reflections-difference}
have the opposite order, but
\[
        \rho_\ell=R_{R_{\ell_0}\ell}R_{\ell_0}=g_{R_{\ell_0}\ell}.
\]
The projective automorphism $\ell\mapsto R_{\ell_0}\ell$ preserves
the tautological class and its fifth power.
By dimension only $\gamma_1\otimes a_5$ in \eqref{eq:degree-action}
contributes to the evaluation of $z$ on this product, giving
$\theta([x])$.

On the return $U(x)=0$ and $S$ commutes with every $\rho_\ell$
used here. Hence $f_0$ and the lifted sphere coordinate are
constant along the return in a trivialization of the interval.
Collapsing that interval gives the circle with endpoint sign $-1$,
by a map of degree one. The evaluation of $z$ is therefore exactly
the pairing with $v^*\alpha(f_1)$ in Lemma~\ref{lem:degree-parity}.
This proves (i).
\end{proof}

\subsection{Keeping both sheets in the norm}

\begin{setup}\label{setup:degree-cover}
In Set-up~\ref{setup:degree-neighborhood} use $X$ and $\cylpair$ from
Proposition~\ref{prop:frames} and Definition~\ref{def:tests}.
The source bundle of the isometries is
\[
                         V=3B\oplus10C
\]
over $BK$. Let $O=EK\times_K N\subset X$ and write $Z_X$ for the
zero set of the section of $7B$ given by $U$ on $X$. Tildes denote
the $b$-cover, with deck transformation $\iota$.
\end{setup}

The maps
$\widetilde X\to Y_0$ and $\widetilde O\to Y$ are homotopy
equivalences, since they are the projections for the free $S$-action
with contractible fibre $EK$. They preserve $A$. We use the classes
of Lemma~\ref{lem:degree-descent} on these spaces and their sphere
bundles.

By \eqref{eq:paired} the section $U$ takes values in $7B$.
Since $O$ is open and contains $Z_X$, we can
apply Lemma~\ref{lem:norm-support} with $r=7$ and section $U$.
Its map $\mu$ multiplies a class on $O$ by $e_{Z_X}(U)|_O$,
extends by excision and forgets supports.

\begin{definition}\label{def:degree-support}
In Set-up~\ref{setup:degree-cover} take $\theta$ as in
Lemma~\ref{lem:degree-descent}. Define $L_*\in H^0(O)$ and the
\emph{absolute class} $\beta$ by
\[
 L_*(\{w,\iota w\})=\theta(w)\theta(\iota w)
 \quad(w\in\widetilde O),\qquad
 \beta=\mu(L_*)\in H^7(X),
\]
using $\mu$ of Lemma~\ref{lem:norm-support} for $U$.
\end{definition}

The two sheets record $[x]$ and $[xT]$ modulo $S$. The identities
\eqref{eq:paired} impose no sign condition on $F$ under $T$.
We need both values of $\theta$ to select a whole orbit on which
both half-degrees are odd. On $Z_X$ their product is one precisely
on the part coming from $Z_*$. The two open and closed level sets
of $L_*$ separate this part from the remaining zeros in $O$.
Thus multiplication by $L_*$ keeps the Thom pullback on the first
part and kills it on the other. By
Construction~\ref{constr:norm-localization}, $\beta$ is the
absolute image of the Euler class localized at the first part.

We write $\mathcal N$ for the norm of the $b$-cover and its
pullbacks. In Construction~\ref{constr:norm-power} we evaluate
the external square on the two lifts $w,\iota w$ of a point.
This is natural under pullback of pairs and commutes with
forgetting supports. Here the extra term
$\Sq^1 y=\theta\psi_6$ prevents us from assuming the square
hypotheses of Proposition~\ref{prop:norm}. We will see how its
norm puts $\beta$ into the square of a relative class.

\begin{lemma}\label{lem:degree-relative}
In Set-up~\ref{setup:degree-cover} take $\psi_6,\theta,y$ as
in Lemma~\ref{lem:degree-descent} and $\beta$ as in
Definition~\ref{def:degree-support}. Put
$\wpoly=(1+b)^7(1+a)^6(1+c)^6$.
Then there exists $P\in H^{19}(\cylpair,X)$ with
\begin{equation}\label{eq:degree-relative}
\begin{gathered}
             \absmap(P)=b^7(ac)^6,\\
 \Sq^j P+[\wpoly]_jP=
 \begin{cases}
    \partial(b\,\beta\,\mathcal N \psi_6)&j=2,\\
    0&j=1,3,4 .
 \end{cases}
\end{gathered}
\end{equation}
\end{lemma}

Thus just one of these four equations remembers the selected zeros.
We shall read it together with the equations for $j=1,4$.

\begin{proof}
We lift $y$ across the sphere bundle, take the norm of the two
square equations and then insert the Euler class with its supports.

\smallskip\noindent\emph{The first square retains the parity term.}
Apply Lemma~\ref{lem:norm-lift}(i) to the pair
$(\widetilde{\cylpair},\widetilde O)$ over $BK$, with $H=q=6$.
By Lemma~\ref{lem:degree-descent} the class $y$ on the sphere of
$6A$ over $\widetilde O$ has degree five and $\pi_!y=1=a^{q-H}$.
We obtain $u\in H^6(\widetilde{\cylpair},\widetilde O)$ with
\[
              \absmap(u)=a^6,\qquad \pi^*u=\partial y .
\]
By stability and the two square formulas for $y$,
\[
 \pi^*\big(\Sq^1 u+\partial(\theta\psi_6)\big)=0,\qquad
 \pi^*\big(\Sq^2 u+a^2u\big)=0 .
\]
Both expressions in parentheses have zero absolute image since
$\Sq^1 a^6=0$ and $\Sq^2 a^6=a^8$. The cover of the cylinder
retracts to the cover of $BK$ classified by $b$, so
$H^*(\widetilde{\cylpair})=H^*(B\langle S\rangle)=\Ftwo[a]$.
Multiplication by $a^6$ is injective here. Lemma~\ref{lem:norm-lift}(ii)
therefore gives relative classes $v_i$ of degree $i$, each with
zero absolute image, such that
\begin{equation}\label{eq:degree-lift}
 \Sq^1 u=\partial(\theta\psi_6)+a^6v_1,\qquad
 \Sq^2 u=a^2u+a^6v_2 .
\end{equation}

\smallskip\noindent\emph{Taking the norm multiplies the parities.}
Put $R_0=\mathcal N u\in H^{12}(\cylpair,O)$. We use
Lemmas~\ref{lem:norm-rules} and~\ref{lem:norm-squares} for the
double cover of $(\cylpair,O)$ of class $b$, with input $u$ of
degree six. For a pulled-back degree-one class the norm is its
square plus $b$ times the class. In particular
$\mathcal N(a)=a^2+ba=ac$ and $\absmap(R_0)=(ac)^6$.

Every transfer in \eqref{eq:norm-squares} vanishes here. In a
product of two relative classes we may pass either factor to
absolute cohomology. Since $\absmap(\Sq^i u)=\binom6i a^{6+i}$,
we may replace $\Sq^i u$ in such a product by $\binom6i a^i u$
and likewise on the other sheet. By Lemma~\ref{lem:norm-rules}(i),
$u\,\iota^*u$ is the pullback of $R_0$. The product inside the
transfer is therefore the pullback of
$\binom6i\binom6j a^{i+j}R_0$, which transfers to zero modulo two.
This also covers the indices above two.

In the norm of either sum in \eqref{eq:degree-lift} the cross term
of Lemma~\ref{lem:norm-rules}(ii) vanishes since one factor has
zero absolute image. Also $\mathcal N(v_i)$ has zero absolute image,
so is a boundary from $O$. The multiplier $(ac)^6$ kills this
boundary. Indeed $a^6=0$ on $\widetilde O$ by Gysin and $\pi_!y=1$,
so $(ac)^6|_O=\mathcal N(a^6|_{\widetilde O})=0$, and a multiplier
on a boundary acts by restriction to its source. This removes
$\mathcal N(a^6v_i)=(ac)^6\mathcal N(v_i)$.

It remains to take the norm of the boundary of
$\theta\psi_6\in H^6(\widetilde O)$. On this cover the degree-zero
norm $\mathcal N\theta$ is $L_*$, by restriction to each point.
By Lemma~\ref{lem:norm-rules}(ii),(iii) we get
\[
 \begin{aligned}
   \mathcal N(\Sq^1 u)&=b\,\partial_{\cylpair,O}
                         \big(L_*\,(\mathcal N\psi_6)|_O\big),\\
   \mathcal N(\Sq^2 u)&=(ac)^2 R_0 .
 \end{aligned}
\]
The factor $b$ comes from the interval in the connecting map.
Its relative generator $s_I$ has square zero, so its norm on
the cylinder is $b s_I$ by Lemma~\ref{lem:norm-rules}(i).

\smallskip\noindent\emph{Multiplication restores the support.}
Take $\tau\in H^7(\cylpair,X\setminus Z_X)$ from
Lemma~\ref{lem:norm-support} for $U$ and $O$ as above. Then
$P=\tau R_0$ belongs to $H^{19}(\cylpair,X)$ and has absolute
image $b^7(ac)^6$. Apply \eqref{eq:norm-support} in degree twelve
to $h=L_*\,(\mathcal N\psi_6)|_O$. Since $\mathcal N\psi_6$ is
defined on all of $X$, multiplication by it commutes with excision.
Thus $\mu(h)=\mu(L_*)\,\mathcal N\psi_6=\beta\,\mathcal N\psi_6$
and
\[
        \tau\,\mathcal N(\Sq^1 u)=
                   \partial_{\cylpair,X}(b\,\beta\,\mathcal N\psi_6).
\]

Through increment four, only $j=0,1,2$ occur in the first sum of
\eqref{eq:norm-squares}. Their multipliers are the corresponding
parts of $(1+b)^{6-j}$, starting at increment $2j$. By Cartan
and $\Sq\tau=(1+b)^7\tau$, the $j=0,2$ terms together have
coefficient on $P$ given by
\[
        (1+b)^7\big((1+b)^6+(ac)^2(1+b)^4\big)
            \equiv(1+b)^7(1+b+ac)^6
            \pmod{\text{terms of degree }>4}.
\]
This is $\wpoly$ in that range. The $j=1$ boundary starts at
increment two and has multiplier $(1+b)^{7+5}$. Since
$\binom{12}1$ and $\binom{12}2$ are even, it contributes only
at increment two. This proves \eqref{eq:degree-relative}.
\end{proof}

\subsection{Changing a frame by two reflections}

We next read \eqref{eq:degree-relative} by moving the frame in
the target. We let the two reflections act on the left and allow
the variable line to range over all of $\R^{19}$.

\begin{construction}\label{constr:degree-difference}
In Set-up~\ref{setup:degree-cover} use
Definition~\ref{def:reflections-difference} with base $BK$,
$V=3B\oplus10C$, $D=19$, $L=13$ and $m=6$. Write $x$ for the
first class of the tautological line on $\RP^{18}$. We use the
reflection difference $\sigma$, its coefficients $Z_i$ and the
inverse classes $\omega_j$ there, also after base change.
\end{construction}

The base $BK$ is a connected CW complex and $V$ is a Euclidean
thirteen-plane bundle. Thus Lemma~\ref{lem:reflections-difference}(i)
gives base linearity, naturality under base change and commutation
with squares. In particular $\sigma(\partial u)$ is the sum of the
pullbacks of $u$ along the action of $g_\ell$ and the projection.
We obtain the same coefficients using $\rho_\ell$, by the change
of projective parameter in the proof of
Lemma~\ref{lem:degree-descent}. For $7\le j\le19$ we use the
classes $t_j$ of Lemma~\ref{lem:reflections-classes}, so
\[
 \absmap(t_j)=\omega_j,\qquad Z_i(t_j)=\omega_{j-1-i}|_X
                              \quad(1\le i\le18).
\]
On the fibre pair $(\operatorname{cone} M,M)$ the class $t_{i+1}$
restricts to $\partial a_i$ for $6\le i\le18$.

\begin{lemma}\label{lem:degree-reflections}
In Construction~\ref{constr:degree-difference} take $\psi_6$ as in
Lemma~\ref{lem:degree-descent}, pulled back to $\widetilde X$.
Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item Every class in $H^7(X)$ comes from $BK$.
\item On the $b$-cover we have
$\sigma(\partial\psi_6)=x^6+a^2x^4+a^4x^2$.
\end{enumerate}
\end{lemma}

In particular a change of frame leaves $\beta$ fixed. The middle
term in the change of $\psi_6$ will contribute to the coefficient
we seek.

\begin{proof}
We use the absolute images of $t_7,t_8$ to settle degree seven
and the reflection coefficients of $t_7$ to settle degree six
upstairs.

\smallskip\noindent\emph{Degree seven comes from the base.}
Write $\omega=w(V)^{-1}$ and let $\omega_{\le3}$ be its truncation
through degree three. Since $(1+c)^4=(1+b)^4+a^4$ we have
\begin{equation}\label{eq:degree-inverse}
 \begin{gathered}
 \omega_{\le3}=(1+b)(1+c)^2,\qquad
 \omega=\frac{\omega_{\le3}}{1+c^{16}}
                      \left(1+\frac{a^4}{1+b^4}\right),\\
 \omega_7=a^4bc^2,\qquad \omega_8=a^4b^4 .
 \end{gathered}
\end{equation}
By Lemma~\ref{lem:reflections-filtration}(i), in total degree eight
the second page for the cylinder pair has just base degree one
times the suspension of $a_6$ and base degree zero times the
suspension of $a_7$. Thus the relative group has dimension at
most three. The three classes $a t_7,b t_7,t_8$ have independent
absolute images by \eqref{eq:degree-inverse}, since $bc^2$ times
a linear form cannot equal $b^4$ in $\Ftwo[b,c]$. The absolute
map in degree eight is therefore injective. Exactness gives (i).

\smallskip\noindent\emph{The degree-six class changes by three terms.}
The $b$-cover of $BK$ is a connected CW complex of type
$B\langle S\rangle$. Over it the bundle becomes
$3\eps\oplus10A$ and the inverse class is $(1+a)^6/(1+a^{16})$.
In total degree seven the relative second page of
Lemma~\ref{lem:reflections-filtration}(i) has only the suspension
of $a_6$ in base degree zero, since $H^i(M)=0$ for $0<i<6$.
The classes $t_7$ and $\partial\psi_6$ both restrict to this
generator by Lemmas~\ref{lem:reflections-classes}(ii)
and~\ref{lem:degree-descent}(i). Thus they agree on the cover.
Reading $\omega_{6-i}$ for $1\le i\le6$ in $\sigma(t_7)$ gives
exactly $x^6+a^2x^4+a^4x^2$.
\end{proof}

\subsection{Reducing to a polynomial calculation}

We will set $a=0$ at the end. First we keep powers through $a^3$.
The reason for this choice is the common factor $a^4$ in
\eqref{eq:degree-inverse}. Adjoining $S(4A)$ kills that factor,
and integration over the sphere recovers the quotient by it.

\begin{construction}\label{constr:degree-four}
In Construction~\ref{constr:degree-difference} use the $t_j$ of
Lemma~\ref{lem:reflections-classes} and put
\[
 \bar t_{i+1}=\sum_{j=7}^{i+1}w_{i+1-j}(V)t_j
                  \qquad(6\le i\le18),\qquad
 \Psi=bc^2(1+b)^3(1+c)^{10}+b^4(1+c)^{12}.
\]
Use the subscript $4$ for adjoining $S(4A)$ to the base and to
the cylinder pair by pullback, with projection $\pi_4$. Write
\[
     R_4=\Ftwo[a,c]/(a^4,c^{16}),\qquad
     I_4=\{6,\ldots,18\}\setminus\{15\}.
\]
\end{construction}

For example $\bar t_8=t_8+w_1(V)t_7$ has $Z_6$ equal to
$\omega_1+w_1(V)=0$ and $Z_7=1$. In general the convolution with
$w(V)$ gives
\begin{equation}\label{eq:degree-normalized}
 Z_h(\bar t_{i+1})=\delta_{hi}\quad(6\le h\le18),\qquad
 \sum_{i=6}^{18}\absmap(\bar t_{i+1})=c^{16}+a^4\Psi .
\end{equation}
Indeed by inversion and the degree bound $13+6=19$ the sum is
\[
              1+w(V)\sum_{j=0}^6\omega_j .
\]
By \eqref{eq:degree-inverse} the truncation of $\omega$ through
six is $\omega_{\le3}+a^4(\omega_{\le3}+bc^2)$.
Using $w(V)\omega_{\le3}=(1+b)^4(1+c)^{12}$ gives the asserted sum.

\begin{lemma}\label{lem:degree-four}
In Construction~\ref{constr:degree-four} the following hold.
\begin{enumerate}[label=(\roman*)]
\item The ring $H^*(X_4)$ is free as an $R_4$-module on the
squarefree products of classes $\eta_i\in H^i(X_4)$, $i\in I_4$,
with
\[
         \partial\eta_i=\pi_4^*\bar t_{i+1},\qquad
         \pi_4^*(\pi_4)_!\eta_i=[\Psi]_{i-3}.
\]
\item For every $P'\in H^j(\cylpair,X)$ with
$\absmap(P')=a^4 h$, $h\in H^{j-4}(BK)$, there exists
$v'\in H^{j-1}(X_4)$ with
\[
              \partial v'=\pi_4^*P',\qquad
              (\pi_4)_!v'=h|_X .
\]
\end{enumerate}
\end{lemma}

Thus we have independent coordinates for classes on the new frame
space. Formula \eqref{eq:degree-normalized} will let us read these
coordinates from changes of frame.

\begin{proof}
We identify the missing index in the fibre basis after adjoining
the sphere and then use the disk Thom class to compute the integrals.

\smallskip\noindent\emph{The missing index is fifteen.}
The Euler class $a^4$ of $4A$ is regular in $\Ftwo[a,c]$.
By Gysin the new base has ring $\Ftwo[a,c]/(a^4)$. We may use the
connected CW model $\RP^3\times\RP^\infty$, since the antipodal
action on the fibre $S^3$ in the first factor is free.
By \eqref{eq:degree-normalized} all $\pi_4^*\bar t_{i+1}$ except
$\pi_4^*\bar t_{16}$ have zero absolute image. We may therefore
choose $\eta_i$ with the stated boundaries for $i\in I_4$.
They restrict to $a_i$ on the fibre, since on the fibre pair only
$t_{i+1}$ contributes to $\bar t_{i+1}$.
By \eqref{eq:degree-inverse}, modulo $a^4$ we have
\[
                 \omega=\frac{(1+b)(1+c)^2}{1+c^{16}},
                 \qquad \omega_{16}=c^{16}.
\]
This is a nonzero divisor since the base ring is polynomial in $c$
over $\Ftwo[a]/(a^4)$. Thus Lemma~\ref{lem:reflections-filtration}(ii)
applies to the pulled-back thirteen-plane bundle with $m=6$ and
$i_0=15$. It gives exactly the asserted basis over $R_4$.

\smallskip\noindent\emph{Integration divides the absolute image by $a^4$.}
For (ii) take base cocycles $f_4,h_0$ representing $a^4,h$.
Use a cone representative $(f_4 h_0,d_0)$ of $P'$ with
$d d_0=(f_4 h_0)|_X$, adjusting the base entry by a coboundary.
In the cone of the sphere projection on the base represent the
disk Thom class by $(f_4,s_3)$, possible since its absolute image
is $a^4$. Thus $d s_3=\pi_4^* f_4$. Suppressing restrictions,
take the cocycle
\[
                   \pi_4^*d_0+s_3\,\pi_4^*h_0
\]
on $X_4$ for $v'$. In the cone for the frame projection, subtracting
the coboundary with first entry $s_3\,\pi_4^*h_0$ from
$\pi_4^*P'$ gives the boundary of $v'$. In the cone for the sphere
over $X$, removing $\pi_4^*d_0$ by a coboundary gives instead the
pair $(f_4h_0,s_3\,\pi_4^*h_0)$ restricted over $X$. This is the
Thom class times $h|_X$, proving (ii). Apply (ii) to
$\bar t_{i+1}$ for $i\in I_4$ using \eqref{eq:degree-normalized}.
Any other choice of $\eta_i$ differs by a class from the sphere
base, which integrates to zero since that base has only pullbacks
from $BK$. This gives the remaining formula of (i).
\end{proof}

\subsection{The coefficient of \texorpdfstring{$c^7$}{c to the seventh power}}

\begin{lemma}\label{lem:degree-coefficient}
In Set-up~\ref{setup:degree-cover} let $\beta$ be as in
Definition~\ref{def:degree-support}. Then its image in $H^7(X_4)$
belongs to the base ring $R_4$ of
Construction~\ref{constr:degree-four} and its coefficient of $c^7$
is one.
\end{lemma}

This is the coefficient left when we restrict to frame negation.
We give the calculation in full.

\begin{proof}
We turn the boundary term into a polynomial by taking the reflection
difference. We then exclude products of two fibre generators.
Integration will give one equation with right side one. We compare
it with the square equations to isolate the desired coefficient.

\smallskip\noindent\emph{The reflection of the boundary term.}
By Lemma~\ref{lem:degree-reflections}, $\beta$ is a base polynomial
already on $X$. In this calculation we suppress pullbacks of
classes from $X$ to $X_4$ and likewise on the $b$-cover.
Take $P$ from Lemma~\ref{lem:degree-relative}. Abbreviate
$Z_i(\pi_4^*P)$ to $Z_i$ and put
\[
          \sigma_4=\sigma(\pi_4^*P)=\sum_{i=1}^{18}x^i Z_i,\qquad
          \xi=x^2+bx .
\]
The action and projection on $\RP^{18}\times X_4$ pull back the
same $b$-cover, since both maps are over the sphere base.
Construction~\ref{constr:norm-power} therefore lets us pull
$\mathcal N\psi_6$ back along either map by taking the norm of
the corresponding pullback of $\psi_6$. When adding these norms
we can discard transfers after multiplication by $b$, since $b$
pulls back to zero on the cover and transfer satisfies the
projection formula. Apply Lemma~\ref{lem:norm-rules}(i),(ii)
on this cover, with $\mathcal N x=x^2+bx=\xi$ and $\mathcal N a=ac$.
By Lemma~\ref{lem:degree-reflections}(ii) we get
\[
 \begin{aligned}
 \sigma\big(\partial(b\,\mathcal N\psi_6)\big)
   &=b\,\mathcal N\big(\sigma(\partial\psi_6)\big)\\
   &=b\,\mathcal N(x^6+a^2x^4+a^4x^2)\\
   &=b\big(\xi^6+(ac)^2\xi^4\big).
 \end{aligned}
\]
The term $(ac)^4\xi^2$ vanishes since $a^4=0$. The mixed term
$(ac)^2\xi^4$ remains. Since $\beta$ comes from the base, we
can take it outside the difference. Thus applying $\sigma$ after
pullback in \eqref{eq:degree-relative} gives
\begin{equation}\label{eq:degree-polynomial}
 \Sq^j\sigma_4+[\wpoly]_j\sigma_4=
 \begin{cases}
      b\beta\big(\xi^6+(ac)^2\xi^4\big)& j=2,\\
      0& j=1,3,4 .
 \end{cases}
\end{equation}

\smallskip\noindent\emph{Only single fibre generators occur.}
Use Lemma~\ref{lem:degree-four}(ii) to choose $v'\in H^{18}(X_4)$
with $\partial v'=\pi_4^*P$ and
$\pi_4^*(\pi_4)_!v'=b^7a^2c^6$. Thus $\sigma_4=\sigma(\partial v')$
is the change of $v'$ under the two reflections.
First $Z_i$ belongs to $R_4$ for $i\ge13$ since $18-i<6$.
For example the coefficient of $x^{16}$ in the equation for $j=4$
contains $\binom{12}4 Z_{12}=Z_{12}$, with all other terms from
higher indices. So $Z_{12}$ also belongs to $R_4$.
In general the coefficient of $x^{i+j}$ uses
$\binom ij Z_i$ and higher indices. Apply this successively to
\[
           (i,j)=(11,2),(10,2),(9,1),(7,4),(6,4).
\]
The indicated binomial coefficients are odd. In the last two
equations $Z_8$ cannot contribute since $\binom83$ and $\binom82$
are even. Thus every $Z_i$ with $i\ge6$ except possibly $Z_8$
belongs to $R_4$.

In the basis of Lemma~\ref{lem:degree-four}(i), $v'$ contains no
triple since $6+7+8>18$. The difference of each $\eta_i$ is a
polynomial in $x$ with base coefficients, with just $x^i$ among
the powers of exponent at least six by \eqref{eq:degree-normalized}.
Thus a term $d_{ih}\eta_i\eta_h$ with $i\ne h$ contributes
$d_{ih}\eta_h$ to $Z_i$. No other term contributes to this
coordinate. At least one of $i,h$ differs from eight, so the base
conditions exclude every pair. The coefficient of each remaining
$\eta_i$ is now exactly $Z_i$, and there is no $\eta_{15}$.
Hence
\[
      v'=\text{a base class}+\sum_{i\in I_4} Z_i\eta_i,\qquad
      Z_i\in R_4\quad(6\le i\le18),\qquad Z_{15}=0 .
\]
All base coefficients pull back from $BK$. Integrating and pulling
back gives the identity in $R_4$
\begin{equation}\label{eq:degree-integral}
              \sum_{i\in I_4} Z_i[\Psi]_{i-3}=b^7a^2c^6 .
\end{equation}

\smallskip\noindent\emph{One coefficient from integration.}
Use $b=a+c$. Write $i[e]$ for the coefficient of
$a^e c^{18-i-e}$ in $Z_i$ and $\beta[e]$ for that of $a^e c^{7-e}$
in $\beta$. Unavailable monomials have coefficient zero.
Several digits in brackets mean a sum, for example
$6[23]=6[2]+6[3]$. We read $a^3 c^{12}$ in
\eqref{eq:degree-integral}. The right side gives $\binom71=1$
modulo two. The term $Z_6[\Psi]_3=Z_6bc^2$ contributes $6[23]$.
In general the multiplier of $i[e]$ is the coefficient of $t^{3-e}$
in
\[
 \sum_{\nu=0}^3\binom3\nu\binom{10}{i-6-\nu}(1+t)^{1+\nu}
                   +\binom{12}{i-7}(1+t)^4 .
\]
Indeed we select degree $i-3$ in $\Psi$ before putting $a=t,c=1$.
We take binomial coefficients outside their range to be zero.
The resulting equation is
\begin{equation}\label{eq:degree-one}
 \begin{aligned}
  1={}&6[23]+7[1]+8[01]+9[1]+10[0123]\\
      &{}+14[23]+16[01]+17[1]+18[0].
 \end{aligned}
\end{equation}

\smallskip\noindent\emph{The square equations give the same sum plus $\beta[0]$.}
For a row $(j,h,e)$ we take the coefficient of
$x^h a^e c^{18+j-h-e}$ in \eqref{eq:degree-polynomial}, bringing
all terms to the left. For example take $(2,8,2)$. The square on
$x^6 Z_6$ contributes $6[2]$ by $\binom62=1$ modulo two.
The term $x^7 Z_7$ contributes $7[12]$, since $\Sq^1$ can raise
$a$ in $ac^{10}$ or $c$ in $a^2c^9$. The term $x^8Z_8$ contributes
$8[1]$ by raising both variables in $ac^9$, while $\binom82$ is
even. There is no multiplication term since $[\wpoly]_2=0$.
The coefficient of $x^8$ on the right is
$b\beta(b^4+a^2c^2)$. Its $a^2c^{10}$ coefficient is
$\beta[012]$, with $\beta[0]$ supplied by the mixed term.

For every row below $h-j\ge6$. Cartan gives the multiplier of
$i[d]$ from the square as
\[
       \binom{i}{h-i}\binom d{e-d}
                  \binom{18-i-d}{j-h+i-e+d}.
\]
For the multiplication term we use
\[
       [\wpoly]_1=b,\qquad [\wpoly]_2=0,\qquad
       [\wpoly]_4=b^4+a^2c^2
\]
by expansion of $(1+b)^7(1+b+ac)^6$. For $j=2$ the multiplier
of $b\beta$ is read from
\[
 \xi^6+(ac)^2\xi^4
    =x^{12}+b^2x^{10}+\big(b^4+(ac)^2\big)x^8+b^6x^6+(ac)^2b^4x^4.
\]
All the monomials read here survive the truncations. The rows are
\[
\begin{array}{c@{\qquad}l}
 (j,h,e)&\text{expression equal to zero}\\ \hline
 (1,8,0)  &7[0]+8[0]\\
 (1,12,0) &11[0]+12[0]\\
 (1,16,0) &16[0]\\
 (1,18,0) &17[0]+18[0]\\
 (1,18,1) &17[1]+18[0]\\[2pt]
 (2,8,2)  &6[2]+7[12]+8[1]+\beta[012]\\
 (2,9,0)  &7[0]\\
 (2,9,2)  &7[2]+9[2]\\
 (2,10,2) &9[12]+10[12]+\beta[012]\\
 (2,10,3) &\beta[0123]\\
 (2,12,0) &10[0]+11[0]+12[0]+\beta[0]\\
 (2,12,1) &10[1]+\beta[01]\\
 (2,12,3) &10[3]+12[3]+\beta[23]\\
 (2,16,3) &14[3]\\
 (2,18,0) &17[0]\\[2pt]
 (4,10,3) &6[3]+10[1]\\
 (4,16,3) &12[3]+16[1]\\
 (4,18,2) &14[2]+18[0]
\end{array}
\]
Adding the rows cancels the two occurrences of $\beta[012]$,
and $\beta[0123]+\beta[01]+\beta[23]=0$. The remaining terms
are $\beta[0]$ and the right side of \eqref{eq:degree-one}.
Thus $\beta[0]=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:localized}]
We identify the support under restriction to frame negation,
then check that the resulting class is nonzero.

\smallskip\noindent\emph{Restriction gives the localized class on the quotient.}
Lemma~\ref{lem:degree-parity} gives well-definedness, evenness and
local constancy. In particular $Z_*$ is open and closed in $Z$,
since $T$ preserves $Z$ and both degree conditions are locally
constant. It is invariant under $T$, and under $S$ since $S$
commutes with $T$ and preserves the degree.

Consider the maps
\[
      M/\langle T\rangle \xleftarrow{\ p_T\ }
      EK\times_{\langle T\rangle}M \xrightarrow{\ j_T\ } X .
\]
The left map has contractible fibre $EK$ since $T$ acts freely.
It respects $B$. Write $\beta_T$ for the absolute image on the
ordinary quotient of the Thom pullback localized at
$Z_*/\langle T\rangle$. Both maps pull the section back to the
one given by $U$. The inverse images of the selected zeros agree
by Definition~\ref{def:degree-support}, since in each case the
frames are precisely those in $Z_*$. Hence naturality of
localization in Construction~\ref{constr:norm-localization} gives
$p_T^*\beta_T=j_T^*\beta$.

By Lemma~\ref{lem:degree-reflections}, $\beta$ has a polynomial
representative of degree seven. Passage to $R_4$ leaves its
coefficient of $a^0c^7$ unchanged. Since $j_T^*$ sets $a=0$ and
$c=b$, Lemma~\ref{lem:degree-coefficient} gives $j_T^*\beta=b^7$.
The isomorphism $p_T^*$ now gives $\beta_T=b^7$.

\smallskip\noindent\emph{The power $b^{15}$ survives.}
Restrict the base of the $T$ construction to $\RP^{15}$, where
$b^{15}\ne0$, and place the thirteen copies of
$B$ one at a time in $\R^{19}$. At column $i$ the sphere bundle is
that of the previous complement tensored with $B$. Adding
$(i-1)\eps$ gives $19B$, so its total class on this base and its
pullbacks is
\[
                    (1+b)^{19}=(1+b)^3 .
\]
The rank $20-i$ is at least seven. The mod-two Euler class thus
vanishes at each stage and Theorem~\ref{thm:gysin} makes each
pullback injective. This proves the nonvanishing of $b^{15}$ and
therefore of $b^7$.
\end{proof}

If $Z_*$ were empty, its localized class would lie in the zero
group $H^7(M/\langle T\rangle,M/\langle T\rangle)$. Thus failure
of a fit for a spanning list of twenty-six vectors forces zeros
of the paired sum at which both disk degrees are nonzero.
We have located these zeros by an absolute class on the space
of frames modulo negation. This lets us follow the class when the
pairing changes without following any one component of the zeros.
\section{Deforming the two disks in dimension nineteen}\label{sec:17-deformation}

We keep the notation of Definition~\ref{def:degree}. A failure to fit
twenty-six labels by a rotation would give a contradiction in
$H^7(M/\langle T\rangle)$. By Theorem~\ref{thm:localized}, the Euler
class localized where both degrees are $2$ modulo four has absolute
image $b^7\ne0$. We deform the pairing while keeping this image
fixed. At the other end the two maps agree on the whole disk at
every zero of the sum. Thus every degree is zero, the selected set
is empty and the same absolute image must vanish.

\begin{theorem}\label{thm:nineteen}
We have $n(19)\ge26$.
\end{theorem}

We will fit any spanning list of twenty-six vectors in $\R^{19}$ to
any continuous odd function by a single rotation and a single linear
form.

\begin{proof}
We vary the sum on a fixed space of frames, extend the disk degree
over the zeros of this family and use excision to carry the localized
class to the final pairing. We then compare the two disks there.

\smallskip\noindent\emph{The sum stays odd on thirteen-frames.}
Let $v_1,\ldots,v_{26}$ span $\R^{19}$ and let
$f\colon\R^{19}\to\R$ be continuous and odd. Take the residual
$F\colon\SO(19)\to\R^7$ with relation columns $C_i$ as in
Proposition~\ref{prop:residual}. Suppose that $F$ never vanishes
and put $\phi=F/\|F\|$.

In Set-up~\ref{setup:frames} take $(D,k,r)=(19,3,7)$. We can choose
a three-plane $J$ perpendicular to $v_1,\ldots,v_{16}$ since their
span has dimension at most sixteen. Together with $J$ the last ten
vectors span at most thirteen dimensions. Include them and $J$ in
a thirteen-plane $E$. Thus $W=E^\perp$ has dimension six and
$M=\Iso(E,\R^{19})$. Proposition~\ref{prop:frames} gives
\eqref{eq:paired} for the rotation $S$ fixing $J$ and negating
$J^\perp$.

We want to move a reflecting line out of $W$ while its reflection
still fixes the last ten vectors. If we also require it to fix $J$
pointwise, these conditions may force it to fix all of $E$. We
therefore reduce the fixed space of $S$ from three dimensions to one.
Fix a unit vector $u\in J$ and orient the plane $J\cap u^\perp$.
For $0\le t\le1$ let $S_t$ fix $u$, rotate this plane through
$\pi t$ and negate $J^\perp$. The plane rotation preserves orientation
and $\dim J^\perp=16$, so $S_t\in\SO(19)$. The two ends are given by
\[
       S_0=S,\qquad S_1v=2(u\cdot v)u-v\qquad(v\in\R^{19}).
\]
Each $S_t$ preserves $E$ and acts by $-I$ on $W$.
For example, the term at $v_1$ in the sum of the residuals cancels
since $f(gS_tv_1)=f(-gv_1)=-f(gv_1)$. The same holds through
$v_{16}$. Both $v_i$ and $S_tv_i$ lie in $E$ for $i\ge17$.
Thus for $x=\pi_M(g)=g|_E$ we have
\begin{equation}\label{eq:deformation-sum}
 F(g)+F(gS_t)=U_t(x)
    =\sum_{i=17}^{26}C_i\bigl(f(xv_i)+f(xS_tv_i)\bigr).
\end{equation}
This defines a continuous family on the same $M$ for all $t$.
At $t=0$ we recover the map $U$ in \eqref{eq:paired}, since every
frame has a completion.
For $0<t<1$ the rotation $S_t$ is no longer an involution.
We still have $xT=-x$, so oddness of $f$ in each term gives
$U_t(xT)=-U_t(x)$. Only at $t=0$ do we need both symmetries
in \eqref{eq:paired}.

\smallskip\noindent\emph{The degree is locally constant on the full zero set.}
At the final pairing, $S_1v_i$ lies in the span of $u$ and $v_i$.
We can therefore choose the disk direction perpendicular to both
$v_i$ and $S_1v_i$ for all ten remaining labels. Take a unit vector
\[
          p\in E\cap\operatorname{span}(u,v_{17},\ldots,v_{26})^\perp .
\]
The indicated span has dimension at most eleven in $E$. Fix a line
$\ell_0\subset W$. As in Definition~\ref{def:degree}, we take the
hemisphere in $S(W\oplus\R p)$ with nonnegative $p$ coordinate.
At a point of this disk we use its line $\ell$ to form
$\rho_\ell=R_{\ell_0}R_\ell$. We keep the disk and all orientations
fixed throughout.

Put
\[
          \mathcal Z=\{(t,x)\in[0,1]\times M\mid U_t(x)=0\}.
\]
For $(t,x)\in\mathcal Z$ choose a completion $g$ of $x$. On the
two copies of the disk we use
\[
                 \phi(g\rho_\ell),\qquad -\phi(gS_t\rho_\ell).
\]
Only the second formula depends on $t$ for fixed $g$. On the boundary
$\ell\subset W$, so $\rho_\ell\in H_0=\SO(W)$ fixes $E$ pointwise
and commutes with $S_t$. Applying \eqref{eq:deformation-sum} at
$g\rho_\ell$ gives
\[
            F(g\rho_\ell)+F(gS_t\rho_\ell)=U_t(x)=0.
\]
The normalized maps therefore agree on the boundary. Gluing with
the orientation reversed on the second copy gives a map
$S^6\to S^6$. Write $\kappa_t(x)\in\Z$ for its degree.

The completions form $g\SO(W)$, which is path connected. A path
between completions gives a homotopy of the glued maps, so the
integer is independent of $g$. Locally we can choose $g$ continuously.
Fix an orthonormal basis of $W$. Project its images under one
completion onto the orthogonal complements of nearby frames and
apply Gram--Schmidt.
Independence and the positive orientation persist near that frame.
The glued maps now vary continuously on this part of $\mathcal Z$
in the uniform topology, by compactness of the disk. Sufficiently
close maps have no pair of antipodal values at the same point, so
normalizing their straight-line homotopy shows that their degrees
agree.

\smallskip\noindent\emph{The selected zeros carry a nonzero class on every slice.}
We can test the integer directly modulo four without assuming it is
even at intermediate times. Since $U_t$ is odd, both integers in
\[
 \mathcal Z_*=\{(t,x)\in\mathcal Z\mid
          \kappa_t(x)\equiv\kappa_t(xT)\equiv2\pmod4\}
\]
are defined. Local constancy makes $\mathcal Z_*$ open and closed
in $\mathcal Z$. Testing both sheets makes the condition invariant
under $T$. At $t=0$ we have $\kappa_0=\kappa$, so the initial slice
is exactly $Z_*$ of Theorem~\ref{thm:localized}.

Put $Q=M/\langle T\rangle$ and $Y=[0,1]\times Q$. The maps $U_t$
give a section $\nu$ of $7B$ on $Y$, with $B$ the line of the
double cover pulled back from $Q$. Write $P$ and $P_*$ for the
images of $\mathcal Z$ and $\mathcal Z_*$ in $Y$. Thus $P$ is the
zero set of $\nu$. The two parts $P_*$ and $P\setminus P_*$ are
disjoint compact sets since they are the images of the two invariant
closed parts of the compact space $\mathcal Z$.

We obtain the mod-two Thom class from
Theorem~\ref{thm:thom} \cite[Theorem~4D.10]{hatcher2002}.
Indeed $(t,[x])\mapsto\R(xu)$ pulls the tautological line on
$\RP^{18}$ back to $B$, by $[x,\alpha]\mapsto\alpha xu$.
Seven copies of that line form a real bundle of positive rank on
a finite CW complex. Its canonical mod-two Thom class pulls back
to the fibre generator on every fibre of $7B$.

Apply Construction~\ref{constr:norm-localization} to the Thom
pullback $e_P(\nu)\in H^7(Y,Y\setminus P)$. Choose disjoint open
neighborhoods $O_*,O'$ of $P_*,P\setminus P_*$ in the compact
metric space $Y$. Their inverse images upstairs contain both lifts
of each zero in the respective part. Since $O_*\cap P=P_*$, we can
restrict $e_P(\nu)$ to $O_*$ and take its preimage under
\[
 H^7(Y,Y\setminus P_*)\ \xrightarrow{\ \cong\ }\
 H^7(O_*,O_*\setminus P_*).
\]
This excises the closed set $Y\setminus O_*$ inside the open set
$Y\setminus P_*$. Write $\beta=\absmap(e_{P_*}(\nu))\in H^7(Y)$
for the absolute image of the resulting class.

For $i_t\colon Q\to Y$, $[x]\mapsto(t,[x])$, the open sets
$i_t^{-1}O_*$ and $i_t^{-1}O'$ meet the zeros of $i_t^*\nu$ in
exactly $i_t^{-1}P_*$ and $i_t^{-1}(P\setminus P_*)$, respectively.
Restriction to the first open set is again the excision isomorphism
for the selected part. The Thom pullback restricts to that of
$i_t^*\nu$, so $i_t^*\beta$ is the absolute image of its localized
class.

The supports may vary with $t$, but the absolute images all lie
in $H^7(Q)$. At $t=0$ the first neighborhood picks out
$Z_*/\langle T\rangle$ and the second contains all the other zeros.
Theorem~\ref{thm:localized} gives $i_0^*\beta=b^7\ne0$.
The inclusions $i_t$ are homotopic, so $i_t^*\beta=b^7$ for every
$t$. An empty selected part would give a class in $H^7(Q,Q)=0$.
Thus for each $t$ there is a zero $x$ with nonzero degrees at both
$x$ and $xT$. We have made no continuous choice of such a zero
as $t$ varies.

\smallskip\noindent\emph{The two maps agree on the entire final disk.}
Suppose $U_1(x)=0$ and take a completion $g$ of $x$. For every
point of the hemisphere, both $\ell_0$ and $\ell$ lie in
$W\oplus\R p$. By our choice of $p$, the vectors $u$ and
$v_{17},\ldots,v_{26}$ are perpendicular to this whole space.
Both reflections fix them. Since $\rho_\ell$ fixes $u$ and
preserves $u^\perp$, it commutes with $S_1$ and fixes $S_1v_i$
for $i\ge17$ as well.
Although $g\rho_\ell$ may change the frame on $E$, applying
\eqref{eq:deformation-sum} at $g\rho_\ell$ gives
\[
 \begin{aligned}
 F(g\rho_\ell)+F(gS_1\rho_\ell)
    &= F(g\rho_\ell)+F(g\rho_\ell S_1)\\
    &= U_1(\pi_M(g\rho_\ell))\\
    &= \sum_{i=17}^{26} C_i
       \bigl(f(g\rho_\ell v_i)+f(g\rho_\ell S_1v_i)\bigr)\\
    &= U_1(x)=0 .
 \end{aligned}
\]
Thus $\phi(g\rho_\ell)=-\phi(gS_1\rho_\ell)$ throughout the disk.
The glued map factors through one disk and has degree zero. This
holds at every zero of $U_1$. On this end $i_1^{-1}O_*$ meets no
zeros and $i_1^{-1}O'$ contains them all. Hence $i_1^*\beta=0$,
contrary to the nonzero initial class.

We conclude that $F(g)=0$ for some $g\in\SO(19)$.
Proposition~\ref{prop:residual} gives one $b_0\in\R^{19}$ with
\[
              f(gv_i)=b_0\cdot gv_i\qquad(1\le i\le26).
\]
For a shorter spanning list we append zero vectors and restrict
the same fit to the original labels. In particular the fit exists
for every admissible list of twenty-six labels and every smooth odd
$f$, as required.
\end{proof}
\section{Putting the dimensions together}\label{sec:18-bound}

We return to the fit in Set-up~\ref{setup:interpolation}. For each
$g\in\OO(d)$, the equations on a basis from the list determine $b_0$.
We count how many more equations we can satisfy at once by choosing $g$.

\begin{theorem}\label{thm:main}
For every integer $d>1$,
\[
                         n(d)\ge\left\lceil\frac{4d}{3}\right\rceil .
\]
\end{theorem}

\begin{proof}
Since $\lceil 4d/3\rceil=d+\lceil d/3\rceil$, we need
$\lceil d/3\rceil$ labels beyond a basis. We first compare the counts
between consecutive powers of two and then check the small dimensions.

\smallskip
\noindent\emph{Dimensions between powers of two.}
For $d\ge8$ choose the unique dyadic $s\ge1$ with $8s\le d<16s$.
For instance, at $d=11$ we have $s=1$. Corollary~\ref{cor:five-band}
with $H=2$ gives $11+4=15$ labels, just the number we need.
In general we have $n(d)\ge d+r$ with the following choices of $r$.
\[
\begin{array}{@{}lll@{}}
 \text{Dimension} & r & \text{Result}\\ \hline
 d=8s                 & 8s-1 & \text{Proposition~\ref{prop:elementary}}\\
 8s<d\le10s\ (s\ge4)  & 4s-2 & \text{Theorem~\ref{thm:four}},\ k=4s\\
 10s<d\le12s          & 4s   & \text{Corollary~\ref{cor:five-band}},\ H=2s\\
 12s<d<14s            & 4s+\lceil(d-12s)/3\rceil & \text{Theorem~\ref{thm:middle}}\\
 14s\le d<16s         & 6s-1 & \text{Corollary~\ref{cor:seven-band}},\ H=2s
\end{array}
\]
It suffices to check $3r\ge d$ in each row. At the dyadic endpoint we
have $n(8s)=16s-1$ and $3(8s-1)\ge8s$. In the second row $k=4s$ is
dyadic and $1\le j=d-8s\le 2s=k/2$. Since $s\ge4$, we have
$3(4s-2)=12s-6\ge10s$.

The last three rows apply even for $s=1,2$. In both corollaries
$H=2s$ is dyadic and at least two. The third row gives $3r=12s\ge d$,
with equality at $d=12s$. In the fourth row $1\le d-12s<2s$, so
Theorem~\ref{thm:middle} gives exactly $r=\lceil d/3\rceil$.
In the last row
$d\le16s-1\le18s-3=3r$, with equality throughout at $s=1$, $d=15$.

\smallskip
\noindent\emph{The small dimensions.}
At $s=1,2$ the first row gives $n(8)=15$ and $n(16)=31$.
The last three rows give $r=4$ on $[11,12]$ and $r=5$ on $[13,15]$.
They give $r=8,9,11$ on $[21,24]$, $[25,27]$, $[28,31]$, respectively.
This leaves $8s<d\le10s$ for $s=1,2$ and the dimensions below $8$.
\[
\begin{array}{@{}r|rrrrrr|rr|rrrr@{}}
 d & 2&3&4&5&6&7&9&10&17&18&19&20\\ \hline
 \text{Lower bound on }n(d) & 3&4&7&7&11&10&12&15&24&24&26&31\\
 \lceil 4d/3\rceil          & 3&4&6&7& 8&10&12&14&23&24&26&27
\end{array}
\]
Proposition~\ref{prop:elementary} gives the bounds for $2\le d\le4$.
Lemma~\ref{lem:frames-two-errors} gives $n(5)\ge7$.
Theorem~\ref{thm:even} gives $n(6)=11$ at $6=2\cdot3$.
With odd multiplier $5$ and dyadic factors $2$ and $4$ it gives
$n(10)\ge10+5$ and $n(20)\ge20+11$.
The case $j=1$ of Theorem~\ref{thm:four} gives $3k$ labels for
$k=4,8$, hence $12$ at $9$ and $24$ at $17$. At $18$ we use
$(k,j)=(8,2)$ and get $18+8-2=24$.
Theorems~\ref{thm:seven} and~\ref{thm:nineteen} give exactly the
required lower bounds at $7$ and $19$, respectively.
\end{proof}

We can now remove the upper limits on $d$ in
Corollaries~\ref{cor:seven-band} and~\ref{cor:five-band}.

\begin{corollary}\label{cor:tails}
For every dyadic $s\ge2$ and every integer $d$,
\begin{enumerate}[label=(\roman*)]
\item if $d\ge7s$, then $n(d)\ge d+3s-1$,
\item if $d\ge5s$, then $n(d)\ge d+2s$.
\end{enumerate}
\end{corollary}

\begin{proof}
For $d\ge5s$, Theorem~\ref{thm:main} gives $n(d)-d\ge\lceil d/3\rceil$.
The ceiling is at least $3s$ for $d\ge9s$ and at least $2s$ for $d\ge6s$.

For (i), Corollary~\ref{cor:seven-band} with $H=s$ gives $3s-1$
extra labels on $7s\le d<8s$. At $8s$ we have $8s-1$ extra labels
by Proposition~\ref{prop:elementary}. For $8s<d<9s$ we take $k=4s$
and $j=d-8s$ in Theorem~\ref{thm:four}. Here $k$ is dyadic and
$1\le j<s<k/2$, so $n(d)-d\ge4s-2\ge3s-1$ even at $s=2$.

For (ii), Corollary~\ref{cor:five-band} with $H=s$ gives $2s$ extra
labels throughout $5s\le d\le6s$.
\end{proof}

Let $v_1,\ldots,v_N$ be an admissible configuration with
$N\le\lceil 4d/3\rceil$. We can extend the list to the size guaranteed
in the proof of Theorem~\ref{thm:main} since $S^{d-1}$ is infinite
for $d>1$ and only finitely many antipodal pairs are forbidden at
each choice. For every smooth odd $f$, a fit for the extended list
gives one $g\in\OO(d)$ and one $b_0\in\R^d$ with
\[
             f(gv_i)=b_0\cdot gv_i\qquad(1\le i\le N).
\]
For the fifteen labels in dimension $11$, all four errors left after
fitting a basis vanish at the same~$g$. Taking the shift of a set of
diameter one and passing to the limit as in Section~\ref{sec:cover-fit},
we place the whole set in a single copy of the polytope cut out by
the fifteen slabs.
\appendix
\section{Actions, orientations and cohomology of frames}\label{sec:19-reference}

We keep the notation of Section~\ref{sec:02-notation}. In
Set-up~\ref{setup:frames} the orbit of $x$ under $S$ determines
$U(x)$. The orbit under both $S$ and $T$ determines it only up to
sign. We record which cover recovers each sign and how we measure
cohomology classes on the fibres of our bundles.

\subsection*{Actions and double covers}

A frame $x\in M$ has source $E$ and target $\R^D$. We act on the
source on the right and on the target on the left. Thus
\[
 (xh)v=x(hv),\qquad (gx)v=g(xv)
 \qquad (h\in K,\ g\in\SO(D),\ v\in E).
\]
On the rotation group inversion takes right translation by $h$ to
left translation by $h^{-1}$, since $(gh)^{-1}=h^{-1}g^{-1}$.
For the reflections in Definition~\ref{def:reflections-difference}
we multiply a frame on the left by $s_\ell s_{\ell_0}$.
In Definition~\ref{def:degree} we multiply a completion on the
right by the inverse product $R_{\ell_0}R_\ell$.

For a principal bundle with right action and a left representation
$\tau$ we use the convention of
\cite[Chapter~1, Lemma~1.8]{bruner2013}. The equivalence of
representatives and the coordinate rule for a section $\psi$ are
\[
             [ph,v]=[p,\tau(h)v],\qquad \psi(ph)=\tau(h)^{-1}\psi(p).
\]
For the character $iI\mapsto i$ on the cover
$\SU(4)\to\PSO(6)$ in Section~\ref{sec:05-five}, this gives
$\psi(p\,iI)=-i\,\psi(p)$.
Each real sign is its own inverse.

For a nontrivial character of $K$ we divide $M$ by its kernel to
obtain the corresponding double cover. The value of $w_1$ on a loop
is $1$ precisely when a lift changes sheets.
\[
\begin{array}{c|ccc|c|c}
 \text{line}& S&T&ST&w_1&\text{space over }M/K\\ \hline
 A&-&+&-&a&M/\langle T\rangle\\
 B&+&-&-&b&M/\langle S\rangle\\
 C&-&-&+&c=a+b&M/\langle ST\rangle
\end{array}
\]
We have $C=A\otimes B$. On $M/\langle S\rangle$ the line $B$ becomes
trivial and $A,C$
both give the sign line of $M\to M/\langle S\rangle$.
On $M/\langle T\rangle$ the line $A$ becomes trivial and $B,C$
both give the sign line for frame negation.

Choose an orthonormal basis of $E$ beginning with one of $J$.
The first $k$ columns have character $B$ and the other $r+k$
have character $C$. By \eqref{eq:paired}, $U$ gives a section of
$rB$ over $M/K$.

On rotations in even dimension, $gT=-g$ and the sign line on
$\PSO(D)$ is $\lambda_D$. The residual of
Proposition~\ref{prop:residual} gives a section of $r\lambda_D$
since $f$ is odd. In odd dimension $xT=-x$ still holds on frames,
although $F(gT)=-F(g)$ need not hold on rotations.

\paragraph{The two projections.}
We use $EK=S^\infty\times S^\infty$ with the right action by
the signs $B,C$ on the respective factors. This space is contractible
and free, with $BK=EK/K=\RP^\infty\times\RP^\infty$.
For the Borel construction we convert the frame action to
$h\cdot x=xh^{-1}$. Thus $(u,x)\sim(uh,xh)$ and we have
\[
 BK \xleftarrow{\ [u,x]\mapsto[u]\ }
 X=EK\times_K M \xrightarrow{\ [u,x]\mapsto[x]\ } M/K .
\]
We call $H^*(X)$ the \emph{equivariant cohomology} of $M$ for this
action. The left map supplies the character classes. Each nonidentity
element negates a nonempty block of columns, so the action is free.
By Proposition~\ref{prop:frames} the right map is a homotopy
equivalence respecting the lines.

Interchanging two factors fixes the diagonal. In
Construction~\ref{constr:norm-power} the Borel construction retains
a copy of $BC_2$ over each diagonal point. Its degree-one generator
occurs in the diagonal formula \eqref{eq:norm-diagonal}.
For a double cover $p$, the additive transfer $\operatorname{tr}_p$
sums over the lifts of each simplex and preserves degree. The
multiplicative norm $N_p$ takes degree $m$ to degree $2m$ over
$\Ftwo$.

\subsection*{Fibre bases and Thom classes}

We take coefficient rings with identity. For a fibre basis we need
one family of classes on the total space that works over every point
\cite[Theorem~4D.1, p.~432]{hatcher2002}.

\begin{theorem}[Leray--Hirsch]\label{thm:leray}
Let $p\colon P\to B_0$ be a fibre bundle with fibre $F_0$
whose cohomology over a commutative ring $R$ is finitely generated
free in each degree. If homogeneous classes in $H^*(P;R)$ restrict
to a basis in each fibre, they freely generate $H^*(P;R)$
over $H^*(B_0;R)$ via $p^*$.
\end{theorem}

This determines the module structure. Products of the chosen
classes still have to be computed. For example, on the projective
bundle $p$ of a real $L$-plane bundle, $L\ge1$, write $y$ for the
first class of the tautological line. The powers
$1,y,\ldots,y^{L-1}$ restrict to a basis over $\Ftwo$ on each
$\RP^{L-1}$. By Theorem~\ref{thm:leray} we can define integration
$p_!$ by extracting the coefficient of $y^{L-1}$. It lowers degree
by $L-1$. The proof of Lemma~\ref{lem:reflections-classes} gives
the relative version.

\paragraph{Orientations.}
We orient a sum by concatenating positive bases in the indicated
order \cite[Property~9.6, p.~100]{milnor1974}. Given an orientation
of $E$, we put the transported basis of $x(E)$ first when orienting
its complement in $\R^D$. We orient a complex line by $(v,iv)$ for
$v\ne0$ and use $c_1$ equal to the integral Euler class of this
plane \cite[\S14, pp.~155, 158]{milnor1974}.

An $R$-orientation chooses a compatible generator of the top
relative cohomology of each disk fibre modulo its boundary. For an
oriented real vector space we take the generator evaluating to $+1$
on its oriented disk. We use
\cite[Theorems~4D.8 and~4D.10, Corollary~4D.9]{hatcher2002}
and \cite[Theorems~8.3, 8.5 and~8.7]{bruner2013}.

\begin{theorem}[Thom isomorphism]\label{thm:thom}
For a real bundle $\xi$ of rank $l>0$ over a CW complex $B_0$,
a choice of orientation over $R=\Z$ or a field $R$ determines
a Thom class $u$ inducing
$H^i(B_0;R)\cong H^{i+l}(D(\xi),S(\xi);R)$ by multiplication.
Its zero-section pullback is $e_R(\xi)$. For $R=\Ftwo$ the orientation
is canonical, $e_R=w_l$ and $\Sq u=w(\xi)u$.
\end{theorem}

Write $p_\xi$ for the disk projection. In Theorem~\ref{thm:thom}
we use $\Phi_\xi(\alpha)=p_\xi^*\alpha\smile u$. We pull back the
orientation together with the bundle. The sources use the following
notation
\cite[\S4.D, pp.~441--444]{hatcher2002}
\cite[\S9, pp.~96--99]{milnor1974}
\cite[Definitions~8.1, 8.2 and~8.8]{bruner2013}.
\[
\begin{array}{c|ccc}
 \text{here}&\text{Hatcher}&\text{Milnor--Stasheff}&
             \text{Bruner--Catanzaro--May}\\ \hline
 (D(\xi),S(\xi))&(E,E')&(E,E_0)&(D_\xi,S_\xi)\\
 u&c&u&u_\xi\\
 e_R(\xi)&e&e(\xi)&\chi
\end{array}
\]
Milnor--Stasheff write $E$ for the total space and $E_0$ for the
nonzero vectors. Restriction to the disk and sphere induces an
isomorphism by radial retraction on each space.

For a section $\nu$ of $\xi$ with zero set $Z$ we use the Thom
class relative to the nonzero vectors.
Construction~\ref{constr:norm-localization} in Section~\ref{sec:08-norm}
gives
\[
     e_Z(\nu)=\nu^*u\in H^l(B_0,B_0\setminus Z;\Ftwo),\qquad
     \absmap(e_Z(\nu))=w_l(\xi).
\]
Here $\absmap$ forgets supports. To localize at a part open and
closed in $Z$ we first isolate it by excision. Its absolute image
requires a separate calculation, as in Theorem~\ref{thm:localized}.

\subsection*{Boundaries and integration}

We use Hatcher's cochain signs
\cite[\S3.1, pp.~197, 200--201, and \S3.2, p.~206]{hatcher2002}.
Thus $\delta\alpha$ evaluates on a chain by evaluating $\alpha$
on its boundary. For a pair $(Q,V)$ we write $\partial$ for
Hatcher's connecting map $\delta$. We extend a cocycle $v$ of
degree $i$ on $V$ to a cochain $\widetilde v$ on $Q$ and take
\[
 \partial[v]=[\delta\widetilde v]\in H^{i+1}(Q,V;R).
\]
On the interval oriented from $0$ to $1$ this gives $v(1)-v(0)$
for a class of degree zero on the endpoints. In
Definition~\ref{def:reflections-difference} desuspension removes
the relative interval generator and lowers degree by one.

The cup product evaluates the first factor on the front face and
the second on the back face. On the same cochains of degrees $i,j$,
Milnor--Stasheff use $(-1)^{i+1}\delta$ in degree $i$ and
$(-1)^{ij}$ times our cup product
\cite[Appendix~A, pp.~258, 264]{milnor1974}.

For a sphere bundle we apply $\partial$ to its disk pair.
Milnor--Stasheff use $E_0$ for the integral sequence and give the
mod-two version just after the proof
\cite[Theorem~12.2, pp.~143--144]{milnor1974}.
Hatcher uses the mapping cylinder of the projection as the disk
bundle \cite[\S4.D, pp.~438, 444]{hatcher2002}.

\begin{theorem}[Gysin sequence]\label{thm:gysin}
Under the hypotheses of Theorem~\ref{thm:thom}, the projection
$\pi\colon S(\xi)\to B_0$ gives a natural exact sequence over $R$
\[
 \cdots\to H^{i-l}(B_0)\xrightarrow{\ \smile e_R(\xi)\ }H^i(B_0)
 \xrightarrow{\pi^*}H^i(S(\xi))\xrightarrow{\pi_!}H^{i-l+1}(B_0)
 \xrightarrow{\ \smile e_R(\xi)\ }H^{i+1}(B_0)\to\cdots .
\]
Here $\pi_!$ is the connecting map followed by inverse Thom isomorphism.
\end{theorem}

Thus $\pi_!=\Phi_\xi^{-1}\partial$ lowers degree by $l-1$.
We orient a boundary by putting the outward normal first.
For $y\in H^{l-1}(S(\xi);R)$, naturality over a point $z$ gives
\[
 (\pi_!y)(z)
 =\big\langle\partial y,[D(\xi_z),S(\xi_z)]\big\rangle
 =\big\langle y,[S(\xi_z)]\big\rangle .
\]
Here the disk class is dual to the chosen generator and the sphere
class is its boundary. For $l=1$ with mod-two coefficients this
adds the two values on $S^0$. For $l=2$ with integral coefficients
it gives the winding of a map to $S^1$ when $y$ is the pullback
of the positive generator.

The order in $\Phi_\xi$ matters over $\Z$. For a base class $\alpha$
of degree $i$ we extend its pullback over the disk by $p_\xi^*\alpha$.
For $y$ of any degree the cochain product rule then gives
\[
 \partial(\pi^*\alpha\smile y)
   =(-1)^i p_\xi^*\alpha\smile\partial y,\qquad
 \pi_!(\pi^*\alpha\smile y)=(-1)^i\alpha\smile\pi_!y .
\]

\paragraph{Changes of coefficients.}
We take rational orientations and reductions of integral
orientations by changing coefficients in $u$. Reversing an integral
orientation negates $u$ and $e_{\Z}$. Reducing $e_{\Z}$ modulo two
gives $w_l$ \cite[Properties~9.3 and~9.5]{milnor1974}.
We write $\rho$ and $\rho_4$ for reduction modulo two and four.
Hatcher's $\Z_2,\Z_4$ are our $\Ftwo,\Z/4$.
In Section~\ref{sec:14-winding} the integral Thom class is first
reduced modulo four. The connecting map there comes from the pair.
We use Theorem~\ref{thm:gysin} on the reduction to $\Ftwo$.

We compare the Bocksteins in Section~\ref{sec:05-five} with
\cite[\S3.E, p.~303, and \S4.L, p.~489, property~(7)]{hatcher2002}.
We omit the outer zeros in the short exact sequences.
\[
\begin{array}{c|c|c}
 \text{coefficients}&\text{here}&\text{Hatcher for }m=2\\ \hline
 \Z\xrightarrow{\,2\,}\Z\longrightarrow\Ftwo
   &\beta&\widetilde\beta\\
 \Ftwo\xrightarrow{\,1\mapsto2\,}\Z/4\longrightarrow\Ftwo
   &\rho\beta=\Sq^1&\beta
\end{array}
\]
For $t\in H^1(Y;\Ftwo)$, transport around a loop $\gamma$ in $Y$
acts on $\Z_t$ by $(-1)^{\langle t,\gamma\rangle}$. Modulo two
this sign disappears. We use $\beta_t$ for the connecting
map with $\Z_t$ in both integral positions of the first row.
In the norm formulas of Section~\ref{sec:08-norm}, $\beta$
denotes the class of the double cover.

\subsection*{The classes of a frame}

For the mod-two cohomology of real Stiefel manifolds see Borel
\cite{borel1953}. For the generators and squares on $\SO(D)$ see
also Ishitoya, Kono and Toda \cite[Proposition~3.1(i)--(ii)]{ishitoya1976}.
We use the following translation from Bruner--Catanzaro--May
\cite[Chapter~1, Definition~1.18 and Lemma~1.23, Chapter~2, \S2]{bruner2013}.
Their two-frame matrix on p.~27 has the vectors as rows. It is the
transpose of our frame matrix.
\[
\begin{array}{c|l}
 \text{Bruner--Catanzaro--May}&\text{here}\\ \hline
 V_q(\R^n)&V_{D,L}\quad(n=D,\ q=L)\\
 \SO(n)/\SO(q)\ \text{in Chapter 5}&V_{D,L}\quad(n=D,\ q=D-L)\\
 x_i\ \text{in cohomology}&a_i\ \text{of degree }i\\
 a_i\ \text{in Corollary 5.5}&\text{homology class dual to our }a_i\\
 (j,i-j)\ \text{in Chapter 6}&\binom ij
\end{array}
\]
We identify $\SO(D)$ with $V_{D,D-1}$ by completing the frame
to a positive orthonormal basis.
A \emph{simple system of generators} gives a basis of products
with distinct indices, including the empty product. A class $a_i$
is \emph{primitive} if multiplication of rotations pulls it back to
$a_i\otimes1+1\otimes a_i$. We use the basis and the coproduct from
\cite[Chapter~2, Theorems~2.3--2.4, p.~29]{bruner2013}.

\begin{theorem}[Cohomology of frames]\label{thm:frames}
Let $1\le L<D$. The mod-two cohomology of $V_{D,L}$ has a basis
of squarefree products of classes $a_i$, $D-L\le i<D$,
compatible under forgetting final vectors. Under pullback to
$\SO(D)=V_{D,D-1}$ they give the corresponding primitive generators
for group multiplication. On $\SO(D)$ the generators are compatible
with block inclusions, are universally transgressive to $w_{i+1}$,
and satisfy $a_i^2=a_{2i}$ and
$\Sq^j a_i=\binom ij a_{i+j}$, with $a_t=0$ for $t\ge D$.
\end{theorem}

For $1\le q<n-1$, the projection $V_{q+1}(\R^n)\to V_q(\R^n)$
pulls back each $x_i$ to the class of the same name, including
$x_{n-q}$. The zero printed for this last pullback in
\cite[Remark~2.4, p.~29]{bruner2013} is a slip. The entire base
row survives in the proof of Theorem~2.3 there.
Section~\ref{sec:04-rotations} describes the choice in
Theorem~\ref{thm:frames} by adding one column at a time.
For restriction from $\SO(D)$ to a block $\SO(D-1)$ we keep
the indices $i<D-1$ and discard $a_{D-1}$.

In the universal oriented frame bundle, $a_i$ survives to page
$i+1$ and $d_{i+1}a_i$ is represented by $w_{i+1}$ in the base
row, modulo earlier differentials. This is the meaning of
\emph{universally transgressive}. The comparison with
$\SO(n)/\SO(q)$ is in
\cite[Chapter~5, proof of Theorem~5.1, pp.~45--46]{bruner2013}.
In the notation of \cite[Corollary~5.5, pp.~48--49]{bruner2013}
the cohomology suspension satisfies $x_i=\sigma^*w_{i+1}$.
For the squares we use
\cite[Chapter~6, Corollaries~6.5--6.6, p.~53]{bruner2013}.
For example, on $\SO(3)$ the squarefree basis is
$1,a_1,a_2,a_1a_2$ and $a_1^2=a_2$.

\subsection*{Degree and regular values}

We take the degree of a map between oriented spheres of the same
positive dimension to be the multiplier on integral fundamental classes
\cite[\S2.2, p.~134]{hatcher2002}. On a completion circle in
Section~\ref{sec:14-winding} we turn the first vector of a positive
basis of the complementary plane towards the second. We give the
target circle its complex boundary orientation. This makes the
integral winding and its rational image in
Section~\ref{sec:15-plane} use the same sign.

In Section~\ref{sec:16-degree}, $W$ has dimension six.
Definition~\ref{def:degree} uses the oriented unit ball $D(W)$
for the first disk and reverses the second.
We orient the target $S^6$ as the boundary of the unit ball in $\R^7$.
Let $f_0,f_1\colon D(W)\to S^6$ agree on $S(W)$ and let $z$ be a
chain representing the relative fundamental class of $D(W)$.
We obtain their \emph{relative degree} by evaluating the positive
generator of $H^6(S^6;\Z)$ on the cycle
\[
                         (f_0)_*z-(f_1)_*z .
\]
The boundaries cancel because we use the same parametrization on
the seam. The minus sign comes from the domain. The second map
$f_1$ in Definition~\ref{def:degree} already includes negation in
the target. If the two maps agree on the whole ball, the displayed
chain is zero. This is the cancellation used in
Section~\ref{sec:17-deformation}.

In the cylinder calculation in Section~\ref{sec:16-degree}, the
two ends map to poles $q_0,-q_0$. We evaluate the lift of the same
generator to $H^6(S^6,\{q_0,-q_0\};\Z)$ on the image of the
relative fundamental class. The lift exists and is unique since
the cohomology of the two poles vanishes in degrees five and six.

\paragraph{Regular parameters.}
We use Sard's theorem for smooth maps to Euclidean spaces
\cite[Theorem~8.4, p.~241]{cohen2026}.

\begin{theorem}[Sard]\label{thm:sard}
For a smooth map of a smooth second countable manifold without
boundary to $\R^n$, $n\ge1$, the set of critical values has
Lebesgue measure zero.
\end{theorem}

In Section~\ref{sec:15-plane} we apply Theorem~\ref{thm:sard} to
the projections onto the parameter coordinates in $(\R^7)^4$.
Their sources are regular zero sets
in $V_{7,5}\times\R^{28}$, hence smooth second countable manifolds
without boundary. There are only finitely many projections, so we
can choose a common regular value in the prescribed open set.
This allows the two winding calculations on the same component.
They force a zero of the residual, which gives a fit to the ten
labels by Proposition~\ref{prop:residual}.
\section{Secondary operations and real K-theory}\label{sec:20-twists}

We retain the cover line $\lambda_D$ on $\PSO(D)$. The power
$w_1(\lambda_D)^r$ can vanish even when every section of
$r\lambda_D$ has a zero. We record the conventions for two tests
in this situation. For Section~\ref{sec:06-even} we specify which
choices can change a restricted secondary value. For
Section~\ref{sec:05-five} we give the degrees and signs in a
product of Euler classes in twisted real K-theory.

\subsection{Restricting a secondary value}

We write $[Z,K]$ for pointed homotopy classes. We use compactly
generated spaces with nondegenerate base points and the usual
addition on products of Eilenberg--Mac Lane spaces with abelian
coefficients. An H-map respects this addition up to homotopy.
Given $K_0\xrightarrow{\theta}K_1\xrightarrow{\varphi}K_2$,
fix a pointed nullhomotopy $H$ of $\varphi\theta$. If
$a\colon Q\to K_0$ satisfies $\theta a\simeq *$, choose a contraction
$N$ of $\theta a$. Reverse $Ha$ and then follow $\varphi N$.
This gives a map from $Q$ to the based loop space of $K_2$, hence
a class in $[\Sigma Q,K_2]$. Changing $N$ adds the image
under $\varphi$ of a loop into $K_1$. We write $\Phi(a)$ for the
class modulo these changes.

The cofiber comparison is a Peterson--Stein formula
\cite{peterson1959}. For its relative form see Adams
\cite[\S3.6, Axiom~5]{adams1960}. We follow Grant's statement
\cite[Proposition~2.1]{grant2026} of Harper's formula
\cite[Proposition~4.2.2]{harper2002}. Grant assumes that $K_2$ is
a simply connected H-space, that $K_1$ is an H-space and that
$\varphi$ is an H-map. We write $P,Q,C_0,i$ for his $X,Y,C_f,f$.
We give the sign comparison for the additional low-degree factors
below.

\begin{theorem}[Cofiber comparison]\label{thm:secondary-cofiber}
Take a homotopy cofiber sequence of pointed CW complexes
$P\xrightarrow{i}Q\xrightarrow{j}C_0\xrightarrow{\tau}\Sigma P$.
Let $K_0\xrightarrow{\theta}K_1\xrightarrow{\varphi}K_2$
be pointed maps of products of Eilenberg--Mac Lane spaces with
$\varphi$ an H-map. Fix a nullhomotopy of $\varphi\theta$ and
write $\Phi$ for its secondary operation. Let $u\in[C_0,K_0]$
satisfy $j^*\theta u=0$. For any $v\in[\Sigma P,K_1]$
with $\tau^*v=\theta u$ one has
\[
 [\varphi v]=-(\Sigma i)^*\Phi(j^*u)
 \quad\text{in }[\Sigma P,K_2]/\varphi_*(\Sigma i)^*[\Sigma Q,K_1].
\]
Here $\Phi(j^*u)$ has indeterminacy $\varphi_*[\Sigma Q,K_1]$.
\end{theorem}

The important point is the denominator. By exactness a preimage
$v$ exists, and two such preimages differ by the restriction of a
class on $\Sigma Q$. Grant's map $B$ is
$\varphi_*(\Sigma i)^*$. Thus we can change the answer only by
restricting the ambiguity on $Q$. Taking the full ambiguity on
$P$ would lose information, since $i^*j^*u=0$.

If $K_2$ has factors in degrees zero or one, the same rule follows
by comparing paths. Use the reduced mapping cone for $C_0$, with
the coordinate of $\tau$ running from the attaching end to the
vertex. Write $a=j^*u$, choose $N$ contracting $\theta a$, and
let $A$ be the contraction of $ai$ given by $u$ on the cone.
Deforming $\theta u$ on $Q$ along $N$ inserts the reverse of $Ni$
at the attaching end of the cone. Thus a choice of $v$ is represented
by the loop that reverses $Ni$ and follows $\theta A$.
Applying $H$ along $A$ gives a square with two constant edges.
Thus its other two edges $\varphi\theta A$ and $H(ai)$ are
homotopic relative to the ends. The resulting loop in $K_2$ is
the reverse of the loop defining $\Phi(a)$ restricted to $P$.
This comparison uses one $N$ for the whole product, so the same
quotient works in these degrees.

\smallskip\noindent\emph{Spaces and spectra.}
For a relation of total degree $L$ among stable squares on a class
of degree $n>0$, the last representing space is $K(\Ftwo,n+L)$. In
Definition~\ref{def:even-systems} the inner and outer degrees are
positive, so $n+L\ge 2$. The middle space is a product of
Eilenberg--Mac Lane spaces and additivity of squares makes the
outer operation an H-map. These are the hypotheses for the space
comparison in Theorem~\ref{thm:secondary-cofiber}. Over $\Ftwo$
the sign disappears. Looping lowers the output degree from $n+L$
to $n+L-1$. For inner degrees $c_\ell$ and outer degrees $b_\ell$,
desuspending the denominator gives
\[
 \sum_\ell \Sq^{b_\ell}i^*\widetilde H^{n+c_\ell-1}(Q)
 \ \subseteq\ \widetilde H^{n+L-1}(P).
\]
Lemma~\ref{lem:even-stable-cofiber} proves the version for spectra.
It gives a lift with the prescribed restriction and keeps the
entire coset of values.

\smallskip\noindent\emph{Returning to ordinary degrees.}
For a real bundle $V$ of rank $r$ over a finite CW complex $Z$,
choose $V\oplus\mu\cong n_0\eps$ with $n_0>r$. Atiyah's stable
Thom construction \cite[\S2, Lemma~2.4 and p.~298]{atiyah1961} gives
$Z^{-V}=\Sigma^{-n_0}\Th(\mu)$. Theorem~\ref{thm:thom} applies to
$\mu$ with its mod-two orientation. Its Thom class has degree $n_0-r$,
so the desuspended class $U_-$ has degree $-r$. The Whitney formula
and stability of squares give
\[
 \widetilde H^k(Z^{-V})=H^{k+r}(Z)U_-,
 \qquad
 \Sq(xU_-)=w(V)^{-1}\Sq(x)U_- .
\]
For example, take $s=4$ and odd $m\ge3$ in the proof of
Theorem~\ref{thm:even}. We subtract $3\lambda_{4m}$.
The input in ordinary degree $10$ has Thom degree
$7$. The relation has degree $8$, so the value has Thom degree $14$
and ordinary degree $17$. This shift changes the action of squares
on the base. It involves only ordinary mod-two cohomology.

\subsection{Transgression for the fourfold cover}

For the cover $\SU(4)\to\PSO(6)$ in Section~\ref{sec:05-five} we
need integral generators with specified transgressions.
Bruner, Catanzaro and May give the exterior algebra on the group
and the polynomial algebra on its classifying space in
\cite[Chapter~2, Theorem~2.2, pp.~26--27, and Chapter~3,
Theorem~3.1, p.~33]{bruner2013}. We use their formula for squares
of Chern classes in \cite[Chapter~6, Remark~6.4, p.~52]{bruner2013}.

\begin{theorem}\label{thm:unitary-cohomology}
The integral cohomology of $\SU(4)$ is the exterior algebra
on classes $a_3,a_5,a_7$ universally transgressive to $c_2,c_3,c_4$.
Their mod-two reductions satisfy $\Sq^2a_3=a_5$.
\end{theorem}

We explain how to normalize $a_{2j-1}$ in
Theorem~\ref{thm:unitary-cohomology}. We call it $\alpha_{2j-1}$
in Section~\ref{sec:05-five} to distinguish it from a rotation
class. In the integral Serre sequence of
$\SU(4)\to E\SU(4)\xrightarrow{\pi}B\SU(4)$, the base is simply
connected and has cohomology $\Z[c_2,c_3,c_4]$.
The generator in bidegree $(0,3)$ must map to
$\pm c_2$ by $d_4$, since this is the only arrow into $(4,0)$ and
the total space is contractible. The generators in fibre degrees
$5$ and $7$ survive to their transgressions.
Indeed odd base columns vanish, and the possible positive target
rows for even lengths are $2,4,6$, all zero. In $(6,0)$ we must
kill $c_3$ by $d_6$. In $(8,0)$ the image of $d_4$ is generated by
$c_2^2$, coming from $c_2a_3$. Thus $d_8$ must hit $c_4$ modulo
$c_2^2$. We choose the three signs to give $+c_j$ on the
respective pages.

Equivalently, we obtain $a_{2j-1}$ by pulling $c_j$ back to
$(E\SU(4),\SU(4))$ and inverting the connecting isomorphism.
Indeed a primitive of the pulled back cocycle on the contractible
total space restricts to a transgressive cocycle on the fibre with
the indicated differential. This description commutes with stable
squares after reduction. The formula for $i=1$, $j=2$ in the cited
remark gives $\Sq^2c_2=c_1c_2+c_3$ on $B\mathrm U(4)$. On
$B\SU(4)$ we have $c_1=0$, giving the stated square on the fibre.

\subsection{Bott degrees and quaternionification}

For a theory $E$ represented by a spectrum we use cohomological
degrees, so $E^q(\mathrm{pt})=\pi_{-q}E$. In particular a reduced
degree-zero class on $S^j$ has coefficient degree $-j$.
We take the trivial group and the identity involution on the base
in \cite[\S2.3, Definitions~2.26, 2.28 and 2.30,
Propositions~2.29 and 2.31, pp.~8--10]{fok2014}.
Fok's $\mathrm{KR}$ becomes $\KO$ by taking the real form fixed
by the antilinear involution. His $\mathrm{KH}$ becomes $\KSp$.
Indeed on a complex vector space an antilinear $J$ with $J^2=-1$
specifies right multiplication by the quaternion $\mathbf j$.
The shift in Proposition~2.31 is from $\mathrm{KH}^q$ to
$\mathrm{KR}^{q-4}$.

\begin{theorem}\label{thm:ko-quaternionification}
For finite CW complexes, complex, real and quaternionic K-theory have
periods $2,8,8$, respectively, and $\KSp^q=\KO^{q-4}$.
The complex coefficients are $\KU^{2j}(\mathrm{pt})=\mathbb Z$
and $\KU^{2j+1}(\mathrm{pt})=0$.
The real coefficient groups in degrees $0,-1,\ldots,-7$ are
$\mathbb Z,\mathbb Z/2,\mathbb Z/2,0,\mathbb Z,0,0,0$.
There is a natural quaternionification
$h:\KU^q(X)\to\KSp^q(X)$, taking
$E$ to $E\otimes_{\mathbb C}\mathbb H$ in degree zero and satisfying
$h(\overline E)=h(E)$.
On coefficients in degree $-4$ it is multiplication by two
$\mathbb Z\to\mathbb Z$. In degree $-6$ it is reduction
$\mathbb Z\to\mathbb Z/2$.
\end{theorem}

In degree zero, complexification $c_{\mathbb C}\colon\KO\to\KU$
extends real scalars to $\mathbb C$. Realification
$r_{\R}\colon\KU\to\KO$ forgets the complex structure.
Quaternionification $h$ gives one
right quaternionic dimension for each complex dimension. The map
$\bar E\otimes_{\mathbb C}\mathbb H\to E\otimes_{\mathbb C}\mathbb H$
sending $\bar v\otimes w$ to $v\otimes\mathbf j w$ is an isomorphism
since $\mathbf j z=\bar z\mathbf j$ for $z\in\mathbb C$ and
$\mathbf j$ is invertible. We apply these constructions to
reduced classes on suspensions in negative degrees. Tensoring with
a real bundle $a$ gives $h(c_{\mathbb C}(a)x)=a\,h(x)$, so the
construction respects real Bott periodicity.

\smallskip\noindent\emph{The two coefficient maps.}
We calculate $h$ using Fok's table for complexification and
realification, which he denotes by $c$ and $r$.
Write $b\in\KU^{-2}(\mathrm{pt})$
for the reduced tautological line on $\CP^1$, Fok's $\beta$.
Let $u_{\mathbb H}$ be the reduced quaternionic Hopf line on
$\mathbb{HP}^1\cong S^4$. Its underlying real class $u_{\R}$ is
Fok's generator $\mu$ in degree $-4$
\cite[Proposition~2.29(1), p.~10]{fok2014}.
We keep his $\eta$ in degree $-1$. Restoring the real Bott unit
$B_{\R}$ of degree $-8$ in the table graded modulo eight
\cite[Proposition~2.29(1)--(2), p.~10]{fok2014} gives
\[
 \begin{aligned}
 u_{\R}^2&=4B_{\R},& c_{\mathbb C}(u_{\R})&=2b^2,&
 c_{\mathbb C}(B_{\R})&=b^4,\\
 r_{\R}(1)&=2,& r_{\R}(b)&=\eta^2,& r_{\R}(b^2)&=u_{\R}.
 \end{aligned}
\]
The last equality in the first row follows by complexifying the
first and using that $\KU^{-8}(\mathrm{pt})$ is torsion free.
The complex class underlying $u_{\mathbb H}$ equals its conjugate
via $J$. Their sum is $c_{\mathbb C}(u_{\R})=2b^2$, so the complex
class is $b^2$.

To compare $h$ with $r_{\R}$, tensor $u_{\mathbb H}$ externally over
$\mathbb C$ with a reduced quaternionic class $y$ on $S^k$ and
take the real form fixed by $J\otimes J$. This pairing of bundles
extends by bilinearity to virtual classes. The product vanishes
on $S^4\vee S^k$ and comes from a unique class
$T(y)\in\widetilde{\KO}^0(S^4\wedge S^k)=\KO^{-k-4}(\mathrm{pt})$,
since the projections split restriction to the wedge in reduced
cohomology in every degree.

For $y=h(x)$ the splitting
$\mathbb H=\mathbb C\oplus\mathbb C\mathbf j$ gives the underlying complex
class $x+\bar x$. The involution exchanges the two summands
after tensoring, so projection onto the first identifies the fixed
vectors with that summand as a real bundle. Hence
\[
 T(h(x))=r_{\R}(b^2x).
\]
Also $T(u_{\mathbb H})=B_{\R}$ since its complexification is $b^4$ and
$c_{\mathbb C}$ is injective in degree $-8$. Thus $T$ identifies the infinite
cyclic groups in degrees $-4$ and $-8$ with these choices of sign.
Using $r_{\R}(c_{\mathbb C}(a)x)=a\,r_{\R}(x)$ gives
\[
 T(h(b^2))=r_{\R}(b^4)=2B_{\R},\qquad
 T(h(b^3))=r_{\R}(b^5)=B_{\R}\eta^2\ne0 .
\]
Here $\eta^2$ generates $\KO^{-2}(\mathrm{pt})$ by Fok's table.
Thus $h(b^2)=2u_{\mathbb H}$, and $h(b^3)$ generates
$\KSp^{-6}(\mathrm{pt})=\Z/2$. These are the two coefficient maps
used in Section~\ref{sec:05-five}.

\subsection{The first differentials}

For a finite CW complex $X$ we filter $E^k(X)$ by the kernels of
restriction to $X^{(p-1)}$. In the Atiyah--Hirzebruch spectral
sequence column $p$ records the cells of dimension $p$ and row $q$
the coefficient degree. The term $E_\infty^{p,q}$ is the quotient
of filtration $p$ by filtration $p+1$ in degree $p+q$.
We first use \cite[\S3.2, p.~23 before Lemma~3.12, and
Lemma~3.13, p.~24]{zibrowius2014}. The latter lemma assumes a
connected finite-dimensional CW complex. We apply it on each
component, since restriction to skeleta and the cohomology groups
split over the finitely many components.

\begin{theorem}\label{thm:ku-ahss}
For a finite CW complex $X$, the skeletal spectral sequence for complex
K-theory has $E_2^{p,q}=H^p(X;\KU^q(\mathrm{pt}))$
and differential of bidegree $(r,1-r)$. It has $d_2=0$ and
$d_3=\beta\Sq^2\rho$ on the integral rows, where $\rho$ is reduction
modulo two and $\beta$ is the integral Bockstein.
For a complex line $L$, the filtration-two class of $[L]-1$ is $c_1(L)$ up to sign.
\end{theorem}

Zibrowius writes $\pi$ for $\rho$ and leaves the sign open.
We identify the oriented two-sphere with $\CP^1$ in its complex
orientation. On collapsing the boundary of the positive two-cell,
the class $[\gamma]-1$ of the tautological line is $b$ by our
choice of generator. The class $c_1(\gamma)$ evaluates to $-1$ since a
nonzero linear form gives a section of the dual with one simple
zero. Thus in units of $b$ the coefficient is $-c_1(L)$.
Indeed $\CP^1\to\CP^j$ detects $H^2$ for every $j\ge1$, and we can
classify $L$ in some $\CP^j$ since $X$ is finite.
Using $-b$ reverses the sign.
In Section~\ref{sec:05-five} the cube is read modulo two under
$h$ in degree $-6$ by Theorem~\ref{thm:ko-quaternionification},
so either choice gives the same class.

\smallskip\noindent\emph{The sign of an integral coefficient.}
In twisted $\KO$ we glue local copies of the $\KO$ spectrum by
equivalences of $\KO$-modules. Classes of degree $k$ are homotopy
classes of sections after fibrewise suspension by $k$. We keep
this degree separate from the twist. For the twists considered
here, a pair $\sigma=(\sigma_1,\sigma_2)$ of classes in degrees
one and two specifies the gluing up to equivalence. We
write $\Z_{\sigma_1}$ for the integers with transport around a loop
$\ell$ given by $(-1)^{\langle\sigma_1,\ell\rangle}$.

We use the topological sequence of Grady and Sati
\cite[\S3.1, (3.1), p.~16, and Proposition~18, pp.~21--22]{grady2019}.
We follow the cohomological indices of Proposition~18. A subscript
on the homotopy groups in (3.1) must therefore be read with the
opposite sign from the row index. For instance the coefficient in
row $-1$ is $\pi_1\KO$. Their reduction $r$ is our $\rho$.
The pair in the next statement indexes the twist on the base.
We give the conversion from a Thom class below.

\begin{theorem}\label{thm:twisted-ko-ahss}
Let $X$ be a finite CW complex and let a real K-theory twist be represented
by $(\sigma_1,\sigma_2)\in H^1(X)\times H^2(X)$.
The twisted skeletal spectral sequence has the sign local system
specified by $\sigma_1$ on its integral coefficient rows and constant
coefficients on its $\mathbb Z/2$ rows. With differential bidegree
$(r,1-r)$, its $d_2$ is
\[
\begin{cases}
(\Sq^2+\sigma_1\Sq^1+\sigma_2\mathbin{\smile}-)\rho,
 &q\equiv0\pmod8,\\
\Sq^2+\sigma_1\Sq^1+\sigma_2\mathbin{\smile}-,
 &q\equiv-1\pmod8.
\end{cases}
\]
Here $\rho$ reduces the possibly twisted integral coefficient system
modulo two.
\end{theorem}

With Theorem~\ref{thm:ko-quaternionification} the nonzero rows are
\[
 E_2^{p,q}=
 \begin{cases}
 H^p(X;\Z_{\sigma_1}) & q\equiv 0,-4\pmod 8,\\
 H^p(X;\Ftwo)         & q\equiv -1,-2\pmod 8 .
 \end{cases}
\]
Sign changes disappear modulo two. The degree-two twist acts by
cup product in $d_2$ even though it leaves the coefficient groups
unchanged.

Proposition~18 uses \v{C}ech cohomology. We can use a finite
simplicial model by successively approximating the attaching
maps simplicially. A cellular homotopy equivalence induces an
isomorphism from page two by the cohomology description of that
page. The covers by open vertex stars in successive subdivisions
are cofinal. Each nonempty intersection is contractible, so the
cochains of the cover are simplicial cochains with the indicated
transport.

We compare the filtration by simplicial degree of the realized
ordered \v{C}ech nerve with the skeletal filtration of the
subdivision. For each $p$-simplex of the subdivision, the realization
has a copy of that simplex times the intersection of the open stars
of its vertices. Forgetting the point in the intersection gives the
projection to the subdivision. On each filtration quotient this is
an equivalence, since the intersection is contractible and the
boundary of the simplex belongs to the preceding layer.
The projection to the point in the intersection gives the original
map to the base. Both points lie in a common simplex, so straight
lines give a homotopy between the projections and identify their
pullbacks of the twist.

For $\KSp$ we use $\sigma=0$ and read row $q-4$ of $\KO$.
In particular, the $d_2$ maps out of rows $-4$ and $-5$ in $\KSp$ are
$\Sq^2\rho$ and $\Sq^2$. The comparison of third differentials
in Section~\ref{sec:05-five} uses quaternionification and
Theorem~\ref{thm:ku-ahss}. It requires no formula for a twisted
third differential.

\subsection{The twist of a Thom class}

For a real bundle $\xi$ write $\omega(\xi)=(w_1(\xi),w_2(\xi))$.
We use the convention fixed just after Lemma~3.3.3 in
\cite[\S3.3, pp.~22--23]{hebestreit2019}.
For bundle twists the rule for composition is the Whitney formula
in the first two degrees,
\[
 (a,b)\star(a',b')=(a+a',b+b'+aa'),\qquad
 (a,b)^{-1}=(a,b+a^2).
\]
This is the product on the degree-one and degree-two coordinates
of the real graded Brauer group
\cite[Lemma~4 and Theorem~6]{donovan1970}.
In particular $\omega(-\xi)=\omega(\xi)^{-1}$.
The alternative coordinates $(a,b+a^2)$ give the same composition
rule, since $(a+a')^2=a^2+(a')^2$.

We take the twist on the relative Thom class as in Hebestreit and
Joachim \cite[Theorem~4.1.2, Proposition~4.1.5, Remark~4.1.6
and Proposition~4.1.7, pp.~29--30]{hebestreit2019}. A spin
structure lifts the oriented frame bundle to the spin group.
Theorem~4.1.2 identifies the orientation in this case.
Proposition~4.1.5 gives the fibre generators and the module
pairing. The discussion before Proposition~4.1.7 gives the Thom
isomorphism, displayed there for the universal bundle.

\begin{theorem}\label{thm:twisted-ko-thom}
Let $\xi$ be a real rank-$r$ bundle on a finite CW complex $X$.
There is a Thom class in real K-theory of degree $r$ with twist
$(w_1(\xi),w_2(\xi))$. Its Thom isomorphism uses the module pairing
of twisted and ordinary real K-theory. A spin structure gives an
untwisted Thom class for a spin bundle.
\end{theorem}

For $\pi\colon D(\xi)\to X$ write $U_\xi$ for such a class. We use
the notation $\KO^k(X;\omega)$ for the twist in this convention.
Multiplication by $U_\xi$ gives
\[
 \KO^k(X)\ \xrightarrow{\ \cong\ }\
 \KO^{k+r}(D(\xi),S(\xi);\pi^*\omega(\xi)).
\]
For $k=0$ the image of $1$ restricts to the suspended unit in each
trivialized fibre with the chosen orientation. On a relative cell
of the base multiplication is therefore the suspension isomorphism.
The exact sequences of successive skeleta give the isomorphism
also for finite CW pairs. We use the zero-section pullback of the
chosen $U_\xi$ for the Euler class.

For a virtual bundle $\xi-\zeta$ choose $\zeta\oplus\zeta'\cong \ell\eps$.
Desuspend the Thom class for $\xi\oplus\zeta'$ by $\ell$.
Its degree is $\rank\xi-\rank\zeta$ and its twist is
$\omega(\xi)\star\omega(\zeta)^{-1}$.

\smallskip\noindent\emph{Moving the twist to the base.}
Grady and Sati put the twist on the base when the Thom space
has ordinary $\KO$ coefficients, as in their line example
\cite[\S3.1, Remark~4, pp.~17--18]{grady2019}.
To see which pair enters Theorem~\ref{thm:twisted-ko-ahss}, take
a complement $\nu$ with $\xi\oplus\nu\cong n_0\eps$, $n_0>r$.
Multiply on the disk pair of $\nu$ by the Thom class of the
pullback of $\xi$. The product disk pair over $X$ is the disk
pair of the sum for the maximum norm. This gives
\[
 \widetilde{\KO}^{k+n_0-r}(\Th(\nu))
 \ \xrightarrow{\ \cong\ }\
 \KO^{k+n_0}(D(n_0\eps),S(n_0\eps);\omega(\xi))
 \ \cong\ \KO^k(X;\omega(\xi)).
\]
We suppress pullbacks of the twist. The same multiplication works
over each pair of successive skeleta and commutes with the boundary
maps up to sign, since the Thom factor extends over the whole base.
A cell of dimension $p$ contributes a Thom cell of dimension
$p+n_0-r$ on the left. Thus the comparison preserves coefficient
degrees and identifies the second differentials.

On integral rows reversing a frame of $\nu$ reverses the fibre
generator. This gives the sign system of $w_1(\nu)=w_1(\xi)$.
Reduction gives the same mod-two Thom generator on every cell.
Let $U_\nu$ be the mod-two Thom class of this positive-rank bundle
as in Theorem~\ref{thm:thom}. Apply the untwisted $d_2$, using
$x=\rho a$ for a class $a$ on row zero and $x$ itself on row
$-1$. Cartan's formula gives
\[
 \Sq^2(xU_\nu)
   =\bigl(\Sq^2 x+w_1(\nu)\Sq^1 x+w_2(\nu)x\bigr)U_\nu .
\]
Thus for the twist on $U_\xi$ the pair to enter in the differential
is
\[
 \sigma=\omega(\nu)=\omega(\xi)^{-1}
       =\bigl(w_1(\xi),w_2(\xi)+w_1(\xi)^2\bigr).
\]
This calculation only compares bundle twists. For
$\lambda=\lambda_6$ on $\PSO(6)$, Theorem~\ref{thm:lifts} with
$s=2$ and $m=3$ gives $t^2=0$ for $t=w_1(\lambda)$.
Thus $(t,0)$ is its own inverse. In both conventions the twist
of $\lambda\oplus4\lambda$ is $(t,0)$ since
$w(4\lambda)=(1+t)^4$.

\smallskip\noindent\emph{The four coordinates with a spin structure.}
For a quaternionic line the two half-spin bundles give the Euler
class directly. Theorem~\ref{thm:ko-quaternionification} identifies
the Grothendieck group $\KSp^0$ of quaternionic bundles with
$\KO^{-4}$, hence with $\KO^4$ by real Bott periodicity.
Freed and Hopkins write the Euler class in $\widetilde{\KO}^4$
\cite[\S6.2.6, pp.~35--36, (6.19) and the explanation following it]{freed2021}.
Indeed, the difference of the two lines has rank zero.

\begin{theorem}\label{thm:quaternionic-euler}
Let $M$ be a quaternionic line bundle on a finite CW complex $X$ and
let $M_{\R}$ have the spin structure induced by $\operatorname{Sp}(1)$.
Up to the choice of orientation sign, its real K-theory Euler class is
$[\mathbb H]-[M]\in\KO^4(X)=\KSp^0(X)$.
\end{theorem}

In the convention of Freed and Hopkins the second factor of
$\Spin(4)=\operatorname{Sp}(1)\times\operatorname{Sp}(1)$
acts on the right. Our right quaternionic lines have changes of
frame acting on the left. Conjugating $v\mapsto qv$ by quaternionic
conjugation gives $v\mapsto v\bar q$. Conjugation reverses the real
orientation. The half-spin bundles are the trivial line and $M$,
and reversing their order negates the class. Section~\ref{sec:05-five}
uses Theorem~\ref{thm:quaternionic-euler} in the displayed order
for $M=\lambda\otimes_{\R}\mathbb H$ on the compact manifold
$\PSO(6)$. Its scalar transitions lift through $\operatorname{Sp}(1)$.
We multiply its spin Thom class by the line Thom class using
Theorem~\ref{thm:twisted-ko-thom}. The coefficient in $(6,-6)$
for $\KSp^0$ lies in $(6,-2)$ for $\KO^4$. The line contributes
$(1,0)$. The pairing $\Z_t\otimes\Z/2\to\Z/2$ reduces the first
factor modulo two. Thus we read the product in $(7,-2)$ for
twisted $\KO^5$.

\smallskip\noindent\emph{A single fit.}
Let $s\ge2$ be dyadic and $m\ge3$ odd. Put $D=sm$ and $r=3s-1$.
For $s=2$ we have $r=5$ and $D=2m\ge6$, so the Euler class
test of Theorem~\ref{thm:five} gives the nonsection assertion
of Theorem~\ref{thm:even}. The restricted secondary value gives
the other cases.

Take an admissible configuration of $D+r$ labels in $\R^D$ and a
continuous odd $f\colon\R^D\to\R$. Order the labels with a basis
first. For each remaining label, subtract its expansion in this
basis to get a relation. These $r$ relations have the identity
matrix on the last $r$ labels, so they form a basis of the
$r$-dimensional relation space. The residual $F$ of
Proposition~\ref{prop:residual} in this basis records the errors
at the last $r$ labels. Since $D$ is even, $-g\in\SO(D)$
for every $g\in\SO(D)$. Oddness gives $F(-g)=-F(g)$, so
\[
          [g]\longmapsto [g,F(g)]
\]
defines a continuous section of $r\lambda_D$ over $\PSO(D)$.
By Theorem~\ref{thm:even} this section vanishes at some $[g]$.
Thus $F(g)=0$, and the first assertion of
Proposition~\ref{prop:residual} gives a fit to all $sm+3s-1$
labels at that rotation.

\clearpage
\phantomsection

\end{document}